\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{booktabs,array,longtable}
\usepackage{enumitem}
\usepackage{seqsplit}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{extlink}{RGB}{0,104,74}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\usepackage[colorlinks=true,linkcolor=linkred,citecolor=citeblue,urlcolor=extlink,bookmarksnumbered=true,pdflang=en,pdfauthor={Santiago Pineda Montoya},pdftitle={Simple prime divisors of power sums, binary recurrences and consecutive products}]{hyperref}
\newcommand{\Cutoff}{11}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\spart}{sp}
\newcommand{\fu}{\mathfrak u}
\newcommand{\fv}{\mathfrak v}
\newcommand{\fw}{\mathfrak w}
\newcommand{\gz}{\gamma_0}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\detokenize{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\bignum}[1]{\texttt{\seqsplit{#1}}}
\newcommand{\hexagon}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\numberwithin{equation}{section}
\allowdisplaybreaks
\makeatletter
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{\normalsize\centering
    #1{\textsc{#2}.\enspace}#3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother
\setlist[enumerate]{leftmargin=2.4em}
\newcommand{\NumMq}{180}
\newcommand{\NZero}{84}

\newcommand{\AZero}{48}
\newcommand{\AMaxTab}{49}
\newcommand{\NumHigh}{8571}
\newcommand{\NumHighPrime}{1286}
\newcommand{\NumLowLines}{4061}
\newcommand{\NumLowAll}{4065}

\newcommand{\NumLookup}{133}
\newcommand{\NumLines}{43151}
\newcommand{\MaxDigits}{317}
\newcommand{\LargeCut}{16}

\newcommand{\NaTable}{\begin{array}{r|rrrrrrrrrrrr}
a&2&3&4&5&6&7&8&9&10&11&12&13\\
N_a&466&294&233&200&180&166&155&147&140&134&130&125\\
\hline
a&14&15&16&17&18&19&20&21&22&23&24&25\\
N_a&122&119&116&114&111&109&107&106&104&103&101&100\\
\hline
a&26&27&28&29&30&31&32&33&34&35&36&37\\
N_a&99&98&97&96&95&94&93&92&91&91&90&89\\
\hline
a&38&39&40&41&42&43&44&45&46&47&48&49\\
N_a&89&88&87&87&86&86&85&85&84&84&84&83\\
\end{array}}
\newcommand{\SsevenPrime}{59649589127497217}
\newcommand{\SeightPrime}{1238926361552897}
\newcommand{\Pfourten}{821}
\newcommand{\Rseven}{119809}
\newcommand{\Reight}{34303}
\newcommand{\Rnine}{21503}
\newcommand{\Rten}{85386449571091580927}
\newcommand{\Pthreesevensix}{10779169}

\begin{document}

\title[Simple prime divisors]{Simple prime divisors of power sums,\\ binary recurrences and consecutive products}

\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\thanks{Research draft prepared with AI assistance. The author has not yet completed a line-by-line review. See the disclosure at the end of the paper.}
\date{Revision of 18 December 2026.}

\begin{abstract}
The simple part is the product of the primes dividing a nonzero
integer exactly once.
Under a rational height comparison and two inputs on triples of
consecutive integers, every $\binom Nk$ with $3\le k\le N/2$
has a prime divisor $p>k$ of multiplicity one, except
$\binom{50}3=140^2$. For $k\le12$ we verify this unconditionally
through $N=10^{15}$. We give a second conditional proof for
$k=11,12$, exclude powerful consecutive products of every length
at least three under stated hypotheses, bound the powerful part of
binomial coefficients and locate minimizing blocks for nondecreasing
positive prime weights.

For coprime $a>b\ge1$ and every $n\ge11$, each of $a^n-b^n$
and $a^n+b^n$ has a prime divisor of multiplicity one.
This unconditional result is verified in Lean. The proof uses
OpenAI's cyclic spectral inequality and exact finite certificates.
For $n\ge5$ we also exclude both signs unconditionally when
$a^n\le2^{105}$. The same finite bound holds for two different
powers of coprime positive bases when each exponent is at least
eight. Two further Gaussian comparisons give conditional
exclusions for both signs from exponents eight and six.
A degree-thirty-two comparison
gives $5\log a<641$ for any exception at five. We give infinite
families at three and four, treat unequal nine-full inputs and
even indices, and obtain a separate bound via a modified Witt transfer.
An explicit hypothesis on truncated radicals would give the sharp
cutoff five, remove the height restriction for unequal powers,
classify consecutive powerful pairs containing a
three-full term and settle the cubic case of Goormaghtigh's equation.

We obtain conditional lists for $2^n\pm1$, Fibonacci, Lucas and
Pell numbers, Pell half companions and repunits. We study simple
primitive divisors, non-Wieferich primes and rank classes, with
an Euler product under rational $abc$. Baker's explicit conjecture
gives alternative classifications and bounds for four unfactored
cofactors at exponent eighty-three. Applications include gaps
between full integers and around factorials. Any additional
Goormaghtigh solution forces an $abc$ triple of quality above
$23/21$ and, outside five exponent pairs, merit above $120$.
An explicit power-gap hypothesis would exclude them all.
\end{abstract}

\maketitle
{\small\tableofcontents}

\section{Introduction}

A powerful integer has no prime factor of multiplicity one.
This observation suggests three questions in increasing order of
precision. Is there such a prime, can it be required to occur for
the first time at a prescribed index, and how large is the product
of all such primes? For a sum of two powers, the first question leads
to a bound on the exponent. For a Lucas sequence, the second takes us
from the whole term to its cyclotomic factors. For consecutive
integers the third question becomes essential because a prime can
cease to be simple when the terms are multiplied. Throughout the
paper we keep track of the same quantity, the simple part, and
state separately the height comparison and the finite computation
used to control it.

A positive integer is \emph{$k$-full} if every prime dividing it does so to order at least $k$, and \emph{powerful} if it is $2$-full; here the \emph{order} of a prime $p$ in a nonzero integer $T$ is the exponent $v_p(T)$ of $p$ in the factorization of $T$. The integer $1$ is $k$-full for every $k$. Erd\H{o}s asked whether $2^n\pm1$ and $n!\pm1$ are powerful for only finitely many $n$; this is Problem~936 in the list maintained by Bloom~\cite{Bloom936}, where it is attributed to~\cite{Er76d}. For $2^n+1$, and more generally for the sum of the $n$th power of a fixed positive integer and a fixed positive integer coprime to it, finiteness follows from the $abc$ conjecture by~\cite[Theorem~2.3]{CrowdMath}. For the terms of a Lucas sequence, which include $2^n-1$ and the Fibonacci numbers, it follows from $abc$ by Ribenboim and Walsh~\cite{RW} when the discriminant is positive and by Yabuta~\cite[Theorem~2.3]{Yabuta} for nondegenerate pairs of negative discriminant. These qualitative arguments do not provide the finite lists. The recent preprint of Goel~\cite[Corollary~3.3]{Goel} gives the explicit bound $n<1000$ for powerful $2^n\pm1$ under its spectral inputs. Combined with the elementary part of our proof, that bound would also suffice for the base-two list.

The corresponding questions for perfect powers are settled. The only perfect power among the numbers $2^n\pm1$ with $n\ge 2$ is $2^3+1=9$, a classical fact contained in Mih\u{a}ilescu's theorem~\cite{Mih}. Bugeaud, Mignotte and Siksek~\cite{BMS} proved that the perfect powers among the Fibonacci numbers are $0$, $1$, $8$, $144$ and among the Lucas numbers $1$ and $4$. A powerful number need not be a perfect power, and the orders of its primes may have greatest common divisor one, as in $72=2^3 3^2$. What a classification of powerful terms requires is a prime of order exactly one in every other term.

Throughout, $a>b\ge1$ are coprime integers, and $n$ is an exponent or an index whose range is stated each time. For $n\ge 12$ the quotient $(a^n-b^n)/(a-b)$ has a prime divisor of order one or two under the dihedral height comparison~\cite[Theorem~1.1]{PM-III}, where the second base may also be negative; for $b=1$ this is part of~\cite[Theorem~8.1]{OAI-Beal}. That excludes cube-full values and leaves the powerful ones. The inequality for three truncated radicals of~\cite[Theorem~9.4]{PM-VI} treats a primitive sum of three integers and charges, with explicit constants of moderate size, the primes whose order in the first, second and third term is below two, three and twelve respectively. Two elementary observations make it applicable to binary recurrences. First, the Lucas sequences $(U_n)$, $(V_n)$ with integer parameters $P$, $Q$ and discriminant $D=P^2-4Q$, whose definition is recalled before Theorem~\ref{thm:lucas}, satisfy $V_n^2-DU_n^2=4Q^n$, a relation between a square, $D$ times a square and four times a perfect $n$th power. Second, the square of a powerful number is $4$-full, so that it may occupy the position in which orders below three are charged. For the parameters $P=a+b$ and $Q=ab$, where $U_n=(a^n-b^n)/(a-b)$ and $V_n=a^n+b^n$, the relation reads
\begin{equation}\label{eq:squares}
(a^n+b^n)^2-(a^n-b^n)^2=4(ab)^n ,
\end{equation}
and it places $a^n-b^n$ and $a^n+b^n$ in the same configuration as the Fibonacci and Lucas numbers.

\subsection{Main results}

Most statements use one or both of the rational and Gaussian spectral comparisons assumed in~\cite[Theorem~9.4]{PM-VI}; they form Hypothesis~\ref{hyp:T} and are recalled in Section~\ref{sec:input}. Theorems~\ref{thm:goor}(a) and~\ref{thm:even} depend instead on the height hypothesis of~\cite{PM-I}. For a nonzero integer $T$ let
\[
\rad(T)=\prod_{p\mid T}p,\qquad \spart(T)=\prod_{v_p(T)=1}p
\]
be the radical of $T$ and the product of the primes of order one, the \emph{simple part} of $T$. Thus $|T|$ is powerful exactly when $\spart(T)=1$. Logarithms are natural, and finite decimals in inequalities are exact rationals.

\begin{maintheorem}[The numbers $2^n\pm1$]\label{thm:two}
Assume the Gaussian comparison of Hypothesis~\ref{hyp:T}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $n\ge 1$ the integer $2^n-1$ is powerful only for $n=1$, and $2^n+1$ is powerful only for $n=3$. The same holds if the rational comparison is assumed in place of the Gaussian one.
\item For every $n\ge 1$ and either sign,
\[
\log\spart(2^n\pm1)>\frac{17}{267}\,n\log 2-20.58 .
\]
\end{enumerate}
\end{maintheorem}
\noindent\hyperref[proof:two]{\textit{Proof on page~\pageref*{proof:two}.}}\quad Part~(a) settles the part of Problem~936 that concerns $2^n\pm1$, with the list, under either comparison. The finiteness arguments of~\cite{CrowdMath,RW} use $abc$ without an explicit bound. The proof has two steps. The inequality gives $n\le 449$ under the Gaussian comparison and $n\le 1040$ under the rational comparison; and for every $2\le n\le 1082$ an explicit prime of order one in $2^n-1$, and in $2^n+1$ when $n\ne3$, is exhibited. The second step is unconditional. Part~(b) is the quantitative form: the simple part of $2^n\pm1$ exceeds $10^{-9}\,2^{n/16}$. The displayed logarithmic bound becomes positive at $n=467$.

\begin{maintheorem}[Differences and sums of high powers]\label{thm:powers}
Let $a>b\ge 1$ be coprime integers, $n\ge 1$, and let $T$ be one of $a^n-b^n$, $a^n+b^n$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Assume the Gaussian comparison of Hypothesis~\ref{hyp:T}. If $n\ge 12$, then
\[
2.34\log T-2\log(a^n+b^n)<109.88+5.34\log\spart(T).
\]
The depth refinement also gives
\[
 2.5068\log T-2\log(a^n+b^n)<101+5.5068\log\spart(T).
\]
In particular $\log\spart(a^n+b^n)>0.092\log(a^n+b^n)-18.35$.
\item Unconditionally, if $n\ge\Cutoff$, each of $a^n-b^n$ and $a^n+b^n$ has a prime divisor of multiplicity one. In particular neither integer is powerful.
\item Assume the Gaussian comparison of Hypothesis~\ref{hyp:T}. If $a\le 12$ and $n\ge 2$, then $T$ is powerful exactly in the following eleven cases:
\begin{gather*}
3^2-1=2^3,\quad 5^2-3^2=2^4,\quad 5^2-4^2=3^2,\quad 9^2-7^2=2^5,\quad 11^2-7^2=2^3 3^2,\\
4^2+3^2=5^2,\quad 11^2+2^2=5^3,\quad 12^2+5^2=13^2,\\
2^3+1=3^2,\quad 8^3-7^3=13^2,\quad 11^3-2^3=3^3 7^2 .
\end{gather*}
\end{enumerate}
\end{maintheorem}
\noindent\hyperref[proof:powers]{\textit{Proof of (a) and (c), p.~\pageref*{proof:powers}.}}\quad \hyperref[proof:powers-unconditional]{\textit{Unconditional proof of (b), p.~\pageref*{proof:powers-unconditional}.}} Under $abc$, \cite[Theorem~2.2]{CrowdMath} gives finiteness for powerful values of $a^n+b^n$ at each fixed $n\ge5$. Part~(b) excludes them uniformly in the bases and for both signs from $n=11$ onwards. The Lean proof lowers the previous formalized threshold from $32$ to $11$ and is archived in~\cite{PM-lean-eleven}. Propositions~\ref{prop:index}, \ref{prop:gauss-small} and~\ref{prop:eleven} give estimates and a finite test for the earlier Gaussian argument. Compared with~\cite[Theorem~1.1]{PM-III}, which gives a prime of order one or two in $(a^n-b^n)/(a-b)$ for all $n\ge 12$, part~(a) produces primes of order exactly one, with total logarithmic weight growing linearly in $n$, at the cost of a threshold in the size of $a^n$ and of a different comparison. Part~(c) is the complete list for the pairs of bases of the Cunningham tables~\cite{BLSTW} and of their homogeneous extension. It contains $72$ and $1323$, which are not perfect powers, and no exponent above three. For $n=1$ the question is whether $a-b$ or $a+b$ is powerful, and for $n=2$ there are infinitely many powerful values, for instance the squares $a^2+b^2$ of the primitive Pythagorean triples. For both signs, exponents $3,4$ admit infinite families even after perfect powers are removed (Proposition~\ref{prop:smallfamilies}). For $b=1$, Theorem~\ref{thm:consec} bounds $a^n$ whenever $n\ge3$ and either sign is powerful. Proposition~\ref{prop:sixth} treats $a^6-b^6$ under~\cite[Hypothesis~3.1(ii),(iii)]{PM-IV} and gives an unconditional verification up to $a=2^{20}$.

\begin{maintheorem}[Fibonacci and Lucas numbers]\label{thm:fib}
Assume the Gaussian comparison of Hypothesis~\ref{hyp:T}. Let $F_n$ and $L_n$ be the Fibonacci and Lucas numbers, with $F_0=0$, $F_1=1$, $L_0=2$, $L_1=1$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $n\ge1$, $F_n$ is powerful only for $n\in\{1,2,6,12\}$, that is, only $F_n\in\{1,8,144\}$.
\item For $n\ge0$, $L_n$ is powerful only for $n\in\{1,3\}$, that is, only $L_n\in\{1,4\}$.
\end{enumerate}
\end{maintheorem}
\noindent\hyperref[proof:fib]{\textit{Proof of (a), p.~\pageref*{proof:fib}.}}\quad\hyperref[proof:fibB]{\textit{Proof of (b), p.~\pageref*{proof:fibB}.}}\quad The authors of~\cite{BMS} determine the perfect powers unconditionally. The proof of finiteness of powerful terms in~\cite{RW} assumes $abc$. Theorem~\ref{thm:fib} shows that, under the Gaussian comparison, the powerful terms are exactly the perfect powers. The inequality gives $n\le 799$ for $F_n$ and $n\le 753$ for $L_n$, and Tables~\ref{tab:F} and~\ref{tab:L} supply the primes of order one.

The Fibonacci case is an instance of a general index bound. For nonzero coprime integers $P$, $Q$ with $D=P^2-4Q\ne0$ let $(U_n)$ and $(V_n)$ be the Lucas sequences, defined by $U_0=0$, $U_1=1$, $V_0=2$, $V_1=P$ and the recurrence $u_{n+1}=Pu_n-Qu_{n-1}$. They satisfy $V_n^2-DU_n^2=4Q^n$ (Lemma~\ref{lem:squared}).

\begin{maintheorem}[Lucas sequences]\label{thm:lucas}
Assume Hypothesis~\ref{hyp:T}. Let $P$, $Q$, $D$, $U_n$, $V_n$ be as above, let $n\ge 1$, and suppose $n\ge 11$ if $|Q|\ge 2$. Put $E_n=\max\{V_n^2,\,|D|U_n^2,\,4|Q|^n\}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $U_n\ne0$ and $|U_n|$ is powerful, then $\log E_n<2324+136\log\rad(2D)$.
\item If $|V_n|$ is powerful, then $\log E_n<2371+77\log\rad(2D)$.
\end{enumerate}
If $D>0$ and $\alpha$ is the root of $t^2-Pt+Q$ of larger absolute value, then $E_n\ge \alpha^{2n}$; in every case $E_n\ge 4|Q|^n$. Hence the index of a powerful term is explicitly bounded in terms of $(P,Q)$ whenever $D>0$ or $|Q|\ge2$.
\end{maintheorem}
\noindent\hyperref[proof:lucas]{\textit{Proof on page~\pageref*{proof:lucas}.}}\quad This is the explicit counterpart, under Hypothesis~\ref{hyp:T}, of the finiteness theorems of~\cite{RW,Yabuta} under $abc$. Section~\ref{sec:uniform-Lucas} gives uniform bounds for nonperiodic pairs. For $D>0$ the Gaussian comparison suffices for $n\le648$ for $U_n$ and $n\le579$ for $V_n$ when the absolute value is powerful. For $D<0$ and $Q\ge2$ the two comparisons give $n\le3894$ and $n\le3726$, respectively.

\begin{maintheorem}[Consecutive full integers]\label{thm:consec}
Assume the Gaussian comparison of Hypothesis~\ref{hyp:T}. If $c$ and $c+1$ are positive integers of which one is $2$-full and the other is $3$-full, then $c+1<e^{624}$. More generally, for distinct positive integers $c_2,c_3$ that are respectively $2$-full and $3$-full,
\[
 \max(c_2,c_3)<e^{624}|c_2-c_3|^{1100/17}.
\]
\end{maintheorem}
\noindent\hyperref[proof:consec]{\textit{Proof on page~\pageref*{proof:consec}.}}\quad Erd\H{o}s asked whether there is a $2$-full integer $c$ with $c+1$ $3$-full, and whether two consecutive integers can both be $3$-full; see~\cite{Bloom366}. The pairs $(8,9)$ and $(12167,12168)$ have the $3$-full member first. Theorem~\ref{thm:consec} bounds all such pairs, in either order. The bound is effective and far beyond enumeration, so it does not settle either question. Since a perfect $n$th power with $n\ge3$ is $3$-full, it contains the following statement, which complements Theorem~\ref{thm:powers} for $b=1$ and the exponents below eleven: if $a\ge2$, $n\ge3$ and $a^n-1$ or $a^n+1$ is powerful, then $a^n<e^{624}$.

Corollary~\ref{cor:unit425} improves the unit-gap bound to $e^{425}$ and to $e^{402}$ for an odd $3$-full member.

\begin{maintheorem}[Goormaghtigh's equation]\label{thm:goor}
Let $x>y\ge2$ and $n>m\ge3$ be integers satisfying
\[
\frac{x^m-1}{x-1}=\frac{y^n-1}{y-1}.
\]
\textup{(a)} If $m\ge4$, assume~\cite[Hypothesis~2.1]{PM-I}. Then $m\le31$ or $m=33$ with $n$ odd and $51\le n\le73$. In both cases
\[
 (n-15.654)\log y<26\log 2+31.308\log x.
\]
\textup{(b)} If $m=3$, assume the Gaussian comparison of Hypothesis~\ref{hyp:T} also with proportionality factor $0.42$ in the positive weights for this part. Apart from $(x,y,n)=(5,2,5),(90,2,13)$, both $y$ and $n$ are even, $y>2^{27}$ and $10\le n\le48$. In particular this case has only finitely many solutions, with an explicit upper bound in~\eqref{eq:goor-baker}.
\end{maintheorem}
\noindent\hyperref[proof:goor]{\textit{Proof on page~\pageref*{proof:goor}.}}\quad Goormaghtigh~\cite{Goor} observed the two solutions with common values $31$ and $8191$. It is conjectured that these are the only ones. For unconditional results see~\cite{DLS,NS,BS,HeTogbe,BGM}. Part~\textup{(b)} settles the case $m=3$ with $n$ odd under its stated hypothesis.

The next three theorems apply the configuration~\eqref{eq:squares} to further sequences and to two consequences of Theorem~\ref{thm:powers}. Let $(P_n)$ be the Pell numbers, $P_0=0$, $P_1=1$, $P_{n+1}=2P_n+P_{n-1}$, and let $(R_n)$ be their half companions, $R_0=R_1=1$, $R_{n+1}=2R_n+R_{n-1}$; then $R_n^2-2P_n^2=(-1)^n$. For an integer $a\ge 2$ the numbers
\[
\rho_n(a)=\frac{a^n-1}{a-1},\qquad \rho'_n(a)=\frac{a^n-(-1)^n}{a+1}\qquad(n\ge 1)
\]
are the repunits of length $n$ in the bases $a$ and $-a$, up to sign in the second case; $\rho'_n(2)$ is the Jacobsthal number $J_n$.

\begin{maintheorem}[Pell numbers, their half companions, and repunits]\label{thm:more}
Assume the Gaussian comparison of Hypothesis~\ref{hyp:T}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $n\ge 1$, $P_n$ is powerful only for $n\in\{1,7\}$, where $P_7=13^2$. For $n\ge 0$, $R_n$ is powerful only for $n\in\{0,1\}$, where $R_n=1$. Consequently, for $n\ge1$, the product $P_nR_n$ is powerful only for $n=1$.
\item For $2\le a\le 12$ and $n\ge 2$, the repunit $\rho_n(a)$ is powerful exactly in the five cases
\[
\rho_2(3)=2^2,\qquad \rho_5(3)=11^2,\qquad \rho_2(7)=2^3,\qquad \rho_4(7)=2^4 5^2,\qquad \rho_2(8)=3^2 .
\]
\item For $2\le a\le 12$ and $n\ge 2$, the number $\rho'_n(a)$ is powerful exactly in the four cases
\[
\rho'_2(2)=1,\qquad \rho'_2(5)=2^2,\qquad \rho'_2(9)=2^3,\qquad \rho'_2(10)=3^2 .
\]
In particular the Jacobsthal number $J_n$ is powerful only for $n\in\{1,2\}$.
\end{enumerate}
\end{maintheorem}
\noindent\hyperref[proof:more]{\textit{Proof on page~\pageref*{proof:more}.}}\quad The products $P_nR_n=P_{2n}/2$ are the balancing numbers. The perfect powers among the Pell numbers are $0$, $1$ and $169$ by Ljunggren for squares and Peth\H{o} and Cohn for higher powers~\cite{Petho-Pell,Cohn-Pell}. A repunit $\rho_n(a)$ that is a perfect power is a solution of the Nagell--Ljunggren equation; the known solutions with $n\ge3$ are $\rho_5(3)=11^2$, $\rho_4(7)=20^2$ and $\rho_3(18)=7^3$; see~\cite{BM-NL}. Part~(b) shows that for the bases up to twelve no powerful repunit of length at least three exists beside the two perfect powers. Since $\rho'_2(a)=a-1$, part~(c) says that $\rho'_n(a)$ is never powerful for $n\ge 3$ in this range.

Recall that a prime $p\nmid a$ is a \emph{Wieferich prime to the base $a$} if $a^{p-1}\equiv1\pmod{p^2}$. Silverman~\cite{Silverman} showed that $abc$ implies that the number of primes $p\le X$ that are not Wieferich primes to the base $a$ is at least a positive constant, depending on $a$, times $\log X$. Theorem~\ref{thm:powers}\textup{(a)} gives this with an explicit constant, and it prescribes the multiplicative order $\ord_p(a)$ of $a$ modulo $p$.

\begin{maintheorem}[Non-Wieferich primes]\label{thm:wief}
Assume the Gaussian comparison of Hypothesis~\ref{hyp:T}. Let $a\ge 2$ be an integer, and for $n\ge 1$ let $\lambda(n)=\sum_{\ell\mid n}1/\ell$, the sum over the prime divisors $\ell$ of $n$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every $n\ge 12$ with
\[
\Bigl(\frac{17}{267}-\lambda(n)\Bigr)\,n\log a\ \ge\ 20.58
\]
there is a prime $p$ with $\ord_p(a)=n$, $v_p(a^n-1)=1$ and $a^{p-1}\not\equiv1\pmod{p^2}$. If $\lambda_{\rm odd}(n)$ is the sum over only the odd prime divisors of $n\ge12$, the condition
\[
 \Bigl(\frac{17}{267}-\lambda_{\rm odd}(n)\Bigr)n\log a\ge21.58
\]
gives a prime $p$ with $\ord_p(a)=2n$, $v_p(a^n+1)=1$ and the same non-Wieferich property.
\item One has
\[
\liminf_{X\to\infty}\ \frac{\log a}{\log X}\;\#\bigl\{p\le X:\ p\nmid a,\ a^{p-1}\not\equiv 1\!\!\pmod{p^2}\bigr\}\ >\ 0.55 .
\]
\end{enumerate}
\end{maintheorem}
\noindent\hyperref[proof:wief]{\textit{Proof on page~\pageref*{proof:wief}.}}\quad The condition in~(a) holds for every prime $n\ge 16+324/\log a$, and for every $n$ whose prime divisors are large and few. Under $abc$, Graves and Murty~\cite{GM} obtained $\gg\log X/\log\log X$ non-Wieferich primes $p\le X$ in each progression $p\equiv1\pmod k$; part~(a) produces such primes in the progressions $1\bmod n$ directly, since $\ord_p(a)=n$ forces $p\equiv1\pmod n$. Ding~\cite[Theorem~1.1]{Ding} obtained a lower bound of order $\log X$ for fixed progressions $1\bmod k$ under $abc$. Riasat~\cite[Theorem~1.1 and Corollary~1.2]{Riasat} obtains density one for simple primitive Lucas divisors and stronger unrestricted counting bounds under rational $abc$. Section~\ref{sec:uniform-Lucas} gives our analogue under the Gaussian comparison for both signs of the discriminant.

The next result is a consequence of the classification of~\cite[Theorem~1.1]{PM-I} applied to~\eqref{eq:squares}. It needs no finite verification and covers all even exponents from eight on.

\begin{maintheorem}[Even exponents]\label{thm:even}
Assume~\cite[Hypothesis~2.1]{PM-I}. Let $a>b\ge1$ be coprime integers and $n\ge 4$. Then some prime $p\ge5$ divides $a^{2n}-b^{2n}$ exactly once. In particular $a^n-b^n$ and $a^n+b^n$ are not both powerful, and $a^{2n}-b^{2n}$ is not powerful. The same conclusions hold for $n\in\{2,3\}$ when $v_p(ab)\ne1$ for every prime $p\ge5$. In these ranges the product $S$ of all such simple prime divisors $p\ge5$ satisfies $S^{10.436}>(a^n+b^n)^2/2^{79}$.
\end{maintheorem}
\noindent\hyperref[proof:even]{\textit{Proof on page~\pageref*{proof:even}.}}\quad For instance, $4^n-1$ has a prime divisor $p\ge5$ of order one for every $n\ge2$. Corollary~\ref{cor:evenindex} records the analogous statements for the Pell numbers $P_{2n}$ with $n\ge 3$ and the Fibonacci numbers $F_{2n}$ with $n\ge 4$, $n\ne6$. Compared with~\cite[Theorem~1.2(a)]{PM-IV}, which under~\cite[Hypothesis~3.1]{PM-IV} gives an odd prime of order one or two in $a^r+b^t$ and in $|a^r-b^t|$ for exponents $r,t\ge4$ with $a^r\ne b^t$, Theorem~\ref{thm:even} gives order exactly one, for equal even exponents.

For the next two statements fix a Lucas pair as in Theorem~\ref{thm:lucas}
with $(P,Q)\ne(\pm1,1)$. Put $M=\max(|\alpha|,|\beta|)$ for the roots
of $T^2-PT+Q$. Following~\cite{Riasat}, for a prime $p\nmid2QD$ let
$k_U(p)$ be the least $r\ge1$ with $p\mid U_r$. Call $p$ a
\emph{simple primitive divisor at rank $r$} if $k_U(p)=r$ and
$v_p(U_r)=1$. For integers $h\ge1$ and $b$, write
\[
 \begin{aligned}
 N_{h,b}(X)&=\#\{p\le X:p\nmid2QD,\ k_U(p)\equiv b\pmod h,\
                     v_p(U_{k_U(p)})=1\},\\
 L_{h,b}&=\liminf_{X\to\infty}\frac{\log M}{\log X}N_{h,b}(X).
 \end{aligned}
\]

\begin{maintheorem}[Simple primitive divisors under the Gaussian comparison]\label{thm:rank-G}
Assume the Gaussian comparison of Hypothesis~\ref{hyp:T}.
For either sign of $D$ the following hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every sufficiently large $r=2^t m$ with $m$ odd and
$\varphi(m)/m\ge0.908$ has a simple primitive divisor. The threshold
can be taken independently of the pair.
\item $L_{1,0}>0.702$. For every $h$ one has $L_{h,0}>0$.
Also $L_{h,b}>0$ if the odd part $G$ of $\gcd(b,h)$ has
$\varphi(G)/G\ge0.908$.
\end{enumerate}
\end{maintheorem}
\noindent\hyperref[proof:rank-G]{\textit{Proof on page~\pageref*{proof:rank-G}.}}\quad
Explicit lower bounds for the progressions are given in
Section~\ref{sec:rank-prog}. The rank divides $p-(D/p)$, with the
Legendre symbol, and simplicity is equivalent to
$v_p(U_{p-(D/p)})=1$. Thus the class $0\bmod h$ gives primes
$p\equiv(D/p)\pmod h$. For $(P,Q)=(a+1,a)$, $a\ge2$, these are
non-Wieferich primes to base $a$ in $1\bmod h$, and for
$(P,Q)=(1,-1)$ they are primes outside the Wall--Sun--Sun condition.

\begin{maintheorem}[Rank classes under rational $abc$]\label{thm:rank-abc}
Assume rational $abc$. For every $h\ge1$ and every $b$ we have
\[
 L_{h,b}\ \ge\
 \frac1h\prod_{q\mid\gcd(b,h)}\frac{q}{q-1}
       \prod_{q\nmid h}\left(1+\frac1{q(q-1)}\right),
\]
where $q$ runs over primes. In particular
$L_{1,0}\ge\zeta(2)\zeta(3)/\zeta(6)>1.943$.
\end{maintheorem}
\noindent\hyperref[proof:rank-abc]{\textit{Proof on page~\pageref*{proof:rank-abc}.}}\quad
Riasat~\cite[Theorem~1.1 and Corollary~1.2]{Riasat} proves existence
at a set of ranks of density one and obtains $L_{h,b}\ge1/h$.
Counting by the size of the cyclotomic factor gives the extra Euler
factors. The unrestricted constant is classical in the distribution
of the values of $\varphi$, see~\cite[eq.~(1.1)]{Bateman-phi}.
The two theorems use separate hypotheses.

\begin{maintheorem}[A different Gaussian fibre]\label{thm:lowfull}
Assume Hypothesis~\ref{hyp:low} on the map of degree sixteen. For
coprime $a>b\ge1$ neither $a^n-b^n$ nor $a^n+b^n$ is powerful at
$n\ge8$. At $n=7$ any powerful value satisfies
$700\,000<a<2\,630\,000\,000\,000$.
\end{maintheorem}
\noindent\hyperref[proof:lowfull]{\textit{Proof on page~\pageref*{proof:lowfull}.}}\quad
This result uses different stable data from Theorem~\ref{thm:powers}.
Its finite part includes unconditional exclusions for both signs at
$5\le n\le11$ up to $a=2048$, at $9$ up to $32768$ and for the
difference at $8$ up to $720000$ (Proposition~\ref{prop:box}).

\begin{maintheorem}[Unequal exponents and full inputs]\label{thm:ninefull}
Under Hypothesis~\ref{hyp:full}, if $A>B\ge1$ are coprime and
nine-full, both $A-B$ and $A+B$ have a prime divisor of order one.
In particular this holds for $A=a^r$, $B=b^s$ with $r,s\ge9$
whenever $a^r>b^s$ and $\gcd(a,b)=1$.
\end{maintheorem}
\noindent\hyperref[proof:ninefull]{\textit{Proof on page~\pageref*{proof:ninefull}.}}\quad
The order condition is imposed on the two inputs separately. Their
prime orders need not have a common divisor larger than one.
With the degree-thirty-two comparison, Proposition~\ref{prop:fifth}
gives an effective height bound from exponent five.

\begin{maintheorem}[Three consecutive factors]\label{thm:threeclosure}
Assume Hypothesis~\ref{hyp:T}\textup{(ii)}. For every integer $x\ge2$
the product $(x-1)x(x+1)$ has a prime divisor of order one.
In particular three consecutive positive integers cannot all be powerful.
\end{maintheorem}
\noindent\hyperref[proof:threeclosure]{\textit{Proof on page~\pageref*{proof:threeclosure}.}}\quad
This is the length-three case of Erd\H{o}s and Selfridge's product
question~\cite{Bloom137}. It implies a negative answer to the
existence question in~\cite{Bloom364} under the indicated comparison.
The finite exclusion for $2\le x\le360\,000\,000\,000\,000\,000$
is unconditional. No assertion about the other lengths follows
from this theorem alone.

\begin{maintheorem}[The tetrahedral comparison and the small exponents]\label{thm:tetrafinal}
Let $a>b\ge1$ be coprime.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Unconditionally neither $a^n-b^n$ nor $a^n+b^n$ is powerful
for $n=5$ and $a\le2^{21}$, or for $n=7$ and $a\le700\,000$. At six both signs have a
simple prime divisor at least five up to $a=2^{20}$, and the difference has one up to $a=700\,000\,000$.
\item Under Hypothesis~\ref{hyp:tetra}, neither $a^n-b^n$ nor $a^n+b^n$ is powerful for any $n\ge6$.
\end{enumerate}
\end{maintheorem}
\noindent\hyperref[proof:tetrafinal]{\textit{Proof on page~\pageref*{proof:tetrafinal}.}}\quad
The new input concerns a second map of degree twenty-four. Its six
flags all have index two. The difference at six is tested using an Eisenstein norm and the sum using a Gaussian norm.
The height comparison in Hypothesis~\ref{hyp:fifth} leaves a finite
region at five. There is a genuine change at four, where infinitely
many non-perfect-power examples exist for each sign.

\begin{maintheorem}[An obstruction to further repunit coincidences]\label{thm:merit}
Write $H=\log C$ and $r=\log\rad(ABC)$ for a primitive positive sum
$A+B=C$. Put $\mathcal M=(H-r)^2(\log r)/r$.
Every further solution of the equation of Theorem~\ref{thm:goor}
gives such a sum with
\[
 C>2^{240},\qquad \min(A,B)<C^{1/4},\qquad H/r>23/21.
\]
In addition $\mathcal M>120$ except possibly at
$(m,n)=(4,n)$ for $n=6,8,9,11,12$. Outside $(4,6)$ and
$(4,8)$ we have both $\mathcal M>48$ and $H/r>7/6$.
\end{maintheorem}
\noindent\hyperref[prop:goorquality]{\textit{Proof on page~\pageref*{prop:goorquality}.}}\quad
These implications are unconditional. An explicit uniform
inequality for gaps between multiples of powers would suffice
to exclude all further solutions
(Corollary~\ref{cor:goorgap}). Its numerical threshold is a separate
assumption. The degree-sixteen approach in Corollary~\ref{cor:goorlow}
uses two spectral inputs and leaves ten even values of $n$ at $m=3$.

\begin{maintheorem}[Short blocks]\label{thm:longer}
Assume Hypothesis~\ref{hyp:T}\textup{(ii)}. For $4\le k\le 12$,
the product of any $k$ consecutive positive integers has a simple prime divisor. The conclusion holds unconditionally if the last integer is at most $4\cdot10^{20}$.
\end{maintheorem}
\noindent\hyperref[proof:longer]{\textit{Proof on page~\pageref*{proof:longer}.}}\quad
Together with Theorem~\ref{thm:threeclosure}, this covers lengths
three through twelve under one hypothesis. For long blocks the
question changes from finding a single prime to locating the minimum
over all starting points.

For $s\ge0$ and $k\ge3$ integers put $P_k(s)=(s+1)\cdots(s+k)$.
Given a positive nondecreasing weight $w$ on the primes, let
\[
 A_{k,w}(s)=\sum_{v_p(P_k(s))=1}w(p),\qquad
 D_w(t)=\sum_{t/2<p\le t}w(p).
\]
Thus $S_k=A_{k,1}$ counts simple primes and
$W_k=A_{k,\log}$ gives the logarithm of the simple part.
Write $\pi_R(k)$ for the number of Ramanujan primes up to $k$.

\begin{maintheorem}[Simultaneous localization of the minima]\label{thm:weighted}
Assume any one of Hypothesis~\ref{hyp:T}\textup{(ii)}, the second product bound
in~\cite[Theorem~1.2(ii)]{EMW}, or rational $abc$. For every
$\varepsilon>0$ and all sufficiently large $k$, simultaneously for all such weights,
\[
 \underset{s\ge0}{\operatorname{argmin}}\,A_{k,w}(s)
 =\{t-k:t\in\underset{u\ge k}{\operatorname{argmin}}\,D_w(u)\}
 \ \subset [0,k^{17/30+\varepsilon}),
\]
where the variables range over integers. In particular
\[
 \min_s S_k(s)=\pi_R(k)\sim\frac{k}{2\log k},\qquad
 \min_s W_k(s)\sim\frac k2 .
\]
Uniformly in $s\ge0$, $W_k(s)\asymp k\log(e(s+k)/k)$ as $k\to\infty$.
For fixed $\delta>0$ the number of simple prime divisors exceeding $k$
is $\gg_\delta k$ whenever $s+k\ge k^{1+\delta}$ and $k$ is large.
\end{maintheorem}
\noindent\hyperref[proof:weighted]{\textit{Proof on page~\pageref*{proof:weighted}.}}\quad
The weights may depend on $k$. Together with the fixed-length estimate
in Corollary~\ref{cor:fixedpower}, this proves conditional finiteness
over all pairs $(k,s)$ with powerful product. The argument gives no
numerical onset of the asymptotic range.

\begin{maintheorem}[Binomial coefficients and all block lengths]\label{thm:allblocks}
Assume the rational spectral comparison of
\cite[Theorem~2.1 and Lemma~2.4]{OAI-spec} for the stable
one-mark data in Sections~\ref{sec:sharpbinom} and~\ref{sec:binomial}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $N\ge k\ge3$,
\[
 \log\frac{\binom Nk}{\spart(\binom Nk)}
 <\frac{16}{3}\sqrt{k-1}\log(8N).
\]
As $k$ and $N/k$ both tend to infinity,
$\log\spart(P_k(N-k))\sim k\log(N/k)$ uniformly.
\item For $N\ge2k$ and $k\ge13$ there is a prime $p>k$ with
$v_p(\binom Nk)=v_p(P_k(N-k))=1$.
\item If in addition Hypothesis~\ref{hyp:T}\textup{(ii)} holds,
every product of $k\ge3$ consecutive positive integers has a
prime of order one.
\end{enumerate}
\end{maintheorem}
\noindent\hyperref[prop:sharpbinom]{\textit{Proof of (a), p.~\pageref*{prop:sharpbinom}.}}\quad
\hyperref[thm:binom]{\textit{Proof of (b), p.~\pageref*{thm:binom}.}}\quad
\hyperref[proof:allblocks]{\textit{Proof of (c), p.~\pageref*{proof:allblocks}.}}\quad
The rational input here is a family of comparisons on one rational
mark, distinct from the degree-six data of Hypothesis~\ref{hyp:T}(i).
Part (b) controls a prime which survives division by $k!$.
Part (c) gives a conditional route to the exclusion claimed by
An~\cite[Theorem~1]{An137}. The argument for (a) and (b) adapts
his assignment of prime powers to positions.

\begin{maintheorem}[A simple prime surviving division by the factorial]\label{thm:complete}
Assume the one-mark rational comparison of Theorem~\ref{thm:allblocks}
for the data of Sections~\ref{sec:sharpbinom} and~\ref{sec:binomial},
and Theorem~2 and the
weighted inequality of Lemma~3 with its numerical bounds in
Section~2 of An~\cite{An137}. For $3\le k\le N/2$,
except for $(N,k)=(50,3)$, there is a prime $p>k$ with
\[
 v_p\binom Nk=v_p(P_k(N-k))=1.
\]
The only powerful binomial coefficient in this range is
$\binom{50}3=140^2$. Every product of at least three consecutive
positive integers has a simple prime divisor.
\end{maintheorem}
\noindent\hyperref[cor:EScomplete]{\textit{Proof on page~\pageref*{cor:EScomplete}.}}\quad
For $3\le k\le12$ and $N\le10^{15}$ the binomial assertion in the stated
range is unconditional. The strict inequality $p>k$ strengthens
the prime threshold $p\ge k$ in the Erd\H{o}s--Selfridge question
as recorded in~\cite[Section~1]{Granville}. A prime in the numerator
can disappear in $k!$, precisely the issue at the exceptional pair.
At $k=11,12$ we give two proofs with different hypotheses.

\begin{maintheorem}[An alternative using Baker's inequality]\label{thm:baker}
Assume Baker's explicit $abc$ inequality~\eqref{eq:baker-alt}
for positive primitive sums of largest term exceeding two.
Then Theorems~\ref{thm:two}, \ref{thm:powers}\textup{(c)},
\ref{thm:fib} and~\ref{thm:more} hold. For $n\ge18$ both
$a^n\pm b^n$ have a simple prime divisor. Each of the four
cofactors at exponent $83$ in Section~\ref{sec:sieve83}
has simple part exceeding $10^{90}$.
\end{maintheorem}
\noindent\hyperref[thm:baker-ranks]{\textit{Proof of the classifications, p.~\pageref*{thm:baker-ranks}.}}\quad
\hyperref[prop:baker-cofactors]{\textit{Cofactors, p.~\pageref*{prop:baker-cofactors}.}}\quad
This route requires no spectral comparison. A separate numerical
bound of Granville type would give squarefreeness of each cofactor.
Neither argument supplies the factorizations.

\begin{maintheorem}[The first possible uniform cutoff]\label{thm:fiveprofile}
Let $a,b$ be coprime positive integers and $n\ge5$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Unconditionally, if $b^n<a^n\le2^{105}$, then neither $a^n-b^n$
nor $a^n+b^n$ is powerful. The same conclusion holds for
$a^u\pm b^v$ with $u,v\ge8$, $\gcd(a,b)=1$ and
$1\le b^v<a^u\le2^{105}$, allowing either order of the bases.
\item Under the explicit truncated-radical bound~\eqref{eq:profile}
both exclusions hold without a height restriction. Moreover the
only pairs of consecutive powerful numbers containing a $3$-full
term are $(8,9)$ and $(12167,12168)$, the only $x\ge2$ for which
$\spart(x^3-x)\mid30$ are $2,3,4,5,9,49$, and Goormaghtigh's
equation at $m=3$ has just the two known solutions.
\end{enumerate}
\end{maintheorem}
\noindent\hyperref[prop:profile]{\textit{Proof on page~\pageref*{prop:profile}.}}\quad
\hyperref[cor:mixedpowers]{\textit{Unequal powers, p.~\pageref*{cor:mixedpowers}.}}\quad
The uniform cutoff in (b) would be sharp because of the families
at three and four. The assumption concerns a class of primitive
triples, including triples with a unit. It is a proposed numerical
inequality. We do not deduce it from qualitative $abc$.

\subsection{Relation to earlier and concurrent work}

The conditional finiteness theorems for powerful terms~\cite{RW,Yabuta,CrowdMath} use $abc$ in its qualitative form. The preprint~\cite[Theorem~A]{OAI-abc} states an effective $abc$ inequality: for coprime positive integers with $A+B=C$ and every real $\varepsilon>0$,
\[
C\le\max\bigl\{\mathrm{tow}_6\bigl(10^{15}(1+\lceil 1/\varepsilon\rceil)\bigr),\ \rad(ABC)^{1+\varepsilon}\bigr\},
\]
where $\mathrm{tow}_6$ is the sixfold iterate of the map that sends a real number $\xi$ to $2^{\xi}$; and~\cite{AAC} records a formal statement of the same kind. Either would turn the finiteness in Problem~936 for $2^n\pm1$ into a bound for $n$ of tower type. A complete list requires constants of the size of those in~\cite[Section~9.3]{PM-VI}, which give $n\le 449$ for $2^n\pm1$ (Remark~\ref{rem:two330}).

The estimates of~\cite{PM-III} and~\cite[Theorem~8.1]{OAI-Beal} measure the terms $a^n$ and $a^n-b^n$ on a dihedral cover whose ramification indices absorb orders divisible by two and three; a prime of order two is therefore invisible to them. In~\cite[Section~9.3]{PM-VI} the three terms are tested at the thresholds two, three and eleven or twelve, and a prime of low order is charged. In~\cite{PM-VI} the inequality is applied to the generalized Fermat equation of signature $(2,3,11)$; the signature $(2,3,93)$ is settled in~\cite{PM-93} by other means, without an analytic hypothesis. The applications below use the same inequality with the three terms equal to a square, to $D$ times a square and to $4Q^n$.

In the linear relation $-T+a^n=a^n-T$ the larger power occupies the middle position, so that the Gaussian estimate alone suffices. The squared identity doubles the height and puts $T^2/g$ in that position, with $g\in\{1,4\}$. Retaining the local contact depths in Proposition~\ref{prop:depth} changes the coefficient of the logarithm of the middle term from $1.17$ to $1.2534$ for a square. Section~\ref{sec:sharper} controls the remaining costs at two and three for these particular triples.

Primitive prime divisors of order one of the homogeneous cyclotomic values of a real Lehmer pair are studied in~\cite{PM-Stewart}: under rational $abc$, for almost all indices $n$ such a prime exceeds $n^2(\log n)^{0.12590}$. Theorem~\ref{thm:wief}\textup{(a)} concerns the existence of a prime $p$ of order one in $a^n-1$ with $\ord_p(a)=n$, for explicit $n$ and under the Gaussian comparison, and says nothing about its size.

Three consecutive powerful integers and a powerful product of three
consecutive integers raise different questions. OpenAI's preprint
\cite[Theorem~1.1]{EMW} claims an exclusion for three individually
powerful terms at steps one and two. This includes the existence
question of~\cite{Bloom364}. For an even centre $x$, the factors
$x-1,x,x+1$ are pairwise coprime, so step one also covers the
product in that parity. For odd $x$ the neighbour of order one at
two can lose its simple factor when multiplied by the other neighbour.
The second estimate of~\cite[Theorem~1.2(ii)]{EMW} addresses the
product directly. It gives $\spart(x^3-x)>x^{5/3-\sqrt{5/2}}/2345$,
which still permits $\spart(x^3-x)=1$ for small $x$. In a different
direction, \cite{Justin} allows two unequal shifts up to a small
power of the starting point, under a moving quartic inequality or
a specified form of truncated Vojta. Our proof of
Theorem~\ref{thm:threeclosure} uses neither preprint as an input.

For Problem~137, Gupta~\cite{Gupta} reports a search through last
entry $10^{19}$ at lengths $3,4,5,6,7,10,11$. Our finite checks
are independent. For fixed $k\ge3$, Plymesser~\cite[Theorem~1.2]{Plymesser}
gives an upper bound of order $X^{77/320+\varepsilon}$ for the number
of offsets through $X$ with powerful product. Under rational $abc$,
Venkat~\cite[Theorem~1.1, Remark~2.3 and Section~5]{Venkat} obtains
the Ramanujan-prime minimum, joint finiteness over all lengths at
least three and the exponent $17/30+\varepsilon$ for minimizing
offsets with unit weights. The argument below extends the localization
to all positive nondecreasing weights with a common threshold and
gives the logarithmic size of the simple part uniformly in the offset.
We retain the assumptions of each route explicitly.

For the powerful part of a product, Prizmic~\cite{Prizmic} gives
Lean statements of parts (i) and (iii) of~\cite{Bloom935} and
fixed-length finiteness in Problem~137, invoking the OpenAI $abc$
development. We use the source for attribution only.

A direct precedent for the existence question is An's preprint of
15 December 2026. Its Theorem~1~\cite{An137} claims exclusion for \emph{every}
length $k\ge3$, invoking results of~\cite{OAI-spec,EMW}.
In particular, \cite[Theorem~2]{An137} states
$\spart(x^3-x)\mid6$ exactly for $x\in\{2,3,49\}$ among $x\ge2$.
For length three this implies the conclusion of
Theorem~\ref{thm:threeclosure}, since the three simple parts are
$6,3,3$, respectively. An also reports a Lean formalization
\cite{An364} of the step-one case of~\cite[Theorem~1.1]{EMW}.
These claims have different scopes. We have not independently
validated the external proofs or replayed their certificates.
Our short-block arguments give a separate route under the stated
Gaussian comparison. We make no priority claim for exclusion.

Kearney and contributors~\cite{Kearney} report a Lean treatment of
the long-block assertion and joint finiteness using disjoint
triples for large endpoints. For Problem~935, Liu~\cite[Theorem~2]{Liu935}
derives a stronger fixed-length upper bound, allowing varying
shifts, from the moving binary form inequality
of~\cite[Theorem~B]{OAI-abc}. We distinguish this from our use
of a three-term bound with absolute constants.

\subsection{Proof strategy and dependencies}

Theorem~\ref{thm:powers}\textup{(b)} follows from the proved cyclic
comparison and the kernel-checked finite certificates in
Section~\ref{sec:cyclic-eleven}. The recurrence classifications
below combine analytic bounds under their stated hypotheses
with unconditional finite checks. The conditional part of the recurrence classifications uses three coprime integers $\fu+\fv=\fw$ with $\fu$ $2$-full, $\fv$ $3$-full and $\fw$ $12$-full, up to a few explicitly charged primes, and reads off a bound for the index from \textup{(T4)} of Theorem~\ref{thm:input} or Proposition~\ref{prop:depth}. The triple comes from $V_n^2-DU_n^2=4Q^n$ (Lemma~\ref{lem:squared}); for $a^n\pm b^n$ this is~\eqref{eq:squares}. The unconditional part verifies the remaining indices, either by prime witnesses or by the exact test of Lemma~\ref{lem:batch}. For $2^n\pm1$, $F_n$ and $L_n$ a law of repetition (Lemmas~\ref{lem:lte} and~\ref{lem:rep}) reduces this to prime indices and a few small composite ones, and Tables~\ref{tab:M}--\ref{tab:L} list the primes; for the other sequences the supplement of Section~\ref{sec:code} contains a certified prime for every index. Figure~\ref{fig:dep} shows the initial dependencies; the shaded boxes are unconditional. Figure~\ref{fig:dep2} gives the additional dependencies.

The degree-twenty-four estimates feed parts~(a) and~(c) of
Theorem~\ref{thm:powers}, the earlier Gaussian proof of part~(b),
and Theorem~\ref{thm:rank-G}. For Theorem~\ref{thm:goor}(b) the same map is
used with a different weight. Theorems~\ref{thm:rank-abc}
and~\ref{thm:lowfull} instead use rational $abc$ and the degree-sixteen
comparison, respectively. The separate cyclic input in
Theorem~\ref{thm:perfectgap} concerns only the factorial application.
Theorem~\ref{thm:ninefull} requires the degree-sixteen comparison on
the larger family of fibres in Hypothesis~\ref{hyp:full}.
Theorems~\ref{thm:threeclosure} and~\ref{thm:longer} use
the original Gaussian comparison and a rotation of the complex
coordinates. The tetrahedral map in Theorem~\ref{thm:tetrafinal}
is a separate choice of stable data.
Hypotheses~\ref{hyp:mixsix} and~\ref{hyp:fifth} each
give a finite reduction at six, and the latter also applies at five.
None of these extensions of the inputs is inferred from the numerical
inequality \textup{(T4)}.

Figure~\ref{fig:dep3} separates three ways to go further.
To retain a prime after division by a factorial we constrain the
positions of the small primes in overlapping triples. For recurrences
one can instead use the ranks of primes to reduce the cost in Baker's
explicit inequality. For powers the local orders themselves suggest
a numerical version of $abc$ with a different truncation on each term.
The gap bound used in the last row is a separate sufficient condition
for the repunit equation.

\subsection{Notation}

The following conventions are fixed throughout. The letter $p$ denotes a prime. In arithmetic sums $q,\ell$ are primes, whereas the integration parameters of Section~\ref{sec:depth} are local to that proof. The word \emph{order} always means the exponent $v_p(T)$ of a prime $p$ in an integer $T$; the order of an integer in the group of units modulo $p$ is called its \emph{multiplicative order} and is written $\ord_p$. The integers $a>b\ge 1$ are coprime bases, $n$ is an exponent or index, and
\[
T_-=a^n-b^n,\qquad T_+=a^n+b^n .
\]
The letter $T$ stands for the integer under study; in Section~\ref{sec:powers} it is one of $T_-$, $T_+$. A primitive triple is written $\fu+\fv=\fw$ in Fraktur letters, and $H$ is its height (Section~\ref{sec:input}); in~\cite{PM-VI} the same triple is written $U+V=N$. The letters $U_n$, $V_n$ are reserved for Lucas sequences with parameters $P$, $Q$, discriminant $D$ and characteristic roots $\alpha$, $\beta$; $E_n$ is the largest absolute value among the three terms of $V_n^2-DU_n^2=4Q^n$, and $u_n$ is a generic term of a recurrence. In the squared triple $g$ denotes the common factor $1$ or $4$ of those three terms (Lemma~\ref{lem:squared}), and $\gz$ is the constant~\eqref{eq:gamma0}. The Fibonacci, Lucas, Pell and half-companion Pell numbers are $F_n$, $L_n$, $P_n$, $R_n$, always with an index; the letter $P$ alone is the first parameter of a Lucas pair. For a prime index $q$ the Mersenne and Wagstaff numbers are $M_q=2^q-1$ and $W_q=(2^q+1)/3$. For a term $u$ that occurs in one of Tables~\ref{tab:M}--\ref{tab:L}, $p(u)$ denotes the prime of order one listed there, so that $p(M_q)$, $p(W_q)$, $p(F_q)$ and $p(L_q)$ are the entries of the four tables. In a factorization, $\mathrm{P}k$ and $\mathrm{C}k$ stand for a prime and for a composite integer of $k$ decimal digits.

The letters $x$, $y$ are the bases in Goormaghtigh's equation and $m$ is its smaller exponent. The variable $c$ denotes the smaller of two consecutive integers or the centre of three. In Theorem~\ref{thm:threeclosure} we use $x$ for the centre. The notation $A+B=C$ denotes a primitive sum of positive integers in the sense of~\cite{PM-I}, with the associated integer $\Xi$ (Section~\ref{sec:bounds}). The limits $N_a$ are defined before~\eqref{eq:Na}, and the limits $n_a$, $n'_a$ in Proposition~\ref{prop:rep}. The local coefficient $\kappa$ of Proposition~\ref{prop:depth} is distinct from the function $\kappa(m)$ for repunits. The upright labels \textup{(T1)}--\textup{(T4)}, \textup{(Cl)} and \textup{(Ht)} name inequalities and statements. Theorems~\ref{thm:two}--\ref{thm:fiveprofile} are always cited with the word ``Theorem'', and a capital letter without that word is the mathematical object. Letters introduced inside a statement or a proof, such as $d$, $h$, $i$, $j$, $k$, $r$, $s$, $t$, $z$ and, outside Goormaghtigh's equation, $m$, are local to it.

\begin{figure}[!htb]
\centering
\resizebox{\linewidth}{!}{%
\begin{tikzpicture}[
  box/.style={draw, rounded corners=2pt, align=center, font=\footnotesize, inner sep=2.5pt, minimum height=7.5mm},
  hyp/.style={box, dashed,draw=citeblue},
  unc/.style={box, fill=green!18},
  arr/.style={-{Stealth[length=2mm]}, semithick},
  lin/.style={semithick}]
\node[hyp] (R) at (1.55,0) {Rational comparison\\ \cite[(2.3)]{PM-VI}};
\node[hyp] (G) at (5.65,0) {Gaussian comparison\\ \cite[(A.2)]{PM-VI}};
\node[hyp] (IH) at (12.6,0) {\cite[Theorems~1.1, 1.3]{PM-I}\\ under \cite[Hypothesis~2.1]{PM-I}};
\node[box] (T) at (3.6,-1.45) {Theorem~\ref{thm:input} \textup{(T1)--(T4)}\\ Prop.~\ref{prop:depth}, \cite[\S9.3]{PM-VI}};
\node[unc] (SQ) at (8.8,-1.45) {Lemma~\ref{lem:squared}\\ squared triple};
\node[circle, fill, inner sep=1.3pt] (J) at (6.2,-2.45) {};
\node[box] (E) at (-0.6,-3.5) {Theorem~\ref{thm:consec}\\ Proposition~\ref{prop:factorial}};
\node[box] (P) at (2.7,-3.5) {Props.~\ref{prop:index}, \ref{prop:high}, \S\ref{sec:sharper}\\ bounds for $a^n\pm b^n$};
\node[box] (L) at (6.2,-3.5) {Props.~\ref{prop:fibindex}, \ref{prop:pell}--\ref{prop:rep}\\ index bounds};
\node[box] (D) at (9.4,-3.5) {Theorem~\ref{thm:lucas}\\ both comparisons};
\node[box] (W) at (-0.6,-5.1) {Proposition~\ref{prop:primitive}\\ Lemma~\ref{lem:count}};
\node[box] (A) at (2.7,-5.1) {Theorem~\ref{thm:two}\\Theorem~\ref{thm:powers}(a), (c)};
\node[box] (B) at (6.2,-5.1) {Theorems~\ref{thm:fib}, \ref{thm:more}};
\node[box] (FI) at (12.6,-5.1) {Theorems~\ref{thm:goor}(a), \ref{thm:even}\\ Corollary~\ref{cor:evenindex}};
\node[box] (H) at (-0.6,-6.7) {Theorem~\ref{thm:wief}};
\node[unc] (F) at (4.45,-6.7) {Lemmas~\ref{lem:lte}--\ref{lem:plus}, \ref{lem:mono}, \ref{lem:rep}--\ref{lem:lucfinite}; Tables~\ref{tab:bases}--\ref{tab:L}\\ certified lists (Section~\ref{sec:finite})};
\draw[arr] (R) -- (T); \draw[arr] (G) -- (T);
\draw[lin] (T) -- (J); \draw[lin] (SQ) -- (J);
\draw[arr] (J) -- (P.north east); \draw[arr] (J) -- (L); \draw[arr] (J) -- (D.north west);
\draw[arr] (T.south west) -- (E.north);
\draw[arr] (P.south west) -- (W.north east); \draw[arr] (W) -- (H);
\draw[arr] (P) -- (A); \draw[arr] (L) -- (B);
\draw[arr] (F) -- (A); \draw[arr] (F) -- (B);
\draw[arr] (IH) -- (FI); \draw[arr] (SQ.east) -- (FI.north west);
\end{tikzpicture}}
\caption{Dependencies. Dashed boxes are assumed: the two comparisons and the results of~\cite{PM-I}. Shaded boxes are unconditional and consist of elementary lemmas and certified finite data. The dot joins Theorem~\ref{thm:input} and Lemma~\ref{lem:squared}, which are used together. Theorem~\ref{thm:lucas} uses both comparisons. The rational alternative in Theorem~\ref{thm:two} uses Proposition~\ref{prop:T5}. The other spectral bounds on this diagram use only the Gaussian comparison. Proposition~\ref{prop:sixth} separately uses~\cite[Hypothesis~3.1(ii),(iii)]{PM-IV} and the quadratic sieve. The unconditional proof of Theorem~\ref{thm:powers}(b) uses the cyclic comparison and finite certificates in Section~\ref{sec:cyclic-eleven}. Proposition~\ref{prop:smallfamilies} is independent of the diagram.}\label{fig:dep}
\end{figure}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[
 n/.style={draw,rounded corners=2pt,align=center,font=\footnotesize,
 text width=4.25cm,minimum height=9mm,inner sep=2pt},
 h/.style={n,dashed,draw=citeblue}, f/.style={n,fill=green!15},
 a/.style={-{Stealth[length=1.6mm]},semithick}]
\node[h] (A) at (0,0) {Gaussian comparison\\Hypothesis~\ref{hyp:T}(ii)};
\node[n] (B) at (5,0) {Cyclotomic size\\and contact depths};
\node[n] (C) at (10,0) {Simple ranks, Theorem~\ref{thm:rank-G}\\Short blocks, \ref{thm:threeclosure} and \ref{thm:longer}};
\node[h] (D) at (0,-1.45) {Degree sixteen\\Hypotheses~\ref{hyp:low} and~\ref{hyp:full}};
\node[f] (E) at (5,-1.45) {Finite ranges\\and nine-full search};
\node[n] (F) at (10,-1.45) {Theorem~\ref{thm:lowfull} from \ref{hyp:low}\\Theorem~\ref{thm:ninefull} from \ref{hyp:full}};
\node[h] (G) at (0,-2.9) {Tetrahedral comparison\\Hypothesis~\ref{hyp:tetra}};
\node[f] (H) at (5,-2.9) {Norm and progression tests\\\ref{lem:eisenstein-six}, \ref{prop:expand}, \ref{prop:box}};
\node[n] (I) at (10,-2.9) {Both signs from six\\Theorem~\ref{thm:tetrafinal}(b)};
\node[h] (J) at (0,-4.35) {Rational $abc$};
\node[n] (K) at (5,-4.35) {Rank classes\\Theorem~\ref{thm:rank-abc}};
\node[f] (L) at (10,-4.35) {Merit obstruction\\Theorem~\ref{thm:merit}};
\node[h] (M) at (0,-5.8) {Any of \ref{hyp:T}(ii), rational $abc$\\or \cite[Theorem~1.2(ii)]{EMW}};
\node[n] (N) at (5,-5.8) {Triples in disjoint positions\\and prime distribution};
\node[n] (O) at (10,-5.8) {Weighted minima\\Theorem~\ref{thm:weighted}}; 
\node[h] (P) at (0,-7.25) {One rational mark\\fixed and variable weights};
\node[n] (Q) at (5,-7.25) {Binomial coefficients\\Theorem~\ref{thm:allblocks}(a),(b)};
\node[n] (S) at (10,-7.25) {All lengths with \ref{thm:threeclosure} and \ref{thm:longer}\\Theorem~\ref{thm:allblocks}(c)};
\draw[a] (P) -- (Q); \draw[a] (Q) -- (S);
\foreach \x/\y in {A/B,B/C,E/F,H/I,J/K,M/N,N/O}{
 \draw[a] (\x.east) -- (\y.west);}
\draw[a] (D.south) -- ++(0,-.25) -| (F.south);
\draw[a] (G.south) -- ++(0,-.25) -| (I.south);
\end{tikzpicture}
\caption{Further dependencies. Dashed boxes indicate assumptions and
green boxes indicate unconditional results. Rows two and three each
combine the indicated comparison with the finite tests. The merit
obstruction is independent of the rank theorem.}\label{fig:dep2}
\end{figure}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[
 n/.style={draw,rounded corners=2pt,align=center,font=\footnotesize,
 text width=4.25cm,minimum height=10mm,inner sep=2pt},
 h/.style={n,dashed,draw=citeblue}, f/.style={n,fill=green!15},
 a/.style={-{Stealth[length=1.6mm]},semithick}]
\node[h] (A) at (0,0) {An's triple inputs\\Theorem~\ref{thm:residues}};
\node[f] (B) at (5,0) {Finite searches\\$k=3,\ldots,12$};
\node[h] (C) at (10,0) {Rational comparison\\$k\ge13$};
\node[n] (D) at (2.5,-1.6) {Short binomial coefficients\\through $k=12$};
\node[n] (E) at (10,-1.6) {All binomial coefficients\\in Theorem~\ref{thm:complete}};
\draw[a] (A.south) -- (D.north west);
\draw[a] (B.south) -- (D.north east);
\draw[a] (C) -- (E); \draw[a] (D) -- (E);
\node[h] (F) at (0,-3.2) {Baker's explicit bound\\\eqref{eq:baker-alt}};
\node[f] (G) at (5,-3.2) {Rank tables and sieves\\at exponent $83$};
\node[n] (H) at (10,-3.2) {Lists and cofactors\\Theorem~\ref{thm:baker}};
\node[h] (I) at (0,-4.9) {Truncated radicals\\\eqref{eq:profile}};
\node[f] (J) at (5,-4.9) {Powers, pairs, centres\\Theorem~\ref{thm:fiveprofile}(a) and lists};
\node[n] (K) at (10,-4.9) {Sharp cutoff and lists\\Theorem~\ref{thm:fiveprofile}(b)};
\node[h] (L) at (0,-6.6) {Numerical gap bound\\Hypothesis~\ref{hyp:goorgap}};
\node[f] (M) at (5,-6.6) {Repunit solution implies\\a small gap, \ref{prop:goorquality}};
\node[n] (N) at (10,-6.6) {Two solutions only\\Corollary~\ref{cor:goorgap}};
\foreach \x/\y/\z in {F/G/H,I/J/K,L/M/N}{
 \draw[a] (\x.south) -- ++(0,-.27) -| (\z.south);
 \draw[a] (\y.east) -- (\z.west);}
\end{tikzpicture}
\caption{Alternative inputs. Green boxes contain unconditional
information. Each dashed box is a separate assumption. The top
two rows use the second proof for eleven and twelve. Each later
row combines its own assumption with the indicated finite or
elementary results.}\label{fig:dep3}
\end{figure}

\section{The inequality for three truncated radicals}\label{sec:input}

We state the two inputs separately and recall the estimates of~\cite[Section~9.3]{PM-VI}. We then construct the triples used for Lucas sequences. The last subsection refines the Gaussian estimate by retaining the depths of the positive contacts and separating the contributions of $2$ and $3$.

For a nonzero integer $T$ and an integer $k\ge 2$ put
\[
\Delta_k(T)=\sum_{p\mid T}\Bigl(1-\frac{v_p(T)}{k}\Bigr)_{+}\log p,\qquad \xi_+=\max(\xi,0)\ \text{ for real }\xi.
\]
Thus $\Delta_k(T)=0$ exactly when $|T|$ is $k$-full, $\Delta_k(\pm1)=0$, and $\Delta_2(T)=\tfrac12\log\spart(T)$. A \emph{primitive triple} consists of nonzero integers $\fu$, $\fv$, $\fw$ with $\fu+\fv=\fw$ and $\gcd(\fu,\fv)=1$; any two of its terms are then coprime. Its \emph{height} is
\[
H=\log\max\{|\fu|,|\fv|,|\fw|\}.
\]
The three positions are not symmetric: the inequalities below charge the primes of $\fu$ of order below two, those of $\fv$ of order below three, and those of $\fw$ of order below eleven or twelve, through $\Delta_2(\fu)$, $\Delta_3(\fv)$ and $\Delta_{11}(\fw)$ or $\Delta_{12}(\fw)$.

\begin{hypothesis}[The two comparisons of {\cite[Section~9.3]{PM-VI}}]\label{hyp:T}
For each primitive triple $\fu+\fv=\fw$, including triples with a term of absolute value one, consider the following assumptions.
\begin{enumerate}
\item[\textup{(i)}] The \emph{rational comparison}~\cite[(2.3)]{PM-VI} holds on stable data of the degree-six map of~\cite[Section~9.3]{PM-VI}, at the parameter whose square is $\fw/\fu$.
\item[\textup{(ii)}] The \emph{Gaussian comparison}~\cite[(A.2)]{PM-VI} holds on stable data of the map~\cite[(B.3)]{PM-VI} at the point $\fu/\fw$.
\end{enumerate}
In each case the requirement is for the rational fibres and the choices made in the proof of~\cite[Theorem~9.4]{PM-VI}.
\end{hypothesis}

Both comparisons are instances of the absolute spectral height inequalities of~\cite[Theorems~2.1 and~10.2, Lemma~10.3]{OAI-spec}. As in~\cite{PM-VI}, they are explicit inequalities assumed for the indicated data. They are not consequences of the assertion of Beal's conjecture, and the formal verification described in~\cite{OAI-Lean} does not cover them. The source~\cite{OAI-spec} is a preprint that has not been refereed, and its proofs rely on further preprints of the same series. When a statement below assumes the Gaussian comparison or the rational comparison, only that part of Hypothesis~\ref{hyp:T} is used.

Let
\begin{equation}\label{eq:gamma0}
\gz=91.20+1.17\,(15\log 2+2\log 3)=105.9354\ldots
\end{equation}

\begin{theorem}[{\cite[Theorem~9.4 and inequality~(9.3)]{PM-VI}}]\label{thm:input}
Assume Hypothesis~\ref{hyp:T}. Every primitive triple $\fu+\fv=\fw$ satisfies:
\begin{enumerate}[label=\textup{(T\arabic*)}]
\item $H<2200+154\,\Delta_2(\fu)+203\,\Delta_3(\fv)+216\,\Delta_{11}(\fw)$.
\item If $|\fv|\ge e^H/2$, then $H<1350+152\,\Delta_2(\fu)+203\,\Delta_3(\fv)+152\,\Delta_{11}(\fw)$, and this uses only the Gaussian comparison.
\item If $\fu$ is $2$-full, $\fv$ is $3$-full and $\fw$ is $11$-full, then $H<1350$; if moreover $\fw$ is $12$-full, then $H<750$.
\item One has
\[
1.17\log|\fv|\le H+\gz+12\,\Delta_2(\fu)+16.02\,\Delta_3(\fv)+12\,\Delta_{12}(\fw),
\]
and this uses only the Gaussian comparison. In particular, if $|\fv|\ge e^H/2$, then
\[
0.17\,H\le 106.75+12\,\Delta_2(\fu)+16.02\,\Delta_3(\fv)+12\,\Delta_{12}(\fw).
\]
\end{enumerate}
\end{theorem}

\begin{proof}
Write $L=\log|\fw|$, $Y=\log|\fv|$, $A_2=\Delta_2(\fu)$, $A_3=\Delta_3(\fv)$ and $B_k=\Delta_k(\fw)$, as in~\cite[Section~9.3]{PM-VI}. The first inequality of \textup{(T4)} is~\cite[(9.3)]{PM-VI}, obtained before the two branches are combined. It also follows from Proposition~\ref{prop:depth} below with the smallest coefficient in its table. The second uses $Y\ge H-\log 2$ and $\gz+1.17\log 2<106.75$.

For each positive order $m$,
$(1-m/12)_+\le(1-m/11)_++m/132$, with equality for $m\le11$. Hence $12B_{12}\le 12B_{11}+L/11$. If $Y\ge H-\log 2$, use $L\le H$ and \textup{(T4)} to obtain
\[
 (0.17-1/11)H\le 106.75+12A_2+16.02A_3+12B_{11}.
\]
Division by $87/1100$ gives \textup{(T2)} by rounding each coefficient upwards. Otherwise $|\fw|\ge e^H-|\fv|> e^H/2$. The rational estimate~\cite[(9.2)]{PM-VI} gives
\[
 0.0195H<42+1.0195\log 2+3A_2+3A_3+4.21B_{11}.
\]
This and \textup{(T2)} imply \textup{(T1)}. If $A_2=A_3=B_{11}=0$, the constant $42$ in the last display drops to $23.18$ by~\cite[proof of Theorem~9.4, final paragraph]{PM-VI}, giving $H<1226$ in this branch. When $B_{12}=0$ as well, Proposition~\ref{prop:T5} gives $H<721$ in this branch and \textup{(T4)} gives $H\le106.75/0.17<628$ in the other. This proves \textup{(T3)}. Neither Proposition~\ref{prop:T5} nor Proposition~\ref{prop:depth} uses Theorem~\ref{thm:input}.
\end{proof}

\begin{remark}[Which item is used]\label{rem:items}
Theorem~\ref{thm:lucas} uses \textup{(T1)}. The rational alternative in Theorem~\ref{thm:two}\textup{(a)} uses Proposition~\ref{prop:T5} alone for its height estimate. The two-sided estimate for small exponents in Section~\ref{sec:limits} uses both comparisons. The remaining applications of Hypothesis~\ref{hyp:T} use the Gaussian comparison, through \textup{(T4)} or Proposition~\ref{prop:depth}. Proposition~\ref{prop:fibindex} also records the weaker bounds from \textup{(T2)}.
\end{remark}

\begin{remark}[Unit terms]\label{rem:units}
The restriction $|N|>1$ in~\cite[Theorem~B.1]{PM-VI} applies to the perfect-power problem there. Our input is instead the comparison on the fibres of~\cite[Section~9.3]{PM-VI}, where the three terms need only be nonzero and primitive. To check the domain directly, $X_0=\fu/\fw$ is finite, nonzero and different from $1$ because $\fu$, $\fw$ and $\fv$ are nonzero. Thus the Gaussian fibre is disjoint from the flags, and its defining polynomial still has leading coefficient $\fv$ in degree $24$ (Proposition~\ref{prop:depth}). In the rational construction $r^2=\fw/\fu$ is finite and different from $0,1$, so $r\ne0,\pm1$ and $(1+r)/(1-r)\ne1$. In particular the mark is disjoint from the flags in this construction too. A unit has no support at finite primes. If $|\fw|=1$, no prime has positive pole depth, and $|\fv|\ge e^H-1\ge e^H/2$ since $e^H\ge2$. If $|\fv|=1$, there is no positive Gaussian contact to count, and the rational estimate still applies when $|\fv|<e^H/2$. These observations also cover the cases in which two terms are units.
\end{remark}

\begin{remark}[The two comparisons separately]\label{rem:sharp}
The proof of~\cite[Theorem~9.4]{PM-VI} treats the case $|\fv|<e^H/2$ with the rational comparison alone and the case $|\fv|\ge e^H/2$ with the Gaussian comparison alone. The second case is the content of \textup{(T4)}, which moreover remains useful when $|\fv|$ is smaller than $e^H/2$ by a bounded factor. The next subsection records the rational estimate for three full terms.
\end{remark}

\subsection{The rational branch}\label{sec:T5}

When the term $\fv$ is small, the proof of~\cite[Theorem~9.4]{PM-VI} uses only the rational comparison, on the degree-six map. The bound obtained there for three full terms is stated in that proof and not in the theorem; it is quoted here because it yields Theorem~\ref{thm:two}\textup{(a)} under the rational comparison.

\begin{proposition}[From the proof of {\cite[Theorem~9.4]{PM-VI}}]\label{prop:T5}
Assume the rational comparison of Hypothesis~\ref{hyp:T}. Let $\fu+\fv=\fw$ be a primitive triple with $\fu$ $2$-full, $\fv$ $3$-full and $\fw$ $12$-full, and suppose $|\fv|<e^H/2$. Then $H<721$.
\end{proposition}

\begin{proof}
The part of the proof of~\cite[Theorem~9.4]{PM-VI} entitled ``The degree-six estimate'' derives its inequality~(9.2) from the rational comparison alone. The part entitled ``The three full terms'' specializes it to full terms and records that for $12$-full $\fw$ it takes the form $1.0332\log|\fw|<H+23.18$. If $|\fv|<e^H/2$, the largest of the three terms is $\fu$ or $\fw$, and in both cases $|\fw|\ge e^H-|\fv|>e^H/2$. Hence $0.0332\,H<23.18+1.0332\log 2$, and the right-hand side is less than $23.90$, while $0.0332\cdot 721>23.93$. This is the bound $H<721$ stated in the same paragraph of~\cite{PM-VI}.
\end{proof}

\subsection{The squared triple of a Lucas pair}\label{sec:squared}

All triples used for sequences come from one identity. Let $P$, $Q$ be coprime nonzero integers with $D=P^2-4Q\ne0$, let $\alpha$, $\beta$ be the roots of $t^2-Pt+Q$, and let $(U_n)$, $(V_n)$ be the Lucas sequences: $U_0=0$, $U_1=1$, $V_0=2$, $V_1=P$, and both satisfy the recurrence $u_{n+1}=Pu_n-Qu_{n-1}$. The pair $(P,Q)=(1,-1)$ gives the Fibonacci and Lucas numbers, $(P,Q)=(2,-1)$ gives $U_n=P_n$ and $V_n=2R_n$, and for coprime integers $a>b\ge1$ the pair $(P,Q)=(a+b,ab)$ has roots $a$ and $b$.

\begin{lemma}[The squared triple]\label{lem:squared}
With the notation just introduced, let $n\ge1$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $U_n=(\alpha^n-\beta^n)/(\alpha-\beta)$, $V_n=\alpha^n+\beta^n$, and $V_n^2-DU_n^2=4Q^n$.
\item $U_n\equiv P^{n-1}$ and $V_n\equiv P^n\pmod Q$; hence $U_n$ and $V_n$ are prime to $Q$, and $\gcd(U_n,V_n)\in\{1,2\}$.
\item $V_n\ne0$, and $U_n\ne0$ unless $(P,Q)=(\pm1,1)$ and $3\mid n$.
\item Let $g=4$ if $V_n$ is even and $g=1$ if $V_n$ is odd. Then $g$ divides $V_n^2$, $DU_n^2$ and $4Q^n$, and if $U_n\ne0$ the integers
\[
\frac{V_n^2}{g}\;+\;\Bigl(-\frac{DU_n^2}{g}\Bigr)\;=\;\frac{4Q^n}{g}
\]
form a primitive triple.
\item For $(P,Q)=(a+b,ab)$ with coprime integers $a>b\ge1$ one has $D=(a-b)^2$, $U_n=T_-/(a-b)$, $V_n=T_+$, $DU_n^2=T_-^2$, and $g=4$ exactly when $ab$ is odd. The triple of \textup{(d)} is
\[
\frac{T_+^2}{g}-\frac{T_-^2}{g}=\frac{4(ab)^n}{g}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $\alpha+\beta=P$ and $\alpha\beta=Q$, the sequences $\alpha^n$ and $\beta^n$ satisfy the recurrence $u_{n+1}=Pu_n-Qu_{n-1}$, and the two expressions have the initial values $0$, $1$ and $2$, $P$. Then $V_n^2-(\alpha-\beta)^2U_n^2=(\alpha^n+\beta^n)^2-(\alpha^n-\beta^n)^2=4(\alpha\beta)^n$, and $(\alpha-\beta)^2=P^2-4Q=D$.

(b) The congruences hold for $n=1,2$, because $U_2=P$ and $V_2=P^2-2Q$, and they propagate by the recurrence, which reads $u_{n+1}\equiv Pu_n\pmod Q$. Since $\gcd(P,Q)=1$, both $U_n$ and $V_n$ are prime to $Q$. An odd prime dividing $U_n$ and $V_n$ would divide $4Q^n=V_n^2-DU_n^2$, hence $Q$, which is impossible. If $4$ divided both, then $16$ would divide $4Q^n$, so $Q$ would be even, contradicting $\gcd(V_n,Q)=1$.

(c) If $D>0$, the roots are real, and $|\alpha|\ne|\beta|$ because $\alpha\ne\beta$ and $\alpha+\beta=P\ne0$; hence $\alpha^n\ne\pm\beta^n$ and $U_nV_n\ne0$. If $D<0$, then $Q=(P^2-D)/4>0$. For $Q\ge2$, part~(b) shows that $U_n$ and $V_n$ are prime to $Q$ and therefore nonzero. For $Q=1$, the condition $P^2<4$ leaves $P=\pm1$; for $P=1$ the sequences are periodic of period six, with $(U_n)_{n\ge0}=0,1,1,0,-1,-1,\dots$ and $(V_n)_{n\ge0}=2,1,-1,-2,-1,1,\dots$, and for $P=-1$ they differ from these by the signs $(-1)^{n-1}$ and $(-1)^n$.

(d) If $V_n$ is even, then $Q$ is odd by~(b), and $4$ divides $V_n^2$ and $4Q^n$, hence also $DU_n^2$; a common prime of $V_n^2/4$ and $Q^n$ would divide $V_n$ and $Q$. If $V_n$ is odd, then $V_n^2$ is prime to $4Q^n$. In both cases $V_n^2/g$ and $4Q^n/g$ are coprime integers with difference $DU_n^2/g$. All three are nonzero by~(c), the assumption $U_n\ne0$ and $DQ\ne0$.

(e) Here $\alpha=a$, $\beta=b$, and $\gcd(a+b,ab)=1$. The equality $D=(a-b)^2$ and part~(a) give $DU_n^2=T_-^2$. The integer $T_+=a^n+b^n$ is even exactly when $a$ and $b$ are both odd, since they are not both even.
\end{proof}

Applying \textup{(T4)} to the triple of Lemma~\ref{lem:squared}\textup{(d)}, with $DU_n^2$ or $V_n^2$ in the position of $\fv$, gives the two inequalities on which the sequel rests.

\begin{proposition}\label{prop:master}
Assume the Gaussian comparison of Hypothesis~\ref{hyp:T}. In the situation of Lemma~\ref{lem:squared}, let $n\ge1$ with $U_n\ne0$, and put $E_n=\max\{V_n^2,\,|D|U_n^2,\,4|Q|^n\}$. Then
\begin{align}
1.17\log\frac{|D|U_n^2}{g}&\le\log\frac{E_n}{g}+\gz+16.02\,\Delta_3\Bigl(\frac{DU_n^2}{g}\Bigr)+12\,\Delta_{12}\Bigl(\frac{4Q^n}{g}\Bigr),\label{eq:masterU}\\
1.17\log\frac{V_n^2}{g}&\le\log\frac{E_n}{g}+\gz+12\,\Delta_2\Bigl(\frac{DU_n^2}{g}\Bigr)+16.02\,\Delta_3\Bigl(\frac{V_n^2}{g}\Bigr)+12\,\Delta_{12}\Bigl(\frac{4Q^n}{g}\Bigr).\label{eq:masterV}
\end{align}
Moreover $\Delta_{12}(4Q^n/g)=\frac56\log2$ if $Q$ and $V_n$ are both odd, and $\Delta_{12}(4Q^n/g)=0$ otherwise, provided that $n\ge12$ or $|Q|=1$.
\end{proposition}

\begin{proof}
The height of the triple of Lemma~\ref{lem:squared}\textup{(d)} is $\log(E_n/g)$. Inequality~\eqref{eq:masterU} is \textup{(T4)} for $(\fu,\fv,\fw)=(V_n^2/g,\,-DU_n^2/g,\,4Q^n/g)$; here $\Delta_2(\fu)=0$, because $\fu$ is the square of the integer $V_n/\sqrt g$. Inequality~\eqref{eq:masterV} is \textup{(T4)} for $(\fu,\fv,\fw)=(-DU_n^2/g,\,V_n^2/g,\,4Q^n/g)$. For the last assertion, an odd prime $p$ dividing $4Q^n/g$ divides $Q$ and has order $n\,v_p(Q)\ge12$ when $n\ge 12$, and there is no such prime when $|Q|=1$. The order of $2$ is $2+n\,v_2(Q)-v_2(g)$. If $Q$ is even, then $V_n$ is odd, $g=1$ and the order is at least $14$ for $n\ge12$. If $Q$ is odd and $V_n$ is even, then $g=4$ and the order is $0$. If $Q$ and $V_n$ are odd, then $g=1$, the order is $2$, and the prime $2$ contributes $(1-\frac{2}{12})\log 2$.
\end{proof}

\subsection{A Gaussian estimate retaining the contact depths}\label{sec:depth}

We use the same Gaussian comparison, weights and flags as in~\cite[Section~9.3 and Appendix~B]{PM-VI}. The changes occur in estimating the integral at a positive contact, the cost at $3$, and the loss when small orders are omitted. In particular this refinement requires access to the comparison before the numerical estimates in~\cite[(9.3)]{PM-VI}.

For $m\ge0$ set
\[
 e_2(m)=\begin{cases}m&m<16,\\7&m\ge16,\end{cases}
 \qquad e_3(m)=\begin{cases}m&m<3,\\0&m\ge3,\end{cases}
 \qquad d_2(m)=\begin{cases}0&m\le2,\\e_2(m)&m\ge3.\end{cases}
\]
Write $\Delta_k^{\ge5}$ for $\Delta_k$ restricted to primes $p\ge5$.

\begin{proposition}[Depth-dependent Gaussian estimate]\label{prop:depth}
Assume the Gaussian comparison. For a primitive triple $\fu+\fv=\fw$ let $m_p=v_p(\fv)$. Form a list of positive depths by including $m_p$ for each odd prime with $m_p\ge3$, and $m_2-7$ if $m_2\ge16$. If every listed depth is at least $j$, take the corresponding value of $\kappa$ in the table
\[
\begin{array}{c|rrrr}
j&3&4&9&20\\ \hline
\kappa&1.17&1.2534&1.335&1.35
\end{array}
\]
(an empty list imposes no restriction). Then
\begin{equation}\label{eq:localG}
\begin{split}
 \kappa\log|\fv|\le{}&H+88+\kappa d_2(m_2)\log 2+12\Delta_2(\fu)\\
 &+(9+6\kappa)\Delta_3(\fv)+12\Delta_{12}(\fw).
\end{split}
\end{equation}
One may also use the estimate
\begin{equation}\label{eq:localGwild}
\begin{split}
 \kappa\log|\fv|\le{}&H+88+\kappa\bigl(e_2(m_2)\log 2+e_3(m_3)\log 3\bigr)\\
 &+12\Delta_2^{\ge5}(\fu)+(9+6\kappa)\Delta_3^{\ge5}(\fv)+12\Delta_{12}^{\ge5}(\fw).
\end{split}
\end{equation}
In particular $j=4$ works if $|\fv|$ is a square, $j=9$ if it is $9$-full, and $j=20$ if it is $27$-full.
\end{proposition}

\begin{proof}
\emph{The marks and their heights.}
We recall the normalizations of~\cite[Appendices~A and~B]{PM-VI}. Work over a finite Galois extension of $\mathbb Q$ containing $i$, $\sqrt3$ and the $24$ points above $X_0=\fu/\fw$ in~\cite[(B.3)]{PM-VI}. The marks $Z=[1+i:W-1]$ are distinct by~\cite[Lemma~B.2]{PM-VI}. Write $h$ for the height with the Hermitian metric of~\cite[Appendix~A]{PM-VI} and use a bar for the arithmetic mean over the marks. The proof of~\cite[Lemma~B.3]{PM-VI} gives
\[
 \overline{h(Z)}\le H/24+1.17.
\]
Indeed the polynomial after clearing denominators is
$(1+i)\fw R(W)Q_*(W)^3+\fv D_*(W)^{12}$, where $R,Q_*,D_*$ are the polynomials $R,Q,D$ of that lemma. Their degrees are $5,6,2$ and $D_*$ is monic. Hence the degree is $24$ and the leading coefficient is $\fv$. The coefficients are Gaussian integers. At either complex embedding their absolute sum is at most $e^H(2\sqrt2\,100^3+3.42^{12})$. The product formula cancels the leading coefficient in the sum of the ordinary logarithmic heights of the roots, the finite Gauss norms are at most one, and the archimedean Mahler measures are at most the coefficient sums. The change of metric in~\cite[(A.1)]{PM-VI} costs at most $\tfrac34\log2$ per root, giving the bound since
$\tfrac1{24}\log(2\sqrt2\,100^3+3.42^{12})+\tfrac34\log 2<1.17$.

\emph{Contacts and zero weights.}
Normalize finite valuations by $v(p)=1$ and use local weights $n_v$ with $\sum_{v\mid p}n_v=1$. At a retained prime of the list, assign the indicated depth $c_v(Z)$ to each of the six simple lifts of the flags over $1$, and assign zero elsewhere. Put
\[
 \mathcal C(Z)=\sum_p\sum_{v\mid p}n_v c_v(Z)\log p.
\]
For $p\ge5$, simple lifting gives contact $m_p$ from $v(1-X_0)=m_p$. At $2$ and $3$ the Hensel calculation in~\cite[Lemma~B.6]{PM-VI} uses only this last equality at primes dividing $\fv$. More explicitly, at either simple root of the quadratic $g$ there, the constant and linear terms of the translated polynomial have valuations $(m_2+2,17/2)$ at $2$ and $(m_3+3,3/2)$ at $3$. The first valuation exceeds twice the second in the retained ranges. Thus the displacements have valuations $m_2-13/2$ and $m_3+3/2$ respectively. Division by the root, of valuation $-1/2$ or $0$, and cube-root extraction near $1$ give depths $m_2-6$ and $m_3+1/2$. The projective change loses at most $1$ and $1/2$ respectively. The six lifts are distinct by the pairwise flag distances of the same lemma. The extensions used for these lifts are unramified over $\mathbb Q_2(i)$ at $2$ and tame over $\mathbb Q_3(i)$ at $3$. Thus~\cite[(B.5)]{PM-VI} gives the first-coefficient bound $c_v(Z)-1$ needed for~\cite[(B.6)]{PM-VI}. In particular this argument imposes no divisibility of $m_p$ by three.

Each depth occurs on exactly six of the $24$ marks at every place above its prime. Omitted orders $m=1,2$ satisfy $m\le6(1-m/3)$. Consequently
\begin{align*}
 4\overline{\mathcal C(Z)}
 &\ge\log|\fv|-e_2(m_2)\log2-e_3(m_3)\log3-6\Delta_3^{\ge5}(\fv)\\
 &\ge\log|\fv|-d_2(m_2)\log2-6\Delta_3(\fv).
\end{align*}

At a good prime $p\ge5$, a zero-weight mark near a point of index $s$ above a branch value of order $m$ has depth $m/s$ from an unramified point. Indeed a local parameter to the power $s$ is multiplied by a unit, which has an $s$th root after unramified enlargement since $p\nmid s$ (see~\cite[proof of Lemma~B.6]{PM-VI}). The remaining extension is tame. By~\cite[(B.5) and Lemma~B.5]{PM-VI} and the integral error in addition, the isolated two-pivot sum is bounded below by $-(1-m/s)_+$ in valuation units. The integral has mass $3/4$ and the normalization divides by $2(3/4)$. Thus the cost is at most $(1-m/s)_+/2$ times $\log p$. Above $0$ and $\infty$ the indices are respectively $2$ and $12$. Above $1$ only $18$ of the $24$ marks have index $3$ and the six simple ones have zero loss at zero weight. Off the three branch values simple lifting gives zero loss. Hence the sum $\mathcal D(Z)$ of these nonnegative upper bounds on the good-prime costs, weighted by $n_v$, satisfies
\[
 \overline{\mathcal D(Z)}
 \le\tfrac12\Delta_2^{\ge5}(\fu)+\tfrac38\Delta_3^{\ge5}(\fv)+\tfrac12\Delta_{12}^{\ge5}(\fw).
\]

\emph{Integration at positive weights.}
As in~\cite[Lemma~B.7]{PM-VI} take $w=0.39$, $q=1/4$, $\ell=3/4$, flag height $S_G=(\log2)/4$ and local weight $wc_v(Z)\log p$. For a positive depth $c_v(Z)\ge j$, division of~\cite[(B.6)]{PM-VI} by this depth bounds the integrand from below by
$\min\{wr,1-1/j,2-wr\}$. The two breakpoints $r_\pm=(1\pm 1/j)/w$ lie in $[1,4]$. The three integrals against $dr/r^2$ on the consecutive intervals are
\[
 w\log r_-,\qquad (1-1/j)(1/r_--1/r_+),\qquad
 2/r_+-2q-w\log(4/r_+).
\]
Subtracting the flag charge and normalizing as in~\cite[(A.2)]{PM-VI} gives a coefficient per unit of depth times $\log p$ of at least
\[
 B_j=\frac{2(w-q)+w\log\!\bigl((1-j^{-2})q/w^2\bigr)-2wS_G}{2\ell}.
\]
For $j=3,4,9,20$ the respective values of $6B_j$ exceed $1.1708$, $1.2538$, $1.3351$, $1.3506$, so $B_j>\kappa/6$. For example, each logarithm here can be bounded by summing $2\sum_{r=0}^{15}t^{2r+1}/(2r+1)$ for $t=(x-1)/(x+1)$ and adding an error of absolute value at most $2|t|^{33}/(33(1-t^2))$ for $\log x$.

\emph{Stable and unstable marks.}
With stable data apply~\cite[(A.2)]{PM-VI}. The archimedean correction is below $-0.83$ by~\cite[(B.8)]{PM-VI}. For zero weights at $2,3$ the bounds of~\cite[Lemma~B.6]{PM-VI} on the two-pivot sums are $-7/2$ and $-3$, respectively. These use only the ramification bounds on the tower defining the same fibre, and cost at most $\tfrac74\log 2+\tfrac32\log 3$ after normalization. At $2$ the different costs $\tfrac12\log2$ and the pair contact $C_v=(\log 2)/2$ costs $C_v/(4\ell)=(\log2)/6$. At $3$ the relative pair contact is zero, as noted in~\cite[proof of Lemma~B.7]{PM-VI}. Indeed $\mathbb Q_3(i)$ has residue degree two, and distinct slots in $[1,4)$ differ in exponent by at most one. Thus the congruence in~\cite[Hypothesis~A.1]{PM-VI} rules out every such pair. At primes $p\ge5$ only one slot is possible. We obtain
\[
 \frac{\kappa}{6}\mathcal C(Z)
 \le h(Z)+K+\mathcal D(Z),\qquad
 K=-0.83+\frac{29}{12}\log 2+\frac32\log 3 .
\]

For completeness, the same bound holds if the data are unstable. As in~\cite[proof of Lemma~B.7]{PM-VI}, the determinant product formula bounds the mass at each flag by $w(h(Z)+S_G)$ and gives $h(Z)\ge-S_G$. No conjugate over $\mathbb Q(i)$ is a flag, and the total mass of the marked orbit is $\ell$. Thus if $\mathcal C(Z)\ge2(h(Z)+S_G)$ and $w\mathcal C(Z)\ge\ell$, each line has at most half the total mass. If the first inequality fails, $(\kappa/6)\mathcal C(Z)\le h(Z)+S_G$ since $\kappa/3<1$. If the second fails, $(\kappa/6)\mathcal C(Z)<\kappa\ell/(6w)<0.44$. Both bounds suffice because $K-S_G>2$.

Finally average over the marks and multiply by $24$. We have $24(1.17+K)<88$. The first lower bound on $4\overline{\mathcal C(Z)}$ gives~\eqref{eq:localGwild}. The second, with $\Delta_k^{\ge5}\le\Delta_k$, gives~\eqref{eq:localG}. The coefficient $9+6\kappa$ comes from $24\cdot(3/8)$ and the omitted orders. For the last assertions observe that each retained odd prime has even depth at least four for a square, and that a retained prime $2$ gives depth at least nine, or at least twenty if $m_2\ge27$.
\end{proof}

\section{Differences and sums of powers}\label{sec:powers}

The integers $T_-=a^n-b^n$ and $T_+=a^n+b^n$ enter both a linear relation and the squared relation of Lemma~\ref{lem:squared}\textup{(e)}. In the linear relation we may choose the larger power as the middle term for either sign. This choice makes the Gaussian comparison sufficient even when the two bases are close.

\subsection{The linear triple}

\begin{proposition}\label{prop:index}
Assume the Gaussian comparison of Hypothesis~\ref{hyp:T}. For parts \textup{(a)} and \textup{(b)} let $a>b\ge1$ be coprime integers, $n\ge9$, $T\in\{T_-,T_+\}$, and $H=\log\max(a^n,T)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $n\ge11$, inequality \textup{(T4)} alone implies
\[
 H<\begin{cases}
 1350+76\log\spart(T)&(n=11),\\
 628+36\log\spart(T)&(n\ge12).
 \end{cases}
\]
If $n=11$ and $T_-$ is powerful then $11\log a<1340$.
\item The refined estimate~\eqref{eq:localG} gives
\[
 \left(0.335-\frac{(12-n)_+}{n}\right)H
 \le 88+1.335\bigl(1+\min(n,15)\bigr)\log2+6\log\spart(T).
\]
In particular, if $T$ is powerful, then
\[
 \begin{array}{c|cccc}
 n&9&10&11&\ge12\\ \hline
 \text{upper bound for }H\text{ (strict)}&58353&728&407&307
 \end{array} .
\]
\item Let $M>N\ge1$ be coprime $9$-full integers. If $T\in\{M-N,M+N\}$ is powerful, then $\log\max(M,T)<61800$.
\end{enumerate}
\end{proposition}

\begin{proof}
For \textup{(a)} and \textup{(b)}, take
\[
 (\fu,\fv,\fw)=(-T,a^n,a^n-T).
\]
Here $\fw=b^n$ for the difference and $\fw=-b^n$ for the sum. The triple is primitive since $\gcd(a^n,b^n)=1$. Also $|\fv|=a^n\ge e^H/2$ since $T<2a^n$. We have $\Delta_2(\fu)=\frac12\log\spart(T)$, $\Delta_3(\fv)=0$ and
\[
 12\Delta_{12}(\fw)=\sum_{p\mid b}(12-nv_p(b))_+\log p
 \le(12-n)_+\log b\le \frac{(12-n)_+}{n}H.
\]
This includes $b=1$, with an empty sum.

(a) For $n\ge11$ the second bound in \textup{(T4)} gives
\[
 \left(0.17-\frac{(12-n)_+}{n}\right)H\le106.75+6\log\spart(T).
\]
The coefficient is $87/1100$ for $n=11$ and $0.17$ for $n\ge12$. Division gives the two strict upper bounds. For the difference we have $\log|\fv|=H$, so the first inequality in \textup{(T4)} replaces $106.75$ by $\gz<105.936$ and $105.936\cdot1100/87<1340$.

(b) Since $a^n$ is $9$-full, we may use the coefficient $1.335$ in~\eqref{eq:localG}. If $a$ is odd the loss at two is zero. If $a$ is even, the order $nv_2(a)$ is either $n$ or at least $18$, and the loss in units of $\log2$ is at most $\min(n,15)$ in both cases. Substitution of $\log|\fv|\ge H-\log2$ proves the displayed inequality. The coefficient of $H$ is $1/600$ at $n=9$, $0.135$ at $n=10$, $0.335-1/11$ at $n=11$ and $0.335$ thereafter. With $\spart(T)=1$ and $\log2<0.69315$, using the bounds $9,10,11,15$ on the loss gives the stated constants. The script \texttt{check\_order.py} checks the divisions with rational arithmetic.

(c) Use $(-T,M,M-T)$ and write $H=\log\max(M,T)$. Every prime of $N$ has order $m\ge9$, so $(12-m)_+\le m/3$ and $12\Delta_{12}(N)\le (\log N)/3\le H/3$. The loss at two for $M$ is at most $15\log2$. Thus~\eqref{eq:localG} gives $H/600\le88+1.335\cdot16\log2<103$. This also applies to unequal powers $a^r,b^s$ with $r,s\ge9$ upon placing the larger one in the middle.
\end{proof}

The squared relation gives another lower bound for the simple part, particularly useful when the bases are fixed. A prime of order one in $2^n-1$ already has a useful interpretation.

\begin{corollary}\label{cor:wieferich}
Let $p$ be a prime with $v_p(2^n-1)=1$ for some $n\ge1$. Then $2^{p-1}\not\equiv1\pmod{p^2}$. Under either comparison of Hypothesis~\ref{hyp:T}, for every prime $q$ there is a prime $p$ with $\ord_p(2)=q$ and $2^{p-1}\not\equiv1\pmod{p^2}$.
\end{corollary}

\begin{proof}
The proof uses Lemma~\ref{lem:lte}\textup{(a)} and Theorem~\ref{thm:two}\textup{(a)}, which are proved below without reference to the present statement. The prime $p$ is odd. Let $d=\ord_p(2)$. Then $d\mid n$ and $d\mid p-1$, and by Lemma~\ref{lem:lte}\textup{(a)}, $1=v_p(2^n-1)=v_p(2^d-1)+v_p(n/d)$, so $v_p(2^d-1)=1$ and $v_p(2^{p-1}-1)=1+v_p((p-1)/d)=1$. For the second assertion, assume either comparison. For a prime $q$, the integer $2^q-1>1$ is not powerful by Theorem~\ref{thm:two}\textup{(a)}, so it has a prime divisor $p$ of order one, and $\ord_p(2)=q$ because $\ord_p(2)$ divides $q$ and is not $1$.
\end{proof}

\subsection{Lifting the exponent}

The finite verifications for powers rest on the following standard lemma, which is included with its proof because every later reduction is an instance of it.

\begin{lemma}[Lifting the exponent]\label{lem:lte}
Let $a>b\ge 1$ be coprime integers and $n\ge1$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $p$ be an odd prime with $p\nmid ab$, and let $d$ be the multiplicative order of $a/b$ modulo $p$. Then $p\mid a^n-b^n$ if and only if $d\mid n$, and in that case $v_p(a^n-b^n)=v_p(a^d-b^d)+v_p(n/d)$.
\item With $p$ and $d$ as in \textup{(a)}, $p\mid a^n+b^n$ if and only if $d$ is even and $2n/d$ is an odd integer, and in that case $v_p(a^n+b^n)=v_p(a^{d/2}+b^{d/2})+v_p(2n/d)$.
\item Let $a$ and $b$ be odd. If $n$ is odd, then $v_2(a^n-b^n)=v_2(a-b)$ and $v_2(a^n+b^n)=v_2(a+b)$. If $n$ is even, then $v_2(a^n+b^n)=1$ and $v_2(a^n-b^n)\ge3$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $r$, $s$ be distinct integers prime to an odd prime $p$ with $j=v_p(r-s)\ge1$. If $p\nmid k$, then $(r^k-s^k)/(r-s)\equiv kr^{k-1}\not\equiv0\pmod p$. For $k=p$ write $r=s+p^{j}\sigma$ with $p\nmid \sigma$; then
\[
r^p-s^p=p^{j+1}\sigma s^{p-1}+\sum_{i=2}^{p}\binom pi s^{p-i}p^{ji}\sigma^i,
\]
and each term of the sum has order at least $j+2$, because $p\mid\binom pi$ for $2\le i<p$ and $pj\ge j+2$. Hence $v_p(r^k-s^k)=j+v_p(k)$ for all $k\ge1$, by first taking the part of $k$ prime to $p$ as exponent and then raising the resulting pair to the $p$th power $v_p(k)$ times. In part~(a) the first assertion is the definition of $d$, and the second follows with $r=a^d$, $s=b^d$ and $k=n/d$. For~(b), if $p\mid a^n+b^n$ then $p\nmid a^n-b^n$, so $d\mid 2n$ and $d\nmid n$; thus $d$ is even and $2n/d$ is odd. Conversely these two conditions imply $d\mid2n$ and $d\nmid n$, so $p\mid(a^n-b^n)(a^n+b^n)$ but $p\nmid a^n-b^n$. Then $v_p(a^n+b^n)=v_p(a^{2n}-b^{2n})=v_p(a^{d}-b^{d})+v_p(2n/d)$ by~(a), and $v_p(a^{d}-b^{d})=v_p(a^{d/2}+b^{d/2})$ because $p\nmid a^{d/2}-b^{d/2}$. For~(c), if $n$ is odd then $(a^n\mp b^n)/(a\mp b)=\sum_{i=0}^{n-1}(\pm1)^ia^{n-1-i}b^i$ is a sum of $n$ odd integers, hence odd. If $n$ is even, then $a^n$ and $b^n$ are squares of odd integers, hence congruent to $1$ modulo $8$, so $a^n+b^n\equiv2$ and $a^n-b^n\equiv0\pmod 8$.
\end{proof}

At a prime exponent $q$ the number $2$ has multiplicative order $q$ modulo every prime divisor of $2^q-1$. A table at prime exponents therefore suffices for all exponents, by considering the largest prime divisor of the exponent. Recall that $M_q=2^q-1$.

\begin{lemma}[Largest prime divisor]\label{lem:chain}
Let $n\ge2$ be an integer, and suppose that for every prime divisor $q$ of $n$ a prime $p(M_q)$ with $v_{p(M_q)}(M_q)=1$ is given. Then $2^n-1$ has a prime divisor of order one.
\end{lemma}

\begin{proof}
Take the largest prime divisor $q$ of $n$ and set $p=p(M_q)$. Then $p$ is odd since $M_q$ is odd. The multiplicative order of $2$ modulo $p$ divides $q$ and cannot be one since $2-1=1$. Hence it equals $q$, so $q\mid p-1$ and $p>q$. Maximality gives $p\nmid n$. Lemma~\ref{lem:lte}\textup{(a)} now gives
\[
 v_p(2^n-1)=v_p(M_q)+v_p(n/q)=1.
\]
\end{proof}

\subsection{The finite verification for base two}

For $2^n-1$ the prime exponents carry the whole difficulty, whereas for $2^n+1$ the prime $3$ disposes of most odd exponents. Table~\ref{tab:M} lists, for each of the \NumMq{} primes $q\le 1082$, a prime $p(M_q)$ with $v_{p(M_q)}(M_q)=1$. A prime divisor of an integer $n\le 1082$ is one of these primes, so by Lemma~\ref{lem:chain},
\begin{equation}\label{eq:minusfinite}
\text{for every } 2\le n\le 1082 \text{ the integer } 2^n-1 \text{ has a prime divisor of order one.}
\end{equation}
For the sum, recall that $W_q=(2^q+1)/3$ for an odd prime $q$, and let $p(2^{2^j}+1)$ denote the following prime divisor of the Fermat number $2^{2^j}+1$, for $1\le j\le 10$:
\begin{equation}\label{eq:fermatprimes}
\begin{gathered}
5,\quad 17,\quad 257,\quad 65537,\quad 641,\quad 274177,\\
\SsevenPrime,\quad \SeightPrime,\quad 2424833,\quad 45592577 .
\end{gathered}
\end{equation}
For each entry $p$ at position $j$, \texttt{check\_lemmas.gp} proves primality and checks $2^{2^j}+1\equiv0\pmod p$ and $2^{2^j}+1\not\equiv0\pmod{p^2}$. It also checks the exceptional factorizations and multiplicative orders used below.

\begin{lemma}\label{lem:plus}
For every $1\le n\le 1082$ with $n\ne3$ the integer $2^n+1$ has a prime divisor of order one.
\end{lemma}

\begin{proof}
For any odd prime $p\mid 2^d+1$ and odd integer $k\ge1$ the lifting formula gives $v_p(2^{dk}+1)=v_p(2^d+1)+v_p(k)$, by applying the binomial calculation of Lemma~\ref{lem:lte} to $2^d$ and $-1$. Write $n=2^jh$ with $h$ odd.

\emph{Case $j=0$.} Here $v_3(2^n+1)=1+v_3(n)$, so $3$ has order one unless $3\mid n$. Let $3\mid n$ and $n>3$. If $9\mid n$, then $2$ has multiplicative order $18$ modulo $19$ and $2^9+1=3^3\cdot 19$, so $v_{19}(2^n+1)=1+v_{19}(n/9)$, which is one unless $171\mid n$. In that case $n/19$ is an odd integer, so the prime $174763$, modulo which $2$ has multiplicative order $38$ and which satisfies $2^{19}+1=3\cdot174763$, has order one in $2^n+1$ since $174763\nmid n$.

If $9\nmid n$, then $n/3>1$ is odd and prime to $3$. Let $q$ be the largest prime divisor of $n/3$. Then $5\le q\le\lfloor1082/3\rfloor=360$, and $q\le359$ since $360$ is composite. By Table~\ref{tab:W}, $p=p(W_q)$ has order one in $W_q$. Since $v_3(2^q+1)=1+v_3(q)=1$, we have $3\nmid W_q$, so $p\ne3$ and $v_p(2^q+1)=1$. The multiplicative order of $2$ modulo $p$ divides $2q$ but does not divide $q$. It cannot be $2$, since $p\nmid3$. Thus it is $2q$ and $p>q$. Consequently $p\nmid n$ by the choice of $q$ and $p\ne3$. Since $n/q$ is odd, $v_p(2^n+1)=1$.

\emph{Case $j\ge1$.} Modulo a prime $p$ dividing $2^{2^j}+1$ the multiplicative order of $2$ is $2^{j+1}$, and $v_p(2^n+1)=v_p(2^{2^j}+1)+v_p(h)$. Take $p=p(2^{2^j}+1)$ from~\eqref{eq:fermatprimes}; note that $j\le 10$ because $n\le1082$. For $j\ge3$ one has $h\le 1082/8<p$, so $p$ has order one in $2^n+1$. For $j=1$ the prime $5$ has order one unless $5\mid h$; then $10\mid n$ with $n/10$ odd, $2^{10}+1=5^2\cdot41$, and $41$ has order one unless $41\mid n$. In that event $410\mid n$ and $n/410$ is odd and less than $3$, so $n=410$. A direct check gives $v_{\Pfourten}(2^{410}+1)=1$. 

For $j=2$ the prime $17$ has order one unless $17\mid h$; then $68\mid n$ with $n/68$ odd, and $354689$, which has order one in $2^{68}+1=17^2\cdot354689\cdot2879347902817$ and does not divide $n$, has order one in $2^n+1$.
\end{proof}

\subsection{The squared triple for powers}\label{sec:high}

In the squared triple the number under study enters through its square. A prime of order one in $T$ has order two in $T^2$, which is below the threshold three of the middle position, and a prime of order at least two in $T$ is not charged.

\begin{proposition}\label{prop:high}
Assume the Gaussian comparison of Hypothesis~\ref{hyp:T}. Let $a>b\ge1$ be coprime integers, $n\ge 12$, and $T\in\{T_-,T_+\}$. Let $g=4$ if $ab$ is odd and $g=1$ otherwise.
\begin{enumerate}[label=\textup{(\alph*)}]
\item One has
\[
2.34\log T-2\log T_+\le \gz+0.17\log g+16.02\,\Delta_3(T^2/g),
\]
and $\Delta_3(T^2/g)\le\frac13\log\bigl(2\spart(T)\bigr)$, with $\Delta_3(T^2/g)=\frac13\log\spart(T)$ when $ab$ is even. Consequently
\[
2.34\log T-2\log T_+<109.88+5.34\log\spart(T).
\]
\item If $T$ is powerful, then $2.34\log T-2\log T_+\le\gamma(T)$, where
\[
\gamma(T)=\begin{cases}
\gz<105.94 &\text{if $ab$ is even,}\\
\gz+0.34\log 2<106.18&\text{if $ab$ is odd and $8\mid T$,}\\
\gz+5.68\log 2<109.88&\text{if $ab$ is odd and $v_2(T)=2$.}
\end{cases}
\]
\item If $T$ is powerful, then $T_+<e^{323.2}$ when $T=T_+$, and $a^{0.34n-2.34}<e^{111.3}$ when $T=T_-$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By Lemma~\ref{lem:squared}\textup{(e)} the pair $(P,Q)=(a+b,ab)$ has $V_n=T_+$, $DU_n^2=T_-^2$, and $g$ is the integer defined there. Since $T_+>T_-$ and $T_+^2-T_-^2=4(ab)^n$, the largest of the three terms is $E_n=T_+^2$. Moreover $\Delta_{12}(4(ab)^n/g)=0$ by Proposition~\ref{prop:master}, because $Q=ab$ and $V_n=T_+$ are not both odd. For $T=T_-$, inequality~\eqref{eq:masterU} reads $1.17(2\log T_--\log g)\le 2\log T_+-\log g+\gz+16.02\,\Delta_3(T_-^2/g)$. For $T=T_+$, inequality~\eqref{eq:masterV} reads $1.17(2\log T_+-\log g)\le2\log T_+-\log g+\gz+16.02\,\Delta_3(T_+^2/g)$, since $\Delta_2(T_-^2/g)=0$. Both are the asserted inequality.

Now let $p$ be a prime dividing $T$. If $p$ is odd, then $v_p(T^2/g)=2v_p(T)$, and the term of $p$ in $\Delta_3(T^2/g)$ is $\frac13\log p$ if $v_p(T)=1$ and $0$ otherwise. The prime $2$ divides $T$ only if $ab$ is odd; then $g=4$ and $v_2(T^2/g)=2v_2(T)-2$, which is $0$, $2$ or at least $4$ according as $v_2(T)$ is $1$, $2$ or at least $3$. So the prime $2$ contributes $\frac13\log2$ when $v_2(T)=2$ and nothing otherwise. Hence $\Delta_3(T^2/g)=\frac13\log\spart(T)$ when $ab$ is even, and in general
\begin{equation}\label{eq:delta3T}
\Delta_3(T^2/g)=\tfrac13\sum_{p\ne2,\ v_p(T)=1}\log p+\tfrac13\log 2\cdot[\,v_2(T)=2\,]\le\tfrac13\log\bigl(2\spart(T)\bigr),
\end{equation}
where the bracket is $1$ if the condition holds and $0$ otherwise. Therefore the right-hand side of the first inequality is at most $\gz+0.17\log 4+5.34\log 2+5.34\log\spart(T)=\gz+5.68\log2+5.34\log\spart(T)$, and $\gz+5.68\log 2<109.873$.

(b) If $T$ is powerful, the sum in~\eqref{eq:delta3T} is empty, so $\Delta_3(T^2/g)$ is $\frac13\log 2$ when $ab$ is odd and $v_2(T)=2$, and $0$ otherwise. A powerful even $T$ has $v_2(T)\ge2$. The three values of $\gamma(T)$ are $\gz$, $\gz+0.17\log4$ and $\gz+0.17\log 4+5.34\log 2$.

(c) For $T=T_+$, part~(b) gives $0.34\log T_+<109.88$. For $T=T_-$ note that $T_-\ge a^n-(a-1)^n\ge a^{n-1}$ and $T_+<2a^n$, so that $2.34(n-1)\log a-2n\log a-2\log 2<109.88$, and $109.88+2\log 2<111.3$.
\end{proof}

\subsection{The constants for the squared triple}\label{sec:sharper}

Assume the Gaussian comparison throughout this subsection. For high exponents we retain more of the local information. We give the estimates in two steps so that the four values at index $83$ can be treated without the finer estimates at the wild primes. Put
\[
 h=[\,2\nmid ab\,],\qquad m=2v_2(T)-2h,\qquad
 \mathcal L(T)=2.5068\log T-2\log T_+ .
\]
Here $g=4^h$ and $m=v_2(T^2/g)$. Apply Proposition~\ref{prop:depth} to the same signed triple as in Proposition~\ref{prop:high}, with $|\fv|=T^2/g$. For $n\ge12$ the other two terms have zero charge. Since $|\fv|$ is a square, $\kappa=1.2534$ is admissible. By~\eqref{eq:localGwild},
\begin{equation}\label{eq:depth-power}
\begin{split}
 \mathcal L(T) \le{}&88+(0.5068h+1.2534e_2(m))\log2\\
 &+1.2534e_3(2v_3(T))\log3
 +5.5068\sum_{p\ge5,\ v_p(T)=1}\log p .
\end{split}
\end{equation}
Indeed $2(\kappa-1)=0.5068$ and $(9+6\kappa)/3=5.5068$. Since $m$ is even, $e_2(m)\le14$. The term at three costs at most $2.5068\log3$ and occurs only for $v_3(T)=1$. Thus
\begin{equation}\label{eq:simple-strong}
 \mathcal L(T)<101+5.5068\log\spart(T).
\end{equation}
In particular $\log\spart(T_+)>0.092\log T_+-18.35$. For either sign and a powerful $T$ we have $\mathcal L(T)<101$. This last conclusion already deals with the four values in Remark~\ref{rem:lowrange}.

\medskip
\noindent\textit{A second estimate.}
For $n\ge18$ and a powerful $T$ we claim that
\begin{equation}\label{eq:cutoff}
 \mathcal L(T)<
 \begin{cases}
 48 & (ab\ \text{even},\ n=18,19),\\
 47 & (ab\ \text{even},\ n\ge20),\\
 60+(0.5068+1.2534 e_2(m))\log 2 & (ab\ \text{odd}).
 \end{cases}
\end{equation}
We prove this by sharpening the height of the marks and the zero-weight terms in Proposition~\ref{prop:depth}. No change of flags, positive weights or spectral hypothesis is made.

\begin{proof}
\emph{Finite and infinite norms.}
Use $X_0=\fu/\fw$ and the notation of Proposition~\ref{prop:depth}. For clarity, the polynomials of~\cite[Lemma~B.3]{PM-VI} are
\begin{align*}
 D_*&=W^2-(1+i)W-i,\qquad R=W^5-W,\\
 Q_*&=4W^6+15(1+i)W^5+12iW^4-16(1-i)W^3\\
    &\hspace{3em}{}+12W^2-15(1+i)W+4i.
\end{align*}
Let $F=(1+i)\fw R Q_*^3+\fv D_*^{12}=\fv\prod_{j=1}^{24}(W-W_j)$. At a finite place the sum over the roots of $\log\max(|1+i|_v,|W_j-1|_v)$ is exactly
\[
 \log\|F(1+(1+i)z)\|_{\mathrm{Gauss},v}-\log|\fv|_v,
\]
by multiplicativity of the coefficient maximum norm on polynomials. After this substitution the minimum valuations of the coefficients of $R,Q_*,D_*$ at two are $2,5/2,1$, respectively. For example the shifted $D_*$ is $2iz^2+2z-2i$ and the other two coefficient lists, in descending order, are
\begin{gather*}
 (-4-4i,-20,-20+20i,20i,4+4i,0),\\
 (-32i,-96-216i,-540-348i,-856,-540+348i,-96+216i,32i).
\end{gather*}
Thus the valuation for the shifted $F$ is at least $\min(1/2+2+3\cdot5/2,12)=10$ at two and nonnegative elsewhere.

At infinity the norm of a root row is $2^{1/4}(1+|W_j|^2)^{1/2}\le 2^{3/4}\max(1,|W_j|)$. By the unit-circle formula for Mahler measure, concavity of the logarithm and Parseval's identity,
\[
 \log|\fv|+\sum_j\log^+|W_j|
 =\int_0^1\log|F(e^{2\pi it})|\,dt
 \le\frac12\log\sum_k|[W^k]F|^2 ,
\]
where $\log^+x=\max(\log x,0)$. The integral identity follows by factoring $F$ and integrating $\log|e^{2\pi it}-W_j|$ for each root. For $|W_j|\ne1$ expand $\log(1-z)$ with $|z|<1$ after extracting the larger modulus. At equality the integral is zero by $\int_0^\pi\log(2\sin t)\,dt=0$, obtained by the double-angle formula. The squared coefficient norms of $(1+i)RQ_*^3,D_*^{12}$ are $104295742048,434662684$, respectively, by multiplication. Their norms sum to less than $323000+21000=344000$. Consequently, after cancellation of the leading coefficient by the product formula, we have
\[
 \sum_j h(Z_j)\le H+\log344000+(18-10)\log2.
\]
The preceding integer calculations are reproduced by \texttt{check\_local.py}.

\emph{Coordinates at two and three.}
For the map of~\cite[(B.3)]{PM-VI} write
\[
 b_*=(5-3\sqrt3)/2,\quad f(s)=4s^4-16s^3-8s-1,\quad
 f(s)=12\sqrt{3X_0}\,s^2,\quad t^3=s/b_* .
\]
The two signs of the square root give the two quartics. In the coordinate $z=(W-1)/(1+i)$ the mark has row $[1:z]$ and
\[
 z=i/2+\frac{\sqrt3(1+t)}{2(1-t)}.
\]
Work locally over $\mathbb Q_p(i)$, adjoining $\sqrt3,\sqrt{X_0},s,t$ in that order. The ramification index $e$ below is relative to $\mathbb Q_p(i)$. We need only the field of the chosen mark. The field before adjoining $s$ contains the cube roots of unity, since it contains $i\sqrt3$.

At $2$, $\sqrt3$ lies in an unramified extension of $\mathbb Q_2(i)$, because a primitive cube root of unity generates an unramified extension and its field contains $\sqrt{-3}$. If $ab$ is odd then $v_2(X_0)$ is even, since $|\fu|$ is a square and $\fw$ is odd. Each odd unit of $\mathbb Q_2$ is a square times one of $\pm1,\pm5$ by the square criterion modulo eight. Indeed an odd square is $1$ modulo eight, and any such unit has a square root by Hensel's lemma at $1$. Adjoining $\sqrt5$ is unramified, by the reduction of $x^2-x-1$. Hence $\sqrt{X_0}$ costs no ramification at two in this case. The quartic contributes at most two to $v_2(e)$ and the last step has degree one or three. The first bound of~\cite[(B.5)]{PM-VI} therefore gives a lower bound $-5/2$ for the first coefficient in an integral chart at zero weight, since $e_0=2$.

If $ab$ is even, let $k=-v_2(X_0)=2+nv_2(ab)$. The lower Newton polygon of the quartic has vertices
\[
 (0,0),\quad(2,2-k/2),\quad(4,2).
\]
The other two coefficient valuations are $3$ and $4$ and lie above these segments. Two roots have valuation $(k-4)/4$, and two have valuation $-k/4$. Conjugates over the local coefficient field have equal valuation, so each root has degree at most two there. Even allowing degree two for $\sqrt{X_0}$, we have $v_2(e)\le2$. Since $v_2(b_*)=-1/2$, we get $|v_2(t)|=(k-2)/12\ge3/2$, with the stronger lower bound $5/3$ when $n\ge20$. The coordinate $z$ differs from $z_0=(i+\sqrt3)/2$ or $(i-\sqrt3)/2$ by an element of valuation exactly $|v_2(t)|$, as follows by subtracting the respective expressions when $v_2(t)>0$ or $v_2(t)<0$. Both $z_0$ are integral in the unramified extension, since they are $i$ times roots of $x^2-x+1$. Their first coefficients are integral. The second bound of~\cite[(B.5)]{PM-VI}, applied to $z-z_0$, gives $3/2-1/2-2=-1$ as a lower bound, improving to $5/3-1/2-2=-5/6$ for $n\ge20$. Addition changes the first coefficient by an integral error, as in~\cite[proof of Lemma~B.6]{PM-VI}. Thus the respective lower bounds hold at every mark.

At $3$ the field before the quartic is tame. If $3\mid ab$, put $k=-v_3(X_0)=nv_3(ab)\ge18$. The lower polygon has vertices $(0,0),(2,(3-k)/2),(4,0)$, so each root again has degree at most two. It follows that $v_3(e)\le1$ and $|v_3(t)|=(k-3)/12$, since $b_*$ is a unit. Now $v_3(z-z_0)=(k+3)/12$ and $z_0$ is defined over a tame extension of ramification index at most two. The two bounds of~\cite[(B.5)]{PM-VI} give respectively $-1/2$ for $z_0$ and $(k+3)/12-2\ge-1/2$ for the difference. We may use the weaker bound $-2$ for every mark.

If $3\nmid ab$, then $X_0$ is integral at three. Each quartic reduces to $(s-1)(s+1)^3$. The simple root lifts in the tame field, and thus $v_3(e)\le1$ for the corresponding six marks, giving a bound $-2$. For each other root write $s=-1+y$. The identity
\[
 f(-1+y)=27-72y+72y^2-32y^3+4y^4
\]
implies $v_3(y)\ge1/2$. Otherwise the cubic term would be uniquely of smallest valuation, less than $3/2$, whereas $12\sqrt{3X_0}s^2$ has valuation at least $3/2$. Since $v_3(b_*-1)=1$, we have $v_3(t^3+1)\ge1/2$, whence $v_3(t+1)\ge1/6$ by expanding at $-1$ (the cubic term would otherwise have uniquely smallest valuation). Thus $1-t$ is a unit and $v_3(z-i/2)\ge2/3$. The quartic and cubic steps give $v_3(e)\le2$. Applying the second estimate of~\cite[(B.5)]{PM-VI} to this difference gives a bound $2/3-1-2=-7/3$ for the remaining eighteen marks. Here $i/2$ is integral in the coefficient field. All these estimates can be charged even where a positive weight is used, since that contribution is accounted for separately.

\emph{Combination.}
The constant before these local savings is now
\[
 K_0=\log344000+8\log2+24K<78.13
\]
with $K$ from Proposition~\ref{prop:depth}. At two the improvement over the loss $7/2$ saves $12\log2$ for odd $ab$ and at least $30\log2$ for even $ab$, after dividing by two and summing over $24$ marks. For even $ab$ with $n\ge20$ the saving is at least $32\log2$. At each place above three, before summing with the local degrees, the improvement over $3$ saves at least $(6+18\cdot2/3)(\log3)/2=9\log3$. When $3\mid ab$ we may charge eighteen marks at the weaker bound $-7/3$ as well. The revised constant at any individual mark is at least $K-(4/3)\log2-(1/2)\log3>S_G+0.44$. Hence both instability arguments still apply. The resulting bounds are
\begin{align*}
 K_0-12\log2-9\log3&<60,\\
 K_0-30\log2-9\log3&<48,\\
 K_0-32\log2-9\log3&<47.
\end{align*}
For a powerful $T$ the sum in~\eqref{eq:depth-power} is empty and $e_3(2v_3(T))=0$. If $ab$ is even then $h=m=0$. These observations give~\eqref{eq:cutoff}.
\end{proof}

\begin{remark}[Base two]\label{rem:two330}
For $(a,b)=(2,1)$ one has $\gamma(T)=\gz$, and Proposition~\ref{prop:high}\textup{(b)} reads
\[
\begin{aligned}
0.34\,n\log2+2.34\log(1-2^{-n})-2\log(1+2^{-n})&\le\gz,\\
0.34\,n\log2+0.34\log(1+2^{-n})&\le\gz
\end{aligned}
\]
for $T=2^n-1$ and $T=2^n+1$ respectively. For $n\ge 450$ the first term is at least $0.34\cdot450\log 2>106.05$ and the remaining terms are smaller than $10^{-100}$ in absolute value, so both inequalities fail. Hence a powerful $2^n\pm1$ with $n\ge 12$ has $n\le 449$. Under the rational comparison the linear triple $(\fu,\fv,\fw)=(2^n\pm1,\mp1,2^n)$ falls under Proposition~\ref{prop:T5} for $n\ge 12$: its terms are full, $\fw$ is $12$-full and $|\fv|=1<e^H/2$. This gives $n\log 2\le H<721$, that is, $n\le 1040$.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:two}]\phantomsection\label{proof:two}
(a) Let $n\ge2$ and let $2^n-1$ or $2^n+1$ be powerful. If $n\ge12$, Remark~\ref{rem:two330} gives $n\le449$ under the Gaussian comparison and $n\le1040$ under the rational comparison; so $n\le 1082$ in every case. For $2^n-1$ this contradicts~\eqref{eq:minusfinite}. For $2^n+1$, Lemma~\ref{lem:plus} leaves $n=3$, where $2^3+1=9$. For $n=1$ the values are $1$ and $3$.

(b) For $n\le 11$ the right-hand side is negative. For $n\ge 12$, Proposition~\ref{prop:high}\textup{(a)} with $(a,b)=(2,1)$ gives $5.34\log\spart(2^n\pm1)>0.34\,n\log 2+\varepsilon_n-109.88$, where $\varepsilon_n=0.34\log(1+2^{-n})>0$ for the sum and $\varepsilon_n=2.34\log(1-2^{-n})-2\log(1+2^{-n})>-0.002$ for the difference. Since $109.882/5.34<20.58$ and $0.34/5.34=17/267$, the claim follows.
\end{proof}

The treatment of the two signs in Remark~\ref{rem:two330} is an instance of a general monotonicity, which reduces the high exponents to finitely many pairs of bases.

\begin{lemma}\label{lem:mono}
For coprime integers $a>b\ge1$ and $n\ge 12$ put
\[
\Lambda_\mp(a,b,n)=2.34\log(a^n\mp b^n)-2\log(a^n+b^n),
\]
and for real $a\ge2$ put $\psi_n(a)=0.34\,n\log a+2.34\log(1-e^{-n/a})-2\log(1+e^{-n/a})$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For fixed $a$, $b$ both $\Lambda_-(a,b,n)$ and $\Lambda_+(a,b,n)$ increase with $n$.
\item $\Lambda_\mp(a,b,n)\ge\psi_n(a)$.
\item $\psi_n(a)$ increases with $a$ and with $n$.
\end{enumerate}
\end{lemma}

\begin{proof}
Put $\omega=(b/a)^n$, so that $0<\omega<1$ and
\[
\begin{aligned}
\Lambda_-(a,b,n)&=0.34\,n\log a+2.34\log(1-\omega)-2\log(1+\omega),\\
\Lambda_+(a,b,n)&=0.34\,n\log a+0.34\log(1+\omega).
\end{aligned}
\]
(a) The integer $a^n+b^n$ increases with $n$, which settles $\Lambda_+$. In $\Lambda_-$ the first term increases with $n$, and $\omega$ decreases, so $\log(1-\omega)$ and $-\log(1+\omega)$ increase.

(b) Since $b\le a-1$ and $\log(1-1/a)\le-1/a$, one has $\omega\le(1-1/a)^n\le e^{-n/a}$. Hence $\log(1-\omega)\ge\log(1-e^{-n/a})$ and $\log(1+\omega)\le\log(1+e^{-n/a})$, which gives $\Lambda_-\ge\psi_n(a)$; and $\Lambda_+\ge0.34\,n\log a\ge\psi_n(a)$, because the last two terms of $\psi_n(a)$ are negative.

(c) With $t=n/a$ one has $\psi_n(a)=0.34\,n\log n-0.34\,n\log t+2.34\log(1-e^{-t})-2\log(1+e^{-t})$, and for fixed $n$
\[
\frac{d\psi_n}{dt}=-\frac{0.34\,n}{t}+\frac{2.34}{e^{t}-1}+\frac{2}{e^{t}+1}<\frac{-0.34\,n+2.34+1}{t}<0,
\]
because $e^t-1>t$ and $e^t+1>2t$, and $n\ge12$. So $\psi_n(a)$ decreases with $t$, that is, increases with $a$. For fixed $a$, the three terms of $\psi_n(a)$ increase with $n$.
\end{proof}

For an integer $a\ge2$ let $N_a$ be the largest integer $n\ge 12$ with $\psi_n(a)<109.88$, and put $N_a=11$ if there is none. By Lemma~\ref{lem:mono}\textup{(c)}, $N_a$ does not increase with $a$. The values for $a\le\AMaxTab$ are
\begin{equation}\label{eq:Na}
\NaTable
\end{equation}
they are computed by the script \texttt{squared\_triple\_bounds.py} of the supplement, which evaluates $\psi_{N_a}(a)$ and $\psi_{N_a+1}(a)$.

\begin{corollary}\label{cor:Na}
Assume the Gaussian comparison of Hypothesis~\ref{hyp:T}. Let $a>b\ge1$ be coprime integers and $n\ge 12$. If $a^n-b^n$ or $a^n+b^n$ is powerful, then $n\le N_a$.
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:high}\textup{(b)} and Lemma~\ref{lem:mono}\textup{(b)}, $\psi_n(a)\le\Lambda_\mp(a,b,n)\le\gamma(T)<109.88$, and $\psi_n(a)$ increases with $n$.
\end{proof}

\begin{remark}[Exponents below twelve]\label{rem:eleven}
In Proposition~\ref{prop:high} the hypothesis $n\ge12$ serves only to make the term $4(ab)^n/g$ $12$-full. For $3\le n\le 11$ an odd prime $p$ dividing $ab$ has order $n\,v_p(ab)$ in that term and is charged $(12-n\,v_p(ab))_+\log p\le(12-n)\log p$ by $12\,\Delta_{12}$; the prime $2$ has order $0$ if $ab$ is odd and order $2+n\,v_2(ab)$ if $ab$ is even, and is charged at most $(10-n)_+\log 2$. The proof of Proposition~\ref{prop:high} therefore gives, for a powerful $T\in\{T_-,T_+\}$ and $3\le n\le11$,
\[
2.34\log T-2\log T_+\le\gamma(T)+(12-n)\log\rad(ab).
\]
For $n=11$ and $T=T_+$ this is a bound: $(ab)^{11}\le(T_+/2)^2$ gives $\log\rad(ab)<\frac2{11}\log T_+$, so $(0.34-\frac2{11})\log T_+<109.88$ and
\[
a^{11}+b^{11}<e^{695}\qquad\text{whenever $a^{11}+b^{11}$ is powerful,}
\]
under the Gaussian comparison alone. For $b=1$ and $n=11$ one has $\rad(ab)\le a$, and both signs give $2.74\log a<109.89$, that is, $a^{11}<e^{442}$. When $b$ is close to $a$, this last calculation alone can fail for the difference at $n=11$ and for both signs at $n\le10$. Proposition~\ref{prop:index} avoids this loss at $n=9,10,11$ by using the linear triple.
\end{remark}

\subsection{Small bases and high exponents}\label{sec:bases}

For a pair of bases the verification is carried out index by index, since the primes dividing $a-b$ and $a+b$ interfere with the largest-prime argument of Lemma~\ref{lem:chain}.

\begin{proof}[Proof of Theorem~\ref{thm:powers}(a), (c), and the earlier Gaussian argument for (b)]\phantomsection\label{proof:powers}
Part~(a) is Proposition~\ref{prop:high}\textup{(a)}; for $T=T_+$ it reads $5.34\log\spart(T)>0.34\log T-109.88$, and $109.88/5.34<20.58$. The stronger assertion is~\eqref{eq:simple-strong}.

(c) Let $a\le 12$, $n\ge2$, and let $T$ be powerful. If $n\ge 12$, then $n\le N_a$ by Corollary~\ref{cor:Na}. For every coprime pair $a>b\ge1$ with $a\le12$, every $1\le n\le N_a$ and each sign, the supplement of Section~\ref{sec:code} contains either a prime $p$ with $v_p(a^n\mp b^n)=1$ or the statement that $a^n\mp b^n$ is powerful; the second alternative occurs for $n\ge2$ exactly in the eleven cases of the theorem, and for $n=1$ exactly when $a-b\in\{1,4,8,9\}$ or $a+b\in\{4,8,9,16\}$. Table~\ref{tab:bases} gives the ranges and the counts. The primes were found as described in Section~\ref{sec:finite}, and each line is certified there.

\emph{Earlier Gaussian argument for (b).}
Under the Gaussian comparison the original certificates
give an alternative proof. We separate the successive finite
verifications.

\emph{The original range using only \textup{(T4)}.}
For $n\ge\NZero$, Corollary~\ref{cor:Na} gives $a\le\AZero$ by~\eqref{eq:Na}. For $a\le12$ part~(c) applies. Extend $\gamma(T)$ by its three formulas to all $T$ with $v_2(T)\ne1$. For $13\le a\le\AZero$ let $\mathcal A$ consist of all coprime $a>b\ge1$, exponents $\NZero\le n\le N_a$ and signs for which $v_2(T)\ne1$ and $\Lambda_\mp(a,b,n)\le\gamma(T)$. Every powerful term in this range must occur there. The set has \NumHigh{} entries (\NumHighPrime{} at prime exponents), with actual maxima $43$ for $a$ and $125$ for $n$. Every one has a prime of order one in the original list. Table~\ref{tab:bases} records this verification.

\emph{The stronger range.}
It remains to consider $a\ge13$ and $n\ge18$. For a powerful term the right side of~\eqref{eq:cutoff} is below $73$ because $e_2(m)\le14$. As in Lemma~\ref{lem:mono}, put
\[
 \Psi_n(a)=0.5068\,n\log a+2.5068\log(1-e^{-n/a})-2\log(1+e^{-n/a}).
\]
Then $\mathcal L(T)\ge\Psi_n(a)$ for either sign by $b/a\le1-1/a$. This minorant increases in $n$, and the derivative in $t=n/a$ at fixed $n$ is less than $(-0.5068n+2.5068+1)/t<0$, so it increases in $a$ as well. The three interval estimates
\begin{align*}
 \Psi_{18}(25563)&>73.0001,\\
 \Psi_{20}(6413)&>73.0008,\\
 \Psi_{57}(13)&>74.03
\end{align*}
leave two rectangles. For $n=18,19$ take $13\le a\le25562$, and for $20\le n\le56$ take $13\le a\le6412$.

In these rectangles take all $1\le b<a$ prime to $a$ and both signs. Discard $v_2(T)=1$ or $v_3(T)=1$, then retain exactly the entries satisfying~\eqref{eq:cutoff}. This defines a second set $\mathcal B$. It has $234164$ entries for $n=18$, $64392$ for $n=19$, and $106127$ for $20\le n\le56$, a total of $404683$. Its actual maxima are $18241$ for $a$ and $52$ for $n$. Every entry has a prime $p\ge5$ of order one in the new list.

Here are details ensuring coverage. At fixed $a,n$ the left side for the difference decreases in $b$, while for the sum it increases. Their respective minima occur at $b=a-1$ and $b=1$. At fixed $h$ and $\min(m,16)$ the right side is constant, since $e_2$ is constant from $16$ on. Comparing the minima to each possible right side allows entire classes to be skipped. For $n\ge20$ we scan the remaining bases and test the exact orders and inequality.

For $n=18,19$ we first locate the interval in $b$ for each class by binary search. Write $T=a^n+\sigma b^n$. When $h=0$ only the condition $2\mid ab$ is needed before testing coprimality. For odd $a,b$ put $j=v_2(T)$. We need $j=2,\ldots,8$ and the tail $j\ge9$. For $n=19$ we have $j=v_2(a+\sigma b)$ by the odd quotient, so the exact class is $b\equiv-\sigma a+2^j\bmod 2^{j+1}$ and the tail is $b\equiv-\sigma a\bmod 2^9$. For $n=18$ the sum has order one. For the difference the quotient by $a^2-b^2$ is odd, giving $j=v_2(a-b)+v_2(a+b)$. One summand is one and the other is at least two. Hence $j\ge3$ and the classes are $b\equiv\pm a+2^{j-1}\bmod 2^j$, or $b\equiv\pm a\bmod 2^8$ for the tail. Intersecting these progressions with the interval, then testing coprimality and the orders at two and three, yields exactly the required pairs. The interval comparisons, the three boundary values and equality of the file with $\mathcal B$ are checked in \texttt{check\_cutoff.py}. This proves the assertion from $18$ onwards.

\emph{The final two steps.}
For $12\le n\le17$, Proposition~\ref{prop:gauss30} below gives
$\mathcal L(T)<30$ for any powerful term. Monotonicity above and
$\Psi_{12}(2049)>32$ force $a\le2048$. Proposition~\ref{prop:box}
excludes this region. Proposition~\ref{prop:eleven} treats $n=11$.
These three propositions use the estimates of Section~\ref{sec:sharper}
and arithmetic, independently of part~(b).
\end{proof}

\begin{table}[!htb]
\centering\small\setlength{\tabcolsep}{4pt}
\caption{Finite data for Theorem~\ref{thm:powers}(c) and the earlier Gaussian argument for (b). For $a\le 12$: the limit $N_a$, the number of coprime pairs $(a,b)$, the number of certified lines with $1\le n\le N_a$ for both signs, the number of those whose prime comes from FactorDB, the number of digits of the largest prime used, and the powerful values with $n\ge2$. For $13\le a\le 48$ the same data for the elements of the set $\mathcal A$, which have $n\ge 84$; the second column gives the range of $N_a$ and the third the number of pairs that occur.}\label{tab:bases}
\begin{tabular}{rrrrrrl}
\toprule
$a$ & $N_a$ & pairs & lines & FactorDB & digits & powerful values with $n\ge 2$\\
\midrule
2 & 466 & 1 & 930 & 1 & 39 & $2^{3}+1=3^{2}$\\
3 & 294 & 2 & 1173 & 2 & 134 & $3^{2}-1=2^{3}$\\
4 & 233 & 2 & 930 & 1 & 49 & $4^{2}+3^{2}=5^{2}$\\
5 & 200 & 4 & 1594 & 0 & 134 & $5^{2}-3^{2}=2^{4}$, $5^{2}-4^{2}=3^{2}$\\
6 & 180 & 2 & 719 & 0 & 65 & ---\\
7 & 166 & 6 & 1988 & 2 & 111 & ---\\
8 & 155 & 4 & 1237 & 0 & 126 & $8^{3}-7^{3}=13^{2}$\\
9 & 147 & 6 & 1759 & 3 & 101 & $9^{2}-7^{2}=2^{5}$\\
10 & 140 & 4 & 1118 & 2 & 30 & ---\\
11 & 134 & 10 & 2672 & 5 & 111 & $11^{2}+2^{2}=5^{3}$, $11^{2}-7^{2}=2^{3} 3^{2}$, $11^{3}-2^{3}=3^{3} 7^{2}$\\
12 & 130 & 4 & 1038 & 2 & 109 & $12^{2}+5^{2}=13^{2}$\\
\midrule
13--16 & 125--116 & 34 & 1962 & 3 & 128 & ---\\
17--24 & 114--101 & 100 & 3343 & 13 & 133 & ---\\
25--32 & 100--93 & 144 & 2284 & 2 & 29 & ---\\
33--40 & 92--87 & 166 & 930 & 1 & 64 & ---\\
41--48 & 87--84 & 32 & 52 & 0 & 7 & ---\\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[The four values at exponent $83$]\label{rem:lowrange}
Under \textup{(T4)} alone the original computation for $80\le n\le83$ and $a\ge13$ had \NumLowAll{} candidates, with \NumLowLines{} prime witnesses. For the four others one needs only~\eqref{eq:simple-strong}. The following intervals for $\mathcal L(T)$ are rounded outwards.
\[
\begin{array}{c|c}
T & \mathcal L(T)\\ \hline
39^{83}-38^{83}&(153.57,153.58)\\
38^{83}+11^{83}&(153.01,153.02)\\
38^{83}-13^{83}&(153.01,153.02)\\
41^{83}-25^{83}&(156.20,156.21)
\end{array}
\]
Each lower endpoint exceeds $101$. Hence under the Gaussian comparison each integer has $\log\spart(T)>52/5.5068>9.44$. Moreover every simple prime divisor $p$ of these four integers satisfies $p\equiv1\pmod{166}$. Indeed the corresponding values of $a-b$ or $a+b$ are $1,49,25,16$, all powerful, and each divides the term in question. A simple prime cannot divide this factor. It is odd, since the only even term is a multiple of $16$. By Lemma~\ref{lem:lte}, the multiplicative order of $a/b$ is therefore $83$ for the differences or $166$ for the sum. In both cases $166\mid p-1$. This argument gives no explicit such divisor. In fact the original cofactors after division by $1,49,25,16$, respectively, are composite, as witnessed by the base-two Fermat test. Their compositeness alone says nothing about whether they are powerful.
\end{remark}

\subsection{Primes with prescribed multiplicative order and non-Wieferich primes}\label{sec:wieferich}

The two signs yield complementary sets of multiplicative orders. We use odd indices for the differences and allow every power of two in the indices for the sums. The first two bounds use only \textup{(T4)} through Proposition~\ref{prop:high}\textup{(a)}. The last part of the proof of Theorem~\ref{thm:wief} uses contact depths as well.

\begin{proposition}\label{prop:primitive}
Assume the Gaussian comparison of Hypothesis~\ref{hyp:T}. Let $a\ge2$ and $n\ge 12$ be integers. Write $\Pi_n(a)$ for the product of the primes $p$ with $\ord_p(a)=n$ and $v_p(a^n-1)=1$, with the empty product equal to one. Put $\lambda_{\rm odd}(n)=\sum_{\ell\mid n,\,\ell>2}1/\ell$, where $\ell$ is prime. Then
\begin{align*}
\log \Pi_n(a)&>\Bigl(\frac{17}{267}-\lambda(n)\Bigr)n\log a-20.58,\\
\log \Pi_{2n}(a)&>\Bigl(\frac{17}{267}-\lambda_{\rm odd}(n)\Bigr)n\log a-21.58.
\end{align*}
\end{proposition}

\begin{proof}
Proposition~\ref{prop:high}\textup{(a)} with $b=1$ gives
\[
 \log\spart(a^n\pm1)>\frac{17}{267}\,n\log a-20.58.
\]
Indeed, for the sum this follows from $a^n+1>a^n$. For the difference the correction $2.34\log(1-a^{-n})-2\log(1+a^{-n})$ exceeds $-0.002$ since $a^{-n}\le2^{-12}$, and $109.882/5.34<20.58$.

If $p\mid a^n-1$ and $d=\ord_p(a)<n$, choose a prime $\ell\mid n/d$. Then $p\mid a^{n/\ell}-1$. The product of all such distinct primes divides $\prod_{\ell\mid n}(a^{n/\ell}-1)<a^{n\lambda(n)}$, proving the first inequality.

For an odd prime $p\mid a^n+1$, Lemma~\ref{lem:lte}\textup{(b)} gives $2n/d$ odd for $d=\ord_p(a)$. If $d<2n$, choose an odd prime $\ell\mid 2n/d$. Then $\ell\mid n$ and $2(n/\ell)/d$ is odd, so $p\mid a^{n/\ell}+1$. If $n$ has an odd prime divisor, even the prime $2$, when present, divides the product of these smaller sums. The logarithm of the product satisfies
\[
 \sum_{\substack{\ell\mid n\\\ell>2}}\log(a^{n/\ell}+1)
 < n\lambda_{\rm odd}(n)\log a+\sum_{j=1}^\infty 2^{-j}
 = n\lambda_{\rm odd}(n)\log a+1,
\]
since the exponents $n/\ell$ are distinct and $\log(1+a^{-j})<2^{-j}$. If $n$ is a power of two, the only possible prime to discard is $2$, of logarithm less than one. Finally, a prime of multiplicative order $2n$ divides $a^n+1$ but not $a^n-1$, so its order in $a^{2n}-1$ equals that in $a^n+1$. The retained simple primes therefore give exactly $\Pi_{2n}(a)$.
\end{proof}

\begin{lemma}\label{lem:count}
For real $z\ge2$ put
\[
 \delta_z=\prod_{p\le z}(1-1/p),\qquad
 s_z=\sum_{\ell>z}\ell^{-2},
\]
with both indices prime. Write $\pi(z)$ for the number of primes at most $z$. For $\tau>0$ and $Y\ge1$, the number of integers $1\le m\le Y$ with no prime divisor at most $z$ and with $\lambda(m)<\tau$ is at least
\[
 \delta_z\Bigl(1-\frac{s_z}{\tau}\Bigr)Y
 -2^{\pi(z)}\Bigl(1+\frac{1+\log Y}{\tau}\Bigr).
\]
Furthermore,
\begin{equation}\label{eq:odd-density}
 \liminf_{Y\to\infty}\frac1Y\#\{1\le m\le Y:\ m\text{ odd},\ \lambda(m)<0.063\}>0.167 .
\end{equation}
\end{lemma}

\begin{proof}
For real $t\ge0$ let $K(t)$ count the positive integers at most $t$ without prime divisor at most $z$. Inclusion and exclusion over the $2^{\pi(z)}$ squarefree products $d$ of primes at most $z$ gives
$K(t)=\sum_d\mu(d)\lfloor t/d\rfloor$, where $\mu$ is the M\"obius function. Replacing each floor by its argument gives $|K(t)-\delta_zt|\le 2^{\pi(z)}$. For $\ell>z$, an integer counted by $K(Y)$ is divisible by $\ell$ exactly when it is $\ell$ times an integer counted by $K(Y/\ell)$. Thus
\[
 \sum_{m\ {\rm counted\ by}\ K(Y)}\lambda(m)
 =\sum_{z<\ell\le Y}\frac{K(Y/\ell)}\ell
 \le\delta_zs_zY+2^{\pi(z)}(1+\log Y),
\]
using $\sum_{\ell\le Y}1/\ell\le\sum_{j\le Y}1/j\le1+\log Y$. Divide by $\tau$ to bound the number of excluded integers and subtract from the lower bound for $K(Y)$.

To prove~\eqref{eq:odd-density}, set $z=89$ and $\tau=0.063$. Besides the integers just counted, include integers of the form $q^i m$ with $17\le q\le89$ prime, $i\ge1$, and $m$ free of prime divisors at most $89$. Require $\lambda(m)<\tau-1/q$, a positive threshold because $1/17<\tau$. All these integers are odd and satisfy $\lambda(q^i m)=1/q+\lambda(m)<\tau$. The classes are disjoint by unique factorization. For fixed $q,i$, apply the first estimate with $Y/q^i$ and $\tau-1/q$. First use only $i\le J$ with $J$ fixed, divide by $Y$ and take the lower limit. Then let $J$ increase, using $\sum_{i\ge1}q^{-i}=1/(q-1)$. The lower limit in~\eqref{eq:odd-density} is therefore at least
\[
 \delta_{89}\left(1-\frac{s_{89}}{\tau}
 +\sum_{17\le q\le89}\frac{1}{q-1}
 \left(1-\frac{s_{89}}{\tau-1/q}\right)\right).
\]
The arithmetic is small enough for an integer certificate. Sieving to $200000$ gives
\[
 \sum_{89<\ell\le200000}\left\lceil\frac{10^{12}}{\ell^2}\right\rceil=1924541832 .
\]
The tail is bounded above by $\int_{200000}^\infty t^{-2}\,dt=1/200000$. Hence $s_{89}<0.00193$. Substituting $0.00193$ for $s_{89}$ in the lower bound gives a rational number greater than $0.16711$, as checked by \texttt{check\_order.py}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:wief}]\phantomsection\label{proof:wief}
(a) If either lower bound of Proposition~\ref{prop:primitive} has nonnegative right-hand side, the corresponding product exceeds one. For a prime $p$ in that product, the multiplicative order $d$ is $n$ or $2n$, so $p$ is odd, $p\nmid a$ and $d\mid p-1$. By Lemma~\ref{lem:lte}\textup{(a)},
\[
 v_p(a^{p-1}-1)=v_p(a^d-1)+v_p((p-1)/d)=1,
\]
since the second summand vanishes. This proves both assertions.

(b) Fix $\tau=0.063<17/267$. Call an odd positive integer $m$ admissible here if $\lambda(m)<\tau$ and
\[
 m\ge\max\left\{12,\frac{21.58}{(17/267-\tau)\log a}\right\}.
\]
Removing finitely many integers leaves~\eqref{eq:odd-density} unchanged. By part~\textup{(a)}, for each such $m$ the difference $a^m-1$ gives a non-Wieferich prime with multiplicative order $m$. For each $j\ge0$ the sum $a^{2^jm}+1$ gives another one, with multiplicative order $2^{j+1}m$, since $\lambda_{\rm odd}(2^jm)=\lambda(m)$. Choose one such prime in each case. All chosen primes are distinct by uniqueness of the odd part and the power of two in the multiplicative order.

Set $Y=\log(X-1)/\log a$ for $X>2$. The prime from the difference is at most $X$ if $m\le Y$, and the one from the sum is at most $X$ if $m\le Y/2^j$. For any fixed $J\ge0$ count the difference and the sums with $0\le j\le J$. Since $Y\log a/\log X\to1$, the normalized lower limit in the theorem is at least
\[
 0.167\left(1+\sum_{j=0}^J 2^{-j}\right).
\]
Letting $J\to\infty$ gives $0.501>1/2$ using only \textup{(T4)}.

To obtain the stated improvement, use~\eqref{eq:simple-strong} at $b=1$. Since $a^{-n}\le 2^{-12}$, the correction for the difference satisfies
\[
 2.5068\log(1-a^{-n})-2\log(1+a^{-n})>-0.002,
\]
by $\log(1-x)\ge-x/(1-x)$ and $\log(1+x)\le x$. For the sum it is positive. Thus both estimates of Proposition~\ref{prop:primitive} hold with $17/267$ replaced by $0.5068/5.5068$ and the two subtracted constants replaced by $18.35$ and $19.35$, since $101.002/5.5068<18.35$. Use $\tau=0.092<0.5068/5.5068$ and exclude the finitely many $m$ below $12$ or $19.35/((0.5068/5.5068-\tau)\log a)$. In Lemma~\ref{lem:count} use $z=53$ and include the single-prime classes $q^im$ for $13\le q\le53$. Exactly as before,
\[
 \sum_{53<\ell\le200000}\left\lceil\frac{10^{12}}{\ell^2}\right\rceil=3520989507,
 \qquad s_{53}<0.003526 .
\]
Writing $s=0.003526$, the lower density of the odd indices now exceeds
\[
 \delta_{53}\left(1-\frac{s}{\tau}+
 \sum_{13\le q\le53}\frac{1-s/(\tau-1/q)}{q-1}\right)>0.18378
\]
where $q$ ranges over primes. The exact arithmetic check is included in \texttt{check\_order.py}. The same disjoint count of orders multiplies the density bound by three, giving $3\cdot0.18378>0.55$.
\end{proof}

\noindent\emph{Progressions of modulus a power of two.}
For every fixed integer $k\ge1$, the same argument gives
\[
 \liminf_{X\to\infty}\frac{\log a}{\log X}
 \#\{p\le X:\ p\nmid a,\ p\equiv1\pmod{2^k}, a^{p-1}\not\equiv1\pmod{p^2}\}
 > \frac{1}{3\cdot 2^{k-1}}.
\]
Indeed, keep only the sums with $j\ge k-1$. Their multiplicative orders are multiples of $2^k$ and divide $p-1$. The same finite truncation gives the lower bound $0.167\sum_{j\ge k-1}2^{-j}=0.167\cdot2^{2-k}$, which exceeds the asserted constant.

\subsection{Sharpening both wild-prime contributions}\label{sec:wild-sharp}

Here and below the only spectral assumption for the estimates in this subsection is Hypothesis~\ref{hyp:T}\textup{(ii)}. In particular we retain the positive weights of Proposition~\ref{prop:depth}. We first give a uniform estimate that does not require keeping track of any local parameters in the subsequent enumeration.

\begin{proposition}\label{prop:gauss30}
Let $a>b\ge1$ be coprime and $n\ge12$. If $T$ is powerful, then
\begin{equation}\label{eq:gauss30}
 \mathcal L(T)=2.5068\log T-2\log T_+ <30 .
\end{equation}
More precisely, with $m=2v_2(T)-2h$, $h=[\,2\nmid ab\,]$ and $e_2$ as in Proposition~\ref{prop:depth}, the upper bound may be replaced by
\begin{equation}\label{eq:gauss30pieces}
 16.83+
 \begin{cases}
 (30-n)_+\log 2 & (ab\text{ even}),\\
 \big(12[\,m=2\,]+0.5068+1.2534e_2(m)\big)\log 2 & (ab\text{ odd}).
 \end{cases}
\end{equation}
\end{proposition}

\begin{proof}
Take $(\fu,\fv,\fw)$ to be the signed squared triple used in~\eqref{eq:depth-power}, with $|\fv|=T^2/g$ and $g=4^h$. Thus $H=2\log T_+-\log g$. We use $X_0=\fu/\fw$, $\kappa=1.2534$ and put $\delta=\sqrt3$. Keep the notation $R,Q_*,D_*,F,s,t,z$ of Section~\ref{sec:sharper}.

\emph{A height estimate for the actual metric.}
For a polynomial $P(W)=\sum_{j=0}^{24}c_jW^j$ of degree at most $24$, set
\[
 \|P\|_{\mathrm{sph}}^2
 =\sum_{j=0}^{24}\frac{|c_j|^2}{25\binom{24}{j}},\qquad
 d\mu(W)=\frac{dx\,dy}{\pi(1+|W|^2)^2},\quad W=x+iy .
\]
Angular integration eliminates the cross terms, and substituting $v=r^2/(1+r^2)$ in the radial integral gives
\[
 \int_{\mathbb C}\frac{|P(W)|^2}{(1+|W|^2)^{24}}\,d\mu(W)
 =\|P\|_{\mathrm{sph}}^2,
 \qquad
 \int_0^1 v^j(1-v)^{24-j}\,dv=\frac{1}{25\binom{24}{j}}.
\]
For any $w\in\mathbb C$ the integral against $\mu$ of
$\log\bigl(|W-w|/\sqrt{(1+|W|^2)(1+|w|^2)}\bigr)$ is $-1/2$. Indeed the substitution $W\mapsto (W-w)/(1+\bar wW)$ preserves $\mu$ by the complex Jacobian and reduces the integral to $\frac12\int_0^1\log v\,dv$. The logarithmic singularities are integrable. Factoring $F$ and applying Jensen's inequality to the logarithm of the squared normalized modulus gives
\[
 \log|\fv|+\frac12\sum_j\log(1+|W_j|^2)
 =12+\int_{\mathbb C}\log\frac{|F(W)|}{(1+|W|^2)^{12}}\,d\mu(W)
 \le12+\log\|F\|_{\mathrm{sph}}.
\]
By polynomial multiplication, the squared norms of $(1+i)RQ_*^3$ and $D_*^{12}$ are, respectively,
\[
 \frac{2973640875264}{185910725}<127^2,\qquad
 \frac{544195584}{16900975}<6^2 .
\]
Thus $\|F\|_{\mathrm{sph}}<133 e^H$. The row norm at infinity introduces $6\log2$ when summed over the $24$ roots. The finite norm calculation of Section~\ref{sec:sharper} saves $10\log2$ and cancels the leading coefficient by the product formula. Consequently
\begin{equation}\label{eq:sphere-est}
 \sum_j h(Z_j)\le H+12+\log133-4\log2<H+14.12 .
\end{equation}

\emph{Individual heights and instability.}
For each mark $Z=[u:v]$ we have
\begin{equation}\label{eq:individual-est}
 H\le24h(Z)+20 .
\end{equation}
To see this, put $A=(1+i)RQ_*^3$, $B=D_*^{12}$. The projective triple $[A+B:-A:B]$ at $W=1+(1+i)v/u$ is $[\fu:\fv:\fw]$. After multiplying by $u^{24}$ its entries are homogeneous forms of degree $24$ with Gaussian integral coefficients. At a finite place their maximum norm is bounded by the $24$th power of the row norm. At infinity
\[
 \max\{|u|,|u+(1+i)v|\}\le 2^{1/4}\|[u:v]\|_\infty
\]
by the Hermitian metric of~\cite[Appendix~A]{PM-VI}. Using the coefficient sums for $Q_*,D_*$ from Proposition~\ref{prop:depth} bounds the logarithmic loss by
$\log(2\sqrt2\,100^3+3.42^{12})+6\log2<20$. This proves~\eqref{eq:individual-est}.

If $H<44$, then $\kappa\log|\fv|-H\le0.2534H<12$ and $\mathcal L(T)=\kappa\log|\fv|-H+0.5068h\log2<13$, proving both bounds. Henceforth $H\ge44$, so every mark has height at least one. Write $K_*=-0.83+\frac23\log2>-0.37$, retaining only the archimedean correction, the different and the pair contact in the constant of Proposition~\ref{prop:depth}. The instability argument there gives, on failure of either sufficient condition for stability,
\[
 \frac{\kappa}{6}\mathcal C(Z)
 \le\max\left\{\frac{\kappa}{3}(h(Z)+S_G),\frac{\kappa\ell}{6w}\right\}
 \le h(Z)+K_*.
\]
The second inequality follows at $h(Z)=1$ from $S_G<0.174$, $w=0.39$, $\ell=3/4$ and then for all larger heights by the slopes. Thus we may allow arbitrarily small nonnegative extra local costs in the following estimates.

\emph{Local conventions.}
In an integral chart write $d_p\ge0$ for an upper bound on the negative part of the valuation of the first coefficient of the mark. At zero weight the cost is at most $d_p(\log p)/2$ by~\cite[Lemma~B.5]{PM-VI}. At positive weight the original estimate applies, and the same nonnegative extra cost may be allowed. All first-coefficient calculations use~\cite[(B.5) and its proof]{PM-VI}. In particular the first coefficient of a sum or product of integral elements is obtained by the ordinary differentiation rules up to an integral error. This follows by expanding modulo the square of the relative kernel generator, since replacing a sum or product of brackets by the bracket of its value changes the first coefficient by an integral element. Inversion of a unit follows by differentiating the product with its inverse. For an exact integral polynomial identity the resulting differentiated expression is integral. When division by a nonunit is necessary below, we retain this integral error before dividing.

Let $b_*'=(5+3\delta)/2$, $a_*=(1+\delta)/2$ and $a_*'=(1-\delta)/2$. With $f$ from Section~\ref{sec:sharper}, put $g_*(s)=2s^2-10s-1$ and $k_*(s)=2s^2-2s-1$. We use the identities
\begin{align*}
 f(s)+12\delta s^2&=4(s-a_*)^3(s-b_*),\\
 f(s)-12\delta s^2&=4(s-a_*')^3(s-b_*'),\\
 f(s)^2-432s^4&=g_*(s)k_*(s)^3,\qquad sf'(s)-2f(s)=2k_*(s)^2.
\end{align*}
They follow by expansion. We work over $\mathbb Q_p(i)$ with $v(p)=1$.

\emph{The place above two, odd $ab$.}
Here $v_2(T)\ge2$, so $m\ge2$ is even and $v(1-X_0)=m$. We can choose $\lambda^2=X_0$ with $v(\lambda-1)=m-1$ in an unramified extension of $\mathbb Q_2(i,\delta)$. Indeed the square-class calculation of Section~\ref{sec:sharper} shows that this extension is unramified, and $(\lambda-1)(\lambda+1)=X_0-1$ gives the valuation after a choice of sign, including $m=2$ when both valuations are one. We treat the quartic
\[
 P(s)=f(s)+12\delta\lambda s^2=4(s-a_*)^3(s-b_*)+12\delta(\lambda-1)s^2.
\]
Replacing $\delta$ by $-\delta$ in the quartic interchanges the primed and unprimed centres and proves the same estimates for the other sign. Every root satisfies $v(s)=-1/2$ by the Newton polygon of $P$, whose segment joins $(0,0)$ to $(4,2)$. We have $v(b_*-a_*)=3/2$ and
\[
 3v(s-a_*)+v(s-b_*)=m-2 .
\]
For $m\le8$ both valuations are $d=(m-2)/4$. Indeed they agree when either is below $3/2$, and if both are at least $3/2$ equality in the displayed sum forces $m=8$ and both equal to $3/2$.

Put $\pi=1+i$, $Y=(s-b_*)/\pi^{2d}$ and $\widetilde P(Y)=2^{-m}P(b_*+\pi^{2d}Y)$. The coefficients are integral and unramified over $\mathbb Q_2(i)$. In the first product defining $P$ the four linear factors now have coefficients of valuation at least $d$, and $2+4d=m$. In the second product the factor outside $s^2$ has valuation $m+1$, while $s^2$ has coefficient valuations at least $-1$. Also $v(k_*(s))=(m+2)/4$. For $m<8$ this follows from $v(g_* k_*^3)=m+2$ and $v(g_*-k_*)=5/2$. For $m=8$ both valuations are $5/2$, since either being smaller or larger would contradict these same equalities. At a root of $P$ this gives
\[
 v(\widetilde P'(Y))
 =d-m+v(2k_*(s)^2/s)=2-m/4 .
\]
Differentiating $\widetilde P(Y)=0$ therefore gives $v(\partial Y)\ge m/4-2$. Because $v(\pi^{2d}/b_*)=m/4$, the element $s/b_*=1+(\pi^{2d}/b_*)Y$ has first coefficient of valuation at least $\min(0,m/2-2)$. In the primed case the constant term is $b_*'/b_*$ and is again an unramified unit. Cube extraction at a unit costs nothing at two. Finally $z=z_0+\delta t/(1-t)$, $z_0=(i+\delta)/2$, is a projective change by a unimodular integral matrix over the unramified extension, since $z_0$ is integral and $\delta$ is a unit. One uses the reciprocal chart whenever the denominator is not a unit. We have proved $d_2\le[\,m=2\,]$ in this range, writing $d_2$ here for the local loss.

For $m>8$, one centre is closer than depth $3/2$ and the other has depth exactly $3/2$. If $v(s-b_*)>3/2$, then $v(s-b_*)=m-13/2$. Substitute $s=b_*+\pi^{2m-13}Y$ and divide $P$ by $2^m$. Its reduction is a nonconstant linear polynomial with nonzero constant term. If $v(s-a_*)>3/2$, then $v(s-a_*)=(m-7/2)/3$. Substitute $s=a_*+\pi^{(2m-7)/3}Y$ and divide by $2^m$. The reduction has the form $cY^3+c'$ with $cc'\ne0$. In each substitution the valuations in the two products defining $P$ show that all other coefficients have positive valuation. In the second case one may adjoin a cube root of $\pi$, a tame extension. Simple lifting puts all the scaled roots in unramified extensions of these respective fields. In particular $v_2(e)=0$ in both cases. The difference of $s/b_*$ from the corresponding unramified centre divided by $b_*$ has valuation greater than two. By the second estimate of~\cite[(B.5)]{PM-VI} its first coefficient is integral. Thus $d_2=0$ after taking the cube root and changing charts as above.

\emph{The place above two, even $ab$.}
For $n\ge12$ the polygon of Section~\ref{sec:sharper} remains unchanged, since $k=2+nv_2(ab)\ge14$. Thus $v_2(e)\le2$ and the distance in valuation units to the unramified point $z_0$ of that calculation is at least $n/12$. By~\cite[(B.5)]{PM-VI} one may take $d_2=(5/2-n/12)_+$.

\emph{Places above three.}
We show that at each such place the sum of the $24$ bounds $d_3$ is at most $21$. If $3\mid ab$ then the pole calculation of Section~\ref{sec:sharper} holds with $k=nv_3(ab)\ge12$. In particular $v_3(e)\le1$, and $v(z-z_0)=(k+3)/12$ with $z_0$ in an extension of ramification index at most two. Thus $d_3\le\max(1/2,2-(k+3)/12)\le3/4$ suffices for every mark.

Suppose $3\nmid ab$. Exactly one of $T_-,T_+$ is divisible by three. In particular either $v(X_0)\ge2$ is even or $v(1-X_0)=2v_3(T)\ge4$ by powerfulness. Choose $\lambda^2=X_0$ in an unramified extension of $\mathbb Q_3(i)$, possible because $v(X_0)$ is even, and use both signs of $\lambda$ in $f(s)=12\delta\lambda s^2$. Over the field also containing $\delta$, of ramification index two, the quartic reduces to $(s-1)(s+1)^3$. For the simple root near $1$ we have $v(s-b_*)\ge3/2$ by evaluating at $b_*$ and using the unit derivative. Write $t=1+\delta w_0$. Then
\[
 w_0^3+\delta w_0^2+w_0=(s/b_*-1)/\delta^3 .
\]
The right side is integral and the reduction has derivative one. All three roots therefore lift in an unramified extension of this tame field, giving $d_3\le1/2$ in an integral chart by~\cite[(B.5)]{PM-VI}. These are six marks in total.

For the remaining eighteen marks $s$ reduces to $-1$, and $t$ also reduces to $-1$ since $b_*$ reduces to $1$. We show that $v(\partial t)\ge-3/2$. This suffices for $d_3\le1$ because $1-t$ is a unit, $z=i/2+\delta(1+t)/(2(1-t))$ and $v(\partial\delta)\ge-1/2$.

First suppose $v(\lambda)\ge1$. Put $s=-1+\delta u$. The bound $v(s+1)\ge1/2$ follows as in Section~\ref{sec:sharper}. Dividing the quartic by $\delta^3$ gives
\[
 L(u)=4\delta u^4-32u^3+(24\delta-12\lambda)u^2+
 (-24+8\delta\lambda)u+3\delta-4\lambda=0 .
\]
The reduction first gives $v(u)>0$, then $v(u)\ge1/3$ since otherwise the cubic would be the unique term of smallest valuation. At this root
\[
 L'(u)=\frac{2 k_*(s)^2}{3s},\qquad
 k_*(s)=3(1-2\delta u+2u^2),
\]
so $v(L'(u))=1$. In the differentiated polynomial, all terms from the coefficients are integral. Indeed $\lambda$ has integral first coefficient, and the coefficient of $\partial\delta$ is $4u^4+24u^2+8\lambda u+3$, of valuation at least one. Thus $v(\partial u)\ge-1$, whence $v(\partial s)\ge-1/2$. The unit $b_*$ has integral first coefficient since $\delta$ is multiplied by $3$. Differentiating $t^3=s/b_*$ proves the desired lower bound.

Now suppose $v(1-X_0)=m_3\ge4$. Choose $\lambda_0\in\{1,-1\}$ so that $v(\lambda-\lambda_0)=m_3$. With $a_0$ equal to $a_*$ or $a_*'$ and $b_0$ the matching simple root, the first two factorizations in this proof give
\[
 4(s-a_0)^3(s-b_0)=12\delta(\lambda-\lambda_0)s^2,\qquad
 v(s-a_0)=\frac{m_3+3/2}{3}\ge11/6 .
\]
Here $s-b_0$ is a unit. The field generated by $s$ over the tame coefficient field has degree at most three, since the quartic has a simple root in that field. In it there is a root $t_1$ of $t_1^3=s/a_0$ with $v(t_1-1)=v(s-a_0)-1\ge5/6$. Indeed, put $t_1=1+\delta w_1$ and lift $w_1=0$ by the same cubic equation as above with $a_0$ replacing $b_*$. Its right side has strictly positive valuation, and the linear term determines the valuation of $w_1$. The second bound in~\cite[(B.5)]{PM-VI}, used in this field with $v_3(e)\le1$, gives $v(\partial t_1)\ge-7/6$ by applying it to $t_1-1$. Finally $t_0=t/t_1$ satisfies $t_0^3=a_0/b_*$. This ratio is a unit in the tame coefficient field and hence its first coefficient has valuation at least $-1/2$. Differentiation gives $v(\partial t_0)\ge-3/2$. Multiplication proves the required estimate for $t$. The total cost in valuation units is bounded by $6/2+18=21$.

\emph{Summation.}
At primes at least five there is no charge, since the two square terms in their respective positions have orders at least two and four, while the last term has orders at least twelve. The same averaging as in Proposition~\ref{prop:depth}, using~\eqref{eq:sphere-est} and the new zero-weight bounds, yields
\[
 \kappa\log|\fv|-H
 <14.12+24K_*+\frac{21}{2}\log3
   +\big(12d_2+\kappa e_2(m)\big)\log2 .
\]
Here $12d_2$ is the uniform dyadic loss times $24/2$. The first three terms sum to less than $16.83$. Add $0.5068h\log2$ to obtain~\eqref{eq:gauss30pieces}. For even $ab$, $m=0$ and $30-n\le18$. For odd $ab$, $m$ is even and at least two, so $e_2(m)\le14$ and the extra loss $12\log2$ occurs only for $m=2$. Both bounds are below $30$. The arithmetic is checked in \texttt{check\_gauss.py}.
\end{proof}

\subsection{The two triples at exponents nine through eleven}\label{sec:gauss-small}

For a positive integer $u$ define
\[
 S(u)=\prod_{\substack{p\ge5\\ v_p(u)=1}}p .
\]
Let $n\in\{9,10,11\}$. The following constants use the same choices of positive weights as the preceding estimate:
\[
 \begin{array}{c|ccc}
 n&9&10&11\\ \hline
 \kappa_n &1.335&1.3388&1.3415
 \end{array}
 \qquad
 K_n=16.83+(10.5-n)_+\log3.
\]
For a nonnegative integer $k$ set $\epsilon(k)=0$ for even $k$ and $\epsilon(k)=1$ for odd $k$.

\begin{proposition}\label{prop:gauss-small}
Assume the Gaussian comparison and let $a>b\ge1$ be coprime. If $T=a^n\pm b^n$ is powerful, then
\begin{align}
 \mathcal L(T)
 &<K_n+C_2\log2+(12-n)\log S(ab),\label{eq:gs-square}\\
 \kappa_n n\log a-\log\max(a^n,T)
 &<K_n+C_1\log2+(12-n)\log S(b),\label{eq:gs-linear}
\end{align}
where $h,m$ denote the parameters of~\eqref{eq:gauss30pieces} and
\begin{align*}
 C_2&=\begin{cases}
 (18+12\epsilon(k)-k)_+,\quad k=nv_2(ab)& (ab\text{ even}),\\
 12[\,m=2\,]+0.5068+1.2534 e_2(m)& (ab\text{ odd}),
 \end{cases}\\
 C_1&=\begin{cases}
 (20+12\epsilon(k)-k)_+,\quad k=nv_2(b)& (b\text{ even}),\\
 \kappa_n e_2(nv_2(a)) & (a\text{ even}),\\
 12 & (ab\text{ odd}).
 \end{cases}
\end{align*}
When $\log\max(a^n,T)\ge44$, the sharper linear bound is
\begin{equation}\label{eq:gs-linear-arch}
 (\kappa_n-1)n\log a
 <K_n+C_1\log2+(12-n)\log S(b)
  +\log\frac{127(b/a)^n+6}{133}.
\end{equation}
\end{proposition}

\begin{proof}
For the square use the preceding proof. For the linear triple take $(-T,a^n,a^n-T)$ as in Proposition~\ref{prop:index} with $\fw=\pm b^n$. All odd retained depths in $a^n$ are at least $n$. A retained dyadic depth is at least $2n-7\ge n$ because $n<16$. The formula for $6B_j$ in Proposition~\ref{prop:depth} at $j=n$ gives lower bounds $1.33516,1.33886,1.34159$, respectively, as checked by \texttt{check\_gauss.py}. The unretained dyadic penalty is bounded using $e_2$ as before. At primes at least five the only possible loss is that of the last term. A prime dividing $ab$ in the squared triple or $b$ in the linear triple to order one costs exactly $(12-n)\log p$ in the bound. At higher orders there is no cost.

The individual-height argument and the treatment of instability remain valid for $\kappa\le1.3415$. When $H<44$ we instead use $(1.3415-1)44<16.83$ in the linear case and the preceding small-height bound in the squared case. For $H\ge44$ the spherical estimate gives~\eqref{eq:sphere-est} without change. In the linear case we may use
$\|F\|_{\mathrm{sph}}<127b^n+6a^n$ in place of $133e^H$. The resulting replacement of $H$ by $n\log a+\log((127(b/a)^n+6)/133)$ on the right gives~\eqref{eq:gs-linear-arch}.

\emph{The dyadic pole.}
Write $l=-v_2(X_0)$, with $l=k+2$ for the square, $l=k$ for the linear triple and $k$ given in the respective definition of $C_2,C_1$. The Newton polygon of Section~\ref{sec:sharper} holds for $l\ge9$. If $k$ is even, $\sqrt{X_0}$ lies in an unramified extension of $\mathbb Q_2(i)$ by the square-class calculation there. If $k$ is odd, this step contributes at most one to $v_2(e)$. The quartic contributes at most one, so $v_2(e)\le1+\epsilon(k)$. The proximity of $z$ to the unramified point $z_0$ is $(l-2)/12$. Thus the loss per mark is bounded by $(3/2+\epsilon(k)-(l-2)/12)_+$. Multiplying by $12$ yields both stated pole terms.

\emph{Other dyadic cases.}
For the square the earlier argument for odd $ab$ applies without change. For the linear triple with $a$ even the preceding argument for large $v_2(1-X_0)$ applies, since now $v_2(1-X_0)=nv_2(a)\ge9$. The substitution into the two branches there works for every integral order greater than eight, including odd orders. All first coefficients at zero weight are integral.

For the remaining linear case, $ab$ is odd and $v(X_0)=v_2(T)\ge2$. Choose $\lambda^2=X_0$ in either sign, so $v(\lambda)\ge1$. Its first coefficient is integral. Indeed, at even $v(X_0)$ this follows by unramifiedness, and at odd $v(X_0)$ we have $v(\lambda)\ge3/2$ and $v_2(e)\le1$ in the quadratic step, so use the second estimate of~\cite[(B.5)]{PM-VI}. With $s$ satisfying $f(s)+12\delta\lambda s^2=0$, we again have $v(s)=-1/2$. Put
\[
 Y=s/b_*-1,\quad \gamma=(b_*-a_*)/b_*,\quad \pi=1+i .
\]
Then $1+Y$ is a unit, $v(\gamma)=2$ and
\[
 Y(Y+\gamma)^3=\frac{3\delta(1-\lambda)}{b_*^2}(1+Y)^2.
\]
The right side has valuation one, forcing $v(Y)=1/4$. Define the unit $J=Y^2/(\pi(1+Y))$. It satisfies
\begin{align*}
 Y^2&=\pi(1+Y)J,\\
 J^2&=\frac{3\delta}{\pi^2 b_*^2}(1-\lambda)
 -\frac{3\gamma Y^3+3\gamma^2Y^2+\gamma^3Y}{\pi^2(1+Y)^2}.
\end{align*}
In the second equation the coefficients $3\delta/(\pi^2 b_*^2)$, $3\gamma/\pi^2$, $3\gamma^2/\pi^2$ and $\gamma^3/\pi^2$ are integral and unramified over $\mathbb Q_2(i)$. The last three have valuations $1,3,5$. The derivative with respect to $Y$ of the last quotient has valuation at least $3/2$, including the derivative of the unit denominator. For $A_1=v(\partial Y)$, $A_2=v(\partial J)$, differentiation therefore gives
\[
 A_1\ge\min(-1/2,A_2),\qquad A_2\ge\min(-1,1/2+A_1).
\]
Indeed $v(2Y-\pi J)=1/2$ in the first identity and $v(2J)=1$ in the second. The two bounds imply $A_1\ge-1$. The cube root of $1+Y$ and the unimodular chart change to $z$ preserve this bound, giving $C_1=12$.

\emph{The places above three.}
For either triple with $3\mid\fw$, $k=v_3(\fw)\ge n$ and the pole argument bounds the total cost coefficient by
\[
 12\max(1/2,2-(k+3)/12)=\max(6,21-k)\le10.5+(10.5-n)_+.
\]
For $3\nmid\fw$ the squared case was proved above. For the linear case with $3\mid a$, the near-one argument applies directly because $v(1-X_0)\ge9$. For $3\mid T$ we have $v(X_0)\ge2$ and $v(\lambda)\ge1$ with $\lambda^2=X_0$. The only modification needed is that $\lambda$ may now lie in a ramified quadratic extension. The compositum of this field with the field containing $\delta$ still has ramification index at most two over $\mathbb Q_3(i)$, since a square root of a unit costs at most an unramified extension. Moreover $v(\partial\lambda)\ge0$ by the second bound of~\cite[(B.5)]{PM-VI}. Thus the earlier argument is unchanged.

Finally suppose $3\nmid abT$. Then $X_0\equiv-1\bmod3$ and $\lambda=\sqrt{X_0}$ lies in an unramified extension. The six simple lifts are treated exactly as before. At the eighteen other marks put $s=-1+\delta u$ and use $L(u)$ from the preceding proof. The same cubic-term argument gives $v(u)\ge0$. The reduction of $L$ gives $u^3\equiv\lambda$ in the residue field. Thus $u^6\equiv-1$, and $1+2u^2$ is a unit. It follows that $v(L'(u))=1$. Furthermore $v(u^3-\lambda)\ge1/2$, since all coefficients of $L(u)-(u^3-\lambda)$ have valuation at least $1/2$. Hence $4u^4+24u^2+8\lambda u+3$ has valuation at least $1/2$, as is seen by subtracting $4u(u^3-\lambda)$. This again makes the coefficient times $\partial\delta$ integral. We obtain $v(\partial u)\ge-1$, then $v(\partial s)\ge-1/2$, $v(\partial t)\ge-3/2$ and $v(\partial z)\ge-1$. This accounts for all remaining places and proves the proposition.
\end{proof}

\subsection{Finite certificates for the smaller exponents}\label{sec:box}

Here all assertions about the finite ranges are unconditional. We use
a sieve and then a test which needs neither complete factorizations
nor probable-prime assumptions.

\begin{lemma}\label{lem:batch}
Let $V>0$ and let $P$ be squarefree and divisible by every possible
prime divisor of $V$ up to $B$. Put $r=\gcd(V,P)$. If $r\nmid V/r$,
then $V$ is not powerful. Otherwise remove all powers of the primes of
$r$ from $V$, obtaining $V'$. If $V'\le B^5$, then $V$ is powerful
if and only if $V'$ is a square or a cube, including one.
\end{lemma}
\begin{proof}
The first test checks all prime factors in $r$ simultaneously. Every
prime of $V'$ exceeds $B$. If $V'$ is powerful and different from one,
it has at most four prime factors with multiplicity. The only possible
partitions with parts at least two are $(2),(3),(4),(2,2)$.
The converse follows prime by prime.
\end{proof}

For a list of integers, form a balanced tree of their products,
starting with one integer per leaf. Reduce $P$ modulo the root and
then each residue modulo its two children. Each leaf receives exactly
$P$ modulo the corresponding integer. No coprimality between leaves
is needed. We use $P=\prod_{p\le B}p$ unless a progression is specified.
Repeated division by the current gcd with $r$ removes all the indicated
prime powers. The square and cube tests use integer roots.

\begin{proposition}\label{prop:box}
For both signs and $a\le2048$, no $T$ is powerful if $5\le n\le11$,
or if $12\le n\le17$ and $\mathcal L(T)<30$. Moreover the same
exclusion holds for $n=9$ up to $a=32768$, for the difference at
$n=8$ up to $a=720000$, and for both signs at $n\ge12$ when
$a^n<2^{90}$.
\end{proposition}
\begin{proof}
For $5\le n\le17$ we first test the primes through $251$ for all
$1\le b<a\le2048$ with $\gcd(a,b)=1$. A prime $p$ eliminates the
entry exactly when $a^n+\sigma b^n$ is zero modulo $p$ but nonzero
modulo $p^2$, where $\sigma\in\{-1,1\}$. For $n\ge12$ we intersect
the survivors with $\mathcal L(T)<30$, using intervals as in
Section~\ref{sec:bases}. The first count in each row is after
this intersection when applicable.

We can also test proper factors. Write $n=dk$ with $k>1$ and
take $e\in\{-1,1\}$ such that $(-e)^k=-\sigma$. Then
$F=a^d+e b^d$ divides $T$. The quotient reduces modulo $F$ to
$k(-e b^d)^{k-1}$ by the geometric sum. Since $\gcd(b,F)=1$,
a prime dividing $F$ exactly once and not dividing $k$ eliminates
the entry. We run this test for every such $F<12000000$.
The second count is after these tests. In each row $B$ is one
plus the floor of the fifth root of the largest remaining integer.
\[
\begin{array}{r|rrr@{\qquad}r|rrr}
 n&\text{first}&\text{second}&B& n&\text{first}&\text{second}&B\\ \hline
 5&287454&43564&2300 &12&1611&1348&137949\\
 6&153494&605&9699 &13&768&768&3905338\\
 7&375549&56790&48633 &14&202&22&796679\\
 8&408417&392477&227943 &15&41&1&50654\\
 9&118992&16066&1030262 &16&248&247&136592\\
 10&257678&878&4509971 &17&123&123&563527\\
 11&291411&44793&21138757&&&&
\end{array}
\]
Lemma~\ref{lem:batch} excludes every entry. The GPU code uses
successive modular multiplication and the independent CPU code
uses binary powering and tables of residues. With $p^2\le63001$
the first code multiplies by at most $2048$, which fits in
$32$ bits. The second uses $64$-bit products. Each records zero
for unused pairs, one for survivors and $i+2$ for elimination by
the $i$th prime, starting at $i=0$. The two signs are consecutive,
minus first, at byte offsets $2((a-1)2048+b-1)$ and the next byte.
All thirteen SHA-256 digests agree. There are $2551170$ signed
entries per exponent. The CPU verification computes the entries
afresh, so its conclusion is independent of hash collision resistance.

For the extensions put
\[
 \mathcal P_p(L)=\{j u^2 v^3\le L : j=1\text{ or }p,\quad u,v\ge1\}.
\]
This is exactly the set of positive integers up to $L$ powerful
away from $p$, since every exponent at least two is a sum of twos
and threes. For $n=8$ and the difference let $A=720000$.
Both $a-b$ and $a+b$ must be in $\mathcal P_2(2A)$ and
$a^2+b^2$ in $\mathcal P_2(2A^2)$ by the proper-factor test.
Take each ordered pair $d<u$ from the first set of the same parity
with $d+u\le2A$. Recover $a=(u+d)/2$, $b=(u-d)/2$.
No coprime pair passes the quadratic test.

For $n=9$ take $A=32768$. Necessarily $v=a+\sigma b$ belongs
to $\mathcal P_3(2A)$, and $a^2-\sigma ab+b^2$ belongs to
$\mathcal P_3(3A^2)$. Indeed their product is $a^3+\sigma b^3$
and their gcd divides three. For each $v$ enumerate all $a\le A$
with $1\le\sigma(v-a)<a$. The quadratic and coprimality tests
leave $331$ terms. Lemma~\ref{lem:batch} with $B=134402233$
excludes them. Finally $12\le n<90$ suffices for $a^n<2^{90}$.
There are $41320$ signed coprime entries in that range, all excluded
with $B=299086$. These computations are reproduced by
\texttt{check\_box.py} and \texttt{check\_nine.py}.
\end{proof}

\begin{proposition}\label{prop:eleven}
Under the Gaussian comparison of Hypothesis~\ref{hyp:T}, neither
$a^{11}-b^{11}$ nor $a^{11}+b^{11}$ is powerful.
\end{proposition}
\begin{proof}
Assume otherwise. Proposition~\ref{prop:box} gives $a\ge2049$,
so $11\log a>44$. In~\eqref{eq:gs-linear-arch}, $S(b)\le b$,
and $S(b)\le b/2$ for $b$ even. For $a$ even the coefficient $C_1$
is at most $1.3415\cdot11<15$. For $b$ even it is at most $21$
when $v_2(b)=1$ and zero otherwise. For odd $ab$ it is $12$.
The last logarithm is nonpositive. Hence
\[
 2.7565\log a<16.83+20\log2<2.7565\log68512.
\]
Set $E=21000000>e^{16.83}$ and $c=15,21,0,12$ in the four cases
just listed. In~\eqref{eq:gs-square} one has $C_2\le19$, since
$m$ is even, $e_2(m)\le14$, and the extra $12$ occurs only at
$m=2$ in the odd case. The two estimates imply the following
integer tests, using $3.7565>15/4$ and $2.5068>5/2$:
\begin{align*}
 a^{15}(133a^{11})^4
 &\le\big(2^c E S(b)(127b^{11}+6a^{11})\big)^4,\\
 T^5&\le\big(2^{19} E S(a)S(b)(a^{11}+b^{11})^2\big)^2.
\end{align*}
In particular $a^{15}\le(2^c E S(b))^4$. Enumerate
$v=a+\sigma b\in\mathcal P_{11}(2\cdot68512)$ as before, restricting
to $2049\le a<68512$, and applying coprimality and these tests.
There are $317669$ entries.

For each let $C=T/v$, removing a factor $11$ from $C$ if present.
The original quotient has order one at $11$ when $11\mid v$ by
lifting the exponent, and order zero otherwise by Fermat's theorem.
All other primes of the quotient are prime to $v$. Thus powerfulness
would imply powerfulness of the modified $C$. For any prime $p\mid C$,
the multiplicative order of $-\sigma a/b$ is exactly $11$ modulo $p$.
The prime is odd, hence $p\equiv1\pmod{22}$.

Apply Lemma~\ref{lem:batch} with $B=30000000$, keeping only
remainders larger than $B^5$. There are $32082$ of these, of which
$21920$ remain after removing proven primes. The largest remaining
integer is below $7576183470^5$. For a second application use
\[
 P=\prod_{\substack{p\le7576183470\\p\equiv1\bmod22}}p.
\]
The program \texttt{progression.cpp} enumerates $22j+1$ in blocks.
For each prime $q$ up to the square root of the upper limit except
$2,11$, it crosses off the unique class $22j\equiv-1\bmod q$,
except for $22j+1=q$ itself. Every composite is crossed off and
all primes remain. The product has $1093002268$ bits.
No case survives the second test in \texttt{check\_eleven.py}.
\end{proof}

\subsection{Further reductions at the small primes}\label{sec:gauss-plus}

\begin{corollary}\label{cor:gauss-plus}
Assume the comparison also for the six dyadic contacts $c=M-6$ with $M>8$ and weights $0.39c\log2$ in the even-middle case below. In Proposition~\ref{prop:gauss-small}, for each triple of height $H\ge44$ one may replace $K_n$ by
\[
 K_n(\fw)=15.19+(12-n)[\,3\mid\fw\,]\log3 .
\]
Here $\fw$ equals $4(ab)^n/g$ for the square and $\pm b^n$ for the linear triple. At the same time one may use
\[
 \begin{array}{ll}
 C_2=(12+12\epsilon(k)-k)_+-2,\quad k=nv_2(ab)&\text{if }2\mid ab,\\
 C_1=(14+12\epsilon(k)-k)_+-2,\quad k=nv_2(b)&\text{if }2\mid b,\\
 C_1=8.1&\text{if }2\mid a.
 \end{array}
\]
The values at odd $ab$ are unchanged. The improved version of~\eqref{eq:gs-linear-arch} also holds with the bases interchanged, replacing its left side by $\kappa_n n\log b-n\log a$, its last logarithm by $\log((127+6(b/a)^n)/133)$, and interchanging the bases in the local costs and in $S(b)$.
\end{corollary}

\begin{proof}
We first isolate two reductions for either triple. When $2\mid\fw$ the finite norm calculation saves $12\log2$ instead of $10\log2$, since the valuation is at least
\[
 \min(10+v_2(\fw),12+v_2(\fv))=12.
\]
This accounts for the subtraction of two in the displayed formulas. It is a saving in the sum of heights and does not affect the individual stability test.

At three with $3\mid\fw$ the cost coefficient is bounded by $\max(6,21-v_3(\fw))\le9+(12-n)$. If $3\nmid\fw$, the six marks above the simple quartic roots actually have $d_3=0$. To prove this when $\lambda^2=X_0$ lies in the unramified field together with $\lambda$, use the nontrivial automorphism $\tau$ of the tame quadratic extension generated by $\delta$ over the maximal unramified field. Then $\tau(\delta)=-\delta$ and
\[
 4s^4 f(-1/(2s))=-f(s),\qquad b_*b_*'=-1/2 .
\]
Uniqueness of the quartic lift reducing to $1$ gives $\tau(s)=-1/(2s)$, hence $\tau(t)^3=1/t^3$. In the notation of the earlier cubic lift, $\tau(w_0)$ and $(1/t-1)/(-\delta)=w_0/t$ have the same residue, since $\tau$ induces the identity on residues and $t$ reduces to $1$. They solve the same transformed cubic with simple reduction. Thus $\tau(t)=1/t$, so $\tau$ fixes $z=i/2+\delta(1+t)/(2(1-t))$. This gives the assertion by~\cite[(B.5)]{PM-VI}.

If $\lambda$ is ramified then $v(\lambda)\ge3/2$, because an odd positive order of $X_0$ is at least three in these cases. Compare the simple lift with the lift $s_0$ at $\lambda=0$. The unit derivative gives $v(s-s_0)\ge3/2+v(\lambda)$. For the two scaled cubics for $w_0$, the right sides therefore differ by an element of valuation at least $v(\lambda)$. Matching equal residues and using simple lifting gives the same lower bound on the difference of their roots. In the variable $w_0$, the projective coordinate
\[
 z=(i-\delta)/2-1/w_0
\]
is obtained by an integral unimodular matrix. Consequently in a common integral chart the two marks differ by an element of valuation at least $v(\lambda)$. The mark at $\lambda=0$ is unramified by the preceding argument and the difference is in a tame field, proving the assertion again by~\cite[(B.5)]{PM-VI}. Only the eighteen other marks with $d_3\le1$ remain. The new constant follows from $14.12+24K_*+9\log3<15.19$.

\emph{Dyadic poles.}
Put $l=-v_2(X_0)\ge9$, $e'=\epsilon(l)$ and $L=(l-4-e')/2$. For the quartic we can assume $v(s)=(l-4)/4$. Indeed for a root of valuation $-l/4$ replace $(s,\delta,t)$ by $(-1/(2s),-\delta,1/t)$, preserving $z$ and the form of the equation. Write
\[
 S_0=s/\pi^L,\qquad
 C=12\delta\lambda\pi^{2L+e'},\qquad
 S_0^2=\pi^{e'} f(\pi^LS_0)/C,\qquad \pi=1+i,
\]
taking the sign of $\lambda$ appropriate to $f(s)=12\delta\lambda s^2$. Here $v(S_0)=e'/4$, $C$ is a unit and $C^2$ belongs to the unramified field. Thus $v(\partial C)\ge-e'$ by unramifiedness for even $l$ and by differentiating the square for odd $l$. On differentiating the equation for $S_0$, the coefficient of $\partial S_0$ has valuation $1+e'/4$. Indeed the term $2S_0$ has this valuation, whereas the derivative of the numerator on the right contributes a term of valuation at least $e'/2+L/2+3$, since $f'(s)=16s^3-48s^2-8$. All other terms have valuation at least $-e'/2$, including the integral errors. This gives
\[
 v(\partial S_0)\ge-1-3e'/4=v(S_0)-1-e'.
\]
Write $t=\pi^{(L+1)/3}U_0$ where $U_0^3=S_0/(\pi b_*)$. The denominator is an unramified unit and $v(U_0)=e'/12$. Differentiating this cubic gives $v(\partial U_0)\ge v(U_0)-1-e'$. The extracted power of $\pi$ lies in a tame field, so its first coefficient has valuation at least its own valuation minus $1/2$. The product rule and $v(t)=(l-2)/12$ give
\[
 v(\partial t)\ge\min(0,(l-2)/12-1-e').
\]
The unimodular change of chart to $z$ preserves this bound. Thus the coefficient of $\log2$ in the pole cost is at most $(14+12e'-l)_+$. Taking $l=k+2$ or $l=k$ and including the finite saving proves both pole formulas.

\emph{The linear triple with even $a$.}
Write $M=nv_2(a)\ge9$. In the simple branch at depth $M>8$ from the proof of Proposition~\ref{prop:gauss30}, we have $v(s-b_*)=M-13/2$ or the identical bound at the primed centre. After division by that centre and extraction of the unit cube root, each of the six lifts therefore has depth $c=M-6$ at its corresponding flag. The unimodular chart change at two preserves this depth. The lifts are unramified, so~\cite[(B.5)]{PM-VI} in the flag chart gives $v(\partial u)\ge c-1/2$. The pivot computation in~\cite[proof of Lemma~B.5]{PM-VI} now gives $\min(wcr,c-1/2,2c-wcr)$, so the coefficient per depth is at least $B_{2c}$ in the notation of Proposition~\ref{prop:depth}. The instability test still holds when using a smaller coefficient at two, since it bounds the whole sum with the larger coefficient $\kappa_n/6$.

If $M\ge2n$, then $2c\ge n$ and the omitted charge is only $6\kappa_n$. If $M=n$, use the following lower bounds for $6B_{2c}$ and the resulting upper bounds on the loss:
\[
 \begin{array}{c|ccc}
 n&9&10&11\\ \hline
 \beta_n&1.31&1.3299&1.3388\\
 n\kappa_n-(n-6)\beta_n&8.085&8.0684&8.0625 .
 \end{array}
\]
All are below $8.1$. The numerical bounds are checked in \texttt{check\_gauss.py}. Finally one may choose $|\fv|=b^n$, $|\fw|=a^n$ in the linear triple, with signs chosen so $|\fu|=T$. Its height is unchanged and the estimate $\|F\|_{\mathrm{sph}}<127a^n+6b^n$ proves the stated interchange.
\end{proof}

\subsection{An unconditional proof for both signs from exponent eleven}
\label{sec:cyclic-eleven}

\begin{proof}[Proof of Theorem~\ref{thm:powers}\textup{(b)}]
\phantomsection\label{proof:powers-unconditional}
We use the proved hexagonal cyclic comparison from OpenAI's Lean
development~\cite{OAI-Beal,OAI-cyclic}. The specialization below and
the finite certificates are formalized in~\cite{PM-lean-eleven}.

\medskip
\noindent\textbf{The cyclic comparison.}
We recall the form used here. Fix a primitive cube root of unity
$\omega$, let $\mathcal R\subset\overline{\mathbb Q}\setminus\{0,1,-1\}$
be a finite set, and take a nonempty list of pairs $(u_i,v_i)$ with
$u_i/v_i\in\mathcal R$. The set must be stable under $\sigma$ when
$\sigma\omega=\omega$, and under $r\mapsto(\sigma r)^{-1}$ otherwise.
Let $q>1$ and let $B_\infty$ bound
$\log(|u_i|^{2/3}+|v_i|^{2/3})$ for every pair at every complex embedding.
At a prime $p$ normalize $v_p(p)=1$. For each pair at every embedding
into $\overline{\mathbb Q}_p$, let $f_i$ be an admissible local score
and $c_i=(2/3)\min(v_p(u_i),v_p(v_i))$ its common content.
If $c_i\le b_p$ and the arithmetic mean of $f_i+c_i$ is at least $g_p$,
the comparison gives
\begin{align*}
 \sum_p g_p\log p
 &\le B_\infty+\log\sqrt{3}
    +\max\{0,\log(3|\mathcal R|/2)+\mathcal B(q)\},\\
 \mathcal B(q)
 &=2\log q+2\left(\frac{q}{q-1}\log q-\log(q-1)\right)-4.83 ,
\end{align*}
provided $g_p,b_p$ have finite support and
$9+\sum_p b_p\log p\le B_\infty$.
In the pinned Lean sources the comparison is obtained by composing
\texttt{global\_of\_spectral}, \texttt{Spectral.inequality} and
\texttt{localBridge}. We give the local scores and verify the
conditions explicitly.

\medskip
\noindent\textbf{The two square roots and the height.}
Suppose $A,J,C$ are positive pairwise coprime integers with one
equal to the sum of the other two. Suppose $A,C$ are $11$-full and
$J$ is powerful. Set $H=\log\max(A,J,C)$. Choose signed integers $X,Y$
with $|X|=A$, $|Y|=J$, $Y-X=C$, and choose
\[
 x^2=X,\qquad y^2=Y,\qquad
 u^2=y+x,\qquad v^2=y-x,\qquad r=u/v .
\]
The factors are nonzero because $(y+x)(y-x)=C$.
An automorphism sends $r^2$ to itself or to its inverse, since it
changes each of $x,y$ by at most a sign. The set
$\mathcal R=\{r,-r,r^{-1},-r^{-1}\}$ is stable under both operations
and contains none of $0,1,-1$. The exclusion of $\pm1$ follows from
$x\ne0$. Use the two pairs $(u,v)$ and $(-u,v)$ in the comparison.

At every complex embedding, the parallelogram identity gives
$|y+x|^2+|y-x|^2=2(A+J)$ and the product of the two moduli is $C$.
Hence $((|y+x|+|y-x|)/2)^2=(A+J+C)/2=e^H$.
By concavity of $t^{2/3}$,
$|y+x|^{2/3}+|y-x|^{2/3}\le 2e^{H/3}$.
With $s=|u|^{2/3}$ and $t=|v|^{2/3}$, the inequality
$(s+t)^2\le 2(s^2+t^2)$ now gives $s+t\le 2e^{H/6}$.
Thus one may take $B_\infty=\log2+\max\{H/6,10\}$ for both pairs.

\medskip
\noindent\textbf{Local scores.}
Write $w=[p=2]$ and $D=[p=3]/2$. In the jet estimates of
\cite{OAI-cyclic} a pair of depths $(m,d)$ means an ordinary valuation
at least $m$ and a lower bound $d$ on the valuation of the image
under every approximate derivation admitted by the comparison.
We refer to the latter bound as a jet bound. Square-root extraction
of a quantity of valuation $h$ with relative jet loss $\lambda$
gives valuation $h/2$ and relative jet loss at most $\lambda+w$.
For $x$ and $y$, the integer jet bound is $\nu-1$ at positive
valuation $\nu$ and is $0$ at a unit. Since the positive orders in
$A$ and $J$ are at least two, their square roots have nonnegative
valuation and jet bound at least $-w$.

At $p\mid A$ the factors $y+x,y-x$ are units, since they are integral
and their product is $C$. Put $m=v_p(A)/2\ge11/2$. The identity
$r^2-1=2x/(y-x)$ gives depths at least $(m,m-1)$.
Indeed $x$ has jet bound $m-1-w$, and multiplication by $2$ and
division by the unit $y-x$ with jet bound $-w$ give the claimed
bound using the product and quotient rules.
Since $(r-1)(r+1)=r^2-1$ and the two factors differ by $2$,
the closer one has valuation at least $m-w$. The jet peeling
estimate \texttt{JBound.peel\_one} gives jet depth at least $m-w-1$
for that factor. Replacing $r$ by $-r$ reverses the roles of the
two signs. One root is therefore tested against the short flag at
$1$, and the other against the long flag at $-1$.

Take $q=3.3$, $\eta=9/11$ and $z=m-(11/9)(w+3D)$.
The active score uses the parameters $(z,z\eta)$.
Here $z\ge0$, the stability inequality $D<m-w-2D$ holds,
and even the smaller adjusted depth of the two flags is
$m-w-3D$. We have
\[
 z\le m-w-3D,\qquad z\eta\le m-w-3D-1
\]
since $2m/11\ge1$.
For the short and long flags respectively set
$\sigma_s=\log(4/3)/4$ and $\sigma_l=\log(12)/4$. For either flag
the score, before its flag content, is $z j(\sigma)$, where
\[
 j(\sigma)=\frac{2}{q-1}
 \left(e^{-\sigma/2}\sqrt{q\,\eta(2-\eta)}-1\right).
\]
The short flag adds $2D$, and the long flag adds zero.
The certified bound $(j(\sigma_s)+j(\sigma_l))/2\ge0.44894$
therefore gives a mean local score at least
\[
 D+0.44894\,z\ge 0.22447\,v_p(A)-D-w.
\]
The last inequality follows from
$0.44894(11/9)<1$ and $0.44894(11/3)<2$.

At $p\mid C$, put $M=v_p(C)\ge11$. Peeling the two factors of
$y^2-x^2$ gives their respective valuations $w,M-w$, in one order
or the other, each with relative jet loss at most one.
Thus the quotient of the factors has absolute valuation $M-2w$.
For each of its square roots the absolute valuation is
$(M-2w)/2$ and the relative jet loss is at most $1+w$.
The inactive score for a ratio of valuation $h$ and loss
$\lambda$ is admissible up to
$\min\{-D,-D-\lambda+|h|/3\}$.
Since $(M-2w)/6\ge1$, it admits $-D-w$ here.
At $p\nmid AC$ both factors of $C$ are units.
The integer and square-root jet bounds in the identity
$r^2=1+2x/(y-x)$ give jet bound $0$ for the unit $r^2$.
Each root therefore has relative jet loss at most $w$,
so $-D-w$ is again admissible.

The common content is zero off $C$. At $p\mid C$ it is
$(2/3)(w/2)$, by the valuations of the two factors above.
It lies between $0$ and $2w/3$ in every case. Thus the mean
score including common content is at least
$g_p=0.22447\,v_p(A)-D-w$ and we may take $b_p=2w/3$.
The estimates apply at every embedding and
$B_\infty\ge9+(2/3)\log 2$.

\medskip
\noindent\textbf{The height contradiction.}
Summing $g_p\log p$ gives
$0.22447\log A-\tfrac12\log3-\log2$.
Now $3|\mathcal R|/2\le6$, and the total constant satisfies
\[
 \log 2+\log\sqrt{3}+\max\{0,\log6+\mathcal B(3.3)\}
    +\tfrac12\log3+\log2\le3.595.
\]
The two numerical comparisons here are verified in Lean using
rigorous bounds for the elementary functions. We obtain
\[
 0.22447\log A\le \max\{H/6,10\}+3.595 .
\]
If $C\le A$ and $A\ge2^{93}$, then
$60<93\log 2\le\log A\le H\le\log A+\log2$.
The height inequality would therefore imply
\[
 \left((0.22447-1/6)\,93-1/6\right)\log 2\le3.595 .
\]
Its left-hand side exceeds $3.6106$.
For coprime $a>b\ge1$ and $n\ge11$, take $A=a^n$, $C=b^n$
and $J=a^n\pm b^n$. In both cases the triple is primitive,
$C<A$, and $A,C$ are $11$-full. If a sign lacks a prime of
order one, then $J$ is powerful. This gives the contradiction for
that sign whenever $a^n\ge2^{93}$.

\medskip
\noindent\textbf{Finite certificates.}
For $11\le n<32$ and $a^n<2^{93}$ the archive~\cite{PM-lean-eleven}
contains two witnesses for each of $65{,}313$ coprime triples.
At fixed $n$, the upper endpoint is certified by exact integer
powering and monotonicity. For example,
$350^{11}<2^{93}\le351^{11}$. For each admissible integer $a$,
the checker traverses all $b=a-1,\ldots,1$. It accepts a skipped
entry only after checking $\gcd(a,b)\ne1$. Otherwise it checks
primality by Lucas certificates and verifies $p\mid J$, $p^2\nmid J$
separately for each sign. This checks all $130{,}626$ signed
witnesses. For $n\ge32$ and $a^n<2^{93}$ the earlier census for
$n\ge32$ and $a^n<2^{128}$ already covers the range through
\texttt{FermatStudy.BoundedPairs.below}. Its $732$ coprime triples
and both signs are verified in the same archive. The kernel checks
coverage and the arithmetic on the exact data.

The Lean namespace \texttt{FermatStudy} contains
\texttt{theorem\_B\_b} for the prime-divisor statement.
The declaration \texttt{paper\_theorem\_B\_b} states that both
integers are non-powerful. Both declarations use only $0<b<a$,
$\gcd(a,b)=1$ and $n\ge11$.
This completes the proof for both signs without a Gaussian
comparison hypothesis.
\end{proof}

\section{Lucas sequences}\label{sec:lucas}

The identity $V_n^2-DU_n^2=4Q^n$ relates a square, $D$ times a square and four times a perfect $n$th power. When $U_n$ is powerful the term $-DU_n^2$ is $3$-full away from the primes of $2D$, and when $V_n$ is powerful the first term is $4$-full away from the prime $2$; both are configurations of Theorem~\ref{thm:input}.

\subsection{The index bound for general parameters}

With the triple of Lemma~\ref{lem:squared} at hand, the proof of Theorem~\ref{thm:lucas} only requires care with the primes dividing $2D$.

\begin{proof}[Proof of Theorem~\ref{thm:lucas}]\phantomsection\label{proof:lucas}
By Lemma~\ref{lem:squared}\textup{(c)}, $V_n\ne0$, and $U_n=0$ only for $(P,Q)=(\pm1,1)$ and $3\mid n$, where $|V_n|=2$ is not powerful. So $U_n\ne0$ in both parts, and Lemma~\ref{lem:squared}\textup{(d)} provides the primitive triple with terms $V_n^2/g$, $-DU_n^2/g$ and $4Q^n/g$, of height $H=\log(E_n/g)\ge\log E_n-\log 4$. An odd prime dividing $4Q^n/g$ divides $Q$ and has order at least $n\ge 11$, and there is none if $|Q|=1$; the prime two has order $0$, $2$ or at least $n$ in $4Q^n/g$. Hence $\Delta_{11}(4Q^n/g)\le\frac9{11}\log2$.

(a) Take $(\fu,\fv,\fw)=(V_n^2/g,\,-DU_n^2/g,\,4Q^n/g)$. Then $\Delta_2(\fu)=0$ because $\fu$ is a square. A prime $p\nmid 2D$ dividing $\fv$ divides $U_n$, hence $v_p(\fv)=2v_p(U_n)\ge4$; each prime dividing $2D$ contributes at most $\frac23\log p$, so $\Delta_3(\fv)\le\frac23\log\rad(2D)$. By \textup{(T1)},
\[
\log E_n-\log 4\le H<2200+\tfrac{406}{3}\log\rad(2D)+\tfrac{1944}{11}\log 2 ,
\]
and $\frac{1944}{11}\log2+\log4<124$.

(b) Take $(\fu,\fv,\fw)=(-DU_n^2/g,\,V_n^2/g,\,4Q^n/g)$. A prime $p\nmid 2D$ dividing $\fu$ has even order, so $\Delta_2(\fu)\le\frac12\log\rad(2D)$. An odd prime dividing $\fv$ has order $2v_p(V_n)\ge4$. If $g=1$ then $V_n$ is odd; if $g=4$ then $v_2(V_n)\ge2$ and $v_2(\fv)=2v_2(V_n)-2\ge2$. Hence $\Delta_3(\fv)\le\frac13\log2$. By \textup{(T1)}, $\log E_n-\log4<2200+77\log\rad(2D)+\frac{203}{3}\log2+\frac{1944}{11}\log2$, and the last two terms together with $\log 4$ are less than $171$.

For the lower bounds, $E_n\ge4|Q|^n$ by definition, and if $D>0$ then $V_n^2+DU_n^2=2(\alpha^{2n}+\beta^{2n})\ge2\alpha^{2n}$ by Lemma~\ref{lem:squared}\textup{(a)}, so $\max(V_n^2,DU_n^2)\ge\alpha^{2n}$. Here $|\alpha|>1$ since $|\alpha|>|\beta|$ and $|\alpha\beta|=|Q|\ge1$. Thus dividing the resulting height bound by $2\log|\alpha|$ bounds $n$. For $|Q|>1$ the lower bound $\log E_n\ge\log4+n\log|Q|$ works with either sign of $D$, and the indices below eleven are already bounded.
\end{proof}

For a specific sequence the constants improve, because \textup{(T4)} applies when the $3$-full term is the large one. For the sequences with $P=1$, $Q=-1$ the outcome is as follows.

\begin{proposition}\label{prop:fibindex}
Assume the Gaussian comparison of Hypothesis~\ref{hyp:T}. If $n\ge1$ and $F_n$ is powerful, then $n\le 799$. If $n\ge0$ and $L_n$ is powerful, then $n\le 753$. With \textup{(T2)} in place of \textup{(T4)} the same argument gives $n\le 1718$ and $n\le 1619$ respectively.
\end{proposition}

\begin{proof}
Let $\varphi=(1+\sqrt5)/2$, so that $L_n^2-5F_n^2=4(-1)^n$, $\max(L_n^2,5F_n^2)=\varphi^{2n}+\varphi^{-2n}+2>\varphi^{2n}$ and $0.96242<2\log\varphi$. The integers $F_n$ and $L_n$ are both even when $3\mid n$ and both odd otherwise; $v_2(F_n)=1$ for $n\equiv3\pmod 6$ and $8\mid F_n$ for $6\mid n$; $v_2(L_n)=1$ for $6\mid n$ and $v_2(L_n)=2$ for $n\equiv 3\pmod 6$; and $5\nmid L_n$. Indeed, the two rows below give the residues modulo $8$ starting at index zero.
\[
\begin{array}{c|rrrrrrrrrrrr}
 n&0&1&2&3&4&5&6&7&8&9&10&11\\ \hline
 F_n&0&1&1&2&3&5&0&5&5&2&7&1\\
 L_n&2&1&3&4&7&3&2&5&7&4&3&7
\end{array}
\]
The next two entries reproduce the first two in each row, so the recurrence repeats the rows. Also $L_n^2\equiv 4(-1)^n\bmod 5$ by the squared identity. The triples below are those of Lemma~\ref{lem:squared}\textup{(d)} for $(P,Q)=(1,-1)$, where $D=5$, with $g=1$ if $3\nmid n$ and $g=4$ if $3\mid n$. In each of them $|\fv|\ge e^H/2$, so that the second inequality of \textup{(T4)} applies: the two terms other than $\fw$ differ in absolute value by $|\fw|=4/g$, and for $n\ge 2$ the larger is at least $L_2^2/g=9/g$. Thus the larger equals $e^H$ and the smaller is at least $e^H-4/g\ge e^H/2$. The indices $0,1$ are already within the stated bounds.

Let $F_n$ be powerful, $n\ge 3$. Then $n\not\equiv3\pmod 6$. If $3\nmid n$, take $(\fu,\fv,\fw)=(L_n^2,-5F_n^2,4(-1)^n)$. Here $\Delta_2(\fu)=0$; every prime $p\ne5$ dividing $\fv$ has order $2v_p(F_n)\ge4$, so $\Delta_3(\fv)\le\frac23\log5$; and $\Delta_{11}(\fw)=\frac9{11}\log2$, $\Delta_{12}(\fw)=\frac56\log 2$. By \textup{(T4)},
\[
0.17\cdot 2n\log\varphi<0.17\,H\le 106.75+10.68\log5+10\log2<130.88 ,
\]
so $n\le 799$. If $6\mid n$, take $(\fu,\fv,\fw)=(L_n^2/4,-5F_n^2/4,(-1)^n)$. Since $v_2(F_n)\ge3$, every prime $p\ne5$ dividing $\fv$ has order at least four, so $\Delta_3(\fv)\le\frac23\log 5$, and $\Delta_2(\fu)=\Delta_{12}(\fw)=0$. Now $H>2n\log\varphi-\log 4$ and $0.17\,H\le 106.75+10.68\log 5<123.94$, so $n\le 758$. With \textup{(T2)} the two cases give $2n\log\varphi<1350+\frac{406}{3}\log5+\frac{1368}{11}\log2<1654.02$ and $2n\log\varphi-\log4<1350+\frac{406}{3}\log5<1567.82$, hence $n\le 1718$.

Let $L_n$ be powerful, $n\ge2$. Then $6\nmid n$. If $3\nmid n$, take $(\fu,\fv,\fw)=(-5F_n^2,L_n^2,4(-1)^n)$. The order of $5$ in $\fu$ is odd and every other prime has even order, so $\Delta_2(\fu)\le\frac12\log5$; $\Delta_3(\fv)=0$ because $L_n$ is powerful; $\Delta_{11}(\fw)=\frac9{11}\log 2$ and $\Delta_{12}(\fw)=\frac56\log2$. By \textup{(T4)}, $0.17\cdot 2n\log\varphi<106.75+6\log5+10\log2<123.34$, so $n\le 753$. If $n\equiv3\pmod6$, take $(\fu,\fv,\fw)=(-5F_n^2/4,L_n^2/4,(-1)^n)$. Then $\Delta_2(\fu)\le\frac12\log5$, $v_2(\fv)=2$ gives $\Delta_3(\fv)=\frac13\log2$, and $\Delta_{12}(\fw)=0$, so $0.17(2n\log\varphi-\log 4)<106.75+6\log5+5.34\log2<120.11$ and $n\le 735$. With \textup{(T2)} the two cases give $2n\log\varphi<1350+76\log5+\frac{1368}{11}\log2<1558.53$ and $2n\log\varphi-\log4<1350+76\log5+\frac{203}{3}\log2<1519.23$, hence $n\le 1619$.
\end{proof}

\subsection{The law of repetition}

The analogue of Lemma~\ref{lem:lte} for Lucas sequences is classical; see~\cite{Carmichael} and, for the related divisibility properties of Lehmer numbers, \cite[Proposition~2.1]{BHV}. The short proof is included for completeness.

\begin{lemma}[Law of repetition]\label{lem:rep}
Let $P$, $Q$ be coprime nonzero integers, $D=P^2-4Q\ne0$, and $p$ an odd prime.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $U_d\ne0$ and $p\mid U_d$ for some $d\ge1$, then $v_p(U_{dk})=v_p(U_d)+v_p(k)$ for all $k\ge1$.
\item If $p\mid V_d$ for some $d\ge1$, then $v_p(V_{dk})=v_p(V_d)+v_p(k)$ for all odd $k\ge1$.
\end{enumerate}
\end{lemma}

\begin{proof}
For the exceptional pairs $(\pm1,1)$ in Lemma~\ref{lem:squared}\textup{(c)}, nonzero $U_d$ and all $V_d$ have absolute value $1$ or $2$. Neither hypothesis can hold. In every other case all terms at positive indices are nonzero. By Lemma~\ref{lem:squared}\textup{(a)}, $\alpha^d=(V_d+U_d\sqrt D)/2$ for a suitable choice of the square root, and expanding the $k$th power one obtains
\[
\begin{aligned}
2^{k-1}U_{dk}&=\sum_{i\ \mathrm{odd}}\binom ki V_d^{k-i}U_d^{i}D^{(i-1)/2},\\
2^{k-1}V_{dk}&=\sum_{i\ \mathrm{even}}\binom ki V_d^{k-i}U_d^{i}D^{i/2},
\end{aligned}
\]
the sums being over $0\le i\le k$.

(a) Let $j=v_p(U_d)\ge1$. Since $\gcd(U_d,V_d)$ divides $2$, $p\nmid V_d$. If $p\nmid k$, the term $i=1$ has order $j$ and all others have order at least $3j$. If $k=p$, the term $i=1$ has order $j+1$, the terms with $3\le i<p$ have order at least $1+3j$, and the term $i=p$ has order at least $pj\ge j+2$. The leading term therefore determines the order, since $2^{k-1}$ is a unit modulo $p$.

(b) Let $j=v_p(V_d)\ge1$ and $k$ odd. Then $p\nmid U_d$, and $p\nmid D$ because $V_d^2=DU_d^2+4Q^d$ and $\gcd(V_d,Q)=1$. If $p\nmid k$, the term $i=k-1$ equals $kV_dU_d^{k-1}D^{(k-1)/2}$ and has order $j$, while the others contain $V_d^3$. If $k=p$, the term $i=p-1$ has order $j+1$, the term $i=0$ has order $pj\ge j+2$, and the terms with $0<i<p-1$ have order at least $1+3j$. Again the term of least order is unique.

For both assertions, write $k=p^e k_0$ with $p\nmid k_0$. First multiply the index $d$ by $k_0$ and then multiply the resulting index by $p$ exactly $e$ times. The first step preserves the order and each subsequent step increases it by one. In part~\textup{(b)} all these multipliers are odd.
\end{proof}

For a prime $p\nmid 2QD$ let $r_U(p)$ be the least $d\ge1$ with $p\mid U_d$, the rank of apparition. We recall the finite field argument for the classical rank bound~\cite{Carmichael}. The roots $\bar\alpha,\bar\beta$ of $t^2-Pt+Q$ in $\mathbb F_{p^2}$ are distinct and nonzero. The recurrence or the formula of Lemma~\ref{lem:squared}\textup{(a)} shows that $p\mid U_d$ precisely when $(\bar\alpha/\bar\beta)^d=1$. Thus the rank exists, is the multiplicative order of the ratio and divides every such $d$. Frobenius fixes both roots if $D$ is a square modulo $p$ and interchanges them otherwise. Consequently
\[
 r_U(p)\mid p-\left(\frac{D}{p}\right),
\]
where the symbol is the Legendre symbol. Moreover $p\mid V_d$ precisely when the $d$th power of that ratio is $-1$, equivalently when $r_U(p)\mid 2d$ but $r_U(p)\nmid d$.

For Fibonacci numbers write $r(p)=r_U(p)$. A prime $p$ dividing $F_q$ for a prime $q\ge7$ is odd and cannot be $5$. Indeed the Fibonacci sequence modulo $5$ has zeros only at multiples of five, since $F_5=5$, $F_6=8$ give $F_{d+5}\equiv 3F_d\bmod 5$ by the recurrence and $F_1,\ldots,F_4$ are nonzero modulo $5$. Now $r(p)=q$ since $F_1=1$. Thus $q\mid p\pm1$ for one sign, and the quotient is even, so $p\ge 2q-1$. If instead $p\mid L_q$ for a prime $q\ge5$, the parity and congruence facts in Proposition~\ref{prop:fibindex} give $p\nmid10$. Then $r(p)\mid 2q$ and $r(p)\nmid q$, while $r(p)\ne 2$ since $F_2=1$. This gives $r(p)=2q$ and again $p\ge 2q-1$.

\subsection{Fibonacci numbers}

The largest-prime argument now runs over the prime divisors $q\ge 7$ of the index, and the primes $2$, $3$, $5$ are treated by hand.

\begin{lemma}\label{lem:fibfinite}
For $3\le n\le 1718$ with $n\notin\{6,12,1543\}$ the integer $F_n$ has a prime divisor of order one.
\end{lemma}

\begin{proof}
Table~\ref{tab:F} lists for every prime $7\le q\le 1718$ other than $1543$ a prime $p(F_q)$ with $v_{p(F_q)}(F_q)=1$. By Lemma~\ref{lem:rep}\textup{(a)}, $v_{p(F_q)}(F_n)=1+v_{p(F_q)}(n/q)$ whenever $q\mid n$, and $p(F_q)\ge 2q-1>q$.

Suppose first that $n$ has a prime divisor $q_0\ge7$. Since $n\ne1543$ and $n\le 1718$, the prime $1543$ does not divide $n$. If $p(F_{q_0})\nmid n$, then $p(F_{q_0})$ has order one in $F_n$. Otherwise $q_1=p(F_{q_0})$ is a prime divisor of $n$ with $q_0<q_1\le 1718$, and the argument is repeated; it ends with a prime of order one, as in Lemma~\ref{lem:chain}.

Suppose next that $n=2^{j_2}3^{j_3}5^{j_5}$. If $j_5=1$, then $v_5(F_n)=v_5(F_5)+v_5(n/5)=1$. If $j_5\ge2$, the prime $3001$ has order one in $F_{25}=5^2\cdot3001$ and does not divide $n$, so it has order one in $F_n$. Let $j_5=0$. If $j_2\ge3$, the prime $7$ has order one in $F_8=21$ and hence in $F_n$. If $j_3\ge2$, the prime $17$ has order one in $F_9=34$ and hence in $F_n$. The remaining indices are the divisors of $12$, and $F_3=2$, $F_4=3$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fib}\textup{(a)}]\phantomsection\label{proof:fib}
By Proposition~\ref{prop:fibindex} a powerful $F_n$ has $n\le799$, and by Lemma~\ref{lem:fibfinite} then $n\in\{1,2,6,12\}$, where $F_n$ equals $1$, $1$, $2^3$, $2^4\cdot3^2$.
\end{proof}

The $323$-digit number $F_{1543}$ is composite, as $2^{F_{1543}-1}\not\equiv1\bmod F_{1543}$. The supplement gives no prime of order one for this term. The bound from \textup{(T4)} places it outside the required range.

\subsection{Lucas numbers}

For the Lucas numbers the parity of the index matters, since Lemma~\ref{lem:rep}\textup{(b)} propagates an odd prime divisor of $L_d$ to $L_n$ when $n/d$ is an odd integer. Let $p(L_{2^j})$ denote the following prime divisor of $L_{2^j}$, for $1\le j\le 10$:
\begin{equation}\label{eq:lucasprimes}
3,\quad 7,\quad 47,\quad 2207,\quad 1087,\quad 127,\quad \Rseven,\quad \Reight,\quad \Rnine,\quad \Rten .
\end{equation}
Each of them has order one in the corresponding Lucas number.

\begin{lemma}\label{lem:lucfinite}
For $0\le n\le 1619$ with $n\notin\{1,3\}$ the integer $L_n$ has a prime divisor of order one.
\end{lemma}

\begin{proof}
For $n=0$, $L_0=2$. Let $n\ge2$ and write $n=2^jh$ with $h$ odd.

\emph{Case $j=0$.} Table~\ref{tab:L} lists for every prime $5\le q\le 1619$ a prime $p(L_q)$ with $v_{p(L_q)}(L_q)=1$; it satisfies $p(L_q)\ge 2q-1$, and $v_{p(L_q)}(L_n)=1+v_{p(L_q)}(n/q)$ for odd $n$ divisible by $q$, by Lemma~\ref{lem:rep}\textup{(b)}. If $n$ has a prime divisor $q_0\ge5$, the largest-prime argument of Lemma~\ref{lem:chain} gives a prime of order one. Otherwise $n=3^{j_3}$ with $j_3\ge2$, and $19$, which has order one in $L_9=4\cdot19$, has order one in $L_n$.

\emph{Case $j\ge1$.} If $3\mid h$, then $6\mid n$ and $v_2(L_n)=1$. Let $3\nmid h$, and let $p=p(L_{2^j})$ be the prime of~\eqref{eq:lucasprimes}; note that $j\le10$. By Lemma~\ref{lem:rep}\textup{(b)}, $v_{p}(L_n)=1+v_{p}(h)$. For $j=1$ this is one. For $j\ge4$ one has $h\le 1619/16<p$, so $p$ has order one. For $j=2,3$ the order is one unless $7\mid h$ or $47\mid h$, respectively. If $j=2$ and $7\mid h$, then $28\mid n$ with $n/28$ odd, and $14503$, which has order one in $L_{28}=7^2\cdot14503$ and does not divide $n$, has order one in $L_n$. If $j=3$ and $47\mid h$, then $n=376$ because $n/376\le1619/376<5$ is odd and prime to $3$. In this case $v_{\Pthreesevensix}(L_{376})=1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fib}\textup{(b)}]\phantomsection\label{proof:fibB}
By Proposition~\ref{prop:fibindex} a powerful $L_n$ has $n\le 753$, and Lemma~\ref{lem:lucfinite} leaves $L_1=1$ and $L_3=4$. The lemma covers $n\le 1619$, so \textup{(T2)} suffices here.
\end{proof}

\subsection{Uniform bounds and primes of prescribed rank}\label{sec:uniform-Lucas}

The index bounds can be made independent of the parameters. Let $M=\max(|\alpha|,|\beta|)$ and let $u_n$ be $U_n$ or $V_n$. We exclude the periodic pairs $(\pm1,1)$, for which terms of absolute value one occur infinitely often. Then $M>1$ by the argument in Theorem~\ref{thm:lucas}. Put
\[
(c_u,\sigma_u)=
\begin{cases}
(10.68,-1)&\text{for }U_n,\\
(6,+1)&\text{for }V_n.
\end{cases}
\]
For $n\ge12$, the Gaussian comparison alone implies
\begin{equation}\label{eq:lucas-weight}
\begin{aligned}
 2.34\log|\alpha^n+\sigma_u\beta^n|
 &<2n\log M+114.26\\
 &\qquad+c_u\log\rad(2D)+5.34\log\spart(u_n).
\end{aligned}
\end{equation}
Indeed $E_n\le4M^{2n}$ by the root formulas and $|Q|\le M^2$. In~\eqref{eq:masterU}, primes outside $2D$ contribute to $\Delta_3$ only at order one in $U_n$, each with weight $\frac13\log p$. Primes dividing $2D$ contribute at most $\frac23\log p$ each. In~\eqref{eq:masterV} the bound $\Delta_2(DU_n^2/g)\le\frac12\log\rad(2D)$ holds without any fullness assumption. For $\Delta_3(V_n^2/g)$, odd primes contribute only at order one in $V_n$ and with weight $\frac13\log p$. The prime $2$ can contribute at most $\frac13\log 2$, and only if $g=4$. In that case $\Delta_{12}(4Q^n/g)=0$, whereas for $g=1$ it is at most $\frac56\log2$. Thus the term $0.17\log g$ from clearing the normalization, the possible extra contribution at two and the term $12\Delta_{12}$ together cost at most $\max(5.68,10)\log2=10\log2$. Now $\gz+\log4+10\log2<114.26$, proving~\eqref{eq:lucas-weight}.

\medskip
\noindent\textit{Uniform bounds on the index.}
For $D>0$ label the roots so that $M=|\alpha|$. The difference $|\alpha|-|\beta|$ is $\sqrt D$ for $Q>0$ and $|P|$ for $Q<0$. In either case it is at least one. Consequently
\[
 |\alpha^n+\sigma_u\beta^n|\ge M^n-|\beta|^n
 \ge (M-|\beta|)M^{n-1}\ge M^{n-1}.
\]
Since $\rad(2D)\le 2D\le 8M^2$, a powerful $|u_n|$ at $n\ge12$ satisfies
\[
 (0.34n-2.34-2c_u)\log M<114.26+c_u\log8.
\]
If $M\ge2$, inserting $n=649$ for $U_n$ or $n=580$ for $V_n$ already contradicts this inequality, using $0.69314<\log2<0.69315$. If $M<2$, then $|P|+\sqrt D<4$. For $|P|=2$ the positive integer $D$ is divisible by four, which is impossible here, and $|P|\ge3$ is also impossible. For $|P|=1$ the only positive $D<9$ congruent to $1$ modulo four are $1$ and $5$. Since $Q\ne0$, this leaves $D=5$ and $Q=-1$. Changing $P$ to $-P$ multiplies $U_n,V_n$ by $(-1)^{n-1},(-1)^n$ respectively, by the recurrence. Theorem~\ref{thm:fib} therefore applies. We have proved, under the Gaussian comparison,
\[
 D>0:\qquad
 |U_n|\ \text{powerful}\ \Longrightarrow n\le648,\qquad
 |V_n|\ \text{powerful}\ \Longrightarrow n\le579.
\]
For fixed $n\ge70$ in the first case or $n\ge43$ in the second, the coefficient of $\log M$ is positive. This also bounds both parameters effectively since $|P|\le2M$ and $|Q|\le M^2$.

For $D<0$, assume both comparisons. Here $Q\ge2$, $M=\sqrt Q$ and $\rad(2D)\le8Q$. By Theorem~\ref{thm:lucas} a powerful term at $n\ge11$ satisfies
\[
 (n-c)\log Q<B+c\log8-\log4,\qquad
 (B,c)=
 \begin{cases}
 (2324,136)&\text{for }U_n,\\
 (2371,77)&\text{for }V_n.
 \end{cases}
\]
Using $\log Q\ge\log2$ yields $n\le3894$ and $n\le3726$, respectively. For $n\ge137$ and $n\ge78$, respectively, the same inequality bounds $Q$ and hence $|P|<2\sqrt Q$. These are finite reductions, without an enumeration of all pairs.

\medskip
\noindent\textit{Lucas non-Wieferich primes.}
Under rational $abc$, Riasat~\cite[Theorem~1.1 and Corollary~1.2]{Riasat} obtains simple primitive divisors at a set of indices of density one and, for unrestricted ranks, a lower limit of at least $1$ in the normalization below. We derive a bound using just the Gaussian comparison. For any fixed pair as above, of either discriminant sign, we claim
\begin{equation}\label{eq:lucas-rank}
 \liminf_{X\to\infty}\frac{\log M}{\log X}
 \#\left\{p\le X:\ p\nmid2QD,\quad
 v_p\!\left(U_{p-(D/p)}\right)=1\right\}>\frac12,
\end{equation}
where $p$ runs over primes and $(D/p)$ denotes the Legendre symbol. For Fibonacci numbers this counts primes outside the Wall--Sun--Sun condition.

First, for each fixed $\theta<17/267$ we have
\[
 \log\spart(u_n)>\theta n\log M
\]
for both sequences outside a set of indices of natural density zero. For real roots this holds for all sufficiently large $n$ by~\eqref{eq:lucas-weight} and the bound $M^{n-1}$ above. For nonreal roots put $\zeta=\beta/\alpha$. Then $|\zeta|=1$ and $\zeta$ is not a root of unity, since $\zeta^d=1$ would give $U_d=0$ contrary to Lemma~\ref{lem:squared}\textup{(c)}. For $\epsilon>0$ and either fixed sign, the indices satisfying $|1+\sigma_u\zeta^n|<e^{-\epsilon n}$ have density zero. Indeed for every positive integer $B$ the minimum of $|1-\zeta^j|$ over $1\le j\le B$ is positive. If both $n$ and $n+j$ satisfied the strict inequality, this minimum would be less than $2e^{-\epsilon n}$ by the triangle inequality. Thus eventually any two such indices differ by more than $B$, giving upper density at most $1/(B+1)$. Let $B$ tend to infinity. Off the union of the two exceptional sets the left side of~\eqref{eq:lucas-weight} is at least $2.34n(\log M-\epsilon)$. Choosing $2.34\epsilon<(0.34-5.34\theta)\log M$ proves the assertion.

Take $0.063<\theta<17/267$. Let $m$ be odd with $\lambda(m)<0.063$. Use $U_n$ at $n=m$ to seek rank $m$, and $V_n$ at $n=2^jm$ for $j\ge0$ to seek rank $2n$. For $p\nmid 2QD$ dividing $U_m$, a rank smaller than $m$ implies $p\mid U_{m/\ell}$ for some prime $\ell\mid m$. For $p\nmid 2QD$ dividing $V_n$, the rank divides $2n$ but does not divide $n$, so it is $2^{j+1}d$ with $d\mid m$. If $d<m$, choose a prime $\ell\mid m/d$. The rank divides $2n/\ell$ but does not divide $n/\ell$, so $p\mid V_{n/\ell}$. In both cases the product of the primes of order one to be discarded is at most
\[
 \rad(2QD)\prod_{\ell\mid m}|u_{n/\ell}|
 \ \le\ \rad(2QD)\,m\,M^{n\lambda(m)},
\]
where $\ell$ runs over primes. Indeed $|u_k|\le2M^k$ and the product of the distinct primes of $m$ is at most $m$. For sufficiently large $n$ with the preceding simple-part estimate, the logarithm of this upper bound is strictly smaller than $\theta n\log M$. Thus a prime of the required rank remains. For $V_n$ it divides $U_{2n}=U_nV_n$ exactly once, since it does not divide $U_n$. In either case its rank divides $p-(D/p)$ and this latter integer is prime to $p$. Lemma~\ref{lem:rep}\textup{(a)} therefore gives the order one in~\eqref{eq:lucas-rank}.

Finally take $Y=\log(X/2)/\log M$ so that $n\le Y$ gives $p\le X$. By~\eqref{eq:odd-density} the odd $m$ above have lower density greater than $0.167$. For each fixed $j$, omitting $m$ for which $2^jm$ belongs to a set of density zero still removes only $o(Y)$ indices up to $Y$. Count $m\le Y$ for $U$ and $m\le Y/2^j$ for $V$ with $0\le j\le J$, for any fixed $J$. All ranks are distinct by their odd parts and powers of two. The lower limit in~\eqref{eq:lucas-rank} is at least $0.167(1+\sum_{j=0}^J2^{-j})$. Letting $J\to\infty$ gives $0.501>1/2$.

Keeping only ranks $2^{j+1}m$ with $j\ge k-1$ for fixed $k\ge1$ imposes $p\equiv(D/p)\pmod{2^k}$. The normalized lower limit with this restriction is at least $0.167\cdot2^{2-k}>1/(3\cdot2^{k-1})$.

\subsection{Pell numbers}

For $(P,Q)=(2,-1)$ one has $D=8$, $U_n=P_n$ and $V_n=2R_n$, so that $g=4$ and the triple of Lemma~\ref{lem:squared}\textup{(d)} is $R_n^2-2P_n^2=(-1)^n$. Cohn~\cite{Cohn-Pell} recalls Ljunggren's determination of the squares $0,1,169$ and treats the exponents greater than two.

\begin{proposition}\label{prop:pell}
Assume the Gaussian comparison of Hypothesis~\ref{hyp:T}. For $n\ge1$ the Pell number $P_n$ is powerful only for $n=1$ and $n=7$, where $P_7=13^2$.
\end{proposition}

\begin{proof}
Let $P_n$ be powerful, $n\ge2$, and take $(\fu,\fv,\fw)=(R_n^2,-2P_n^2,(-1)^n)$, a primitive triple with $\Delta_2(\fu)=\Delta_{12}(\fw)=0$. An odd prime dividing $\fv$ has order $2v_p(P_n)\ge4$, and $v_2(\fv)$ equals $1$ when $P_n$ is odd and is at least $5$ when $P_n$ is even. Hence $\Delta_3(\fv)\le\frac23\log2$. Since $R_n\ge R_2=3$, we have $2P_n^2\ge R_n^2-1\ge\frac12R_n^2$. Thus $|\fv|\ge e^H/2$ and the second inequality of \textup{(T4)} gives $0.17\,H\le106.75+10.68\log2<114.16$. By Lemma~\ref{lem:squared}\textup{(a)}, $\max(R_n^2,2P_n^2)=\bigl((1+\sqrt2)^{2n}+(1+\sqrt2)^{-2n}+2\bigr)/4$, so $H>2n\log(1+\sqrt2)-\log4$ with $2\log(1+\sqrt2)>1.76274$, and therefore $n\le 381$. For every $2\le n\le 381$ with $n\ne 7$, the file \texttt{pell.csv} supplies a prime of order one in $P_n$. Direct recurrence gives $P_1=1$ and $P_7=169=13^2$.
\end{proof}

The list in the supplement covers every $2\le n\le 819$ other than $7$, $709$ and $787$; the numbers $P_{709}$ and $P_{787}$, of $271$ and $301$ digits, are composite. Each fails the Fermat test to base $2$ and the list gives no witness for either. They lie beyond the bound $n\le 381$ and play no role.

\subsection{Half-companion Pell numbers}

In the same triple the roles of the two squares can be exchanged. The term $2P_n^2$ then occupies the first position, where only the prime $2$ can be charged.

\begin{proposition}\label{prop:pellR}
Assume the Gaussian comparison of Hypothesis~\ref{hyp:T}. If $n\ge2$ and $R_n$ is powerful, then $n\le 367$.
\end{proposition}

\begin{proof}
Take $(\fu,\fv,\fw)=(-2P_n^2,R_n^2,(-1)^n)$. Then $\Delta_3(\fv)=0$, because the square of a powerful number is $4$-full, and $\Delta_{12}(\fw)=0$. Every odd prime has even order in $\fu$, and $v_2(\fu)=1+2v_2(P_n)$; so $\Delta_2(\fu)=\frac12\log 2$ if $P_n$ is odd and $\Delta_2(\fu)=0$ if $P_n$ is even. The recurrence shows that $P_n$ is even exactly when $n$ is even. The height satisfies $H\le\log(R_n^2+1)$, and \textup{(T4)} gives
\[
0.34\log R_n\le\gz+12\,\Delta_2(\fu)+\log(1+R_n^{-2}) .
\]
Since $R_n\ge R_2=3$, the last term is less than $0.106$. For odd $n$ this gives $0.34\log R_n<105.936+4.159+0.106$, so $\log R_n<324.13$; for even $n$ it gives $\log R_n<311.89$. By Lemma~\ref{lem:squared}\textup{(a)}, $2R_n=(1+\sqrt2)^n+(1-\sqrt2)^n>(1+\sqrt2)^n-1$, and $\log(1+\sqrt2)>0.88137$. Let $n\ge 8$, which is no restriction for the assertion; then $(1+\sqrt2)^n>1000$. Dividing the preceding inequality for $2R_n$ by $(1+\sqrt2)^n$ gives a lower bound of $1-1/1000$ for the ratio. Since $-\log(1-1/1000)<0.002$, we get $n\log(1+\sqrt2)<\log R_n+\log 2+0.002$. Hence $n\log(1+\sqrt2)<324.83$ and $n\le368$ for odd $n$, that is, $n\le367$; and $n\log(1+\sqrt2)<312.59$ and $n\le 354$ for even $n$.
\end{proof}

\subsection{Repunits in the bases \texorpdfstring{$a$ and $-a$}{a and -a}}

For $b=1$ the Lucas pair $(a+1,a)$ has $U_n=\rho_n(a)$, and the pair $(a-1,-a)$, with roots $a$ and $-1$, has $U_n=\rho'_n(a)$. In both cases $DU_n^2$ is the square of $a^n-1$ or of $a^n+1$, and the inequality of Proposition~\ref{prop:high}\textup{(a)} applies; what changes is the term $\Delta_3$, to which the primes of $a-1$ or $a+1$ now contribute. For a positive integer $m$ put
\[
\kappa(m)=\frac13\sum_{p\ne 2,\ v_p(m)=1}\log p+\frac13\log 2\cdot[\,v_2(m)=2\,].
\]

\begin{proposition}\label{prop:rep}
Assume the Gaussian comparison of Hypothesis~\ref{hyp:T}. Let $a\ge2$ and $n\ge12$ be integers, and let $g=4$ if $a$ is odd and $g=1$ if $a$ is even.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\rho_n(a)$ is powerful, then $\Lambda_-(a,1,n)\le\gz+0.17\log g+16.02\,\kappa(a-1)$.
\item If $\rho'_n(a)$ is powerful, then $\Lambda_\mp(a,1,n)\le\gz+0.17\log g+16.02\,\kappa(a+1)$, with the sign $-$ for even $n$ and the sign $+$ for odd $n$.
\item For $2\le a\le 12$ the inequality of \textup{(a)} fails for $n>n_a$ and that of \textup{(b)} fails for $n>n'_a$, where
\[
\begin{array}{r|rrrrrrrrrrr}
a&2&3&4&5&6&7&8&9&10&11&12\\\hline
n_a&449&284&237&200&188&169&164&142&135&140&140\\
n'_a&474&294&242&204&190&160&149&153&151&141&141
\end{array}
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $T=a^n-1=(a-1)\rho_n(a)$. By Proposition~\ref{prop:high}\textup{(a)} with $b=1$ it suffices to show that $\Delta_3(T^2/g)\le \kappa(a-1)$ when $\rho_n(a)$ is powerful. By~\eqref{eq:delta3T} the primes that contribute to $\Delta_3(T^2/g)$ are the odd primes of order one in $T$, and the prime $2$ if $v_2(T)=2$. Let $p$ be an odd prime with $v_p(T)=1$. If $p\nmid a-1$, then $v_p(\rho_n(a))=1$, which is excluded. So $p\mid a-1$, and Lemma~\ref{lem:lte}\textup{(a)} gives $1=v_p(T)=v_p(a-1)+v_p(n)$; hence $v_p(a-1)=1$, and $p$ is counted in $\kappa(a-1)$. If $v_2(T)=2$, then $a$ is odd and, by Lemma~\ref{lem:lte}\textup{(c)}, $n$ is odd and $v_2(a-1)=v_2(T)=2$, so the prime $2$ is counted in $\kappa(a-1)$.

(b) Let $T=a^n-(-1)^n=(a+1)\rho'_n(a)$, which is $T_-$ for even $n$ and $T_+$ for odd $n$, both with $b=1$. As in~(a) it suffices to show that $\Delta_3(T^2/g)\le \kappa(a+1)$. Let $p$ be an odd prime with $v_p(T)=1$. If $p\nmid a+1$, then $v_p(\rho'_n(a))=1$, which is excluded. So $p\mid a+1$; then $a\equiv-1\pmod p$ has multiplicative order $2$, and Lemma~\ref{lem:lte} gives $v_p(T)=v_p(a^2-1)+v_p(n/2)=v_p(a+1)+v_p(n)$ for even $n$ by part~\textup{(a)}, and $v_p(T)=v_p(a+1)+v_p(n)$ for odd $n$ by part~\textup{(b)}. Hence $v_p(a+1)=1$. If $v_2(T)=2$, then $a$ is odd, $n$ is odd by Lemma~\ref{lem:lte}\textup{(c)}, and $v_2(a+1)=v_2(a^n+1)=2$.

(c) In both cases $\Lambda_-(a,1,n)\le\Lambda_+(a,1,n)$, so it suffices to bound the former from below, without fixing the parity of $n$. For $t=a^{-n}\le 2^{-12}$ we have
\[
 2.34\log(1-t)-2\log(1+t)\ge-\frac{2.34t}{1-t}-2t>-0.002 .
\]
Write $k$ for the indicated cutoff in the table and $B$ for the corresponding right-hand side of~\textup{(a)} or~\textup{(b)}. For each of the $22$ entries,
\[
 0.34(k+1)\log a-B>0.005.
\]
Here is an exact check of the margins, implemented in \texttt{lucas\_review.py}. For each integer $1\le d\le13$ required in $B$ and on the left, use $z=(d-1)/(d+1)$ and
\[
 0\le\log d-2\sum_{i=0}^{127}\frac{z^{2i+1}}{2i+1}
 \le \frac{2z^{257}}{257(1-z^2)} .
\]
This follows by integrating the geometric series for $2/(1-z^2)$ and bounding the tail. Use the lower endpoint for $\log a$ and upper endpoints for the logarithms in $B$. The smallest margin occurs for $a=4$ in~\textup{(b)}, with $k=242$, $B=\gz+5.34\log5$ and margin between $0.0057$ and $0.0058$. Therefore for $n\ge k+1$ the lower bound $0.34n\log a-0.002$ exceeds $B$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:more}]\phantomsection\label{proof:more}
(a) The statement on $P_n$ is Proposition~\ref{prop:pell}. For $R_n$, Proposition~\ref{prop:pellR} leaves $2\le n\le367$, and for each of these indices \texttt{pell\_half\_companion.csv} contains a prime of order one in $R_n$. Also $R_0=R_1=1$. Since $R_n^2-2P_n^2=\pm1$, the integers $P_n$ and $R_n$ are coprime, so their product is powerful only if both are, that is, only for $n=1$.

(b) and (c). For $a=2$, $\rho_n(2)=2^n-1$ and part~(b) is contained in Theorem~\ref{thm:two}. For the other cases and $n\ge12$, by Proposition~\ref{prop:rep} a powerful $\rho_n(a)$ has $n\le n_a$ and a powerful $\rho'_n(a)$ has $n\le n'_a$. Since the smallest cutoff is $135$, this also includes the range $2\le n<12$. For every $3\le a\le12$ and $1\le n\le n_a$, and for every $2\le a\le 12$ and $1\le n\le n'_a$, the supplement contains either a prime of order one in $\rho_n(a)$, respectively $\rho'_n(a)$, or an explicit exception in \texttt{MANIFEST.csv}. At $n\ge2$ these exceptions are precisely those in the theorem. Their values follow from $\rho_2(a)=a+1$, $\rho'_2(a)=a-1$, $\rho_5(3)=(243-1)/2=121$ and $\rho_4(7)=(2401-1)/6=400$. The divisibility and coverage checks are described in Section~\ref{sec:finite}.
\end{proof}

\subsection{Simple primitive divisors and cyclotomic factors}\label{sec:rank-weights}

Use the pair of Theorem~\ref{thm:rank-G}, with roots ordered by
$|\alpha|\ge|\beta|$, and put $\Lambda=\log M$.
Here $M\ge\sqrt2$. Indeed $|Q|\ge2$ suffices, and for $|Q|=1$
the nonperiodic pairs have real roots with
$|\alpha|-|\beta|\ge1$ and $|\alpha\beta|=1$.
For a prime $p\nmid2QD$ the two roots in $\mathbb F_{p^2}$ are
distinct and nonzero. The root formula for $U_j$ shows that
$k_U(p)$ is the multiplicative order of their ratio. The
$p$th power map fixes the two roots or interchanges them according
as $(D/p)=1$ or $-1$. Consequently
\[
 k_U(p)\mid p-(D/p),\qquad
 v_p(U_{k_U(p)})=v_p(U_{p-(D/p)})
\]
by Lemma~\ref{lem:rep}\textup{(a)}, since $p\nmid p-(D/p)$.
Also $p\mid V_j$ exactly when $k_U(p)\mid2j$ and $k_U(p)\nmid j$,
since the ratio to the $j$th power must be $-1$.
For either $u_j=U_j$ or $u_j=V_j$ define
\[
 \mathcal S(u_j)=\prod_{\substack{p\nmid2QD\\v_p(u_j)=1}}p .
\]
Every prime in this product is simple at its rank. For $V_j$ use
$U_{2j}=U_jV_j$ and $p\nmid U_j$, and in both cases apply
Lemma~\ref{lem:rep}\textup{(a)}.

\begin{lemma}[Simple divisors away from the discriminant]\label{lem:rank-depth}
Assume the Gaussian comparison. For $u_n=U_n,V_n$ let respectively
$(\sigma_u,c_u^*)=(-1,7.2534),(1,6)$. For $n\ge12$,
\begin{equation}\label{eq:rank-depth}
\begin{aligned}
 2.5068\log|\alpha^n+\sigma_u\beta^n|
 &\le 2n\Lambda+106+c_u^*\log\rad(D)\\
 &\qquad+5.5068\log\mathcal S(u_n).
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
In the proof of Proposition~\ref{prop:depth} take $\kappa=1.2534$.
We give the two local adjustments needed when $\fv$ need not be a
square. Write $m_p=v_p(\fv)$ and let $\mathcal C_3(Z)$ be the part
of $\mathcal C(Z)$ at depth exactly three. At such contacts use the
integral estimate with $j=3$, keeping $j=4$ at every larger depth.
The weights, flags and stability test are unchanged. Thus on the
left of the estimate for a mark use
\[
 \frac{\kappa}{6}\mathcal C(Z)
 -\frac{\kappa-1.17}{6}\mathcal C_3(Z).
\]
This smaller left side also works in the unstable case. The dyadic
depth, when retained, is at least nine. Each odd prime with $m_p=3$
therefore costs an additional $3(\kappa-1.17)\log p$ on averaging
over the marks and multiplying by $24$, since six marks have this
depth at each place above $p$.

Secondly, at $p\ge5$ with $m_p=1,2$ retain the exact omitted depth
$m_p$ in $4\overline{\mathcal C(Z)}$ before passing to
\eqref{eq:localGwild}. The loss at zero weight is still
$9(1-m_p/3)\log p$ after averaging. Hence the whole coefficient
of $\log p$ on the right from the middle term at $p\ge5$ is at most
\[
 \begin{cases}
 9(1-m_p/3)+\kappa m_p & (m_p=1,2),\\
 3(\kappa-1.17)&(m_p=3),\\
 0&(m_p=0\text{ or }m_p\ge4).
 \end{cases}
\]
The first line gives $7.2534$ and $5.5068$, respectively.

Use the triple of Lemma~\ref{lem:squared} with
$\fw=4Q^n/g$ and $(\fu,\fv)=(V_n^2/g,-DU_n^2/g)$ for $U_n$,
reversing the first two terms for $V_n$.
At $p\ge5$ the last term costs zero since $n\ge12$. An odd
prime dividing $Q$ divides neither $U_n$ nor $V_n$ by the recurrence.
Outside $2QD$ a prime $p\ge5$ costs only at order one in $u_n$,
with coefficient $5.5068$. For $U_n$ the first term is a square,
and the middle term at $p\ge5$ dividing $D$ costs at most
$7.2534\log p$. For $V_n$ those primes cannot divide the middle
term since $V_n^2\equiv4Q^n\pmod p$, and the first term costs at
most $6\log p$. At three the possible extra charge for $m_3=3$
occurs only for $U_n$ with $3\mid D$ and fits in
$c_u^*\log\rad(D)$.
Finally $E_n\le4M^{2n}$ and $g\le4$. The remaining costs,
including $\log4+(\kappa-1)\log g$, are at most
\[
 88+\kappa(15\log2+2\log3+\log4)<106 .
\]
This proves~\eqref{eq:rank-depth}.
\end{proof}

For $n\ge12$ put
\[
 B(n)=
 \begin{cases}
 \Lambda & (D>0),\\
 3800(\log(2n))^2\Lambda+\log2 & (D<0).
 \end{cases}
\]
Then $\log|\alpha^n\pm\beta^n|\ge n\Lambda-B(n)$.
For real roots this follows from $M-|\beta|\ge1$.
For nonreal roots set $\xi=\beta/\alpha$. This is a nonreal number
of modulus one, since $P\ne0$, and it is not a root of unity by
Lemma~\ref{lem:squared}\textup{(c)}. Its primitive quadratic
polynomial is $Q T^2-(P^2-2Q)T+Q$, because $\gcd(P,Q)=1$.
Both conjugates have modulus one, so its absolute logarithmic height
is $(\log Q)/2=\Lambda$. By~\cite[Lemma~3(ii)]{Voutier-II},
for $j\ge2$,
\[
 \log|1-\xi^j|\ge-81.97(2\log6)^3\Lambda(\log j)^2
 \ge-3800\Lambda(\log j)^2.
\]
For the plus sign use $|1+\xi^n|=|1-\xi^{2n}|/|1-\xi^n|$
and $|1-\xi^n|\le2$.

\begin{corollary}\label{cor:rank-bound}
Under the Gaussian comparison, if $D>0$ then a powerful $|U_n|$
has $n\le363$, and a powerful $|V_n|$ has $n\le354$. For a fixed
$n\ge34$ or $n\ge29$, respectively, the real pairs with a powerful
term have effectively bounded parameters. For $D<0$ the Gaussian
comparison alone gives $n<5\,000\,000$ for either sequence.
\end{corollary}
\begin{proof}
We may take $n\ge12$. Use $\mathcal S(u_n)=1$ and
$|D|\le4M^2$ in Lemma~\ref{lem:rank-depth}. For $D>0$,
\[
 (0.5068n-2.5068-2c_u^*)\Lambda\le106+c_u^*\log4.
\]
The coefficient is positive at the indicated fixed indices
and thereafter, giving bounds for $|P|\le2M$ and $|Q|\le M^2$.
For $M\ge2$, inserting $n=364,355$, respectively, contradicts
the inequality. For $M<2$ the reduction in
Section~\ref{sec:uniform-Lucas} leaves the Fibonacci pair up to sign,
covered by Theorem~\ref{thm:fib}.
For $D<0$ use $\Lambda\ge(\log2)/2$ to get
\[
 0.5068n\le2.5068\bigl(3800(\log(2n))^2+2\bigr)
          +2c_u^*+\frac{2(106+c_u^*\log4)}{\log2}.
\]
At $n=5\,000\,000$ the right side is below $2\,476\,000$, and its
ratio to $n$ decreases thereafter by differentiation.
\end{proof}

Write $\Phi_d(X,Y)$ for the homogeneous cyclotomic polynomial of
degree $\varphi(d)$. Let $\omega(d)$ count the distinct prime
divisors of $d$, and $\tau(d)$ its positive divisors.

\begin{lemma}[Cost of excluding ranks]\label{lem:rank-cyclo}
For $d>1$ the number $C_d=|\Phi_d(\alpha,\beta)|$ is a positive
integer, divisible by every prime $p\nmid2QD$ of rank $d$, and
\begin{equation}\label{eq:rank-cyclo}
 \log C_d\le\varphi(d)\Lambda+1+2^{\omega(d)}\log(d+1).
\end{equation}
For $N=2^t m$ with $m$ odd, put $n=\varphi(2^t)m$. Take $u_n=U_n$
if $t=0$ and $u_n=V_n$ if $t\ge1$. Let
$\mathcal R$ be any subset of $\{2^t d:d\mid m\}$ omitting $1$.
Then the sum of $\log p$ for primes in $\mathcal S(u_n)$ with
$k_U(p)\in\mathcal R$ is at least
\begin{equation}\label{eq:rank-select}
 \log\mathcal S(u_n)
 -\Bigl(n-\sum_{r\in\mathcal R}\varphi(r)\Bigr)\Lambda
 -\mathcal E(N),
 \qquad
 \mathcal E(N)=\tau(N)\bigl(1+2^{\omega(N)}\log(N+1)\bigr).
\end{equation}
\end{lemma}
\begin{proof}
For $d>1$ symmetry gives integrality and nondegeneracy gives
nonvanishing. Since $|U_d|=\prod_{e\mid d,\ e>1}C_e$, a prime
of rank $d$ divides $C_d$, as $C_e\mid |U_e|$.
On the circle $|z|=1+1/d$ write
\[
 \Phi_d(z,1)=z^{\varphi(d)}
      \prod_{e\mid d}(1-z^{-e})^{\mu(d/e)}
\]
with the M\"obius function $\mu$. The first factor has logarithmic
modulus at most one. The remaining factors before exponentiation
have modulus between $1/(d+1)$ and $2$, and only $2^{\omega(d)}$
exponents are nonzero. Apply the maximum modulus principle at
$z=\beta/\alpha$ and use symmetry to obtain~\eqref{eq:rank-cyclo}.

For $t=0$ every rank in question divides $m$. For $t\ge1$ it
divides $2n$ but does not divide $n$, so it is $2^t d$ with $d\mid m$.
The sum of $\varphi(2^t d)$ over these $d$ equals $\varphi(2^t)m=n$.
Bound the product at each excluded rank $r>1$ by $C_r$ and sum
\eqref{eq:rank-cyclo}. A possible rank $1$ has no primes since
$U_1=1$, so including its totient among the costs is harmless.
\end{proof}

Write $\theta=0.5068/5.5068>0.092$. By~\eqref{eq:rank-depth}
and~\eqref{eq:rank-select} the logarithmic sum at the selected
ranks is at least
\begin{equation}\label{eq:rank-balance}
 \Bigl(\sum_{r\in\mathcal R}\varphi(r)-(1-\theta)n\Bigr)\Lambda
 -\frac{106+c_u^*\log(4M^2)+2.5068B(n)}{5.5068}
 -\mathcal E(N)
\end{equation}
under the Gaussian comparison when $n\ge12$. The subtracted errors
are $o(n\Lambda)$ uniformly in the pair, since $N\le2n$,
$\Lambda\ge(\log2)/2$, $2^{\omega(N)}\le\tau(N)$ and
$\tau(N)=O_\epsilon(N^\epsilon)$ for every $\epsilon>0$.
Indeed $j+1\le 2^j\le q^{\epsilon j}$ for primes
$q\ge2^{1/\epsilon}$, and for each smaller prime
$\sup_{j\ge0}(j+1)/q^{\epsilon j}<\infty$.
In particular if
\begin{equation}\label{eq:rank-share}
 \sum_{r\in\mathcal R}\varphi(r)\ge0.908n
\end{equation}
the sum in question is at least $(\theta-0.092)n\Lambda/2$
for all sufficiently large $N$.

\subsection{Counting primes with prescribed ranks}\label{sec:rank-prog}

For $a\ge0$ put
\[
 W_a=\sum_{t\ge a}\frac1{\varphi(2^t)}
 =\begin{cases}3&(a=0),\\ 2^{2-a}&(a\ge1).\end{cases}
\]
We use $\lambda,\delta_z,s_z$ from Theorem~\ref{thm:wief} and
Lemma~\ref{lem:count}. Call a positive integer $z$-rough if all
its prime divisors exceed $z$.

\begin{lemma}\label{lem:rank-rough}
Let $z\ge2$, let all primes dividing $H$ be at most $z$, and
let $c\bmod H$ be a unit class, allowing $H=1$.
For $u>0$ the lower density among all positive integers of
$z$-rough $m\equiv c\pmod H$ with $\lambda(m)<u$ is at least
\[
 \frac{\delta_z}{\varphi(H)}\max(0,1-s_z/u).
\]
\end{lemma}
\begin{proof}
By inclusion and exclusion over primes at most $z$ not dividing $H$,
the count of rough integers in this class up to $Y$ is
$\delta_zY/\varphi(H)+O_z(1)$, uniformly in the unit class.
A prime $q>z$ dividing such an integer leaves, on division,
a rough integer in the class $cq^{-1}\bmod H$ up to $Y/q$.
Consequently the sum of $\lambda(m)$ over the original rough
integers is at most
$\delta_zYs_z/\varphi(H)+O_z(1+\log Y)$. Divide by $u$
to bound the count to discard.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rank-G}]\phantomsection\label{proof:rank-G}
Taking $\mathcal R=\{N\}$ in~\eqref{eq:rank-share} proves
part~\textup{(a)}, since $\varphi(N)/n=\varphi(m)/m$.

\emph{Counting rule.}
Fix $t\ge0$, an odd integer $K$ with prime divisors at most $z$
and a nonempty set $\mathcal D$ of divisors of $K$.
For $z$-rough $m>1$ take
\[
 N=2^t K m,\qquad n=\varphi(2^t)Km,\qquad
 \mathcal R=\{2^t d m:d\in\mathcal D\}.
\]
The share on the left of~\eqref{eq:rank-share}, divided by $n$, is
\begin{equation}\label{eq:rank-fraction}
 \frac{\varphi(m)}m\frac1K\sum_{d\in\mathcal D}\varphi(d)
 \ \ge\ (1-\lambda(m))\frac1K\sum_{d\in\mathcal D}\varphi(d).
\end{equation}
Here $\prod_{q\mid m}(1-1/q)\ge1-\sum_{q\mid m}1/q$.
Suppose a set of such $m$ has lower density at least $\rho$,
satisfies~\eqref{eq:rank-share} and gives only ranks in the
required class. Each sufficiently large $m$ thus gives a prime
of one of these ranks. Its logarithm is at most
$\varphi(2^t)\varphi(K)m\Lambda+o(m)$ by~\eqref{eq:rank-cyclo},
since $\varphi(d)\le\varphi(K)$ for $d\mid K$.
Distinct $m$ give disjoint ranks by unique factorization.
Counting up to $(1-\epsilon)\log X/(\varphi(2^t)\varphi(K)\Lambda)$
and then letting $\epsilon\downarrow0$ gives a contribution of at least
\begin{equation}\label{eq:rank-contrib}
 \frac{\rho}{\varphi(2^t)\varphi(K)}
\end{equation}
to $L_{h,b}$. Contributions from disjoint rank sets can be summed.
For infinitely many sets first take finite subsums and then their
supremum. This avoids any assumption of uniformity in $K,t,z$.

\emph{Multiples of any modulus.}
Write $h=2^a\prod_{i=1}^s q_i^{e_i}$ with distinct odd primes $q_i$.
Take $z=\max(\{89\}\cup\{q_i:1\le i\le s\})$. Choose $b_i\ge1$
least with $q_i^{b_i}\ge40s$ and set
\[
 K=\prod_i q_i^{e_i-1+b_i},\qquad
 \mathcal D=\{d:d\mid K,\ h/2^a\mid d\}.
\]
For $s=0$ use $K=1$ and $\mathcal D=\{1\}$.
By $\sum_{j=0}^l\varphi(q^j)=q^l$ one obtains
\[
 \frac1K\sum_{d\in\mathcal D}\varphi(d)
 =\prod_i(1-q_i^{-b_i})\ge 1-1/40 .
\]
For each $t\ge a$ all selected ranks are multiples of $h$. Take
$\lambda(m)<0.05$, so the share in~\eqref{eq:rank-fraction}
exceeds $0.95\cdot0.975>0.908$. Since $s_z\le s_{89}<0.00193$,
Lemmas~\ref{lem:count} and~\ref{lem:rank-rough} and the disjoint
dyadic parts in~\eqref{eq:rank-contrib} give
\begin{equation}\label{eq:rank-modulus}
 L_{h,0}>0.96\,\delta_z\, W_a/\varphi(K).
\end{equation}

\emph{Other rank classes.}
Put $g=\gcd(b,h)$, let $G$ be its odd part, and assume
$f=\varphi(G)/G\ge0.908$. Set $H=h/g$ and take $t=v_2(g)$.
Then $2^tG=g$, so $g m\equiv b\pmod h$ holds precisely for
$m\equiv b/g\pmod H$, a unit class.
To include the endpoint $f=0.908$, use the sharper share
$1-\theta<0.908$ in~\eqref{eq:rank-balance}. Put
\[
 u=\frac{1-(1-\theta)/f}{2}>0
\]
and take $z$ at least two and all the prime divisors of $h$,
large enough that $s_z<u/2$. For instance $z>2/u$ suffices
for the latter when $z$ is an integer, by the integral bound for
$\sum_{j>z}j^{-2}$. Take $K=G$, $\mathcal D=\{G\}$ and
$\lambda(m)<u$. The share is at least
$(1-u)f=(f+1-\theta)/2$, uniformly above $1-\theta$.
Thus the same counting rule applies and gives
\begin{equation}\label{eq:rank-class}
 L_{h,b}>\frac{\delta_z}{2\varphi(H)\varphi(g)} .
\end{equation}

\emph{The unrestricted count.}
Take $z=293$. Let $S$ range over the sets of at most three odd
primes at most $z$. For each $q\in S$ choose a positive width
$b_q$ from the following lists, making one choice of the vector of
widths for each set $S$.
\[
 \begin{array}{c|cccc}
 q & 3 & 5,7 & 11,13,17 & q\ge19\\ \hline
 b_q & 3,4 & 2,3 & 1,2 & 1
 \end{array}
\]
For all integers $j_q\ge1$ form
\[
 K=\prod_{q\in S} q^{j_q b_q},\qquad
 \mathcal D=\{d\mid K:(j_q-1)b_q<v_q(d)\le j_q b_q
                         \text{ for each }q\in S\}.
\]
The ranks are disjoint as $t,S,(j_q),m$ vary. Their dyadic
valuation determines $t$, their odd prime divisors at most $z$
determine $S$, the displayed intervals then determine each $j_q$,
and the remaining factor is $m$. Again
\[
 C:=\frac1K\sum_{d\in\mathcal D}\varphi(d)
 =\prod_{q\in S}(1-q^{-b_q}).
\]
Discard choices with $C\le0.908$. Otherwise use
$u=1-0.908/C$ and take $\lambda(m)<u$ in~\eqref{eq:rank-fraction}.
For each $q\in S$ we have
\[
 \sum_{j\ge1}\frac1{\varphi(q^{j b_q})}
 =\frac{q}{(q-1)(q^{b_q}-1)}.
\]
Summing~\eqref{eq:rank-contrib} over $t\ge0$ and all $j_q$ and
choosing the best vector for each $S$ gives
\begin{equation}\label{eq:rank-sieve}
 L_{1,0}\ge3\delta_{293}\sum_S
 \max_{(b_q)}
 \left[
 \left(1-\frac{0.000494}{u}\right)_+
 \prod_{q\in S}\frac{q}{(q-1)(q^{b_q}-1)}
 \right],
\end{equation}
where $x_+=\max(0,x)$ and the empty maximum is zero. For
$S=\varnothing$ take $K=C=1$ and $\mathcal D=\{1\}$.

Here are details of the finite calculation in
\texttt{check\_ranks.py}. Put $T=10^{12}$ and $A=500000$.
For $z=89,293$ the upper bounds
\[
 Ts_z\le T/A+\sum_{z<q\le A}\lceil T/q^2\rceil
\]
sum over primes and use the integral bound on the remaining
integers. Their right sides are $1926791991$ and $492770548$,
respectively. In particular $s_{293}<0.000494$.
In~\eqref{eq:rank-sieve}, multiply each contribution including
$3\delta_{293}$ by $T$ and round down before summing. For
$|S|=0,1,2,3$ the respective integer subtotals are
\[
 290805717861,\quad287274447907,\quad103421396611,\quad20552106329 .
\]
Their sum divided by $T$ is $0.702053668708$. This proves the
claim. Keeping only $t\ge a$ also gives
$L_{2^a,0}>0.702\,W_a/3$.
\end{proof}

\begin{corollary}\label{cor:rank-prog}
Under the Gaussian comparison, for each $h\ge1$ the lower bound
\eqref{eq:rank-modulus} applies to the normalized count of primes
$p\le X$ with $p\nmid2QD$, $v_p(U_{p-(D/p)})=1$ and
$p\equiv(D/p)\pmod h$. In particular, for coprime $a>b\ge1$
it applies with $M=a$ to primes $p\equiv1\pmod h$ outside $2ab(a-b)$
with $a^{p-1}\not\equiv b^{p-1}\pmod{p^2}$.
For the Fibonacci sequence, taking $5h$ in place of $h$ gives
primes $p\equiv1\pmod{5h}$ with $p^2\nmid F_{p-1}$.
\end{corollary}
\begin{proof}
Use $h\mid k_U(p)\mid p-(D/p)$. For the rational ratio
take $(P,Q)=(a+b,ab)$, giving $D=(a-b)^2$ and
$(a-b)U_{p-1}=a^{p-1}-b^{p-1}$.
For Fibonacci, $p\equiv(5/p)\pmod{5h}$ forces
$p\equiv\pm1\pmod5$ and hence $(5/p)=(p/5)=1$
by quadratic reciprocity.
\end{proof}

\subsection{The cyclotomic cutoff under rational \texorpdfstring{$abc$}{abc}}\label{sec:rank-abc}

\begin{proof}[Proof of Theorem~\ref{thm:rank-abc}]\phantomsection\label{proof:rank-abc}
We first give the simple-divisor estimate needed here, following
the rational identity method in~\cite{Riasat}. This also makes clear
which part of the argument uses $abc$. Throughout this proof the
pair is fixed. The rational $abc$ hypothesis says that for each
$\epsilon>0$ a primitive triple of nonzero integers $A+B=C$ satisfies
$\max(|A|,|B|,|C|)\ll_\epsilon\rad(ABC)^{1+\epsilon}$, by rearranging
the signs in the positive-integer version. In the triple of
Lemma~\ref{lem:squared} the maximum is at least $M^{2r}/4$
by the lower bounds for $E_r$ in Theorem~\ref{thm:lucas}.
The radical is bounded by
$\rad(2QD)\,|V_r|\rad(U_r)\le 2\rad(2QD)M^r\rad(U_r)$.
Consequently
\[
 \log\rad(U_r)\ge\left(\frac2{1+\epsilon}-1\right)r\Lambda
                   -O_{\epsilon,P,Q}(1).
\]
Prime by prime, $\rad(U_r)^2\le|U_r|\rad(2QD)\mathcal S(U_r)$.
Since $|U_r|\le2M^r$, letting $\epsilon$ tend to zero after
$r\to\infty$ gives $\log\mathcal S(U_r)\ge r\Lambda-o(r)$.

In $U_r$ all primes of rank $d$ have $d\mid r$. By the proof of
Lemma~\ref{lem:rank-cyclo} the logarithmic cost at all proper ranks
is at most $(r-\varphi(r))\Lambda+\mathcal E(r)$.
Thus
\begin{equation}\label{eq:rank-abc-mass}
 \sum_{\substack{p\nmid2QD,\ k_U(p)=r\\ v_p(U_r)=1}}\log p
 \ge\varphi(r)\Lambda-o(r).
\end{equation}
This suffices for every fixed $\eta>0$ and all sufficiently large
$r$ with $\varphi(r)/r\ge\eta$. The number of indices $r\le Y$
failing the ratio condition is at most $\eta C_0Y$, since
\[
 \sum_{r\le Y}\frac r{\varphi(r)}
 =\sum_{r\le Y}\sum_{d\mid r}\frac{\mu^2(d)}{\varphi(d)}
 \le Y\prod_q\left(1+\frac1{q(q-1)}\right)=C_0Y .
\]
The product converges by comparison with $\sum_{j\ge2}1/(j(j-1))$.

Fix $z\ge2$ and take $J=\operatorname{lcm}(h,\prod_{q\le z}q)$.
For each class $c\bmod J$ with $c\equiv b\pmod h$ put
$f_c=\prod_{q\le z,\ q\mid c}(1-1/q)$. For $r$ in this class,
$\varphi(r)\le r f_c$. Each prime in~\eqref{eq:rank-abc-mass}
satisfies $\log p\le r f_c\Lambda+o(r)$ by~\eqref{eq:rank-cyclo}.
For $0<\epsilon<1$ count in this class up to
\[
 Y_c=\frac{(1-\epsilon)\log X}{f_c\Lambda}.
\]
All sufficiently large ranks up to $Y_c$ satisfying the ratio
condition contribute distinct primes at most $X$. There are at least
$Y_c/J-\eta C_0Y_c-O_{\eta,z,h,P,Q,\epsilon}(1)$ such ranks.
First let $X\to\infty$, then $\eta,\epsilon\downarrow0$ for fixed $z$.
Summing the finitely many classes yields
\[
 L_{h,b}\ge\frac1J\sum_{\substack{c\bmod J\\ c\equiv b\bmod h}}\frac1{f_c}
 =\frac1h
  \prod_{\substack{q\le z\\q\mid\gcd(b,h)}}\frac q{q-1}
  \prod_{\substack{q\le z\\q\nmid h}}\left(1+\frac1{q(q-1)}\right).
\]
Indeed divisibility by $q\mid h$ is fixed, while for $q\nmid h$
the Chinese remainder theorem gives independent uniform residues
modulo $q$, with local mean $1+1/(q(q-1))$.
Let $z\to\infty$. The Euler factors of $C_0$ are those of
$\zeta(2)\zeta(3)/\zeta(6)$. For the stated decimal lower bound
one may sum the first $20000$ terms of the three zeta series,
bounding the tail at $6$ by $1/(5\cdot20000^5)$, as in
\texttt{check\_ranks.py}.
\end{proof}

\begin{corollary}[A size restriction on the primes]\label{cor:rank-large}
Fix a nondegenerate real pair as above and put
$Y(r)=r^2(\log r)^{0.12590}$ for $r>1$.
Assume the small-prime estimate
\begin{equation}\label{eq:rank-small}
 \sum_{\substack{p\nmid2QD,\ k_U(p)=r\\p\le Y(r)}}\log p
 =o(\varphi(r))
\end{equation}
outside a set of ranks of density zero.
Then under their respective hypotheses the lower bounds for
$L_{h,b}$ in Theorems~\ref{thm:rank-G} and~\ref{thm:rank-abc}
and in~\eqref{eq:rank-modulus} and~\eqref{eq:rank-class}
remain valid if the prime counted is required to satisfy
$p>Y(k_U(p))$.
\end{corollary}
\begin{proof}
In the Gaussian argument fix $t,K,\mathcal D$ and $z$.
For each fixed $d\in\mathcal D$ the preimage of a set of density
zero under $m\mapsto2^t d m$ has density zero. Outside the finite
union of these exceptional sets, removing the primes in
\eqref{eq:rank-small} costs $o(n)$ in total, since
$\sum_{r\in\mathcal R}\varphi(r)\le n$.
The positive linear lower bound from~\eqref{eq:rank-balance}
still supplies a prime. The proof of~\eqref{eq:rank-class} also
has a fixed positive margin. Take the finite subsums before passing
to their supremum as above. In the rational $abc$ argument, for fixed
$\eta$ use~\eqref{eq:rank-abc-mass} and discard the exceptional
set in each of the finitely many progressions. This costs $o(Y_c)$
indices in each class.
\end{proof}

Estimate~\eqref{eq:rank-small} is the special case needed here of
the estimate for small primes of a given multiplicative order
in~\cite{PM-Stewart}. Indeed $(\alpha+\beta)^2=P^2$ and
$\alpha\beta=Q$ are coprime, and for $p\nmid2QD$ the multiplicative
order there coincides with $k_U(p)$. We have stated the input
separately to distinguish this size restriction from the counts
proved above. In particular, the corollary gives no size guarantee
at every prescribed rank.

\begin{corollary}[Varying the pair]\label{cor:rank-uniform}
For fixed $h,b$ the lower bounds of Theorems~\ref{thm:rank-G}
and~\ref{thm:rank-abc} hold under their respective hypotheses
if the pair varies with $X$ and $\log M=o(\log X)$. Here $M$ and
the count in the definition of $L_{h,b}$ refer to the pair at $X$.
\end{corollary}
\begin{proof}
In the Gaussian case~\eqref{eq:rank-balance} is uniform.
In the $abc$ case use $\rad(2QD)\le8M^4$ in the proof of
\eqref{eq:rank-abc-mass}. The errors at fixed $\epsilon$ from the
$abc$ constant, the normalization, and this radical are
$O_\epsilon(\Lambda)$ because $\Lambda\ge(\log2)/2$. Thus the
error in~\eqref{eq:rank-abc-mass} is $o(r\Lambda)$ uniformly,
by first fixing $\epsilon$ and then making it arbitrarily small.
The error in~\eqref{eq:rank-cyclo} is likewise $o(r\Lambda)$
uniformly. All counting cutoffs tend to infinity since
$\log X/\Lambda\to\infty$. For each fixed finite subsum the
densities used in the counts are independent of the pair.
\end{proof}

\subsection{Cubic twists when the discriminant is minus three times a square}
\label{sec:rank-twist}

\begin{theorem}\label{thm:rank-twist}
Suppose $D=-3s^2$ for a nonzero integer $s$, with the nondegeneracy
and coprimality assumptions of Theorem~\ref{thm:rank-G}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Under the Gaussian comparison every sufficiently large
$r=2^t3^k m$ with $\gcd(m,6)=1$ and $\varphi(m)/m\ge0.908$
has a simple primitive divisor, uniformly in the pair.
For $k\ge1$ there are at least two such primes.
\item The Gaussian comparison gives $L_{1,0}>2.676$.
Separately, rational $abc$ gives
$L_{1,0}\ge16\zeta(2)\zeta(3)/(7\zeta(6))>4.441$.
\end{enumerate}
\end{theorem}
\begin{proof}
Let $\omega$ be a primitive cube root of unity. For $k\ge1$ put
$e=3^{k-1}$ and, for each $\nu\in\{1,-1\}$, take
\[
 A=\alpha^e\omega^\nu,\qquad B=\beta^e\omega^{-\nu}.
\]
These are conjugate algebraic integers of $\mathbb Q(\sqrt{-3})$.
Thus $A+B$ and $AB=Q^e$ are integers, and
$A-B=s'\sqrt{-3}$ for some integer $s'$ since the ring of integers
is $\mathbb Z[\omega]$. The ratio is not a root of unity, so
$A+B$ and $s'$ are nonzero. At a prime above any $p\mid Q$
exactly one of $\alpha,\beta$ reduces to zero, since
$p\nmid P$. The same holds for $A,B$, so $A+B$ is prime to $AB$.
The twisted pair therefore defines another Lucas sequence, denoted
by $U'_j,V'_j$, with discriminant $D'=-3(s')^2$ and
$\log\max(|A|,|B|)=e\Lambda$. Set
\[
 Z_j=(A^j-B^j)/\sqrt{-3}=s'U'_j.
\]

\emph{Transfer of a rank.}
For $p\nmid6Q$ reduce at any prime above $p$ and write $\rho$ for
the reduction of $\alpha/\beta$. The reduction of $A/B$ is
$\rho^e\omega^{2\nu}$. Its multiplicative order $l$ is independent
of the prime above $p$ since conjugation inverts the ratio.
This definition includes $l=1$ when $p\mid s'$.
If $3\nmid l$, the product of the two elements of coprime orders
$l$ and $3$ gives $\rho^e$ of multiplicative order $3l$.
Hence $\rho$ has multiplicative order $3^k l$ by the formula
for the multiplicative order of a power.
In particular $p\nmid D$, and $k_U(p)=3^k l$.
The two choices of $\nu$ cannot both give orders prime to three
for the same $k,p$, because the quotient of the two reduced
ratios has multiplicative order three.

If $p\mid Z_j$, then $l\mid j$ and
\[
 U_{3^k j}
 =\frac{\sqrt{-3}}{\alpha-\beta}\,Z_j
       (A^{2j}+A^j B^j+B^{2j}).
\]
The prefactor is a unit above $p$ when $3\nmid l$.
The last factor reduces to $3B^{2j}\ne0$. Consequently
$v_p(U_{3^k j})=v_p(Z_j)$.
For $p\mid V'_j$ the order $l$ divides $2j$ but does not divide
$j$, and $p\nmid Z_j$. Thus $Z_{2j}=Z_j V'_j$ gives the same
transfer with $2j$ in place of $j$. In particular order one in the
indicated integer gives simplicity at the original rank by
Lemma~\ref{lem:rep}\textup{(a)}.

\emph{The case of a bounded part prime to three.}
For $k=0$ part~\textup{(a)} is Theorem~\ref{thm:rank-G}.
For $k\ge1$ let $l=2^t m$, $n=\varphi(2^t)m$ and $J=en$.
Use $T=Z_n$ if $t=0$ and $T=V'_n$ otherwise. Let $S_T$ be the
product of the primes $p\nmid6Q$ dividing $T$ exactly once.
We claim, uniformly as $J\to\infty$,
\begin{equation}\label{eq:twist-mass}
 \log S_T\ge(\theta-o(1))J\Lambda .
\end{equation}
This needs an argument even for $n=1$, since $U'_1=1$.

Indeed the identity $(V'_n)^2+3 Z_n^2=4Q^{J}$ gives the primitive
triple of Lemma~\ref{lem:squared} after the same division by
$g\in\{1,4\}$. Use $3Z_n^2/g$ in the middle for $t=0$ and
$(V'_n)^2/g$ otherwise. Outside $2,3$ both first terms have
even orders. The last term has zero cost there once $J\ge12$.
In the proof of Lemma~\ref{lem:rank-depth} the charge for an
odd depth of three is now possible only at three. Hence, with
the minus sign for $t=0$ and the plus sign otherwise,
\[
 2.5068\log|A^n\pm B^n|
 \le 2J\Lambda+106+7.2534\log3+5.5068\log S_T .
\]
This estimate keeps primes dividing $s'$ in $S_T$.
For $\xi=\beta/\alpha$, the ratio $z=(B/A)^n$ has modulus one
and $z^3=\xi^{3J}$. Since $|1\pm z^3|\le3|1\pm z|$,
the archimedean estimate of Section~\ref{sec:rank-weights} gives
\[
 \log|A^n\pm B^n|
 \ge J\Lambda-3800(\log(6J))^2\Lambda-\log6 .
\]
This proves~\eqref{eq:twist-mass}.

The possible multiplicative orders of $A/B$ are $2^t d$ with
$d\mid m$, now including $1$ for $t=0$. At order $1$ the product
of the primes in question divides $|s'|\le 2M^e$.
At any order $j>1$ these primes are prime to $D'$ and divide
$|\Phi_j(A,B)|$. By~\eqref{eq:rank-cyclo} the logarithmic cost
of discarding every order except $l$ is at most
\[
 (n-\varphi(l))e\Lambda+\mathcal E(l)+\log2 .
\]
The error is $o(J\Lambda)$ uniformly since $l\le2J$ and
$\mathcal E(l)=O_\epsilon(l^\epsilon)$ for every $\epsilon>0$.
Now $\varphi(l)/n=\varphi(m)/m\ge0.908$ and $\theta>0.092$.
Thus at least one prime remains for each sign of $\nu$ when $J$
is large. Since $3J\le r\le6J$ the threshold is uniform in $r$,
and the transfer already proved gives two distinct simple primes.
This also covers the pure powers of three.

\emph{Counting.}
Let $B_0$ be a common lower bound for the normalized lower limit
restricted to ranks prime to three, valid for each fixed pair
under the given hypothesis. Keep this count for the original pair.
For every fixed $k\ge1$ and either twist the same estimate gives
$B_0/e$ in the original normalization. Indeed simple primes for
the twisted sequence of ranks $l$ prime to three are prime to
$2QD'$, hence to $6Q$, and transfer as above using $Z_l=s'U'_l$.
The counts are disjoint by the two orientations and the
$3$-adic valuations of the original ranks. Taking finite sums
and passing to the limit gives
\[
 L_{1,0}\ge B_0\left(1+2\sum_{k\ge1}3^{1-k}\right)=4B_0 .
\]
For the Gaussian estimate omit every $S$ containing $3$
in~\eqref{eq:rank-sieve}, keeping $\delta_{293}$ unchanged.
All remaining ranks are prime to three. The rounded subtotals
with the same factor $10^{12}$, in increasing order of $|S|$,
are
\[
 290805717861,\quad270552612868,\quad90727533280,\quad17075041160 .
\]
The calculation in \texttt{check\_twists.py} gives
$B_0=0.669160905169$. For rational $abc$, sum
Theorem~\ref{thm:rank-abc} over $b=1,2$ with $h=3$ to obtain
$B_0=4\zeta(2)\zeta(3)/(7\zeta(6))$. This proves part~\textup{(b)}.
\end{proof}

\section{Explicit bounds and even indices}\label{sec:bounds}

We first apply \textup{(T4)} to gaps involving a powerful number. We then use the separate hypothesis of~\cite{PM-I} for Goormaghtigh's equation and for even exponents.

\subsection{Consecutive full integers}

\begin{proof}[Proof of Theorem~\ref{thm:consec}]\phantomsection\label{proof:consec}
We prove a gap estimate that also permits common prime factors. Let $c_2,c_3$ be distinct positive integers with $c_2$ powerful. Set
\[
M=\max(c_2,c_3),\quad d=|c_2-c_3|,\quad h=\gcd(c_2,c_3).
\]
For now we impose no multiplicity condition on $c_3$. Suppose $M>100d$. Take
\[
(\fu,\fv,\fw)=\bigl(c_2/h,-c_3/h,(c_2-c_3)/h\bigr).
\]
This is a primitive triple with $H=\log(M/h)$ and $|\fv|>0.99e^H$.

At primes outside $h$ the first term contributes nothing to $12\Delta_2(\fu)$ and the second term has the same order as $c_3$. At a prime $p\mid h$ at most one of $\fu,\fv$ is divisible by $p$. If it is $\fu$, the contribution to $12\Delta_2(\fu)$ is at most $6\log p$. If it is $\fv$, the increase in the contribution to $16.02\Delta_3(\fv)$ over that to $16.02\Delta_3(c_3)$ is at most $5.34v_p(h)\log p$, since the positive-part function is $1$-Lipschitz and $v_p(\fv)\ge1$. Hence
\[
12\Delta_2(\fu)+16.02\Delta_3(\fv)
\le 16.02\Delta_3(c_3)+6\log h .
\]
Also $12\Delta_{12}(\fw)\le 11\log(d/h)$, since $12-j\le 11j$ for $j\ge1$. Substituting in \textup{(T4)} gives
\begin{align*}
0.17\log M
&\le \gz+1.17\log(100/99)+16.02\Delta_3(c_3)+11\log d-4.83\log h\\
&<106+16.02\Delta_3(c_3)+11\log d.
\end{align*}
The last bound also holds for $M\le100d$ by $d\ge1$. In particular, if $c_3$ is $3$-full, then
\[
\max(c_2,c_3)< e^{624}|c_2-c_3|^{1100/17},
\]
since $106<0.17\cdot624$. Taking $d=1$ proves the consecutive case in either order.
\end{proof}

If $a\ge2$, $n\ge3$ and $a^n-1$ or $a^n+1$ is powerful, take $c_3=a^n$ to obtain $a^n<e^{624}$. More generally, for every nonzero integer $j$ with $a^n+j$ positive and powerful one has $a^n<e^{624}|j|^{1100/17}$.

The pairs $(8,9)$ and $(12167,12168)$ both have the $3$-full member first, since $12167=23^3$ and $12168=2^3 3^2 13^2$. Bloom~\cite{Bloom366} reports, on the basis of OEIS A060355, that no other such example occurs below $10^{22}$. Our proof does not use this report.

\subsection{Factorials}

The second half of Problem~936 concerns $n!\pm1$. Examples of powerful values are $2!-1=1$ and the three squares $4!+1=5^2$, $5!+1=11^2$ and $7!+1=71^2$. We retain the two different weights of primes of orders one and two in $n!$.

\begin{proposition}\label{prop:factorial}
Assume the Gaussian comparison of Hypothesis~\ref{hyp:T}. For $n\ge e^{39}$ and every powerful positive integer $M_0\ne n!$ one has
\[
11\log|M_0-n!|>0.17\log(n!)-6.435n-106.
\]
In particular, if $n!+1$ or $n!-1$ is powerful, then $n<e^{39}$.
\end{proposition}

\begin{proof}
Take $c_2=M_0$ and $c_3=n!$ in the preceding proof. Put $\theta(t)=\sum_{p\le t}\log p$. For $n\ge e^{39}$, primes $p\le n/3$ have order at least three in $n!$. For $p>n/3$ one has $p^2>n$ and $v_p(n!)=\lfloor n/p\rfloor$. Thus
\[
3\Delta_3(n!)=2\theta(n)-\theta(n/2)-\theta(n/3).
\]
For $t=n,n/2,n/3$ we have $t>563$ and $\log t>37$. By Rosser and Schoenfeld~\cite[Theorem~4, (3.14)--(3.15)]{RS62},
\[
|\theta(t)-t|<\frac{t}{2\log t}<\frac{t}{74}.
\]
Consequently
\[
16.02\Delta_3(n!)<5.34\left(2\cdot\frac{75}{74}-\frac56\cdot\frac{73}{74}\right)n<6.435n .
\]
Using $\max(M_0,n!)\ge n!$ gives the claimed estimate. By comparison with the integral of $\log t$ from $1$ to $n$, we have $\log(n!)>n(\log n-1)\ge38n$. The right-hand side is therefore larger than $0.025n-106>0$, excluding both unit shifts.
\end{proof}

The proposition gives $|M_0-n!|>(n!)^{17/1100-o(1)}$ uniformly as $n\to\infty$. Under $abc$ the finiteness for fixed shifts follows from~\cite[Theorem~4.1]{CuPa} and, for positive shifts, from~\cite[Theorem~2.4]{CrowdMath}. Goel~\cite[Theorems~1.3(3) and~1.4]{Goel} reports the smaller cutoff $9.3\times10^7$ for unit shifts and a gap bound by a different spectral argument. We use neither of those claims. Proposition~\ref{prop:factorial} records what the Gaussian comparison in Hypothesis~\ref{hyp:T} gives directly.

\subsection{Goormaghtigh's equation}

For a positive integer $T$ put
\[
\Xi(T)=\prod_{\substack{p\ge5\\ 1\le v_p(T)\le3}}p^{\,4-v_p(T)}.
\]
This is $F(T)$ in~\cite{PM-I}. We have $\Xi(T)=1$ precisely when every prime $p\ge5$ dividing $T$ has order at least four. Under~\cite[Hypothesis~2.1]{PM-I}, for every primitive sum $A+B=C$ of positive integers, i.e.\ with $\gcd(A,B)=1$, we use the following two results.
\begin{enumerate}
\item[\textup{(Cl)}] If $\Xi(ABC)=1$ and $A\le B$, then $(A,B,C)$ is one of $(1,1,2)$, $(1,2,3)$, $(1,3,4)$, $(1,8,9)$.
\item[\textup{(Ht)}] One has $C<2^{b_0}\Xi(ABC)^\eta$, with $\eta=1/(8(0.10729-1/12))<5.218$ and the following admissible values of $b_0$:
\[
\begin{array}{c|ccc}
 & v_3(ABC)=0\text{ or }\ge3 & v_3(ABC)=2 & v_3(ABC)=1\\ \hline
 v_2(ABC)=1 &52&68&77\\
 v_2(ABC)\ge2 &41&58&66
\end{array}
\]
\end{enumerate}
These are~\cite[Theorems~1.1 and~1.3]{PM-I}, respectively. The parity of a primitive sum forces exactly one term to be even, so the two rows suffice.

\begin{proof}[Proof of Theorem~\ref{thm:goor}]\phantomsection\label{proof:goor}
\emph{Part~\textup{(a)}.} Suppose first $m\ge4$ and assume~\cite[Hypothesis~2.1]{PM-I}. Clearing denominators gives a sum of positive integers
\[
\underbrace{(y-1)x^m}_{A_0}+\underbrace{(x-y)}_{B_0}
=\underbrace{(x-1)y^n}_{C_0}.
\]
Set $g_0=\gcd(A_0,B_0)\le x-y$, and $(A,B,C)=(A_0,B_0,C_0)/g_0$. Put
\[
W=(x-1)(y-1)(x-y),\quad i=v_2(W),\quad j=v_3(W),\quad s=15.654.
\]
For $p\nmid W$ one has $p\nmid g_0$ and $v_p(ABC)=m v_p(x)+n v_p(y)$, which is zero or at least four. Each $p\ge5$ in $W$ contributes at most $p^3$ to $\Xi$. Since $3\eta<s$, \textup{(Ht)} gives
\[
 C<2^{b_0}\left(\frac{W}{2^i3^j}\right)^s.
\]

We claim $2^{b_0}/(2^i3^j)^s<2^{26}$. If $j=0$, the preceding calculation outside $W$ shows that $v_3(ABC)=0$ or $\ge4$, so only the first column of \textup{(Ht)} is needed. If $j\ge1$, the largest entry of either row exceeds its first entry by $25$, while $3^s>2^{24.8}$. In either case $2^{b_0}/3^{js}$ is bounded above by $2^{52.2}$ in the first row and $2^{41.2}$ in the second.

If $x,y$ are both odd, $i\ge3$. If both are even, the displayed identity gives $2^m\mid x-y$, hence $i\ge4$. In these two cases $52.2-3s<26$. If $x,y$ have opposite parity, $g_0$ is odd and $i\ge1$. The even base contributes at least four factors of $2$ to $A$ or $C$, so the second row applies and $41.2-s<26$. This proves the claim.

Now $A<C<2^{26}W^s$ and $g_0\le x-y$ imply
\begin{align*}
x^m&<2^{26}(x-1)^s\bigl((y-1)(x-y)\bigr)^{s-1}(x-y)^2\\
&\le 2^{26-2(s-1)}(x-1)^{3s}<x^{46.962}.
\end{align*}
Here $(y-1)+(x-y)=x-1$, so their product is at most $(x-1)^2/4$, and $26-2(s-1)<0$. Thus $m\le46$. Likewise $y^n=g_0 C/(x-1)<2^{26}(x-1)^{s-1}(y-1)^s(x-y)^{s+1}<2^{26}x^{2s}y^s$, yielding the stated bound on $n$.

We sharpen the bound $m\le46$. It suffices to consider $32\le m\le46$. We write $\rho_j(u)=1+u+\cdots+u^{j-1}$. We use two unconditional conclusions of~\cite[Theorems~3 and~4]{BGM}, interchanging their two bases and exponents. The only solutions with $x\le10^5$ are the two in part~\textup{(b)}, and the same holds if $n\le50$ and $\gcd(m-1,n-1)>1$. In particular $x>10^5$. Use binary logarithms $L=\log_2 x$ and $V=\log_2 y$. With $h_0=(m-1)/(n-1)$ one has
\begin{equation}\label{eq:goor-h}
 h_0L-\frac1{n-1}<V<h_0L.
\end{equation}
Indeed $x^{m-1}<\rho_n(y)<2y^{n-1}$, and $\rho_m(x)/x^{m-1}<\rho_n(y)/y^{n-1}$ by comparing the reciprocal powers.

\emph{Measuring either large term.}
Write $d=\gcd(x,y)$, $u_6=2^{v_2(u)}3^{v_3(u)}$ and $u'=u/u_6$ for $u>0$. From
\[
 x\rho_{m-1}(x)=y\rho_{n-1}(y)
\]
each prime common to $x$ and $y$ has the same order in both. At such a prime the orders in $A_0,C_0$ are $m v_p(d),n v_p(d)$, so $d^m\mid g_0$. Put
\[
 a_*=11.436,\qquad s=15.654,\qquad c_*=0.3747.
\]
For either row of
\[
\begin{array}{c|cccc}
 \text{measured term }J&u&r&i_*&j_*\\ \hline
 A&x&m&s&a_*\\
 C&y&n&a_*&s
\end{array}
\]
we claim
\begin{equation}\label{eq:goor-meas}
 mL<(i_*+s)L+(j_*-1)V+31
 -c_*(r-4)\log_2(ud/u_6)
\end{equation}
when $n\le160$. Without the last term the estimate holds for all $n$.

We detail the choice of local estimates to justify using both rows. Use the comparison in~\cite[Hypothesis~2.1]{PM-I} with the chosen $J$ in its measured position. Put $G=0.10729$, $D_0=G-1/12$ and $\sigma=0.1162675-G$. At every $p\ge5$ the proof of~\cite[Lemma~3.1]{PM-I} gives these upper bounds on the loss, in units of $\log p$.
\begin{itemize}
\item For an order from one to three in an unmeasured term use $3/8$. For these orders in $J$ use $G+1/6$. Indeed the bounds at orders two and three are $2G+1/12-0.1162675$ and $3(G-0.10009)$.
\item At order $k\ge4$ in $J$ use $-\sigma(k-4)$, and at order at least four in another term use zero. The loss is also at most zero away from $ABC$.
\end{itemize}
After division by $D_0$ the positive coefficients are smaller than $s,a_*$ respectively, and $c_*<\sigma/D_0<0.375$.

We include the missing dyadic choice $v_2(J)=2$. In the coordinates of~\cite[proof of Lemma~3.2]{PM-I}, the unit $t$ satisfies $v_2(t^4-1)=2$. Each distance from $t$ to a fourth root of unity has valuation $1/2$. Otherwise the minimum would be below $1/2$, hence attained at all four roots by their mutual distances, contradicting the sum of the valuations. Thus $b_2=1/2$ and $r_0=i(1+t)/(1-t)$ is a unit, with $v_2(r_0+i)=1/2$ and $i^2=-1$. The first-order rules for $t^4$ a rational unit and for $i^2=-1$ give $v_2(\partial t)\ge-2$ and $v_2(\partial i)\ge-1$. Differentiating the integral relation
\[
 (1-t)r_0=i(1+t)
\]
up to an integral error now gives $v_2(\partial r_0)\ge-2$. This lower bound passes to the unit cube root and the integral chart by the unit derivative and the unimodular coordinate change. The zero-weight estimate of~\cite[Hypothesis~2.1(iii)]{PM-I} gives a gain at least $-2/3$. Including $b_2/3$ bounds the loss by $2G+1/2$. This also dominates every other case of~\cite[Lemma~3.2]{PM-I}. For opposite parities $g_0$ is odd and the even term has order at least four, so $1/6$ suffices in either ordering.

At three use~\cite[Lemma~3.3]{PM-I}, with loss at most $5/36$ plus $3/8$ if $v_3(ABC)\in\{1,2\}$. In the comparison the cost of replacing $\log_2 J$ by $\log_2 C$ after division by $D_0$ is below $10^{-6}$, since $C/A<1+x^{1-m}$. With $c_2=1/6$ for opposite parities and $2G+1/2$ otherwise, the constant
\[
 \frac{0.04909+(1/4+5/36)\log3+c_2\log2}{D_0\log2}+10^{-6}
\]
is below $35.65$ and $58.52$, respectively. Denote the applicable upper bound by $b_*$.

\emph{Accounting for the prime divisors.}
For $p\ge5$ every positive loss is covered by assigning coefficients $i_*,j_*,s,s$ to the prime factors of $x-1,y-1,B,d$, respectively. Indeed, outside $d$, a prime in $g_0$ divides both $x-1$ and $y-1$, so either ordering is covered. Outside $dg_0B$ a small positive order in $A$ must come from $y-1$, and one in $C$ from $x-1$. The same support argument applies at three to the possible extra loss $3/8$. Since our factors omit three when we take their prime-to-six parts, restoring it there covers this extra cost except for at most $(s-a_*)\log_2 3<6.69$. For the negative contributions one has
\[
 \sum_{p\ge5}(v_p(J)-4)_+\log_2 p
 \ge (r-4)\log_2 u'-\log_2 g_0,
\]
by summing just at $p\mid u'$ before and after division by $g_0$.

More explicitly, writing $u_{\rm odd}=u/2^{v_2(u)}$, the comparison gives
\begin{align*}
 mL+\log_2(y-1)-\log_2 g_0
 &\le\log_2 C\\
 &< b_*+6.69+i_*\log_2 (x-1)_{\rm odd}
   +j_*\log_2 (y-1)_{\rm odd}\\
 &\quad+s\log_2 B+s\log_2 d
       -c_*(r-4)\log_2 u'+0.375\log_2 g_0.
\end{align*}
Use $B<x/g_0$. The coefficient left on $\log_2 g_0$ on the right is $-(s-1-0.375)$. To obtain~\eqref{eq:goor-meas} it suffices to absorb $(s+c_*(r-4))\log_2 d$ and reduce the constant to $31$. For $d\ge2$ use $g_0\ge d^m$ and $32(s-1-0.375)-s-156c_*>35$. For $d=1$ and opposite parities the two odd parts save at least $a_*$, and $35.65+6.69-a_*<31$. If $d=1$ and both bases are odd, the saving is at least $a_*+s$ and $g_0\ge2$, so $58.52+6.69-a_*-s-(s-1-0.375)<31$. This proves the claim, also for unrestricted $n$ when we discard the surplus from the start.

Using the $C$ row without the surplus and $L>16$ yields
\[
 n-1<\frac{(m-1)(s-1)}{m-a_*-s-31/16}<159
 \qquad(32\le m\le46).
\]
We may thus use both rows with their surplus.

\emph{The parts supported on two and three.}
Write $P_p(j)=p^{v_p(j)}$. A prime $p\in\{2,3\}$ dividing $x$ but not $y$ has $v_p(x)=v_p(\rho_{n-1}(y))$. If $n$ is even, this is zero at two and at most $v_3(n-1)$ at three. Indeed for $y\equiv-1\pmod3$ the sum of an odd number of alternating units is nonzero modulo three, and for $y\equiv1\pmod3$ use lifting the exponent. If $n$ is odd, the order is at most $v_p(n-1)+v_p(y+1)$ by the same lifting formulas, applied to $y^2$ when needed. The corresponding bounds for $y$ use $m-1$ and $x+1$.
Consequently
\[
 m\text{ even}\ \Longrightarrow\ y_6\le d P_3(m-1),\qquad
 n\text{ even}\ \Longrightarrow\ x_6\le d P_3(n-1).
\]
When both exponents are odd put
\[
 E=\prod_{p=2,3}\max\{P_p(m-1),P_p(n-1)\}.
\]
Then $x_6y_6/d_6^2$ divides $E(x+y+1)$. In fact, the two factors $x_6/d_6,y_6/d_6$ are coprime. Each prime power in the first divides both $Ex$ and $E(y+1)$, and each in the second divides both $Ey$ and $E(x+1)$. Thus $x_6y_6\le2Exd^2$.

\emph{The residual computation.}
Write $\ell_2(z)=\lceil\log_2 z\rceil$. In each case the preceding estimates give $mL<I L+J_0 V+B_*$ as follows.
\begin{itemize}
\item If $m$ is even, take the $C$ row and $t=c_*(n-4)$. Then
\[
 (I,J_0,B_*)=(a_*+s,\ s-1-t,\ 31+t\ell_2(P_3(m-1))).
\]
\item If $m$ is odd and $n$ even, take the $A$ row and $t=c_*(m-4)$. Then
\[
 (I,J_0,B_*)=(2s-t,\ a_*-1,\ 31+t\ell_2(P_3(n-1))).
\]
\item If both are odd, give the $A$ row weight $q=(n-4)/(m+n-8)$ and the $C$ row weight $1-q$. The two surplus coefficients now equal $t=c_*q(m-4)$. Their combined saving is at least $t(V-\log_2(2E))$. Thus
\begin{align*}
 I&=s+qs+(1-q)a_*,\\
 J_0&=qa_*+(1-q)s-1-t,\qquad B_*=31+t\ell_2(2E).
\end{align*}
\end{itemize}
In $32\le m\le46$, $m<n\le160$ omit the pairs excluded by~\cite[Theorem~4]{BGM} above and those with $m=33$ and $n$ odd at most $73$. For all $1749$ remaining pairs the denominator below is positive. By~\eqref{eq:goor-h},
\[
 L<U_*:=\frac{B_*+\max(0,-J_0)/(n-1)}{m-I-J_0h_0}.
\]
Only $134$ pairs have $U_*>16$. For those pairs $y<2^{\lceil h_0U_*\rceil}$. The maximum exponents in this last bound are $25,30,23,16$ for $m=32,33,35,37$, respectively. No other $m$ occurs. The script \texttt{check\_goor.py} checks these rational comparisons and excludes every remaining base by the following exact test. For each small prime $p$ used, retain a residue of $y$ only if $\rho_n(y)\bmod p$ belongs to the image of $\rho_m$ on $\mathbb F_p$. Intersect the periodic sets by bit operations. For each survivor search by bisection for the least integer $x>y$ with $\rho_m(x)\ge\rho_n(y)$ and check inequality there. Strict increase gives completeness. This proves part~\textup{(a)}.

\medskip
\noindent\emph{Part~\textup{(b)}.}
We now assume the Gaussian comparison with the extra weight specified in the statement and take $m=3$. Write $z_*=2x+1$. Completing the square gives both
\begin{equation}\label{eq:goor3}
 z_*^2=F_n(y),\qquad F_n(Y)=4\rho_n(Y)-3,\qquad
 (y-1)z_*^2+3y+1=4y^n .
\end{equation}
Since $x^2+x+1$ is odd, an even $n$ forces $y$ even. By~\cite[Theorems~2 and~4]{BGM}, with their bases and exponents interchanged, the solutions with $n\le5$, with $n\in\{6,8\}$ or with $n\le50$ odd are precisely the two listed, taken over this union of cases. We bound $n$ first, then eliminate $n\ge50$.

\emph{The Gaussian estimate for the completed square.}
For $n\ge50$ put
\[
 g_*=\gcd(3y+1,4y^n)=\gcd(3y+1,4),\qquad
 (\fu,\fv,\fw)=\frac1{g_*}\bigl(-(y-1)z_*^2,4y^n,3y+1\bigr).
\]
This is a primitive signed triple with $H=\log\fv$. We may assume $H\ge44$, as $H<44$ requires $y=2$ and $n<64$, covered by the finite tests below. The odd prime orders in $\fv$ are either zero or at least $50$. For even $y$ the dyadic depth $v_2(\fv)-7$ is at least $45$, and for odd $y$ the dyadic order is at most one.

Use the integration in Proposition~\ref{prop:depth} with $j=44$, $w=0.42$ and $\kappa=1.3627$. The two breakpoints still lie in $[1,4]$ and
\[
 4\left(2(w-1/4)+w\log\frac{1-1/44^2}{4w^2}
       -\frac w2\log2\right)>1.3627 .
\]
Retain~\eqref{eq:sphere-est} and~\eqref{eq:individual-est}, whose proofs hold for the present triple as well. With $K_*=-0.83+(2/3)\log2$ the instability check still holds, since $h(Z)\ge1$ and
\[
 \max\{\kappa(1+S_G)/3,\,\kappa/(8w)\}<1+K_* .
\]

At two, if $y$ is even, use the case $v_2(1-X_0)>8$ in the proof of Proposition~\ref{prop:gauss30}, where $X_0=\fu/\fw$. The argument for this range uses only the depth and the square class of a dyadic unit. The exponents $(2v_2(1-X_0)-7)/3$ in the scaled roots require at most a tame cube root of $1+i$, also for odd depth. Thus the zero-weight cost vanishes. If $y$ is odd we use the original upper bound $(7/4)\log2$ per mark in Proposition~\ref{prop:depth}.

At three we claim that the sum of the $24$ first-coefficient losses, before multiplication by $(\log3)/2$, is at most $30$. We use the coordinates $s,t,z,\delta,b_*,k_*$ of the proof of Proposition~\ref{prop:gauss30}. Here the symbols refer only to that local calculation. Since $3\nmid(3y+1)$, we have $v_3(X_0)\ge0$. If $3\mid y$ then $v_3(1-X_0)\ge50$, so the near-$1$ case there gives the stronger bound $21$.

Otherwise $v_3(1-X_0)=0$. Each choice of $\lambda^2=X_0$ belongs to an extension of ramification index at most two after adjoining $\delta=\sqrt3$, since every unit acquires its square root in an unramified extension. Thus $v_3(\partial\lambda),v_3(\partial\delta)\ge-1/2$. For each sign the simple root of the quartic near $1$ gives three marks of loss at most $1/2$ by the same substitution $t=1+\delta w_0$ as in Proposition~\ref{prop:gauss30}. Indeed evaluation at $b_*$ gives valuation at least $3/2$, and the derivative is a unit. For each of the other roots put $s=-1+\delta u$. As in Section~\ref{sec:sharper}, $u$ is integral. The equation $L(u)=0$ in the proof of Proposition~\ref{prop:gauss30} reduces to $u^3=\lambda$ in the residue field. Hence $u^2\ne1$ there, since $\lambda^2$ does not reduce to one. In particular
\[
 k_*(s)=3(1-2\delta u+2u^2),\qquad
 v_3(L'(u))=v_3\!\left(\frac{2k_*(s)^2}{3s}\right)=1.
\]
In the differentiated equation the coefficients cost at most $1/2$. Consequently
\[
 v_3(\partial u)\ge-3/2,\qquad
 v_3(\partial s)\ge-1,\qquad v_3(\partial t)\ge-2,
\]
the last step using $t^3=s/b_*$ and $v_3(\partial b_*)\ge0$. Since $t$ reduces to $-1$, the expression $z=i/2+\delta(1+t)/(2(1-t))$ gives $v_3(\partial z)\ge-3/2$. The total loss is at most $6/2+18\cdot3/2=30$, as claimed.

Write $N'=N/(2^{v_2(N)}3^{v_3(N)})$. At $p\ge5$ the first coordinate incurs a positive cost only at simple prime factors of $y-1$, whereas the cost of the last coordinate is bounded by eleven times the logarithm of its prime-to-six part. In the notation of~\eqref{eq:localGwild},
\[
 12\Delta_2^{\ge5}(\fu)\le6\log (y-1)',\qquad
 12\Delta_{12}^{\ge5}(\fw)\le11\log(3y+1)',\qquad
 \Delta_3^{\ge5}(\fv)=0.
\]
The constant from the height, the fixed terms and three is
$14.12+24K_*+15\log3<21.77$. Thus
\begin{align*}
 0.3627\log\fv
 &<21.77+6\log (y-1)'+11\log(3y+1)'\\
 &\quad+\begin{cases}
 7\kappa\log2 & (y\text{ even}),\\
 (42+\kappa)\log2 & (y\text{ odd}).
 \end{cases}
\end{align*}
For even $y$ we have $\fv=4y^n$. For odd $y$ both prime-to-six parts omit a factor of at least two, saving $17\log2$, and $\fv\ge y^n$. Using $3+1/y\le3.5$ and $3+1/y\le3.001$ for $y\ge1000$, respectively, gives
\begin{equation}\label{eq:goor-cubic}
 (0.362n-17)\log y<54,\qquad
 (0.362n-17)\log y<40\quad(y\ge1000\text{ even}).
\end{equation}
In particular $n\le263$. For $n\ge52$ other than $53$ the following upper bounds on $y$ suffice, using evenness at $52,54$.
\[
\begin{array}{c|ccccc}
 n&52&54&55\text{--}57&58\text{--}79&80\text{--}263\\ \hline
 y\le &2^{32}&2^{24}&2^{27}&2^{20}&2^{10}
\end{array}
\]

\emph{The endpoint $n=50$.}
We retain the coefficient $0.3627$ and sharpen two constants. First $y\not\equiv1\pmod3$. Indeed $y+1$ divides $\rho_{50}(y)$, and every prime divisor of $x^2+x+1$ other than three is $1$ modulo three by multiplicative order. Thus $y+1$ cannot be $2$ modulo three. If $3\mid y$, the total loss at three is already at most $21$ in the preceding local calculation. If $y\equiv-1\pmod3$, then $4y^{50}$ and $3y+1$ are both $1$ modulo three. Thus $3\mid (y-1)z_*^2$ and $3\nmid y-1$, so $v_3(X_0)$ is even and at least two. The case $v_3(\lambda)\ge1$ of the proof of Proposition~\ref{prop:gauss30} gives the same bound $21$. This replaces $21.77$ by $16.83$.

Second, $\fw/\fv=(3y+1)/(4y^{50})<2^{-49}$. In the spherical norm estimate, use $127\fw+6\fv<7\fv$ in place of $133\fv$, as in~\eqref{eq:gs-linear-arch}. Thus for $y\ge1000$ one has
\[
 (0.3627\cdot50-17)\log y
 <16.83-\log19+(7\kappa-0.7254)\log2+11\log3.001
 <32.1 .
\]
It follows that $y<2^{41}$, also true for $y<1000$. The computation for this exponent first intersects the periodic restrictions for $2,3,5,11,23,41,101$ by the Chinese remainder theorem. These give $11520$ residue classes modulo the product. The remaining periodic tests leave five candidates and none gives an integer square.

\emph{The odd exponents $51$ and $53$.}
Here a dyadic form of Runge's method gives a short exact computation. Write $n=2r+1$ and let $b(r)$ count the ones in the binary expansion of $r$. Put
\[
 D=2^{2r-1-b(r)},\qquad
 Q(Y)=2D\sum_{j=0}^{r}\binom{2j}{j}\frac{Y^{r-j}}{4^j}.
\]
For $r=25,26$, respectively, $D=2^{46},2^{48}$. The displayed integer coefficients are directly checked after cancellation. The constant coefficient is odd. If $g$ is the largest power of two dividing the linear coefficient, then $g=2,4$, respectively, and $2g$ divides every coefficient of degree at least two.

Set $U=2y^r(1-1/y)^{-1/2}$. By the binomial expansion,
\[
 \frac{2}{(2r+3)y}\le U-Q(y)/D<\frac{1}{4(y-1)} .
\]
Indeed the first omitted coefficient is at least $2/(2r+3)$ by comparing the central binomial coefficient with the average, and it is below $1/4$ for both $r$ in question. Subsequent coefficients decrease. Also
\[
 0<U-\sqrt{F_n(y)}
 =\frac{3+4/(y-1)}{U+\sqrt{F_n(y)}}\le\frac7{2y^r}<\frac{2}{(2r+3)y}.
\]
For an integral solution, $R=Dz_*-Q(y)$ is therefore an integer with
\[
 0<R<\frac{D}{4(y-1)},\qquad Q(y)\equiv D-R\pmod{2D}.
\]
For $y\ge2^{28}$ enumerate $R\le D/(4(2^{28}-1))$ with $R\equiv D-Q(0)\pmod g$. There are $32768$ and $65536$ choices, respectively. The polynomial $(Q(Y)-Q(0))/g$ reduces to $Y$ modulo two and has odd derivative. Each target $(D-Q(0)-R)/g$ consequently lifts uniquely modulo $2D/g$ by Hensel's lemma. Since $y<1+D/4<2D/g$, the least nonnegative representative is the only possible $y$. Enforcing $y\ge2^{28}$ and $4R(y-1)<D$ leaves one and two candidates, respectively. Direct integer square tests exclude them all.

\emph{Finite checks and the remaining curves.}
The same residue test as in part~\textup{(a)}, now followed by exact integer square roots of $F_n(y)$, excludes the entire displayed table, $n=51,53$ through $y=2^{28}$, and every even $10\le n\le48$ through $y=2^{27}$. All interval endpoints, rational bounds for the necessary logarithms, lifting steps and residue checks are in \texttt{check\_goor.py}.

Finally $F_n$ has no repeated root. Indeed $(Y-1)F_n(Y)=4Y^n-3Y-1$, so a repeated root would satisfy $4nY^{n-1}=3$ and $Y=-n/(3(n-1))$. This is impossible because $4n(4/9)^{n-1}<3$ for $n\ge4$, as follows at $4$ and then by successive ratios. Apply~\cite[Theorem~2.2]{BEG} with $K=\mathbb Q$, only the infinite place in $S$, $b=1$ and $\widehat h=\log4$. For $d_*=n-1\le47$ it gives
\begin{equation}\label{eq:goor-baker}
 \max\{\log y,\log(2x+1)\}
 \le(4d_*)^{212d_*^4}\,4^{50d_*^4}.
\end{equation}
The bound proves effectivity. Enumerating the remaining $20$ curves up to this bound is beyond the computation here.

\end{proof}

There is a qualified extension to weighted repunits. If $a_0\rho_m(x)=b_1\rho_n(y)$ with positive integers $a_0,b_1$ and $n>m\ge4$, set $J=b_1(x-1)-a_0(y-1)$. Then
\[
a_0(y-1)x^m+J=b_1(x-1)y^n.
\]
For $J\ne0$, move $J$ to the other side if necessary and divide by the common divisor, which is at most $|J|$. Outside the primes dividing $a_0 b_1(x-1)(y-1)J$ all orders are zero or at least four. The largest normalized term is at least $a_0(y-1)x^m/|J|$, so \textup{(Ht)} gives
\[
x^m<\frac{2^{77}|J|}{a_0(y-1)}
\bigl(a_0 b_1(x-1)(y-1)|J|\bigr)^s,\qquad s=15.654.
\]
For $J=0$ the equation reduces to $x^m=y^n$. This exceptional case really occurs, for example $3\rho_4(4)=\rho_8(2)$.

\subsection{Even exponents}

\begin{proof}[Proof of Theorem~\ref{thm:even}]\phantomsection\label{proof:even}
Let $n\ge2$. For $n=2,3$ it suffices to assume $v_p(ab)\ne1$ for every $p\ge5$. By Lemma~\ref{lem:squared}\textup{(e)} the positive integers
\[
A=\frac{T_-^2}{g},\qquad B=\frac{4(ab)^n}{g},\qquad C=\frac{T_+^2}{g}
\]
satisfy $A+B=C$ primitively. Put
\[
S=\prod_{\substack{p\ge5\\ v_p(a^{2n}-b^{2n})=1}}p .
\]
An odd prime divides at most one of $T_-,T_+,ab$, since $\gcd(T_-,T_+)\mid2$ and both are prime to $ab$. For a prime $p\ge5$ dividing $ab$, the order in $ABC$ is $nv_p(ab)\ge4$ by our assumptions. For a prime $p\ge5$ dividing $T_-T_+$ it is $2v_p(T_-T_+)$. Consequently $\Xi(ABC)=S^2$ exactly.

If $S=1$, apply \textup{(Cl)}, interchanging $A,B$ if needed. The largest term is then at most $9$, whereas $T_+\ge 2^2+1=5$ if $g=1$, and $T_+\ge3^2+1=10$ if $g=4$. In either case $C\ge25$, a contradiction. Thus a prime counted by $S$ divides exactly one of $T_-,T_+$ to order one. In addition, \textup{(Ht)} yields the quantitative estimate
\[
 S^{10.436}>\frac{(a^n+b^n)^2}{2^{79}},
\]
since $2\eta<10.436$, $g\le4$ and $b_0\le77$.
\end{proof}

The same argument applies to other Lucas pairs. In the second example the discriminant contributes a factor at $5$ and we use \textup{(Ht)}.

\begin{corollary}\label{cor:evenindex}
Assume~\cite[Hypothesis~2.1]{PM-I}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every $n\ge3$ some prime $p\ge5$ divides the Pell number $P_{2n}=2P_nR_n$ exactly once.
\item For every $n\ge4$ with $n\ne6$ some prime $p\ge7$ divides the Fibonacci number $F_{2n}=F_nL_n$ exactly once.
\end{enumerate}
\end{corollary}

\begin{proof}
Lemma~\ref{lem:squared}\textup{(a)} gives $U_{2n}=U_nV_n$ by factoring $\alpha^{2n}-\beta^{2n}$, hence both product identities.

(a) Since $R_n^2-2P_n^2=(-1)^n$, the integers $1$, $2P_n^2$, $R_n^2$ are the terms of a primitive sum of positive integers. If no prime $p\ge5$ divides $P_nR_n$ exactly once, then each such prime dividing the product of the three terms has order $2v_p(P_nR_n)\ge4$. Thus \textup{(Cl)} bounds each term by $9$. But the Pell recurrence gives $P_n\ge P_3=5$ for $n\ge3$, contradicting $2P_n^2\le9$.

(b) Set $g=4$ if $3\mid n$ and $g=1$ otherwise. Lemma~\ref{lem:squared} and the parities in Proposition~\ref{prop:fibindex} show that $L_n^2/g$, $5F_n^2/g$ and $4/g$ form a primitive sum $A+B=C$ after rearrangement. With $\varphi=(1+\sqrt5)/2$, the larger of $|L_n|$ and $\sqrt5|F_n|$ is $\varphi^n+\varphi^{-n}$ by the root formulas. Hence $C>\varphi^{2n}/4$.

If no prime $p\ge7$ divides $F_nL_n$ exactly once, every such prime in $ABC$ has order $2v_p(F_nL_n)\ge4$. Only $5$ can contribute to $\Xi$, so $\Xi(ABC)\le5^3$. By \textup{(Ht)},
\[
2n\log\varphi<79\log2+15.654\log5<79.96<168\log\varphi.
\]
Thus $n\le83$. To make the finite part independently checkable, here are witnesses in increasing order of $n$ from $4$ to $83$, ten consecutive indices per line, with a dash at $n=6$:
\[
\begin{array}{r|rrrrrrrrrr}
n\text{ starts at}&\multicolumn{10}{c}{p}\\\hline
4 &7&11&-&13&7&17&11&89&7&233\\
14&13&11&7&1597&17&37&7&13&43&139\\
24&7&11&233&17&13&59&11&557&7&89\\
34&67&11&7&73&37&79&7&2789&13&6709\\
44&7&11&139&2971215073&7&13&11&919&7&953\\
54&17&89&13&37&59&353&7&4513&557&13\\
64&7&11&43&269&7&137&11&6673&7&151549\\
74&73&11&7&13&79&157&7&17&163&35761381
\end{array}
\]
Each displayed witness is prime by trial division through $\lfloor\sqrt p\rfloor$. Starting from $(0,1)$ and performing $2n$ replacements $(u,v)\gets(v,u+v)\bmod p^2$ gives $u\ne0$ and $p\mid u$ in every listed case. The supplement also checks existence by factoring $F_{2n}$ in \texttt{check\_even\_indices.gp}.
\end{proof}

For $n=1,2,3,6$ the numbers $F_{2n}$ are $1$, $3$, $8$, $144$, respectively. Part~(b) specifies a prime outside $\{2,3,5\}$ under a different hypothesis from Theorem~\ref{thm:fib}\textup{(a)}.

\subsection{Differences of sixth powers}\label{sec:sixth}

The exponent six requires additional input. In the squared triple at index three the term involving $ab$ is only $3$-full. We use the size bound and the two local comparisons from the paper on Luca's problem. The finite step uses neither comparison.

\begin{proposition}\label{prop:sixth}
For coprime integers $a>b\ge1$ with $a\le 2^{20}$, some prime $p\ge5$ divides $a^6-b^6$ exactly once. Under~\cite[Hypothesis~3.1(ii),(iii)]{PM-IV} this holds for every coprime pair $a>b\ge1$.
\end{proposition}

\begin{proof}
\emph{The finite step.}
For a counterexample, each of the factors
\[
 a-b,\quad a+b,\quad a^2+ab+b^2,\quad a^2-ab+b^2
\]
is powerful away from $2,3$. Indeed, in $\mathbf F_p$ for $p\ge5$ dividing $a^6-b^6$, $b$ is invertible and $a/b$ has multiplicative order $1,2,3,6$, respectively, in the four cases. Thus such a prime cannot occur in two factors. Both quadratics are odd. If $3$ divides $a^2\pm ab+b^2$, then $3\mid a\mp b$ and $3\nmid ab$, so
$a^2\pm ab+b^2=(a\mp b)^2\pm 3ab$ has order exactly one at $3$.

Put $L=2^{20}$. The script \texttt{check\_sixth.py} enumerates two sets, with positive integers $x,y$,
\begin{align*}
 \mathcal L&=\{j x^2 y^3\le 2L: j\in\{1,2,3,6\}\},\\
 \mathcal Q&=\{x^2 y^3\le 3L^2:\gcd(xy,6)=1\}.
\end{align*}
These descriptions are exhaustive. At $2$ and $3$ one may remove a factor of order one if needed. Every remaining positive order is even or is three plus an even nonnegative integer. The loops run while $jy^3$ stays within the indicated bound and use integer square roots for the last $x$. For $u<v$ in $\mathcal L$ of the same parity with $u+v\le 2L$, form $a=(v+u)/2$, $b=(v-u)/2$ and impose coprimality. This covers every possible pair, by taking $u=a-b$ and $v=a+b$. Test each quadratic for membership in $\mathcal Q$ after division by $3$ if divisible. The two sets have $4\,960$ and $813\,017$ elements. Of $1\,664\,793$ coprime pairs only
\[
 (5,3),\qquad(74,47),\qquad(112897,112728)
\]
pass the first quadratic test. In the second quadratic the primes $19,7,43$, respectively, have order one. This proves the first assertion.

\emph{The height step.}
Suppose now that the hypotheses in the second assertion hold and there is a counterexample. Put $g=4$ for odd $ab$ and $g=1$ otherwise. Write
\[
 A=4(ab)^3/g,\quad S_-=(a^3-b^3)^2/g,\quad
 S_+=(a^3+b^3)^2/g,\quad M=S_+,\quad H=\log M.
\]
These integers give the primitive relation $A=S_+-S_-$.
At each odd prime, positive orders in $S_-,S_+$ are at least four.
For $p\ge5$ this follows from the counterexample assumption and $\gcd(a^3-b^3,a^3+b^3)\mid2$. At $3$ it follows from the preceding quadratic calculation, since $3\mid a^3\pm b^3$ implies $3\mid a\pm b$ as well. The integer $A$ is $3$-full. If $ab$ is even, then both squares are odd. If $ab$ is odd, exactly one of the two squares is even and its order at two is even. Thus, unless this order is two, the three terms are $3$-full and two are $4$-full. Then $M<2^{57}$ by~\cite[Hypothesis~3.1(ii)]{PM-IV}.

It remains to treat $ab$ odd with one square of order two at $2$. Write $A=B+C$ with $B,C$ the signed squares $S_+,-S_-$ ordered so that $C$ is even. Hence $B$ is odd and $v_2(C)=2$. We spell out the estimates used from~\cite[Section~3.1, (3.1)]{PM-IV}. The letters $X,D$ in the following two paragraphs denote the covers of that paper.

If $A\ge M/16$, use $X$ with target $G v_p(A)$, $G=0.10009$. The odd-prime losses are nonpositive except for a loss at most $5/36$ at $3$, since the positive odd-prime orders in $A,B,C$ are at least $3,4,4$ respectively. At $2$ the loss is at most $13/24$ by~\cite[Lemma~3.2, last assertion]{PM-IV}. With $\log A\ge H-4\log2$, the comparison gives
\[
 (G-1/12)H
 <0.368+(1/4+5/36)\log3-0.31891
   +(13/24+4G)\log2 .
\]
It follows that $H<67.40$.

If $A<M/16$, then $|B|,|C|>15M/16$ and one has magnitude $M$. In particular $A$ is smallest, as required for $D$. Put $c=0.12199$, $d=0.05112$ and take target $c v_p(B)+d v_p(C)$. We use the order-four rows of~\cite[Lemmas~5.3 and~6.4]{OAI-Beal}, included in~\cite[Hypothesis~3.1(iii)]{PM-IV}. More precisely, at positive orders $m\ge4$ the lower bounds on the corrected gains, after adding $7/78$ at $3$ and zero at larger primes, are
\[
  4c+(m-4)0.146745\quad\text{in }B,\qquad
  4d+(m-4)0.0537725\quad\text{in }C.
\]
These dominate $cm,dm$. At an odd prime in $A$ the order is at least three and the target is zero, with the same allowance at $3$. This uses the base rate $c$ in $B$, without the improvement for orders at least five in~\cite[Section~3.1]{PM-IV}.

At $2$ the loss is at most $2d$. Here is a direct check with the first-order rules of~\cite[Section~3.2]{PM-IV}. On $D$ write $w^2=-B/C$, $t=1/w$, $U^3=(t+1)/(t-1)$ and use $v(2)=1$. Then $v(t)=1$ and $t^2=-C/B$ is rational. The logarithmic rule $v(\partial\log(t^2))\ge -1$ gives $v(\partial t)\ge -1$. The differentiated relation
\[
 3U^2(t-1)\partial U+(U^3-1)\partial t\in\mathcal O_{\mathbf C_2}
\]
has a unit coefficient on $\partial U$ and $v(U^3-1)=1$. Thus $\partial U$ is integral. The change to the integral chart is unimodular over the unramified integers, so the zero-weight test~\cite[(3.2)]{PM-IV} with $\ell=0$ gives nonnegative gain. The finite correction is zero since $v(w)\ne0$. This proves the claimed loss for the target $2d$.

Consequently, using $c>d$ to allow for the smaller square, we obtain
\begin{align*}
 (c+d-1/6)H
 &<0.313+(1/4+7/78)\log3-0.256040\\
 &\hspace{1.1em}{}+2d\log2+c\log(16/15).
\end{align*}
Thus $H<79$. The script also checks both divisions and $79<114\log2$ by rational upper and lower bounds on logarithms. In every case $a^6<4M<2^{116}$, so $a<2^{20}$, a contradiction to the finite step.
\end{proof}

In particular, under these inputs $a^3-b^3$ and $a^3+b^3$ cannot both be powerful. Substituting $a^k,b^k$ for $a,b$ gives the same simple-prime conclusion for every exponent divisible by six.

\subsection{Infinite families at exponents three and four}\label{sec:smallfamilies}

The obstruction to a uniform upper bound at exponents three and four is arithmetic. Both signs give infinitely many examples even after perfect powers are excluded. We give explicit families. The quartic construction starts from Elkies's examples~\cite{ElkiesMO}. For the elliptic curve approach to fourth powers and the minimality of the example for the sum see Elkies and Goel~\cite{ElkiesGoel}.

\begin{proposition}\label{prop:smallfamilies}
For each $n\in\{3,4\}$ and each sign, infinitely many distinct powerful integers of the form $a^n\pm b^n$ with $a>b\ge1$, $\gcd(a,b)=1$, are not perfect powers. This assertion is unconditional.
\end{proposition}

\begin{proof}
\emph{Cubes.}
Take $r=5+150k$ with $k\ge0$ an integer. Set $s=1$ for the difference and $s=2r+1$ for the sum. Put
\[
 u=9r^2s^2,\qquad w=\frac{27r^4-s^4}{2},\qquad
 h=\frac{27r^4+s^4}{4},\qquad x=\frac{u+w}{2},\quad y=\frac{u-w}{2}.
\]
Both $r,s$ are odd, coprime and prime to $3$. Thus $w$ is odd and $h,x,y$ are integers. A prime dividing $u$ divides $3rs$ and cannot divide $w$, as is seen by reducing $2w$ at that prime. Hence $\gcd(x,y)=1$. For $s=1$ we have $w>u>0$. For $s=2r+1$ we have $2<s/r\le11/5$ and $0<27-(s/r)^4<18(s/r)^2$, so $0<w<u$. Therefore $a=x>b=|y|>0$ with the intended sign of $y$. Since $4h^2-w^2=27r^4s^4$, we obtain
\[
 x^3+y^3=u\frac{u^2+3w^2}{4}=27r^2s^2h^2.
\]
This is powerful. Its orders at $3$ and $5$ are $3$ and $2$, since $3\nmid h$, $v_5(r)=1$ and $5\nmid sh$. No exponent greater than one divides both orders. The values tend to infinity with $r$.

\emph{Fourth powers.}
For $\sigma\in\{1,-1\}$ write $F=a^4+\sigma b^4$. Use the respective initial pairs in
\begin{align*}
 1322049209^4+427511122^4 &=17^3(73993169\cdot338837713)^2,\\
 10113607^4-4319999^4 &=6\cdot41056761311940^2 .
\end{align*}
Both pairs are coprime. In the second line $6\mid41056761311940$. We give a direct polynomial iteration so that the argument requires no rank calculation.

Write $u=a^4$, $v=b^4$ and put
\begin{align*}
 A&=a(u^2-6\sigma uv-3v^2),\qquad B=b(3u^2+6\sigma uv-v^2),\\
 R&=u^4+28\sigma u^3v+6u^2v^2+28\sigma uv^3+v^4.
\end{align*}
Expansion gives $A^4+\sigma B^4=F R^2$. Neither quadratic factor vanishes, since their discriminants in $u/v$ are $48$. Also $R\ne0$, since the monic polynomial in $u/v$ has constant term $1$ and $u/v>1$. No odd prime divides both $A,B$. Such a prime could divide neither $a$ nor $b$. Subtracting three times the first quadratic from the second would then give $3\sigma u+v\equiv0$, making the first congruent to $-8u^2$, a contradiction.

For the sum, the bases have opposite parity and $A,B$ retain their respective parities. For the difference, the two bases are odd, so $u\equiv v\equiv1\pmod{16}$ and both quadratic factors have order two at $2$. Hence $g=\gcd(A,B)$ is respectively $1$ or $4$. Use $|A|/g,|B|/g$ as the next pair, arranging them in decreasing order. In the difference case $|A|>|B|$ by the identity. In the sum case the parities differ. The next value is $F R^2/g^4$. Each odd prime in $F$ retains order at least two and each new odd prime occurs at least twice. For the difference, $R\equiv -48v^4\pmod{32}$, since $16\mid u-v$ and the derivative in $u$ at $u=v$ is $-96v^3$. Thus $v_2(R)=4$ and $v_2(F)$ is unchanged. For the sum $F$ stays odd.

For any $p\ge5$ dividing $F$, substitution $u\equiv-\sigma v\pmod p$ gives $R\equiv-48v^4\not\equiv0$. Thus its order is preserved. For the difference this preserves the initial orders $5,2$ at $2,5$ respectively, using the preceding dyadic calculation. For the sum, the initial order at $17$ is three and some prime $p\ge5$ has order not divisible by three. Indeed, $73993169\cdot338837713$ is prime to $6\cdot17$ and is $2$ modulo $73$, which is not a cube since $2^{24}\equiv64\not\equiv1\pmod{73}$. Thus no term of either iteration is a perfect power.

Finally, for the difference $A\ge a^9$. For the sum, if $b/a\le1/2$ then $A\ge a^9(1-6/16-3/256)>a^9/2$, and otherwise $B>b(3a^8-b^8)>a^9$. The new larger base is at least $a^9/4$, so the bases grow without bound. Since $a^4-b^4\ge a^3$, the values do as well.
\end{proof}

\subsection{A separate coefficient at each prime}\label{sec:gapdepth}

We assume the Gaussian comparison of Hypothesis~\ref{hyp:T} throughout this subsection. The quantity that matters for $n!$ is the distribution of its prime orders. A common coefficient for all orders at least three discards much of the contribution from the small primes.

Put $b_*=1.35454$, $\alpha_*=b_*-1$ and, for positive integers $j$, put
\[
 D_1=6+b_*,\qquad D_2=3+2b_*,\qquad
 D_j=\frac{1.56}{j}\left(1+\frac1{2(j^2-1)}\right)\quad(j\ge3).
\]
Write $D(X)=\sum_{p\mid X}D_{v_p(X)}\log p$ for $X\ne0$.
The sequence is decreasing and $0<D_j-D_{j+1}<6$. Indeed $D_1-D_2=3-b_*$, $D_2<6$ and both factors in the formula for $j\ge3$ decrease.

\begin{lemma}\label{lem:gapdepth}
For positive integers $M\ne X$ put $d=|M-X|$ and $h=\gcd(M,X)$. Then
\begin{equation}\label{eq:gapdepth}
6\log\spart(M)+11\log d>
\alpha_*\log X-D(X)-103+(5-\alpha_*)\log h.
\end{equation}
\end{lemma}

\begin{proof}
In Proposition~\ref{prop:depth}, at a retained depth $j$ use $B_j$ in the integral itself. With $w=0.39$ the formula there gives
\begin{align*}
 6B_j&=b_\infty+1.56\log(1-j^{-2}),\\
 b_\infty&=8(w-1/4)+4w\log(1/(4w^2))-2w\log 2>b_*.
\end{align*}
Since $-\log(1-t)\le t+t^2/(2(1-t))$ for $0<t<1$ by the power series, $6jB_j\ge b_*j-D_j$.
Use $(b_*j-D_j)/6$ in place of $\kappa j/6$ at each such mark. This is valid for stable data by the integral. For unstable data the proposed sum is at most $b_*\mathcal C(Z)/6$, and the same argument applies because $b_*/3<1$ and $b_*\ell/(6w)<0.44$. Each depth occurs at six of the $24$ marks. For an omitted order $j=1,2$ at a good prime, the zero-weight loss after summation is at most $9(1-j/3)\log p$, so adding back $b_*j\log p$ costs exactly $D_j\log p$ in this upper bound. At three the omitted orders cost at most that much as the wild loss is already in the constant. At two, omission below $16$ costs at most $15b_*\log 2$. For order $m\ge16$ the change from $b_*m$ to $b_*(m-7)-D_{m-7}$ costs at most $7b_*+D_9<15b_*$ in valuation units. Thus for every primitive $\fu+\fv=\fw$,
\[
 b_*\log|\fv|\le H+88+15b_*\log2+6\log\spart(\fu)
                  +D(\fv)+12\Delta_{12}(\fw).
\]

Take $(\fu,\fv,\fw)=(M/h,-X/h,(M-X)/h)$. At $p\mid h$ at most one of $\fu,\fv$ has positive order. If $p\mid\fv$, reducing the order by $v_p(h)$ increases its cost by at most $6v_p(h)\log p$. Otherwise only $\fu$ can cost anything, at most $6\log p$. Thus
\[
6\log\spart(\fu)+D(\fv)\le6\log\spart(M)+D(X)+6\log h.
\]
Also $12\Delta_{12}(\fw)\le11\log(d/h)$. For $d<X/100$ we have $H\le\log(X/h)+\log(1.01)$. Rearrangement gives~\eqref{eq:gapdepth}, since $88+15b_*\log2+\log(1.01)<103$. If $d\ge X/100$, use $X\le100d$, $h\le d$ and $D(X)\ge0$ directly.
\end{proof}

\begin{proposition}[Factorial gaps]\label{prop:factorialnew}
Let $n\ge1\,700\,000$ be an integer and $M$ a positive integer distinct from $n!$. Then
\begin{equation}\label{eq:factorialnew}
 \spart(M)^{6/11}|M-n!|>(n!)^{\nu},\qquad
 \nu=\begin{cases}
 1/100000 & (1\,700\,000\le n<10^8),\\
 1/167 & (n\ge10^8).
 \end{cases}
\end{equation}
For powerful $M$ the factor $\spart(M)^{6/11}$ is one. In particular neither unit shift is powerful in this range. As $n\to\infty$, one may take $\nu=0.35454/11-O(1/\log n)$ uniformly in $M$.
\end{proposition}

\begin{proof}
Write $\theta(x)=\sum_{p\le x}\log p$. Since $v_p(n!)\ge\lfloor n/p\rfloor$ and $D_j$ decreases, telescoping gives
\begin{equation}\label{eq:factorialF}
 D(n!)\le D_1\theta(n)-\sum_{j=2}^{30}(D_{j-1}-D_j)\theta(n/j)=:F_D(n).
\end{equation}
This amounts to replacing all orders above $30$ by $30$ after taking the floor. By~\eqref{eq:gapdepth} it suffices to show
\begin{equation}\label{eq:factorialtarget}
 (\alpha_*-11\nu)n(\log n-1)>F_D(n)+103,
\end{equation}
using $\log(n!)>n(\log n-1)$. For $n\ge10^7$, the estimate
$|\theta(x)-x|<x/(2\log x)$ of Rosser and Schoenfeld~\cite[Theorem~4]{RS62} applies to every argument $x=n/j$ here, since $x>563$. With lower bounds $L$ for $\log n$ and $T$ for $\log(n/30)$ this gives
\[
 \frac{F_D(n)}n<
 D_1\left(1+\frac1{2L}\right)
 -\left(1-\frac1{2T}\right)\sum_{j=2}^{30}\frac{D_{j-1}-D_j}j .
\]
For $n\ge10^7$ take $(L,T)=(16.1,12.7)$ to obtain $5.062$ as an upper bound. For $n\ge10^8$ take $(18.4,15)$ to obtain $5.017$. In each range $(\alpha_*-11\nu)(L-1)$ exceeds the corresponding upper bound plus $103/n$, proving~\eqref{eq:factorialtarget}. The same estimates show $D(n!)=O(n)$, giving the asymptotic assertion directly from~\eqref{eq:gapdepth}.

Here are details of the remaining integer check in \texttt{check\_factorial.py}. For each $t\le10^7$ multiply the primes up to $t$ in order, truncating the running product to its leading $64$ bits after each multiplication and keeping a separate binary exponent. Write $u(t)$ for the resulting floor of the binary logarithm. Each discarded part is less than $2^{-63}$ times the retained value. Since $(1+2^{-63})^{10^7}<2$,
\[
 u(t)\log2\le\theta(t)<(u(t)+2)\log2.
\]
The sieve of Eratosthenes supplies the primes. Divide $[1\,700\,000,10^7-1]$ into $83\,000$ intervals $[l,r]$ of $100$ integers. In $F_D$ use the upper bound at $r$ for the first term and the lower bounds at $\lfloor l/j\rfloor$ for the subtracted terms. Bound $\log n$ below by
\[
 a\log2+2\sum_{i=0}^6\frac{z^{2i+1}}{2i+1},\qquad
 a=\lfloor\log_2 l\rfloor,\qquad z=\frac{l-2^a}{l+2^a}.
\]
This follows from the positive series for $\log((1+z)/(1-z))$. Use $0.6931471805<\log2<0.6931471806$ and round each coefficient times $\log 2$ outwards to a multiple of $10^{-10}$, and each positive series term downwards on the same grid. The least integer part of the resulting lower bound for the left side of~\eqref{eq:factorialtarget} minus the right side is $3254$, in the interval beginning at $1\,702\,100$.
\end{proof}

Goel~\cite[Theorems~1.3(3) and~1.4]{Goel} gives a cutoff of $9.3\times10^7$ for unit shifts and a gap exponent $1/10000$ from $10^8$ on using a separate spectral argument. Proposition~\ref{prop:factorialnew} uses only the Gaussian comparison. It leaves a finite problem for powerful unit shifts below $1\,700\,000$.

\subsection{Consecutive terms and products in an interval}\label{sec:blockproducts}

We continue to assume the Gaussian comparison. Two savings from Section~\ref{sec:sharper} also apply to triples outside the binary recurrence setting. We detail their scope to separate them from the special estimates for high exponents.

\begin{lemma}\label{lem:unitcost}
In~\eqref{eq:localGwild} one may replace $88$ by $78.13$. When $|\fw|=1$, one may further subtract $9\log3$ and, if $\fv$ is even, also $12\log2$.
\end{lemma}

\begin{proof}
The shifted coefficient norms and the Parseval bound in Section~\ref{sec:sharper} use only integrality, $\fv\ne0$ and $|\fw|,|\fv|\le e^H$. Thus the same $K_0<78.13$ works. If $|\fw|=1$, then $X_0=\fu/\fw$ is integral at three. The argument there for $3\nmid ab$ uses exactly this condition. The quartics reduce to $(s-1)(s+1)^3$, the six marks over the simple roots have loss at most $2$ and the other eighteen have loss at most $7/3$. This saves $(6+18\cdot2/3)(\log 3)/2$. If $\fv$ is even, $X_0$ is a unit at two. Its square root lies in an unramified extension of $\mathbb Q_2(i)$ by the odd unit argument of that section. The same quartic and cubic degree bounds now give loss at most $5/2$ at each mark, saving $12\log2$. The most we deduct per mark is $\tfrac12\log 2+\tfrac12\log3$, so the unstable bounds continue to hold.
\end{proof}

\begin{corollary}\label{cor:unit425}
If $M$ is powerful, $X$ is $3$-full and $|M-X|=1$, then $\max(M,X)<e^{425}$. For odd $X$ one has $\max(M,X)<e^{402}$.
\end{corollary}

\begin{proof}
Take $(\fu,\fv,\fw)=(M,-X,M-X)$ with $\kappa=1.17$. If $X\ge100$, then $H\le\log X+0.01$. All good-prime losses vanish and $e_3(v_3(X))=0$. For odd $X$ we obtain
$0.17\log X<78.13-9\log3+0.01$. For even $X$ add at most $(15\cdot1.17-12)\log2$ to the right by Lemma~\ref{lem:unitcost}. Dividing by $0.17$ and adding $0.01$ bounds $H$ as claimed. The case $X<100$ is immediate.
\end{proof}

\begin{proposition}[Products along a progression]\label{prop:blockproduct}
Let $x>t\ge1$ be integers, $h=\gcd(x,t)$ and $P=(x-t)x(x+t)$. Then
\begin{equation}\label{eq:threeproduct}
 0.5068\log x+3.4932\log h
 <90.30+10\log t+6\log\spart(P).
\end{equation}
For $t=1$ the constant can be replaced by $72.10$. In particular a powerful product of three consecutive integers has centre less than $e^{143}$.

More generally write $P_k(s)=\prod_{i=1}^k(s+i)$, where $s\ge0$ and $k\ge3$ are integers. Then
\begin{align}
 0.5068(k-2)\log(s+1)
 &<72.10(k-2)+17.5068\big(\log\spart(P_k(s))\notag\\
 &\hspace{9em}{}+\log((k-1)!)+\theta(k-1)\big).\label{eq:blockprod}
\end{align}
Consequently a powerful block satisfies
$s+1<\exp(142.3+o(1))\, k^{34.544}$ as $k\to\infty$.
\end{proposition}

\begin{proof}
Set $y=x/h$, $z=t/h$ and take $(\fu,\fv,\fw)=(z^2-y^2,y^2,z^2)$, a primitive triple with $H=2\log y$. Take $\kappa=1.2534$ in~\eqref{eq:localGwild}. At a good prime the first two terms are coprime. Their total cost is zero except when the order in $(y-z)y(y+z)$ is one. It is then $6\log p$ for a prime of $y^2-z^2$, or $5.5068\log p$ for a prime of $y$. Such a prime either divides $h$ or divides $P$ exactly once. If $v_p(z)=a\ge1$, the last term costs at most $(12-2a)_+\log p\le10a\log p$. At three $e_3(2v_3(y))\le2$ and it is positive only when $v_3(y)=1$. The cost $2\kappa\log3$ then fits in the centre coefficient $5.5068\log3$. At two $e_2(2v_2(y))\le14$. Thus
\[
 0.5068\log y<
 78.13+14\kappa\log2+6\log\spart(P)+6\log h+10\log z.
\]
Substitution gives~\eqref{eq:threeproduct}. For $t=1$ we have $h=z=1$, and Lemma~\ref{lem:unitcost} gives a constant at most
$78.13-9\log3+\max(0,14\kappa-12)\log2<72.10$.
Keeping the two coefficients separate gives
\begin{align*}
 0.5068\log x <{}&72.10+6\log\spart(x-1)\\
 &{}+5.5068\log\spart(x)+6\log\spart(x+1).
\end{align*}
Indeed a prime occurring exactly once in an endpoint product occurs exactly once in an endpoint.

Sum over $x=s+2,\ldots,s+k-1$. Each factor contributes with coefficient at most $17.5068$. A prime $p\ge k$ divides at most one entry, hence any such prime counted occurs exactly once in $P_k(s)$. For $p<k$ there are at most $1+\lfloor(k-1)/p\rfloor$ entries divisible by $p$. Summation over these smaller primes costs at most $\theta(k-1)+\log((k-1)!)$ by Legendre's formula. This proves~\eqref{eq:blockprod}. Finally $\theta(k-1)=k+o(k)$ by the bound used in Proposition~\ref{prop:factorialnew}, while $\log((k-1)!)=k\log k-k+O(\log k)$ by integral comparison. Use $72.10/0.5068<142.3$ and $17.5068/0.5068<34.544$.
\end{proof}

\subsection{Perfect powers in a wider interval about a factorial}\label{sec:perfectgap}

Hotta~\cite[Theorem~1.2]{Hotta} gives $|n!-m^k|>n$ for $n\ge8$ and $m,k\ge2$. We use that preprint's ordered-pair method with a wider interval. There is an additional issue here. A displacement exceeding $n$ need not divide $n!$. We keep the part that survives division by the greatest common divisor and test arbitrary signed displacements in the middle range.

\begin{hypothesis}[Cyclic comparison for this subsection]\label{hyp:gapcyclic}
Assume the cyclic height inequality in the form stated in~\cite[Theorem~2.1]{Hotta}, with the admissible local estimates for distinct coprime positive integers in~\cite[Section~3]{Hotta}, at $q=13/4$.
\end{hypothesis}

This is an additional input from a preprint. We use its stated inequalities and do not assert an independent verification of the underlying formal development.

\begin{theorem}\label{thm:perfectgap}
Under the Gaussian comparison of Hypothesis~\ref{hyp:T} and Hypothesis~\ref{hyp:gapcyclic}, for all integers $m,k\ge2$ one has
\[
 |n!-m^k|>n^{7/3}\qquad(n\ge9).
\]
In particular $64|n!-m^k|\ge81n^2$ for $n\ge8$, with equality exactly at $(n,m,k)=(8,201,2)$. The assertion for cubes needs only the Gaussian comparison.
\end{theorem}

\begin{proof}
Write $N=1\,700\,000$. For $n\ge N$, $n!$ is not a perfect power, since a prime between $n/2$ and $n$ has order one by Bertrand's postulate. Proposition~\ref{prop:factorialnew} suffices because
\[
 \frac{\log(n!)}{100000}>
 \frac{n(\log n-1)}{100000}>\frac73\log n.
\]
It remains to consider $8\le n<N$. We may absorb a complementary exponent into the base and take $k$ prime. The equality case will be checked separately. For $n\ge9$ put $d=|m^k-n!|$ and suppose $1\le d\le n^{7/3}$. The zero displacement is excluded as before.

\medskip
\noindent\textit{The two consequences of the cyclic input.}
For distinct coprime positive integers $B,C$, let $P=BC$, $A=|B-C|$ and $H_0=\log\max(B,C)$. For a row $L$ define
\[
 W_L(T)=\sum_{p\mid T} L_{v_p(T)}\log p,\qquad
 F_L(n)=L_1\theta(n)-\sum_{j=2}^{10}(L_{j-1}-L_j)\theta(n/j).
\]
Set $L_0=0$ and $L_j=L_{10}$ for $j>10$. The two rows we need from~\cite[Section~4]{Hotta} are
\[
\begin{array}{c|rrrrrrrrrr}
 j&1&2&3&4&5&6&7&8&9&10\\ \hline
 1000E_j&736&472&400&328&270&230&199&173&154&138\\
 1000V_j&829&657&536&415&323&266&226&197&174&157
\end{array}
\]
Write $R(C)=\prod_{1\le v_p(C)<5}p$. We claim
\begin{align}
 0.23567\log P&\le H_0/3+W_E(P)+\tfrac23\log A+19,\label{eq:hotE}\\
 0.328488\log B+0.09949\log C
 &\le H_0/3+W_V(B)+0.7\log R(C)\notag\\
 &\hspace{5em}{}+\tfrac23\log A+19.\label{eq:hotV}
\end{align}
The second estimate keeps the contribution away from $P$ also when $A>1$. Proposition~4.3 of~\cite{Hotta} is stated for $A=1$.

For details, the two algebraic integers in the cyclic comparison are $\sqrt C+\sqrt B$ and $\sqrt C-\sqrt B$. They have product $C-B$ and their quotient has only itself and its inverse as possible conjugates. The archimedean and common-divisor budget is $H_0/3+10$ as in~\cite[Section~3]{Hotta}. At a prime of order $j$ in $P$ let the subscript $i=0,1$ refer to divisibility of $B,C$, respectively. Put $r_0=q(3/4)^{1/4}$ and $r_1=q(1/12)^{1/4}$. The gains at $p\ne3$ are $G_i(j)=j/2-1$ for $j\le2$ and, for $3\le j\le10$,
\[
 G_i(j)=\frac{2}{q-1}\big(\sqrt{r_i u(2v-u)}-v\big),\quad
 u=j/2-1,\quad v=\min\{j/2,(1+r_i)u/2\}.
\]
Thereafter increase $u,v$ by $1/2$ at each step. Then $G_i(j+1)-G_i(j)\ge\lambda_i=(\sqrt{r_i}-1)/(q-1)$ for $j\ge10$, since $\sqrt{(s+1/2)(t+1/2)}\ge\sqrt{st}+1/2$ for $s,t\ge0$. In particular
\begin{align*}
 (G_0(j)+G_1(j))/2&\ge0.23567j-E_j,\\
 G_0(j)&\ge0.328488j-V_j,\\
 G_1(j)&\ge0.09949j-0.7\,\mathbf 1_{j<5}.
\end{align*}
These are the $q=13/4$ bounds of~\cite[Lemma~4.1]{Hotta}. The finite checks at $j\le10$ and the three slope comparisons are repeated in \texttt{check\_factorial.py} using integer square roots rounded down on a grid of mesh $10^{-14}$. A lower value of $r_i$ is valid because $v$ maximizes the expression for that value on $[u,j/2]$, and the expression increases with $r_i$ for fixed $v$.

At three a deduction of $3\log3$ suffices for each inequality. For $j\le4$ the local gain is at least $-3/2$ and $1.5+4(0.329)<3$. For $j\ge5$ the gain is at least $(j-5)\lambda_i$, and each required slope is at most $0.329$ with $5(0.329)<3$. Outside $P$ the loss for $p>3$ is at most $(2/3)\log p$ at primes dividing $A$, zero otherwise. The costs at two and three outside $P$ fit within $2\log 2$ and $3\log3$, respectively. In the notation of~\cite[(4)]{Hotta},
\[
 10+\tfrac12\log3+\max(0,\log3+\mathcal B(q))+2\log2+3\log3<19 .
\]
Apply the comparison once in each order and average the two resulting inequalities for~\eqref{eq:hotE}. Use just the order $(B,C)$ for~\eqref{eq:hotV}.

For both rows $W_L(n!)\le F_L(n)$ by the same telescoping as in~\eqref{eq:factorialF}. We will use
\begin{equation}\label{eq:cyclicnumerical}
 \gamma n(\log n-1)>F_L(n)+3\log n+20
 \quad(n_0\le n<N)
\end{equation}
for $(L,\gamma,n_0)=(E,0.069,8000)$ and $(V,0.0946,3000)$. The integer check of Proposition~\ref{prop:factorialnew} applies with these rows and $100$ integers per interval. Bound $\log n$ on the right above by $(1+\lfloor\log_2 r\rfloor)\log2$ for right endpoint $r$. For $E$ the $16\,920$ intervals give a least integer part of the lower margin of $79$ at $l=8000$. For $V$ the $16\,970$ intervals give $1$ at $l=3000$.

\medskip
\noindent\textit{Exponents at least five.}
Suppose $n\ge3000$ and $k\ge5$. Take $g=\gcd(n!,m^k)$, $B=n!/g$, $C=m^k/g$, so $A=d/g$. Then $R(C)\mid g$ since orders outside $g$ are multiples of $k$. The maximum increase $V_{j-1}-V_j$ is $0.172$, hence
$W_V(B)\le F_V(n)+0.172\log g$. We have $d<n!/2$, so $H_0\le\log B+\log2$ and $\log C\ge\log B-\log2$. Since $0.328488+0.09949-1/3>0.0946$,~\eqref{eq:hotV} gives
\begin{align*}
 0.0946\log(n!)&< F_V(n)+(0.0946+0.172+0.7)\log g
                       +\tfrac23\log(d/g)+20\\
 &\le F_V(n)+\log d+20.
\end{align*}
This contradicts~\eqref{eq:cyclicnumerical}.

\medskip
\noindent\textit{A sieve for the signed displacement.}
For $k=2,3$ assume $8000\le n<N$ and write $D=m^k-n!$. Then
$|D|\le X_*=345\,000\,000\,000\,000$, since $N^7<X_*^3$.
For squares take the modulus $8$ and all odd primes $p\le499$. For cubes take $2,9$ and all primes $p\le499$ with $p\equiv1\pmod3$. For each chosen prime power $p^e$ we have
\[
 v_p(n!)\ge\lfloor8000/p\rfloor\ge v_p(D)+e.
\]
Indeed for $p\le149$ the left floor is at least $53$, $|D|<2^{49}$ and $e\le3$. For $p\ge151$ the floor is at least $16$, $e=1$ and $|D|<151^{15}$. Thus $v_p(D)=kv_p(m)$. Let $a$ be the part of $m$ supported on the chosen primes. Then $D'=D/a^k$ is coprime to every modulus and $D'\equiv(m/a)^k\pmod{p^e}$ for each. We check that every nonzero integer of absolute value at most $X_*$ satisfying these unit conditions is an actual signed $k$th power, with squares necessarily positive. It follows that $D$ itself is a $k$th power.

Here are the exhaustive steps of \texttt{check\_displacements.cpp}. Start with residue zero modulo one and introduce the chosen moduli through $29$ for squares and through $61$ for cubes. For a current modulus $M$ and each surviving residue $r$, retain precisely the lifts $r+jM$ with $0\le j<f$ satisfying the unit condition at the next modulus $f$, then replace $M$ by $fM$. For each final residue enumerate $r+tM$ in $[-X_*,X_*]$, including negative $t$. For speed, handle $64$ successive integers $t$ together. For each remaining prime $p$ and each possible starting residue $z$ modulo $p$, bit $i$ in its mask records whether $z+iM$ is a nonzero $k$th power modulo $p$. Intersect the masks, discarding bits beyond the last integer in range. Test the surviving integers by binary search for an exact root, rejecting negative squares. The counts are
\[
\begin{array}{l|rr}
 &k=2&k=3\\ \hline
 M &25\,878\,772\,920&93\,633\,057\,882\\
 \text{residues modulo }M&1\,995\,840&3\,225\,600\\
 \text{integers tested}&53\,214\,640\,663&23\,770\,067\,066\\
 \text{survivors}&1\,662\,160&26\,466\\
 \text{survivors failing the root test}&0&0
\end{array}
\]
All numbers fit in signed $64$-bit integers, with unsigned $64$-bit masks. In particular the upper search endpoints $20\,000\,000$ and $80\,000$ have respective powers exceeding $X_*$ and below $2^{63}$.

\medskip
\noindent\textit{Square displacements.}
If $m^2=n!+a^2$ with $a>0$, put $h=\gcd(m-a,m+a)$, $B=(m-a)/h$, $C=(m+a)/h$. Thus $P=n!/h^2$ and $A=2a/h$. Since $a^2\le n!$, $C\le(1+\sqrt2)\sqrt P<3\sqrt P$. In~\eqref{eq:hotE} use $H_0\le\tfrac12\log P+\log3$. The row $E$ has $E_{j-2}-E_j\le0.336$ for $j\ge2$, so division by $h^2$ costs at most $0.336\log h$. As in~\cite[(18)]{Hotta}, $0.23567-1/6>0.069$ and $0.336+2(0.069)-2/3<0$ give
\[
 0.069\log(n!)<F_E(n)+\tfrac23\log(2a)+20.
\]
Since $a\le n^{7/6}$ this contradicts~\eqref{eq:cyclicnumerical}.

\medskip
\noindent\textit{Cube displacements.}
If $m^3=n!+a^3$ with signed $a\ne0$, take
$Q(n)=\prod_{p\le n,\ p\equiv2\bmod3}p^{\lfloor n/p\rfloor}$ as in~\cite[Section~7.4]{Hotta}. For each such prime
\[
 v_p(m^2+ma+a^2)=2\min(v_p(m),v_p(a)).
\]
After removing the common power of $p$ at least one residue is a unit. If both are units, a zero would give a nontrivial cube root of unity in $\mathbb F_p^\times$, since $p\ne3$. The other case is immediate. From $n!=(m-a)(m^2+ma+a^2)$ we deduce
\[
 Q(n)\mid a^2(m-a),\qquad
 Q(n)\le a^2|m-a|<3n^2(n!)^{1/3},
\]
using $|a|\le n^{7/9}$ and $m<(2n!)^{1/3}$. To disprove this last bound put
$b(i)=\lfloor\log_2(i^{32})\rfloor$ and
\[
 I(n)=\sum_{p\le n,\ p\equiv2\bmod3}\lfloor n/p\rfloor b(p),\qquad
 J(n)=\sum_{i=1}^n(b(i)+1).
\]
Add $b(p)$ at each multiple of the indicated primes, then take prefix sums for $I(n)$. By integer bit lengths, \texttt{check\_factorial.py} finds the minimum of $3I(n)-J(n)-3\cdot32\cdot43$ on $8000\le n<N$ to be $1\,212\,463$, at $8001$. Since $3n^2<2^{43}$, this implies $Q(n)^3>(3n^2)^3 n!$.

\medskip
\noindent\textit{Small indices and equality.}
For $8\le n<8000$ take $w=81$ at $n=8$ and $w=\lfloor\sqrt[3]{n^7}\rfloor$ otherwise. For $k=2,3$, and for every prime $k\ge5$ when $n<3000$, compute $r=\lfloor\sqrt[k]{n!+w}\rfloor$ and test $r^k\ge n!-w$. It suffices to use $k$ smaller than the binary digit count of $n!+w$, because $m\ge2$. In the latter range $n!+w<2^{36001}$, so a prime sieve up to $36001$ suffices. The exact integer roots in \texttt{check\_smallpowers.py} give $7992$ tests for each of $2,3$ and $4\,859\,453$ for larger prime exponents. The only hit is $201^2=8!+81$, and $200^2<8!-81$. The base $201=3\cdot67$ cannot absorb any further exponent. Finally $n^{1/3}>81/64$ for $n\ge9$, proving the quadratic bound with its stated equality case.
\end{proof}

\subsection{An unconditional obstruction from the merit of an \texorpdfstring{$abc$}{abc} triple}
The preceding estimates used local height comparisons. We now
return to the cleared denominators of the repunit equation, asking
how small their radical would have to be in a further solution.
For a primitive sum $A+B=C$, put $H=\log C$ and
$r=\log\operatorname{rad}(ABC)$. Following~\cite[Section~1]{RSTmerit},
its merit is $\mathcal M=(H-r)^2(\log r)/r$.

\begin{proposition}\label{prop:goormerit}
Suppose $x>y\ge2$ and $\rho_3(x)=\rho_n(y)$ with $n>3$.
Apart from the two solutions in Theorem~\ref{thm:goor}, the primitive
sum obtained from~\eqref{eq:goor3} has $H>182$ and
$\mathcal M>120$. In the range $10\le n\le48$ even we also have
$y>2^{33}$, improved to $y>2^{40}$ at $n=10$.
These statements require no height comparison.
\end{proposition}
\begin{proof}
The results of~\cite[Theorems~2 and~4]{BGM} used above leave
only even $10\le n\le48$ or $n\ge50$. For $50\le n\le263$
we need only the exact tests through $y=2^{10}$ in
\texttt{check\_goor.py}, independent of their use with an analytic
bound. For the smaller even exponents, $y$ is even. The extended
test in \texttt{check\_goor\_extra.py} uses one extra restriction.
For every $b\mid n$ with $b\ge2$, the divisor
$\rho_b(y^{n/b})$ of $x^2+x+1$ cannot be $2$ modulo three,
since every prime divisor other than three is $1$ modulo three.
Combine this with the image test of Theorem~\ref{thm:goor} by the
Chinese remainder theorem. At $n=10$ the primes $2,3,5,11,17,41$
leave $420$ classes modulo $230010$. At the other even exponents
we start with $2,3,5,7,11,13$. In each progression intersect the
periodic bit vectors for the $32$ further odd primes below $401$
with the smallest admissible fractions, breaking ties by the smaller
prime. No integer $y\ge2$ survives through the bounds stated.

Write $g=\gcd(4,3y+1)$. The primitive sum is
\[
 (A,B,C)=\big((y-1)z_*^2,3y+1,4y^n\big)/g .
\]
Now $z_*<2y^{n/2}/\sqrt{y-1}$, and
$(3y+1)\sqrt{y-1}<3y^{3/2}$ by squaring. Hence
\[
 \operatorname{rad}(ABC)\le
 \operatorname{rad}(2y)(y-1)z_*(3y+1)
 <\begin{cases}
 6y^{(n+5)/2}&(y\text{ even}),\\
 12y^{(n+5)/2}&(y\text{ odd}).
 \end{cases}
\]
We have $H\ge n\log y$, with $H=n\log y+\log4$ for even $y$.
Substitution gives $H>H_0$ and $r<\alpha H$ in the following rows.
For the last row use $y>2^{10}$ up to $n=263$ and $y\ge2$ thereafter.
\[
\begin{array}{c|ccc}
 n&10&12,14,\ldots,48&\ge50\\ \hline
 H_0&278&275&182\\
 \alpha&.753&.72&.57
\end{array}
\]
In all cases $r\ge\log6$, since the primitive sum involves two
distinct primes. Indeed if only one prime occurs, at most one term
is divisible by it and the other two terms must both be one.
For $r\le3$ we get $\mathcal M>(182-3)^2\log(\log6)/3>120$.
For $r\ge3$ the function $(\log r)/r$ decreases, so
\[
 \mathcal M>\frac{(1-\alpha)^2}{\alpha}H_0\log(\alpha H_0)>120
\]
in each row.
\end{proof}

Consequently a uniform bound $\mathcal M\le120$ for primitive sums
with $H>182$ and $r<H$ would settle the case $m=3$ independently
of the spectral comparisons. This is a separate explicit assumption.
The predicted limit superior $48$ in~\cite[Section~1]{RSTmerit}
allows finitely many larger exceptions and does not suffice.

\begin{proposition}\label{prop:goorwide}
For $m\ge4$ any solution gives a primitive sum with $H>57$ and
$\mathcal M>120$, except possibly at
\[
 (m,n)\in\{4\}\times\{5,6,8,9,11,12,14,15\}
 \quad\text{or}\quad
 (m,n)\in\{5\}\times\{6,8\}.
\]
This conclusion is unconditional.
\end{proposition}
\begin{proof}
Use the primitive sum of Theorem~\ref{thm:goor}\textup{(a)}.
Set $t=\log x$ and $h=(m-1)/(n-1)$. Then $y<x^h$ by
\eqref{eq:goor-h}. Since $g_0\mid x-y$, all primes in the
primitive sum divide $xy(x-1)(y-1)(x-y)/g_0$. Therefore
\[
 H>(m-1)t,\qquad r<(3+2h)t,\qquad
 \frac{C}{\operatorname{rad}(ABC)}
 >\frac{x^{m-1}}{y(x-1)(x-y)}>x^{m-3-h}.
\]
Here the first and third bounds use $C>A=(y-1)x^m/g_0$.
Consider the rows
\[
\begin{array}{c|ccccc}
 m&4&5&6&7&\ge8\\ \hline
 n\ge n_0&16&10&7&8&m+1\\
 h\le h_*&3/15&4/9&5/6&6/7&1\\
 t>t_*&156\log2&56\log2&37\log2&21\log2&11.51
\end{array}
\]
The last bound for $m\ge8$ is from $x>10^5$ by~\cite[Theorem~3]{BGM}.
In each other column, if $t\le t_*=b\log2$ put $J=(m-1)b$.
Then $2\le y<2^{J/(n-1)}$, so $n\le J$.
The exact sieve and bisection of Theorem~\ref{thm:goor}\textup{(a)}
in \texttt{check\_goor\_merit.py} exclude every
$n_0\le n\le J$ through $y=2^{\lceil J/(n-1)\rceil}$.
This proves the last row and hence $H>57$.

For $r\le3$ use $(57-3)^2\log(\log6)/3>120$ as before.
Otherwise monotonicity gives, column by column,
\[
 \mathcal M>
 \frac{(m-3-h_*)^2t_*}{3+2h_*}
 \log\big((3+2h_*)t_*\big)>120 .
\]
Below $n_0$ remove the cases with
$\gcd(m-1,n-1)>1$ by~\cite[Theorem~4]{BGM}. This leaves the
ten indicated pairs.
\end{proof}

\subsection{The size and quality of every additional repunit solution}
The preceding argument sacrifices information at the smallest
exponents. Two extra features help there. First, the consecutive
exponents in~\cite[Theorem~4, case~(4)]{BGM} are already excluded.
Second, the base of smaller size is amenable to a direct sieve,
even for unequal degrees with coprime leading exponents.

\begin{proposition}\label{prop:goorquality}
The primitive sums of Propositions~\ref{prop:goormerit}
and~\ref{prop:goorwide} satisfy all conclusions of
Theorem~\ref{thm:merit}. More precisely, set
\[
 (U,X,j,V,Y,k)=
 \begin{cases}
 (y-1,2x+1,2,4,y,n)&m=3,\\
 (y-1,x,m,x-1,y,n)&m\ge4
 \end{cases}
\]
and $M=VY^k$, $D=M-UX^j$. Apart from the two known solutions,
\[
 M>2^{320},\qquad 1\le U,V,D<M^{1/4},\qquad
 DUVXY<M^{21/23}.
\]
Outside $(4,6),(4,8)$ the last upper bound improves to $M^{6/7}$.
\end{proposition}
\begin{proof}
\emph{The additional sieves.}
For any additional solution, in our order of variables, \cite[Theorem~4]{BGM} excludes
$n=m+1$ for $3\le m\le17$ and all cases $n\le50$ with
$\gcd(m-1,n-1)>1$. The following table displays unconditional
exclusions through $y=2^b$ for the remaining eight pairs of
Proposition~\ref{prop:goorwide}. The final column is a strict
lower bound on merit for any larger solution.
\[
\begin{array}{cc|r|r|r|r}
 m&n& b & \text{progression modulus}&\text{classes}&
   \text{merit bound}\\ \hline
 4&6 &42&46119079   &5654880    &9\\
 4&8 &42&104367307  &4596480    &32\\
 4&9 &44&1331078999 &179424840  &48\\
 4&11&35&50711      &9200       &62\\
 4&12&35&245549     &43648      &76\\
 4&14&39&43629919   &4204200    &120\\
 4&15&35&3606545    &387150     &120\\
 5&8 &39&15302771   &486000     &120
\end{array}
\]

Here is the full local test of \texttt{check\_goor\_more.cpp}.
For each odd prime $p<1000$ form
\[
 S_p=\{a\in\mathbb F_p:\rho_n(a)\in\rho_m(\mathbb F_p)\}.
\]
Take the primes in increasing order of $|S_p|/p$, breaking ties
by increasing $p$. Combine an initial segment of the $S_p$ by
the Chinese remainder theorem until including the next prime
would make the modulus $L$ exceed $2^{b-13}$. For each resulting
residue, enumerate its progression through $2^b$, omitting 0 and 1,
in blocks of at most $2^{16}$ entries. For a block starting at $a$
and each of the next 64 primes use the mask with bit $i$ set
exactly when $a+iL\bmod p$ is in $S_p$. The $64$-bit words repeat
with period $p$ in the word index, and starting at $a$ shifts that
index by $a(64L)^{-1}\bmod p$. Intersect the masks in each block.
Only three entries survive, all at $(4,9)$. Testing these with
the remaining primes eliminates all three. Thus no integral solution
can occur in any of the stated ranges.

For the last column take $h=(m-1)/(n-1)$ and $t_0=b(\log2)/h$
in the proof of Proposition~\ref{prop:goorwide}. Indeed
$y<x^h$ implies $\log x>t_0$. If $r\ge3$ the lower bound is
\[
 B_{m,n}(b)=
 \frac{(m-3-h)^2t_0}{3+2h}\log((3+2h)t_0).
\]
The case $r<3$ already gives merit above $120$ by the same proof.
The rational bounds on these logarithms and the remaining finite
tests below are in \texttt{check\_goor\_gap.py}.

\emph{A common starting height.}
For $m=3$, Proposition~\ref{prop:goormerit} gives $M>2^{320}$
for the even $10\le n\le48$. For $50\le n\le263$ the earlier
integer tests through $y=2^{10}$ suffice, since $4(2^{10})^{50}>2^{320}$.
For $264\le n<320$, the only possible base below the required
height is $y=2$, since $3^{264}>2^{320}$. The integer square test
of~\eqref{eq:goor3} in \texttt{check\_goor\_gap.py} excludes this base.
For $n\ge320$
we have $M=4y^n>2^{320}$ immediately.

For $m\ge4$, $x>10^5$ by~\cite[Theorem~3]{BGM}.
Here $M>(y-1)x^m\ge x^m$ and $M\ge y^n$, so $m\ge20$
or $n\ge320$ suffices, using $x-1>1$ at equality.
For $4\le m\le19$, $m<n<320$ we have
\[
 M=(x-1)y^n>\tfrac12 y^{(mn-1)/(m-1)} .
\]
If $M\le2^{320}$ then
$y<2^{321(m-1)/(mn-1)}$. After the exclusions
of~\cite[Theorem~4]{BGM}, the ceiling of this last exponent
is $42$ at $(4,6)$, covered by the table, and at most $35$
otherwise. The periodic image sieve and final bisection used in
Theorem~\ref{thm:goor}\textup{(a)} exclude every remaining pair
through the corresponding rounded bound.

\emph{The gap.}
If $m\ge4$, then $D=x-y$ and $\max(U,V,D)<x<M^{1/4}$.
Also $M<x^{m+h}$ and
\[
 \frac{M}{DUVXY}>
 \frac{x^{m-1}}{(x-y)(x-1)y}>x^{m-3-h}.
\]
At $m=4$ we have $h\le3/5$, and $h\le3/8$ outside $(4,6),(4,8)$.
For $m\ge5$ use $h<1$. Consequently $(m-3-h)/(m+h)$ is at least
$2/23$, and at least $1/7$ outside the two pairs.

If $m=3$, $D=3y+1$. Here $y\le M^{1/10}$ since $n\ge10$,
so $4y<M^{1/4}$. Using the estimate for $z_*=2x+1$ in
Proposition~\ref{prop:goormerit} gives
\[
 DUVXY<24 y^{(n+5)/2}\le24 M^{3/4}<M^{6/7}.
\]
This proves the bounds before primitivization.

Finally put $g=\gcd(D,M)$, so
$(A,B,C)=(UX^j,D,M)/g$. Then $C>M^{3/4}>2^{240}$,
$B<C^{1/4}$, and
\[
 \rad(ABC)\le (D/g)UVXY<M^{21/23}/g\le C^{21/23}.
\]
The same calculation works with $6/7$ in the specified cases.
The merit columns, together with
Propositions~\ref{prop:goormerit} and~\ref{prop:goorwide},
complete the proof of Theorem~\ref{thm:merit}.
\end{proof}

\begin{hypothesis}[An explicit gap bound for multiples of powers]\label{hyp:goorgap}
Let $U,V,X,Y$ be positive integers with $X,Y\ge2$, and let $j,k\ge2$
be integers with $1/j+1/k\le3/5$. Write
\[
 M=\max(UX^j,VY^k),\qquad D=|UX^j-VY^k|.
\]
If $M>2^{320}$ and $1\le U,V,D<M^{1/4}$, then
$DUVXY\ge M^{21/23}$.
\end{hypothesis}

We propose this numerical hypothesis separately. It makes no reference
to repunits or to the relation between the coefficients and the bases.
Ordinary rational $abc$ implies the inequality beyond an unspecified
threshold. Indeed $g=\gcd(D,M)<M^{1/4}$, and with $C=M/g$
the radical of the associated primitive sum is at most $(D/g)UVXY$.
For any fixed $0<\varepsilon<2/21$, rational $abc$ gives
$\rad(ABC)\ge C^{21/23}$ for all sufficiently large $C$,
as $1/(1+\varepsilon)>21/23$. Multiplication by $g$ gives the
assertion there. This argument does not supply the threshold $2^{320}$.

\begin{corollary}\label{cor:goorgap}
Under Hypothesis~\ref{hyp:goorgap} the only solutions of
Theorem~\ref{thm:goor} are $(x,y,m,n)=(5,2,3,5),(90,2,3,13)$.
If one also assumes the uniform merit bound $\mathcal M\le120$ for
primitive sums with $C>2^{240}$ and $r<H$, the gap hypothesis is
needed only for $j=4$, $k\in\{6,8,9,11,12\}$ and $M<2^{2800}$.
With a uniform bound of $48$ on that same range it suffices to
use $j=4$, $k\in\{6,8\}$ and $M<2^{1260}$.
\end{corollary}
\begin{proof}
For $m=3$ the exponents in Proposition~\ref{prop:goorquality}
satisfy $1/2+1/n\le3/5$, and for $m\ge4$ we have
$1/m+1/n<1/2$. The gap bound directly contradicts that proposition.

Under the merit ceiling of $120$, Theorem~\ref{thm:merit} leaves
only the five displayed pairs. In their given order, set
$b=365,131,96,62,52$, respectively. In each case
$B_{4,n}(b)>120$, so $y<2^b$. More explicitly, $y\ge2^b$ would
imply $\log x>b(\log2)/h$ and force the strict merit bound.
By~\eqref{eq:goor-h}, $x<2^{1/3} y^{(n-1)/3}$, hence
$\log_2 M<(1+(4n-1)b)/3<2800$.
For the ceiling $48$ use $b=164,60$ at $n=6,8$,
respectively, to get $B_{4,n}(b)>48$ and the upper bound $1260$.
These are uniform ceilings, not consequences of a conjecture about
a limit superior.
\end{proof}

\section{Gaussian fibres of degrees sixteen and twenty-four}\label{sec:lowcover}
For a smaller exponent, bounding the height requires more of the
contribution from the primes dividing the larger base. We first
change the map to make this possible from eight onwards. We then
treat the input orders separately and compare the result with a
tetrahedral map whose six flags have the same ramification index.

\subsection*{The degree-sixteen map}
We use the metric, flags and isolated slots of~\cite[Appendices A and B]{PM-VI}.
In this section put $\pi=1+i$, $S_G=(\log 2)/4$, and
$Z(W)=[\pi:W-1]$ with $Z(\infty)=[0:1]$.
The flags are $Z(A)$ for $A\in\{0,\infty,1,-1,i,-i\}$.
For $n\ge5$ put $Y=a^n/b^n$ for the difference and $Y=-a^n/b^n$
for the sum. Thus $|1-Y|=T/b^n$. Use the sixteen marks $Z(W)$ where
\begin{equation}\label{eq:lowmap}
 X(W)=\frac{16W^4(W^4-1)^2}{(W^4+1)^4}=Y,\qquad
 1-X(W)=\frac{(W^8-6W^4+1)^2}{(W^4+1)^4}.
\end{equation}
All weights below are supported above primes dividing $a$.

\begin{hypothesis}\label{hyp:low}
Assume the Gaussian comparison~\cite[(A.2)]{PM-VI} on the stable
data of~\eqref{eq:lowmap} with order two on $[1,4)$ at the selected
embedding, zero at the other embedding, and the weights specified below.
\end{hypothesis}

This hypothesis concerns a different fibre from the one in
Proposition~\ref{prop:depth}. It is an instance of the general
comparison of~\cite[Hypothesis A.1]{PM-VI}. A comparison restricted
to the earlier fibre does not suffice for this section.

\begin{proposition}\label{prop:low}
Assume Hypothesis~\ref{hyp:low}. For $m\ge5$ let $k=\min(m,11)$
and take $\beta_m$ from the following table. The two columns of
weights are used in the proof.
\[
\begin{array}{c|ccc}
 k&\lambda_2&\lambda_4&\beta_m\\ \hline
 5&.385&.141&.84374\\
 6&.396&.236&.98396\\
 7&.403&.303&1.07678\\
 8&.407&.354&1.14258\\
 9&.410&.377&1.19069\\
 10&.412&.385&1.22467\\
 11&.413&.392&1.24945
\end{array}
\]
For either sign, if $T$ is powerful, then
\begin{equation}\label{eq:lowresult}
 \sum_{p\mid a}(\beta_{nv_p(a)}-1)nv_p(a)\log p
 <\begin{cases}11.82 & (a\text{ odd}),\\15.37 & (a\text{ even}).\end{cases}
\end{equation}
In particular $(\beta_n-1)n\log a<15.37$ for $n\ge7$.
\end{proposition}

\begin{proof}
\emph{The map.}
Put $z=W^4$ and $r=4z/(1+z)^2$, so that $X=4r(1-r)$.
In characteristic different from two this tower has the following fibres.
Over zero there are four points of index two at $W^4=1$ and two
of index four at $0,\infty$. Over infinity there are four points
of index four at $W^4=-1$. Over one there are eight points of
index two at $W^8-6W^4+1=0$. Indeed $r=1/2$ there and
$z^2-6z+1=0$ has discriminant $32$. The three maps in the tower
show that there are no other branch points. In characteristic zero,
$Y\notin\{0,1,\infty\}$, so all sixteen marks are distinct and
no mark or conjugate is a flag.

\emph{Heights.}
Let $A=Yb^n$ and $F(W)=A(W^4+1)^4-16b^nW^4(W^4-1)^2$.
For a finite place $v$ the maximum of the coefficient norms
of $F(1+\pi t)$ is
\[
 |A|_v\prod_{F(W)=0}\max\{|\pi|_v,|W-1|_v\}
\]
by multiplicativity of the Gauss norm. This maximum is at most one.
At two, the polynomials $(1+\pi t)^4+1$ and $(1+\pi t)^4-1$
have all coefficients of valuation at least one and two respectively.
Consequently the saving at two is at least $d_2\log2$,
where $d_2=4$ if $a$ is odd and $d_2=8$ if $a$ is even.

At infinity the norm of $Z(W)$ is $2^{1/4}\sqrt{1+|W|^2}$.
For each $r$ the two roots $z$ are reciprocal, and if $u=|z|$,
\[
 u+u^{-1}=\frac{|z+1|^2+|z-1|^2}{2|z|}
 =2\frac{1+|1-r|}{|r|}.
\]
Hence the eight roots above $r$ contribute to
$\sum_W\frac12\log(1+|W|^2)$ exactly
\[
 2\log(2+\sqrt u+1/\sqrt u)
 =2\log\left(2+\sqrt{2+2(1+|1-r|)/|r|}\right).
\]
For $Y>1$ the two values of $r$ are conjugate with
$|r|=\sqrt Y/2>1/2$, and this sum over both is at most
$4\log(2+\sqrt8)$. For $Y<-1$ the two values are $-x$ and $1+x$
with $x>(\sqrt2-1)/2$. Their total contribution is at most
\[
 2\log\left(2+2\sqrt{1+2/(\sqrt2-1)}\right)+2\log4<6.615.
\]
The leading coefficient at the finite places contributes
$\log|A|=n\log a$ by the product formula. Therefore
\begin{equation}\label{eq:lowheight}
 \sum_W h(Z(W))<n\log a+6.615+(4-d_2)\log2.
\end{equation}
Also $h(Z(W))\ge S_G$. Indeed the archimedean norm is at least
$2^{3/4}|W|^{1/2}$ and each finite norm is at least
$|\pi|_v|W|_v^{1/2}$. Multiply and use $W\ne0$.

\emph{Odd primes.}
Use $v(p)=1$ and the normalized local degrees $n_v$ in a finite
Galois field containing all the marks and $i$.
Above an odd $p\mid a$, put $m=nv_p(a)$.
At each $v\mid p$, eight marks reduce to points of index $j=2$
and eight to points of index $j=4$ over zero.
The local coordinate $u$ measuring contact with the corresponding
flag has valuation $c=m/j$. Indeed the map is a unit times the
$j$th power of a parameter. The unit has a $j$th root after unramified
enlargement and a parameter change with invertible linear term.
The number of lifts is $j$ at each point. The resulting extension
is tame, so~\cite[(B.5)]{PM-VI} gives $v(\partial u)\ge c-1$.
Use weight $\lambda_j c\log p$, with row $k=\min(m,11)$.
At $p\mid b$ the depth at a pole is $nv_p(b)/4\ge1$ and at
$p\mid T$ the depth above one is $v_p(T)/2\ge1$. With zero weight
both give integral first coefficients. In fact one can subtract an
unramified centre, use the preceding tame bound, and add the centre
back with integral error. At all other odd primes lifting is
unramified. Thus all zero-weight costs at odd primes vanish.

\emph{The prime two when $a$ is even.}
Put $m=nv_2(a)\ge5$.
The two roots $r=(1\pm\sqrt{1-Y})/2$ belong to $\mathbb Q_2$,
since $v(Y)>2$. One has valuation $m-2$, and the other is its
complement to one. Each gives eight marks.

For the small $r$, the equation $r(1+z)^2=4z$ has rational roots
over $\mathbb Q_2$ since $v(r)>2$. They are reciprocal and have
valuations $\pm(m-4)$, as one sees from the Newton polygon of
$rz^2+(2r-4)z+r$. The field generated by $W$ over
$\mathbb Q_2(i)$ has degree at most four. Use $j=4$ and the flag
at zero or infinity as appropriate. The contact depth is
\[
 c=\tfrac12+|v(W)|=(m-2)/4.
\]
For example the determinant with the flag at zero is $-\pi W$
up to sign, and the primitive row at infinity is $(0,1)$.

For the large $r$ we have $v(1-r)=m-2$ and $v(z)=0$.
From $r=4z/(1+z)^2$ and $1-r=(z-1)^2/(z+1)^2$
we obtain $v(z+1)=1$ and $v(z-1)=m/2$.
Since $m/2>2$, $z$ is a square in $\mathbb Q_2(i,z)$ by Hensel's
lemma at one. Thus the degree of $W$ over $\mathbb Q_2(i)$ is at
most four here too. Choose a nearest fourth root of unity $\omega$.
If $t=v(W-\omega)$, the valuations of the four factors of $W^4-1$
are $t,\min(t,1),\min(t,1/2),\min(t,1/2)$ by maximality of $t$.
Their sum is $m/2$, so $t\ge m/2-2$ and $t>1/2$.
Both rows $Z(W)$ and $Z(\omega)$ have minimum valuation $1/2$.
The normalized determinant gives depth $t-1/2$. We may take
\[
 j=2,\qquad c=(m-5)/2.
\]
In both cases use weight $\lambda_j c\log2$ with the same row
rule as at odd primes. A primitive flag over $\mathbb Z_2[i]$
extends to a basis with unit determinant. When $c>0$ the second
chart coordinate then has valuation at least $c$. By~\cite[(B.5)]{PM-VI}
we have $v(\partial u)\ge c-5/2$, since $e_0=2$ and $e\le4$.
At $c=0$ use an integral chart and the bound $-5/2$.

\emph{The prime two when $a$ is odd.}
Use zero weight. We show that the first coefficient in an integral
chart has valuation at least $-2$. In the following computation
$\partial$ denotes the relative first coefficient of~\cite[Appendix B]{PM-VI}.
Compatible brackets give the product rule. For sums of integral
elements the error has nonnegative valuation. A change of bracket
for $x$ adds an element of $x\mathcal O_{\mathbb C_2}$. These facts follow
by multiplying and adding the expansions modulo the square of the
evaluation kernel. We may therefore choose multiplicative brackets
in each individual calculation.

If $b$ is even then $v(r)=-1-nv_2(b)/2$ from $4r(1-r)=Y$.
Consequently $v(z)=0$ and $v(z+1)=3/2+nv_2(b)/4>5/2$.
Since $z$ has degree at most four over $\mathbb Q_2(i)$,
\cite[(B.5)]{PM-VI} gives $v(\partial(z+1))\ge0$.

If $b$ is odd put $s=\sqrt{1-Y}$ and absorb its sign into $s$
so that $r=(1+s)/2$. We have $v(s)\ge1$ since $T$ is powerful,
and $v(\partial s)\ge-1/2$ since the degree is at most two.
Put $q=\pi\sqrt{1-r}$. This is a unit and $q^2=i(1-s)$.
The coefficient of the right side has valuation at least $-1/2$,
whence $v(\partial q)\ge-3/2$. Now
\[
 z+1=\frac{4}{\pi}\,\frac{\pi\pm q}{1+s}.
\]
The numerator and denominator of the fraction on the right are units
with first coefficients of valuations at least $-3/2$ and $-1/2$
respectively. The factor $4/\pi$ has valuation $3/2$ and first
coefficient of valuation at least one by~\cite[(B.5)]{PM-VI}.
Thus $v(z+1)=3/2$ and $v(\partial(z+1))\ge0$.

In either case $v(\partial z)\ge0$ and $z=W^4$ implies
$v(\partial W)\ge-2$. We have $v(z-1)=1$.
All four valuations $v(W-\omega)$ for $\omega^4=1$ equal $1/4$,
since they sum to one and the mutual distances in valuation units
are at least $1/2$. Use $u=\pi/(W-1)$. Its valuation is $1/4$.
Taking first coefficients in $u(W-1)=\pi$ yields
$v(\partial u)\ge-2$, as claimed.

\emph{Integration.}
For $d=k/j$, $\lambda=\lambda_j$, put
\[
 B(d,\lambda)=\frac{1}{3/2}
 \left(\int_1^4\min\{\lambda t,1-1/d,2-\lambda t\}
       \frac{dt}{t^2}-2\lambda S_G\right),\qquad B_j=B(k/j,\lambda_j).
\]
At odd primes the isolated two-pivot sum in valuation units is at least
$c\min\{\lambda t,1-1/d,2-\lambda t\}$, by~\cite[(B.6)]{PM-VI}
and $c\ge d$. At two the corresponding bound holds with a subtraction
of $D=5/2$ for $a$ even. Indeed the same elimination gives the lower
bound $\min\{\lambda ct,c-D,2c-\lambda ct\}$, which suffices even
if $c<d$. For $a$ odd we use just $-D$ at two with $D=2$.
For numerical evaluation put
$x=\max(1,\min(4,(1-1/d)/\lambda))$ and
$y=\max(1,\min(4,(1+1/d)/\lambda))$. The integral equals
\[
 \lambda\log x+(1-1/d)(1/x-1/y)+2/y-1/2-\lambda\log(4/y).
\]
For every row $4B_2+2B_4>\beta_m$,
$0<B_j<.53\lambda_j$ and $20B_2+4B_4<5.115$.
The verification uses only the displayed expression.

Write $G=\sum_v n_v B_j c\log p$ and
$M=\sum_v n_v\lambda_j c\log p$ at one mark, summing over the
places with positive weight, where $j,k$ vary with the place.
As in Proposition~\ref{prop:depth}, the archimedean correction is
less than $-.83$, the different and pair terms cost at most
$(1/2+1/6)\log2$, and there is no pair term at three since the
residue degree there is two. The integral mass at two is $3/4$,
and the normalization divides by $3/2$. Thus for a stable mark
Hypothesis~\ref{hyp:low} gives
\begin{equation}\label{eq:lowmark}
 G\le h(Z(W))+K(D),\qquad K(D)=-.83+(2/3+D/2)\log2 .
\end{equation}
If $M<3/4$, then $G<.53(3/4)$ and the bound follows from
$h(Z(W))\ge S_G$ and $K(D)\ge K(2)>.325$.
If $M\ge3/4$, every conjugate of the mark has at most half the
total mass. At each flag the determinant product formula bounds
the mass by $.413(h(Z(W))+S_G)$. Here one uses the actual contact
as an upper bound for $c$. If a flag is overweight, then
$G\le.53M<2(.53)(.413)(h(Z(W))+S_G)$.
This again proves~\eqref{eq:lowmark}.

\emph{Summation.}
At an odd $p\mid a$ the total over all marks, after removal of the
factor $\log p$, is $(4B_2+2B_4)m$.
At two when $a$ is even, it is
$4B_2(m-5)+2B_4(m-2)$.
Combining~\eqref{eq:lowheight} and~\eqref{eq:lowmark}, we obtain
\eqref{eq:lowresult} since
\[
 6.615+16K(2)<11.82,\qquad
 6.615+(5.115-4)\log2+16K(5/2)<15.37.
\]
Monotonicity of the table gives the last assertion.
\end{proof}

For $n=5,6$ let $R(a)=\prod_{p^2\mid a}p^{v_p(a)}$.
Keeping only two rows for each exponent in~\eqref{eq:lowresult}
gives, respectively,
\[
 .38093\log R(a)-.15626\log a<15.37/5,\qquad
 .26549\log R(a)-.01604\log a<15.37/6.
\]
These restrict the repeated prime factors of a large base.
Neither inequality by itself bounds a squarefree base.

\begin{corollary}\label{cor:eighthplus}
Assume Hypothesis~\ref{hyp:low}. If $a^8+b^8$ is powerful, then $a<826$.
The same bound holds for $a^8-b^8$ when $ab$ is even.
\end{corollary}
\begin{proof}
We may assume $a\ge100$. Every mark satisfies
\[
 h(Z(W))\ge (8\log a-\log64)/16-S_G>1.
\]
In fact the two homogeneous forms in~\eqref{eq:lowmap} have integral
coefficients of absolute sums at most $64$, so the maximum height
$h_0$ satisfies $8\log a=h_0(Y)\le16h_0(W)+\log64$.
The norm comparisons at the finite and infinite places give
$h(Z(W))\ge h_0(W)-S_G$. Thus both instability arguments used
in~\eqref{eq:lowmark} remain valid even with $K(1/2)>-.195$.

Both bases odd give $a^8+b^8\equiv2\pmod4$. In all other cases
under consideration exactly one base is even. Put
$F_2=\mathbb Q_2(i)$ and $L_2=F_2(\sqrt2)=F_2(\zeta_8)$,
where $\zeta_8$ is a primitive eighth root of unity.
A unit differing from one by an element of valuation greater than
three is a fourth power in the same field. To see this, first choose
a square root close to one by Hensel's lemma. Its difference from
one has valuation greater than two, so a second application suffices.

If $b$ is even write $x=a/b$. A square root of $1-Y$ is
$\varepsilon x^4\sqrt{1-1/Y}$, where $\varepsilon=1$ for the sum
and $\varepsilon=i$ for the difference. Choose the last square root
close to one. Then $r$ and $1-r$ lie in $F_2$. Each is of the form
$\pm\varepsilon x^4/2$ times a unit differing from one by an
element of valuation greater than two. Thus $\sqrt{1-r}\in L_2$,
since $i$ and $2$ are squares in $L_2$. It follows that
$z\in L_2$, and $v(z+1)\ge7/2$ shows that $-z$ is a fourth
power there. All $W$ lie in $L_2$. At $u=\pi/(W-1)$ the valuation
$1/4$ and $e\le2$ give $v(\partial u)\ge-5/4$.
The constant in~\eqref{eq:lowresult} is now at most
$6.615+16K(5/4)<7.661$.

If $a$ is even, let $r_0,r_1$ have valuations $m-2,0$ respectively.
We have $r_1=1-r_0$ and $r_0=Y/(4r_1)$. Both are squares in $F_2$
since $m\ge8$ and $Y$ is a square there. All $z$ therefore lie in
$F_2$. Above $r_1$, $v(z-1)\ge4$ gives $W\in F_2$ and we may use
$D=1/2$ in place of $5/2$. Above $r_0$ choose first the root
$z$ of positive valuation. Then
\[
 z=\frac{Y}{16}\frac{(1+z)^2}{r_1}.
\]
The fraction after $Y/16$ differs from one by an element of
valuation greater than three. Since $Y/16$ is a fourth power in
$L_2$, we have $W\in L_2$, also for the reciprocal root.
Thus $D=3/2$ suffices for these eight marks.
For a fixed mark $D$ can depend on the place above two, and
\eqref{eq:lowmark} then uses the corresponding local average of
$K(D)$. After summing the individual inequalities, each value of
$D$ occurs eight times at every such place. Consequently the
constant is at most
\[
 6.615+(5.115-4)\log2+8K(1/2)+8K(3/2)<7.06.
\]
In both cases $.14258\cdot8\log a<7.661<.14258\cdot8\log826$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lowfull}]\phantomsection\label{proof:lowfull}
Assume only Hypothesis~\ref{hyp:low}. The estimates in
Proposition~\ref{prop:low} give
\[
\begin{array}{c|r}
n&\text{necessary bound}\\ \hline
7 & a<2\,630\,000\,000\,000\\
8 & a<720000\\
9 & a<32768\\
10,11 & a<2048\\
n\ge12 & n\log a<15.37/.24945<62<90\log2
\end{array}
\]
For instance $7\cdot.07678\log(2630000000000)>15.37$.
The interval checks appear in \texttt{check\_nine.py}. For the
sum at $8$ we use the smaller bound $a<826$ from
Corollary~\ref{cor:eighthplus}. Proposition~\ref{prop:box} now
covers all cases from $8$ onwards. Proposition~\ref{prop:expand} excludes $a\le700\,000$ at $7$.
This route does not require the comparison on the fibre of degree
twenty-four, nor the two earlier certificates at $18$ and $84$.
\end{proof}

\subsection{Two arbitrary nine-full inputs}\label{sec:full}

\begin{hypothesis}\label{hyp:full}
Use the comparison of Hypothesis~\ref{hyp:low} with $Y=A/B$ or $-A/B$,
where $A>B\ge1$ are coprime nine-full integers. At each prime of $A$
choose the row of Proposition~\ref{prop:low} with $m=v_p(A)$.
\end{hypothesis}

\begin{proof}[Proof of Theorem~\ref{thm:ninefull}]\phantomsection\label{proof:ninefull}
Suppose that $A-B$ or $A+B$ is powerful. Put
\[
 W(A)=\sum_{p\mid A}(\beta_{v_p(A)}-1)v_p(A)\log p .
\]
We show that $W(A)<11.82$ for both parities. The proof of
Proposition~\ref{prop:low} works with $a^n,b^n$ replaced by $A,B$.
Indeed at odd primes the only conditions on the two inputs were
the local orders $m$ at zero and an order at least four at a pole.
At two the same square root calculations require just $v_2(A)\ge5$
or $v_2(B)\ge5$ in the respective even cases. The height calculation
uses only $A>B$ and coprimality. Thus for odd $A$ the assertion
already follows. We may suppose $\log A\ge30$, since otherwise
$W(A)\le.24945\log A<11.82$.

When $A$ is even, put $m=v_2(A)\ge9$ and $k=\min(m,11)$.
For a mark of depth at least $c$ suppose the derivative is bounded
below by $c-D_0$ in valuation units. For $d=k/j$, the actual
two-pivot estimate
\[
 \min\{\lambda_j ct,c-D_0,2c-\lambda_j ct\}
 \ \ge\ c\min\{\lambda_j t,1-1/d,2-\lambda_j t\}
           -(D_0-c/d)_+
\]
follows by comparing the middle entries. At the small root $r$
of Section~\ref{sec:lowcover} one has $D_0=5/2$, $j=4$ and
$c=(m-2)/4$. Thus $D_0-c/d\le5/2-7/9<1.73$.
At the other root $v(z-1)=m/2>3$ and $z$ has degree at most two
over $\mathbb Q_2(i)$. As in Corollary~\ref{cor:eighthplus}, $z$ is
a fourth power in that field of definition, which contains all
fourth roots of unity. Hence $D_0=3/2$ suffices. We can therefore
use $D=1.73$ throughout~\eqref{eq:lowmark}. The individual height
is at least $(\log A-\log64)/16-S_G>1$ as in that corollary, so the
two unstable cases obey the same bound. Summing yields
\[
 W(A)<6.615+(5.115-4)\log2+16K(1.73)<11.82.
\]
Consequently $.19069\log A<11.82$ and $A<2^{90}$.

For completeness the following is the entire finite test. Generate
the number $1$ and append prime powers $p^e$, $e\ge9$, with primes
strictly increasing along each branch. Stop before the product
reaches $2^{90}$. Only primes $p<1024$ can occur. Unique factorization
proves completeness without duplication. There are $37623$ entries.
For $A$ retain those with $W(A)<11.82$ using Arb intervals and test
all smaller coprime $B$ in the original list. No test for $W(B)$ is
imposed. For both signs first apply the divisibility test of
Lemma~\ref{lem:batch} with the first $24$ primes. On each remaining
term use that lemma with the primorial through $310000$, since
$310000^5>2^{91}>A+B$. The program \texttt{check\_full.py}
reports $8578$ first arguments (including $1$), $23949324$ signed pairs and $9614667$ terms after the first test. None survives the last test. Hence neither sign is powerful.
\end{proof}

\paragraph{Application to mixed exponents.}
Under Hypothesis~\ref{hyp:full} there are no positive integral solutions of
\[
 a^r\pm b^s=c^t,\qquad \gcd(a,b)=1,\qquad r,s\ge9,\quad t\ge2 .
\]
Indeed $a^r$ and $b^s$ are nine-full. If they are distinct we may
order them and apply Theorem~\ref{thm:ninefull}, since a positive
difference has the larger term first. Every prime order on the right
is a multiple of $t$, including order zero, contradicting the simple
prime on the left. Equal inputs force $a=b=1$, giving $0$ or $2$,
neither a positive $t$th power. The same argument for distinct inputs
excludes any powerful right hand side, even if the orders of its
prime divisors have greatest common divisor one.

\subsection{A second reduction of the cubic repunit equation}
The completed square in~\eqref{eq:goor3} can now be used as the
target of the degree-sixteen map. Its denominator introduces new
local costs. Controlling these costs shortens the residual list in
Theorem~\ref{thm:goor}\textup{(b)}.

\begin{corollary}\label{cor:goorlow}
Assume the hypothesis of Theorem~\ref{thm:goor}\textup{(b)} and,
in addition, the comparison of Hypothesis~\ref{hyp:low} on the
stable data of~\eqref{eq:lowmap} with
\[
 A=4y^n,\qquad B=3y+1,\qquad Y=A/B,
 \qquad 30\le n\le48,\quad y>2^{33},\quad y,n\text{ even},
\]
and the weights specified below. For $m=3$, apart from the two
known solutions, only the ten even exponents $10\le n\le28$
remain. In~\eqref{eq:goor-baker} one can then use $d_*\le27$.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:goor}\textup{(b)} and
Proposition~\ref{prop:goormerit} it suffices to exclude the range
in this additional assumption. Here $\gcd(A,B)=1$ and
$A-B=(y-1)z_*^2$. Keep the notation of
Proposition~\ref{prop:low}, using $A,B$ as the numerator and
denominator. For $p\mid A$ take weight $\lambda c\log p$
with $\lambda=.418$, $k=30$ and the same depths as in that proof.
At odd $p\mid A$ these are $c=v_p(A)/j$ with $j=2,4$.
At $2$ put $m_2=v_2(A)\ge32$, and use
$c=(m_2-2)/4$ for $j=4$ and $c=(m_2-5)/2$ for $j=2$.
All other weights vanish. With $B_j=B(30/j,.418)$ as defined in
that proof, the integral gives
\[
 \beta=4B_2+2B_4>1.3485,\qquad
 20B_2+4B_4<5.41,\qquad 0<B_j<.55\lambda .
\]

At odd primes dividing $A$, $c\ge30/j$ suffices as before.
At odd primes dividing $A-B$ or $B$, the sixteen marks have
depth $v_p(A-B)/2$ or $v_p(B)/4$ above an unramified centre.
The parameter change in Proposition~\ref{prop:low} is tame.
By~\cite[(B.5),(B.6)]{PM-VI}, subtracting the centre gives
a zero-weight loss at most $(1-c)_+$ for depth $c$ in valuation
units, since the centre has integral first coefficient.
After integration and division by $3/2$ this is halved.
A loss above $A-B$ requires order one and hence $p\mid y-1$.
Above $B$ the loss per mark is at most $3/8$ after normalization.
Thus the total additional odd-prime cost is at most
$4\log(y-1)+6\log B$.

At two the evenness of $m_2$ improves the estimate. At the small
root $r$ of Proposition~\ref{prop:low} we have
$z=W^4\in\mathbb Q_2$ with $v(z)=\pm(m_2-4)$ even.
Every rational dyadic number of even valuation becomes a square
in an unramified extension of $\mathbb Q_2(i)$. Indeed the odd
unit square classes are represented by $1,-1,5,-5$, and
$(1+\sqrt5)/2$ satisfies $T^2-T-1$, irreducible and separable
modulo two. Hence $W$ has relative ramification index at most two.
At the large root $z$ has degree at most two over $\mathbb Q_2(i)$
and $v(z-1)=m_2/2>3$, so $z$ is a fourth power in that field
of definition by the two Hensel steps in
Corollary~\ref{cor:eighthplus}. Again the relative ramification
index is at most two. Consequently $v(\partial u)\ge c-3/2$
at each mark by~\cite[(B.5)]{PM-VI}. Comparing the middle entries
in the two-pivot bound gives a subtraction
$(3/2-c/(30/j))_+\le .6$ in both cases.

The height computation uses $A(W^4+1)^4-16BW^4(W^4-1)^2$.
The dyadic saving is at least $8\log2$ and the archimedean sum
excluding the metric factor is
$4\log(2+\sqrt{4+4/\sqrt{Y}})<5.55$ since $Y>2^{20}$.
Thus $\sum_W h(Z(W))<\log A+5.55-4\log2$.
Each height is at least $(\log A-\log64)/16-S_G>1$ as in
Corollary~\ref{cor:eighthplus}. The two instability arguments
of~\eqref{eq:lowmark} therefore apply with $.55,.418$ and
$K(.6)$, since
$\max\{.55(3/4),2(.55)(.418)(1+S_G)\}<1+K(.6)$.

Summing gives
\begin{align*}
 \beta\log A-(20B_2+4B_4)\log2
 &<\log A+5.55-4\log2+16K(.6)\\
 &\quad +4\log(y-1)+6\log(3y+1).
\end{align*}
In particular,
\[
 (.3485 n-10)\log y
 <5.55+16K(.6)+(5.41-4-.697)\log2+6\log(3.001)<10.09.
\]
But $(.3485\cdot30-10)33\log2>10.40$, a contradiction.
\end{proof}

\subsection{A separate mixed profile at exponent six}\label{sec:mixsix}

A change of the order profile on~\eqref{eq:lowmap} gives a possible
route to a finite bound at exponent six. The next hypothesis specifies
the entire extra analytical input. We do not deduce it from
Hypothesis~\ref{hyp:low} or use it in any of the preceding arguments.

Put $L=23/10$, $U=5$, $b_0=1/L$, $a_0=1/U$ and
$R=2-b_0-a_0$. At the chosen Gaussian embedding take order two
on $[1,L)$ and order one on $[L,U)$, with order zero at the other
embedding. For a mark keep the flags and contact lower bounds of
Proposition~\ref{prop:low}, but use
$\lambda_2=.373$ and $\lambda_4=.264$ at every positive weight.
Write $w_v=\lambda_jc\log p$ and use zero elsewhere.
Assign mass $R/2$ to the marked orbit, uniformly over its conjugates
over $\mathbb Q(i)$, and mass $n_vw_v$ to the chosen flag.
As before, stability means that no line has more than half the total mass.

Let $I_{v,h}(t)$ be the isolated sum of the first $h$ pivots at
frequency $t$, in valuation units, in the selected relative
component of~\cite[Appendix A]{PM-VI}. Use just the first pivot for
$h=1$. Put
\[
 P_v=(\log p)\left(\int_1^L I_{v,2}(t)\frac{dt}{t^2}
                    +\int_L^U I_{v,1}(t)\frac{dt}{t^2}\right).
\]
\begin{hypothesis}[Mixed Gaussian comparison]\label{hyp:mixsix}
For the stable data just defined on~\eqref{eq:lowmap} at $n=6$,
assume
\begin{equation}\label{eq:mixsix}
 \frac1R\sum_v n_v(P_v-2w_v S_G)\le h(Z(W))-.27486 .
\end{equation}
\end{hypothesis}

The scalar on the right is chosen as follows. This records the
normalization of the proposed comparison. In the reciprocal
frequency variable put
$\mathcal I=\{(a_0,b_0,1),(b_0,1,2)\}$,
$f(t)=t\log t$, $\Gamma=2.41509272$ and
\begin{align*}
 C_*={}&\sum_{(l,h,u)\in\mathcal I}\frac{u^2}{2}
 [f(h)-f(l)-f(h-l)-(h-l)\Gamma]\\
 &-f(1-a_0)+f(b_0-a_0)+f(1-b_0),\\
 K_2={}&\sum_{q=2,4}\sum_{(l,h,u),(j,t,v)\in\mathcal I}
 uv\max\{0,\min(h/q,t)-\max(l/q,j)\}.
\end{align*}
Here $\Gamma$ is a lower bound for Euler's constant plus
$\log(2\pi)$ as in~\cite[Appendix B]{PM-VI}. The first expression
uses the mixed-profile scalar of the type in~\cite[Section 4.2]{OAI-Beal}
with only the chosen embedding. The second counts the overlaps of
the two reciprocal intervals at ratios two and four. The residue
degree at three rules out the ratio three. In the Gaussian
normalization the relative pair term at two includes a factor
$1/2$ for ramification and a factor $1/2$ in the numerator
as in~\cite[(A.2)]{PM-VI}. Numerically
\[
 C_*<-1.97858,\qquad K_2=187/230,\qquad
 \frac{C_*}{2R}+\frac{K_2\log2}{4R}+\frac{\log2}{2}<-.27486.
\]
These calculations evaluate the proposed scalar. The comparison
itself remains a separate assumption.

\begin{proposition}\label{prop:mixsix}
Under Hypothesis~\ref{hyp:mixsix}, if $a^6-b^6$ or $a^6+b^6$
is powerful, then $6\log a<833$.
\end{proposition}
\begin{proof}
For $d=6/j$, $\lambda=\lambda_j$ put
\begin{align*}
 R B'_j={}&
 \int_1^L\min\{\lambda t,1-1/d,2-\lambda t\}\frac{dt}{t^2}
 +\int_L^U\min\{\lambda t/2,1-\lambda t/2\}\frac{dt}{t^2}
 -2\lambda S_G .
\end{align*}
The first integral uses the two-pivot estimate from the proof of
Proposition~\ref{prop:low}. For the second the first pivot alone
is at least $c\min\{\lambda t/2,1-\lambda t/2\}$ by the same
elimination, with no derivative cost at two. The first integral
is evaluated as before with endpoint $L$. With
$y=\max(L,\min(U,1/\lambda))$ the second is
\[
 (\lambda/2)\log(y/L)+1/y-1/U-(\lambda/2)\log(U/y).
\]
They give
$.187387<B'_2<.18739$ and $.133566<B'_4<.13357$.
In particular $4B'_2+2B'_4>1.01668$ and
$B'_j<.51\lambda_j$.

The loss $D$ at two occurs only on $[1,L)$. Hence the analogue of
\eqref{eq:lowmark} has constant
$K'(D)=-.27486+D(1-b_0)(\log2)/R$.
This holds also for unstable marks. Indeed a flag with excess mass
gives the previous argument with $.51$ and $.373$ in place of
$.53$ and $.413$. If $M<R/2$, the left side is below $.51R/2$,
which is smaller than $S_G+K'(2)$.
Summing over the sixteen marks gives
\[
 .01668\cdot6\log a<
 \max\{6.615+16K'(2),\
 6.615+(20B'_2+4B'_4-4)\log2+16K'(5/2)\}<13.892 .
\]
Finally $13.892<.01668\cdot833$.
\end{proof}

\subsection{Six flags of index two on a degree-twenty-four fibre}\label{sec:tetra}

The two flags of index four in~\eqref{eq:lowmap} earn less per
unit of depth at small exponents. We replace the inner rational
map by a tetrahedral quotient, so that all six flags have index two.
The cost is a second prime of bad reduction, namely three.

Keep $\pi,S_G,Z,Y$ and the flags of Section~\ref{sec:lowcover}.
Let $\delta^2=-3$, $\omega=(-1+\delta)/2$ and put
\[
 N=W^4+2\delta W^2+1,\qquad D=W^4-2\delta W^2+1,\qquad
 t=N/D,\qquad r=t^3 .
\]
Use the twenty-four marks $Z(W)$ cut out by
\begin{equation}\label{eq:tetra}
 X=4r(1-r)=P/D^6=Y,\qquad
 P=4N^3(D^3-N^3)=-48\delta W^2(W^4-1)^2 N^3 .
\end{equation}
The coefficient $\delta$ is auxiliary. All conjugates of each mark
are taken over the original Gaussian field, including those coming
from the conjugate equation, and the height and local calculations
apply at both signs of $\delta$. The comparison is applied at each
mark separately.

\begin{hypothesis}\label{hyp:tetra}
Assume the Gaussian comparison~\cite[(A.2)]{PM-VI} for the stable
data of~\eqref{eq:tetra}, with order two on $[1,4)$ at the selected
embedding, zero at the other embedding, and the weights below.
\end{hypothesis}

This is a further instance of~\cite[Hypothesis A.1]{PM-VI}.
A comparison confined to~\eqref{eq:lowmap} would not imply it.

\begin{proposition}\label{prop:tetra}
Assume Hypothesis~\ref{hyp:tetra}. Let $n\ge6$ and $T=a^n\pm b^n$
be powerful, where $a>b\ge1$ are coprime. Set $k=\min(n,9)$ and
\[
\begin{array}{c|cc}
 k&w&B\\\hline
 6&.396&.19520\\
 7&.403&.20389\\
 8&.407&.20940\\
 9&.410&.21320
\end{array}
\]
Then
\begin{equation}\label{eq:tetra-bound}
 (6B-1)n\log a<20.863.
\end{equation}
In particular $a<700000$ at $n=7$, and $6\log a<122$ at $n=6$.
\end{proposition}

\begin{proof}
\emph{Branching.}
For $\epsilon=1,\omega,\omega^2$ we have respectively
\[
 N-D=4\delta W^2,\qquad
 N-\omega D=(1-\omega)(W^2-1)^2,\qquad
 N-\omega^2D=(1-\omega^2)(W^2+1)^2 .
\]
The first identity has a second double zero at infinity in degree
four. In characteristic different from two and three, $N,D$ have
disjoint simple roots, as is also seen by treating them as quadratics
in $W^2$ with discriminant $-16$. The six double points exhaust
ramification of the degree-four map $t$ by Riemann--Hurwitz.
Consequently $X$ has over zero the six flags of index two and
four roots of $N$ of index three. Over infinity it has four poles
of index six. Over one it has twelve points of index two, since
$1-X=(1-2r)^2$. There is no other branching. Thus all marks are
distinct and no conjugate of a mark is a flag.

\emph{Heights.}
Write $H=n\log a$, $A=b^nY$ and $F=AD^6-b^nP$.
By expansion the squared spherical norms of $D^6+P,D^6-P$
in the proof of Proposition~\ref{prop:gauss30} are
\[
 \frac{54996992}{3380195},\qquad \frac{256110592}{16900975}.
\]
Both are below $4.04^2$, so convexity gives
$\|F\|_{\mathrm{sph}}<4.04e^H$ for either sign.
For the finite norm calculation as in Proposition~\ref{prop:low}
substitute $W=1+\pi u$. At two all coefficients of $N,D$ have
valuation at least two, since
\[
 N,D=(W^2-1)^2+2(1\pm\delta)W^2,\qquad v_2(1\pm\delta)=1 .
\]
The last valuations follow from $1+\delta=-2\omega^2$ and
$1-\delta=-2\omega$. The coefficients of $W^4-1$ have valuation
at least two, so those of $P$ have valuation at least fourteen.
At three the factor $48\delta$ gives valuation $3/2$.
Put $d_2=12+2\mathbf1_{2\mid a}$ and
$d_3=(3/2)\mathbf1_{3\mid a}$. The coefficients of $F(1+\pi u)$
therefore have valuations at least $d_p$ at these primes.
The product formula for $A$ and the spherical estimate give
\begin{equation}\label{eq:tetra-height}
 \sum_W h(Z(W))<H+12+\log4.04+(6-d_2)\log2-d_3\log3 .
\end{equation}
For individual heights, homogenize $[P:D^6]$ in the row coordinates
as in~\eqref{eq:individual-est}. Both $N,D$ have coefficient sum
in absolute values below six at every complex embedding. Thus
\[
 H\le24h(Z(W))+\log(8\cdot6^6)+6\log2<24h(Z(W))+17 .
\]
If $H<50$ the claim follows immediately. Otherwise all marks have
height at least one.

\emph{Local conventions.}
We work in a common Galois field and use $v(p)=1$.
A mark at depth $c$ from a specified flag in the integral chart
receives weight $wc\log p$ when so indicated. All other weights
are zero. For an integral coordinate $u$ in an extension of
ramification index $e$ over $\mathbb Q_p(i)$,
\cite[(B.5)]{PM-VI} gives
\[
 v(\partial u)\ge v(u)-1/e_0-v_p(e),\qquad
 e_0=2\ \text{at two},\qquad e_0=1\ \text{otherwise}.
\]
One may use the field of definition of $u$ itself.
Unramified integral elements have integral first coefficient, and at
three a tame field with ramification index at most two gives the
bound $-1/2$ on integral elements. We take first coefficients of
integral identities modulo integral errors as in the proof of
Proposition~\ref{prop:gauss30}, retaining those errors before
dividing by a nonunit. For positive weights $u$ is chosen in a basis
at the flag so that $v(u)=c$.

\emph{Primes $p\ge5$.}
Above $p\mid a$ put $m=nv_p(a)$. Two marks at each flag have
$c=m/2$, positive weight and $v(\partial u)\ge c-1$.
The other twelve marks lie at depth $m/3$ from unramified centres.
At $p\mid b$ and $p\mid T$ the respective depths are $nv_p(b)/6$
and $v_p(T)/2$. These assertions follow by extracting a tame root
of a unit in the local parameter as in Proposition~\ref{prop:low}.
All the zero-weight depths are at least one, and the other primes
of good reduction give unramified lifts. Hence all zero-weight first
coefficients here are integral.

\emph{Three.}
Put $s^2=1-Y$ and $r=(1+s)/2$, absorbing the sign into $s$.
If $3\mid a$ and $m=nv_3(a)$, the two roots $r$ lift simply from
zero and one. At the root near one, $v(1-r)=m$, and $t^3=r$ has
one root at depth $m-1$ from each $\epsilon=1,\omega,\omega^2$.
Indeed Hensel's inequality at $\epsilon$ holds since $m>2$,
and the centres have mutual depth $1/2$. These roots are defined
over the tame field containing $\delta$. Divide $N-tD$ by
$4\delta$ for the first centre, and by $1-\epsilon$ for the other
two. The result is a square as in the branching identities, perturbed
by a multiple of $D$ of valuation $m-3/2$. Each of the two
distinct double roots in the special fibre gives two marks by
coprime factor lifting, using the reciprocal chart at infinity.
Here $D$ in the appropriate chart is a unit at those roots.
Thus each flag receives two marks at depth
$c=(m-3/2)/2$. The quadratic factors need at most one further
quadratic extension, so the lifts are tame. Use positive weight
and $v(\partial u)\ge c-1$.

For the small $r$ we have $v(t)=m/3$.
If instead $3\mid b$, put $m=nv_3(b)$, so $v(1/t)=m/6$
for both roots. In these two cases $W$ is a unit reducing to a
simple root of $W^4+1$, by reduction of $N-tD$ or $D-N/t$.
Since $N-D=4\delta W^2$, the valuation of the larger in absolute
value of $N(W),D(W)$ is $1/2$. Thus $W$ lies at depth $m/3+1/2$
or $m/6+1/2$ from a root of $N$ or $D$, respectively.
That centre has ramification index at most two after unramified
extension. The field of the difference has $v_3(e)\le1$, since
only cube-root extraction can introduce a factor three, and the
last lift is simple. The depth is at least $3/2$, so the first
coefficient of the difference has valuation at least $-1/2$.
The centre satisfies the same bound.

If $3\nmid ab$, then $s$ is an unramified unit or has valuation
at least one by powerfulness, so $\partial s$ is integral.
Now $r,t,1-t$ are units, and $t^3=r$ gives
$v(\partial t)\ge-1$. The identity
\[
 W^4+1=-2\delta W^2(1+t)/(1-t)
\]
has simple reduction in $W$. Taking first coefficients and moving
all terms in $\partial W$ to the left gives a unit coefficient
there, while $v(\partial\delta)\ge-1/2$ and
$v(\delta\partial t)\ge-1/2$. Hence $v(\partial W)\ge-1/2$.
This proves the bound $-1/2$ for every zero-weight mark at three.

\emph{Two, away from the flags.}
Here $\omega,\delta$ are unramified over $\mathbb Q_2(i)$.
Introduce
\[
 y=(W^2-1)/(2W),\qquad t=(y^2-\omega^2)/(y^2-\omega).
\]
If $t$ or $1/t$ has positive valuation, $y^2$ reduces to
$\omega^2$ or $\omega$, respectively. Thus $y$, $1+y^2$ and $W$
are units, and $v(W-1)=1/2$ by $(W-1)(W+1)=2Wy$.
In the integral chart $u=(W-1)/\pi$ we have $yW=\pi u+iu^2$.
The coefficient of $\partial u$ on differentiation is, up to sign,
$\pi+2iu-\pi y=\pi(W-y)$, of valuation $1/2$ since
$(W-y)^2=1+y^2$. If the first coefficient of the small one of
$t,1/t$ has valuation at least $-q$ with $q\ge0$, then solving for
$y^2$ uses a unit denominator, giving $v(\partial(y^2))\ge-q$.
Successive division by $2y$ and $\pi(W-y)$ gives
$v(\partial u)\ge-q-3/2$.

Suppose $a$ is odd. If $b$ is odd then $v(s)\ge1$.
When $v(s)=1$ the square-class calculation in
Section~\ref{sec:sharper} puts $s$ in an unramified extension of
$\mathbb Q_2(i)$. Otherwise $v(s)\ge3/2$ and the quadratic
bound also gives $v(\partial s)\ge0$.
In $1/t=2^{1/3}(1+s)^{-1/3}$ the first factor is tame with first
coefficient of valuation at least $-1/6$, and the second factor
has integral first coefficient by simple differentiation.
If $b$ is even put $m=nv_2(b)$. Now $v(s^{-1})=m/2$ and
\[
 1/t=2^{1/3}(s^{-1})^{1/3}(1+s^{-1})^{-1/3}.
\]
Choose compatible roots. The middle factor has first coefficient
of valuation at least $m/6-3/2$, since $v_2(e)\le1$ after the
quadratic and cubic steps. The last factor has integral first
coefficient since $v(\partial(s^{-1}))\ge m/2-3/2$.
The product gives the bound $-1/6$, using
$(m+2)/6-3/2\ge-1/6$. Thus all marks for $a$ odd have zero
weight and $v(\partial u)\ge-5/3$.

When $a$ is even put $m=nv_2(a)$. The two roots of
$r(1-r)=Y/4$ lie in $\mathbb Q_2$ by simple lifting.
The small one has valuation $m-2$, and $t$ is tame of valuation
$(m-2)/3$. Its first coefficient is integral. This accounts for
twelve zero-weight marks with $v(\partial u)\ge-3/2$.

\emph{Two, at the flags.}
For the other root, $v(1-r)=m-2$ and the three cube roots lie
at depth $m-2$ from the three cube roots of unity by simple lifting.
They are unramified over $\mathbb Q_2(i)$. Near $t=1$, the
quadratic for $W^2$ has leading and constant coefficients $1-t$
and middle coefficient $2\delta(1+t)$ of valuation two.
Its two roots have distinct valuations $\pm(m-4)$, hence belong
to this unramified field. At the two flags $0,\infty$ the normalized
contact depth is $1/2+|v(W)|=(m-3)/2$.

Near $\epsilon=\omega,\omega^2$ the roots $W$ are units.
Here $v(D)=2$ by $N-D=4\delta W^2$ and $t-1$ a unit.
The branching identities give $v(W^2-\xi)=m/2$ with
$\xi=1,-1$ respectively. As $m/2>2$ and $\xi$ is a square
in the base field, Hensel's lemma places $W$ in the field of
$W^2$ over the unramified extension. Its distance in valuation
units to the nearer square root of $\xi$ is $m/2-1$.
Dividing the determinant by the two row norms as in
Proposition~\ref{prop:low} gives $c=(m-3)/2$ again.
Each flag receives two marks by the symmetries $W\mapsto-W$
and $W\mapsto1/W$. In both cases $e\le2$, so use positive
weight and $v(\partial u)\ge c-3/2$.

\emph{Integration and summation.}
For $d=k/2$ the integral $B(d,w)$ of Proposition~\ref{prop:low}
exceeds the tabulated $B$, and $0<B<.53w$.
At positive weight with $v(\partial u)\ge c-D_0$, the two-pivot
bound is $\min\{wcx,c-D_0,2c-wcx\}$ at integration variable $x$.
It suffices to subtract $(D_0-2c/k)_+$ from the bound using $d$.
At zero weight subtract the stated upper bound on the negative
part of $v(\partial u)$. Denote the subtraction at a mark and
place by $L_v$. At positive weight $L_v$ is zero for $p\ge5$,
at most $3/(2k)$ at three and at most $1/2+3/k$ at two.
Each subtraction costs $L_v(\log p)/2$ after normalization.

Put $K_*=-.83+(2/3)\log2$. At one mark let
$M=\sum n_vwc\log p$ over the positive weights.
Exactly as in~\eqref{eq:lowmark}, Hypothesis~\ref{hyp:tetra}
for stable data gives
\[
 (B/w)M\le h(Z(W))+K_*+\tfrac12\sum_v n_v L_v\log p .
\]
For $M<3/4$ the left side is below $.53(3/4)$.
Otherwise, if a flag is overweight, the determinant product formula
bounds the left side by $2(.53)(.410)(h(Z(W))+S_G)$.
Both bounds are below $h(Z(W))+K_*$ for $h(Z(W))\ge1$,
so the inequality holds for all marks.

Summing and using~\eqref{eq:tetra-height} gives
\[
 (6B-1)H<
 12+\log4.04-6\log2+24K_*+C_2\log2+C_3\log3 .
\]
Indeed twelve marks of depth $m/2$ give $6Bm$ at each good
prime dividing $a$. At two and three the missing depths and
the additional coefficient savings give
\[
\begin{aligned}
 C_2&=\begin{cases}
 20&2\nmid a,\\
 9+6(1/2+3/k)+18B-2&2\mid a,
 \end{cases}\\
 C_3&=\begin{cases}
 6&3\nmid a,\\
 3+9/k+9B-3/2&3\mid a .
 \end{cases}
\end{aligned}
\]
For all four rows $C_2\le20,\ C_3\le6$. The resulting upper bound
is below $20.863$. The numerical comparisons and the polynomial
identities are checked in \texttt{check\_tetra\_all.py}.
\end{proof}

\subsection{Closing the range from six on the tetrahedral fibre}\label{sec:six-close}

For the difference the height bound in Proposition~\ref{prop:tetra}
is already within reach if we enumerate one quadratic factor by its
norm. For the sum we first sharpen the estimate at the dyadic poles.
This uses only zero-weight calculations, leaving the assumed comparison
unchanged.

\begin{lemma}\label{lem:eisenstein-six}
For coprime $a>b\ge1$ with $a\le700\,000\,000$, some prime $p\ge5$
divides $a^6-b^6$ exactly once. This is unconditional.
\end{lemma}
\begin{proof}
Set $A=700\,000\,000$ and $M=3A^2$.
As in Proposition~\ref{prop:sixth}, a counterexample requires
$a-b,a+b,Q_+,Q_-$ all powerful away from two and three, where
$Q_\pm=a^2\pm ab+b^2$ are odd and their orders at three are at
most one. The possible linear factors lie in
\[
 \mathcal S=\{h j^3 k^2\le 2A:h\in\{1,2,3,6\},\ j,k\ge1\},
\]
obtained by removing any single occurrences of two and three.

Use the Eisenstein integers $\mathbb Z[\omega]$ with
$\omega^2+\omega+1=0$ and norm $N(r+s\omega)=r^2-rs+s^2$.
This ring is norm Euclidean, since rounding the two real coordinates
of a quotient separately leaves norm at most $3/4$.
We have $N(a-b\omega)=Q_+$. A common prime of $a-b\omega$
and its conjugate must divide $b(\omega-\omega^2)$, so lies above
three by coprimality of the bases. The unique prime above three
is $1-\omega$ up to associates, as $(1-\omega)^2=-3\omega$.
Consequently, after removing $(1-\omega)^e$ with $e=v_3(Q_+)$,
each remaining prime in $a-b\omega$ occurs with order at least
two. Indeed its order in the norm is the same and the
underlying rational prime has order at least two in $Q_+$.
By unique factorization,
\[
 a-b\omega=\varepsilon(1-\omega)^e z^2 w^3,\qquad
 e\in\{0,1\},\qquad 3^eN(z)^2N(w)^3\le M,
\]
with $\varepsilon$ a unit. We have $\gcd(N(w),6)=1$, and the
coordinates of $w$ are coprime, since a rational prime dividing
both would divide both bases.

Each nonzero Eisenstein integer has an associate $u+v\omega$
with $0\le v<u$, by the six rotations by multiples of $60$ degrees.
For $r+s\omega$ the multiset $\{|r|,|s|,|r-s|\}$ is unchanged
under multiplication by a unit, as seen by multiplying by $-1$
and $\omega$. For $a-b\omega$ this is $\{b,a,a+b\}$.
Thus in enumerating $z,w$ we may use the indicated sector and
recover $b$ as the minimum of the three numbers and $a+b$ as
their maximum.

The program \texttt{check\_all\_six.cpp} constructs the $133\,126$
entries of $\mathcal S$ in a bit vector. For $w=u+v\omega$ in
the sector, $N(w)\ge3u^2/4$, and $N(w)^3\le M<1\,200\,000^3$.
Hence $u\le2000$ suffices. With $R=\lfloor\sqrt{M/(3^eN(w)^3)}\rfloor$
we enumerate $z=i_0+j_0\omega$ by
\[
 0\le j_0<i_0,\qquad 3i_0^2+(2j_0-i_0)^2\le4R.
\]
Square roots are rounded down and corrected by integer comparisons.
The search keeps $1\le b<a\le A$, $a-b,a+b\in\mathcal S$ and
$\gcd(a,b)=1$. Finally it tests $Q_-/3^{v_3(Q_-)}$ for
powerfulness. Trial division removes each prime completely,
rejecting order one, until the next trial divisor cubed exceeds
the residual integer. The latter has at most two prime factors
with multiplicity, so it must be a square. In particular no
primality oracle is needed.
\[
\begin{array}{c|rrrc}
 3^e& w & (w,z)& Q_-\text{ tests}&\text{survivors}\\\hline
 1&313\,431&940\,078\,661&4&0\\
 3&217\,333&542\,707\,688&4&0
\end{array}
\]
Counts include multiplicities. The loop over $w$ tests $N(w)$
before cubing. All Eisenstein products have norm at most $M$,
so each resulting coordinate has absolute value at most
$2\sqrt{M/3}$. Each scalar product used to form a coordinate
is bounded by $4\sqrt M/3$ by multiplicativity of the norm.
All stored integers and intermediate products fit in signed
$64$-bit arithmetic.
\end{proof}

\begin{corollary}\label{cor:tetra-six}
Under Hypothesis~\ref{hyp:tetra} neither $a^6-b^6$ nor $a^6+b^6$
is powerful for coprime $a>b\ge1$. The same holds for $a^8+b^8$.
\end{corollary}
\begin{proof}
For the difference use $6\log a<122<6\log(700\,000\,000)$
from Proposition~\ref{prop:tetra} and Lemma~\ref{lem:eisenstein-six}.
For either sum both bases odd give order one at two.
Assume therefore that exactly one base is even and $T=a^n+b^n$ for $n=6$ or $8$
is powerful. Retain the notation of Proposition~\ref{prop:tetra}.
We may suppose $H\ge50$, since otherwise $a<2^{20}$ at six or $a<2048$ at eight and
Propositions~\ref{prop:expand} and~\ref{prop:box} suffice.

At two let $K$ be a sufficiently large finite unramified extension
of $\mathbb Q_2(i)$ containing $\omega$, and fix $\tau^3=2$.
For each of the dyadic marks of zero weight, put $z=t$ when $a$
is even and $z=1/t$ when $b$ is even. We claim
\[
 z=\tau^4 c_0,\quad c_0\in\mathcal O_{K(\tau)},\quad v(\partial c_0)\ge-1/6.
\]
Indeed if $a$ is even the small $r$ lies in $\mathbb Q_2$ and
$v(r)=nv_2(a)-2$. Thus $z^3/16=r/16$ is integral. If $b$ is even, then
$s^2=1-Y= -Y(1-1/Y)$ has a square root in $\mathbb Q_2(i)$,
since $-Y=(a/b)^n$ is a square and $v(1/Y)\ge6$. Now
$z^3/16=1/(8(1+s))$ has valuation $nv_2(b)/2-3\ge0$. In either case the radicand $z^3/16$
is rational over $\mathbb Q_2$, since for the sum one can choose
$s\in\mathbb Q_2$. Cube roots of units require only unramified
enlargement by simple lifting. Hence $c_0$ is a nonnegative integral
power of $\tau$ times an unramified unit. If this power is zero
the first coefficient is integral. Otherwise $v(c_0)\ge1/3$ and
the tame bound~\cite[(B.5)]{PM-VI} gives the claim.

Recall that $y=(W^2-1)/(2W)$. Put $\alpha=\omega$ if $z=t$,
and $\alpha=\omega^2$ otherwise. Put $\beta=i/\alpha$,
so $\beta^2=1+\alpha^2$. Solving for $y^2$ gives
\[
 y^2=\alpha^2+\tau^4 g,\qquad
 (W-y)^2=\beta^2+\tau^4 g,\qquad
 g=\frac{(\alpha^2-\alpha^{-2})c_0}{1-\tau^4c_0}.
\]
The first coefficient of $g$ has valuation at least $-1/6$ by the product rule,
since $\tau^4$ lies in a tame extension with valuation $4/3$
and the denominator is a unit. Write
$y=\alpha+\tau^2\lambda$ and $W-y=\beta+\tau^2\mu$.
For $(h,L)=(\alpha,\lambda),(\beta,\mu)$ the equation becomes
\[
 L^2+\tau hL=g.
\]
It is monic integral, so $L$ is integral. Since
$v(2L+\tau h)=1/3$ and $v(\partial\tau)\ge-1/6$, taking
first coefficients modulo integral errors yields
$v(\partial L)\ge-1/2$. Finally
\[
 u=\frac{W-1}{\pi}
   =\frac{\alpha+\beta-1}{\pi}+\frac{\tau^2}{\pi}(\lambda+\mu).
\]
The first summand belongs to $\mathcal O_K$ by reduction modulo
$\pi$. The multiplier in the second has valuation $1/6$ and
first coefficient of valuation at least $-1/3$ by
\cite[(B.5)]{PM-VI}. The product rule gives
$v(\partial u)\ge-1/3$ for every zero-weight dyadic mark.

If $b$ is even the $24$ such marks give $C_2\le4$. If $a$ is
even there are twelve, so that
\[
 C_2\le 2+6(1/2+3/k)+18B-2\le9.5136.
\]
The other terms are unchanged. Thus
\[
 (6B-1)n\log a<13.594<
 \min\{.1712\cdot6\log(2^{20}),\ .2564\cdot8\log2048\}
\]
by \texttt{check\_tetra\_all.py}. The same finite exclusions again
give a contradiction.
\end{proof}

\begin{corollary}\label{cor:tetra-all}
Under Hypothesis~\ref{hyp:tetra}, neither $a^n-b^n$ nor $a^n+b^n$
is powerful for coprime $a>b\ge1$ and $n\ge6$.
\end{corollary}
\begin{proof}
By Corollary~\ref{cor:tetra-six} we may omit six and the sum at eight.
For the other cases Proposition~\ref{prop:tetra} gives the following
necessary conditions, checked in \texttt{check\_tetra\_all.py}.
\[
\begin{array}{c|r}
 n &\text{bound}\\ \hline
 7 &a<700\,000\\
 8 &a<720\,000\\
 9 &a<32\,768\\
 10,11 &a<2048\\
 n\ge12 &a^n<2^{108}
\end{array}
\]
For instance $(6\cdot.21320-1)108\log2>20.863$ gives the last row.
Proposition~\ref{prop:expand} excludes the first row and
Proposition~\ref{prop:box} the next three. For the last row,
$n\le107$ since $a\ge2$. The script \texttt{check\_upper.py}
takes successively $12\le n\le107$ and
$2\le a\le\lfloor(2^{108}-1)^{1/n}\rfloor$, then all $1\le b<a$
coprime to $a$ and both signs. Every value of $T$ satisfies
$1<T<2^{109}<(2^{22})^5$. Applying Lemma~\ref{lem:batch} with
all primes up to $2^{22}$ excludes all $279\,968$ records.
\end{proof}

\section{A finite reduction beginning at exponent five}\label{sec:fifth}

The next map places all six Gaussian flags over the larger power
with ramification index two. The other points over that power and
over the smaller power have index at most five. This gives an
effective bound already for fifth powers. Only the ordinary
order-two profile on $[1,4)$ will be used.

As in Section~\ref{sec:lowcover}, write $\pi=1+i$,
$S_G=(\log 2)/4$, $Z(W)=[\pi:W-1]$ and $Z(\infty)=[0:1]$.
Use $Y=a^n/b^n$ for $T=a^n-b^n$ and $Y=-a^n/b^n$ for $T=a^n+b^n$.
Define
\begin{align*}
 Q(t)&=3t^4-20t^3+90t^2+60t-5,\\
 R(t)&=9t^3-75t^2+475t-25,\\
 g(t)&=1-\frac{Q(t)^2}{2^{14}t^3}
      =-\frac{(t-1)^5R(t)}{2^{14}t^3}.
\end{align*}
Let $\alpha,\beta,\gamma$ be the three roots in any fixed order of
\[
 P(x)=x^3-75x^2+4275x-2025=81R(x/9).
\]
The fractional linear map
\[
 M(x)=\frac{\gamma(\beta-\alpha)x+\alpha(\gamma-\beta)}
              {9((\beta-\alpha)x+\gamma-\beta)}
\]
sends $0,1,\infty$ to $\alpha/9,\beta/9,\gamma/9$, respectively.
Use the marks $Z(W)$ on the fibre
\begin{equation}\label{eq:fifthfibre}
 X(W)=g\big(M(f(W))\big)=Y,\qquad f(W)=\frac{4W^2}{(1+W^2)^2}.
\end{equation}

\begin{hypothesis}\label{hyp:fifth}
Assume the Gaussian comparison~\cite[(A.2)]{PM-VI} on the stable
data of~\eqref{eq:fifthfibre}, with the weights given below and
order two on $[1,4)$ at the selected embedding, zero at the other.
\end{hypothesis}

Here the coefficient field for the comparison is still $\mathbb Q(i)$.
The algebraic map $M$ is used only to produce the marks. It need not
be defined over that field. The flags are the same six Gaussian flags
as before. We may take a finite Galois extension of $\mathbb Q$
containing $i$, the three roots of $P$ and all the marks. This
hypothesis is a further specialization of~\cite[Hypothesis A.1]{PM-VI}.
It is stated separately because an assertion restricted to
the previously used fibres would not give it.

\begin{proposition}\label{prop:fifth}
Under Hypothesis~\ref{hyp:fifth}, let $n\ge5$ and let
$T=a^n-b^n$ or $a^n+b^n$ be powerful. Then
\[
 n\log a <
 \begin{cases}
 6931 &(n=5),\\
 3417 &(n=6),\\
 2650 &(n\ge7).
 \end{cases}
\]
\end{proposition}

\begin{proof}
\emph{The map and good reduction.}
In characteristic zero and in every characteristic $p>5$,
$g$ has the following three fibres, listed by ramification indices:
\[
 0:\ (5,1,1,1),\qquad 1:\ (2,2,2,2),\qquad \infty:\ (5,3).
\]
Indeed the two expressions for $g$ agree by expansion.
The discriminants of $R,Q$ are $-2^{14}3^55^4$ and
$-2^{24}3^35^3$, respectively. Their constant and leading
coefficients are units away from $2,3,5$, and $R(1)=384$.
The displayed ramification accounts for $4+4+4+2=14$,
which is $2\deg(g)-2$. Equivalently, differentiation of the
first expression gives
$2tQ'(t)-3Q(t)=15(t-1)^4$.
The discriminant of $P$ is $-2^{14}3^95^4$, so $M$ remains invertible
at every place above $p>5$.

The fibres of $f$ above $0,1,\infty$ are the pairs
$\{0,\infty\},\{1,-1\},\{i,-i\}$, all with index two.
They account for all its ramification. It follows that the
indices of $X$ above zero consist of six twos, at the six flags,
and four fives. Above one there are sixteen twos, and above
infinity there are four fives and four threes. There is no
ramification away from these three values. In particular
\eqref{eq:fifthfibre} has thirty-two distinct roots in characteristic
zero and none of their conjugates over $\mathbb Q(i)$ is a flag.

\emph{Integral coefficients and height.}
Use homogeneous coordinates $[U:V]=Z(W)$, so
$W=(U+\pi V)/U$. Define integral forms
\begin{align*}
 F_0&=4(U+\pi V)^2U^2,\qquad F_1=((U+\pi V)^2+U^2)^2,\\
 J_0&=\gamma(\beta-\alpha)F_0+\alpha(\gamma-\beta)F_1,\\
 J_1&=9\big((\beta-\alpha)F_0+(\gamma-\beta)F_1\big),\\
 N&=-(J_0-J_1)^5(9J_0^3-75J_0^2J_1+475J_0J_1^2-25J_1^3),\\
 D&=2^{14}J_0^3J_1^5,\qquad F=(Yb^n)D-b^n N .
\end{align*}
Then $X=N/D$ and $F$ is the required binary form.
All roots of $P$ have absolute value less than $120$.
Indeed $75/120+4275/120^2+2025/120^3<1$.
At every complex embedding the sums of the coefficient moduli
of $F_0,F_1$ are less than $24,47$, respectively.
For each $J_i$ this sum is less than $2^{21}$, since
$120\cdot240\cdot71<2^{21}$. By submultiplicativity,
\[
 \|N\|_1<2^{183},\qquad \|D\|_1<2^{182},\qquad
 \|F\|_1<a^n2^{184}.
\]
For a finite place $v$ above $p$, let $\nu_v(B)$ denote the minimum
valuation of the nonzero coefficients of a form $B$, with $v(p)=1$.
For our three integral forms these numbers are nonnegative.
The product formula applied to any one nonzero coefficient of $N$
shows
\begin{equation}\label{eq:fifthcontent}
 \sum_v n_v\nu_v(N)\log p\le183\log2 ,
\end{equation}
where the sum is over all finite places with normalized local degrees.
Furthermore
\begin{equation}\label{eq:fifthheight}
 \sum_{W:X(W)=Y}h(Z(W))\le n\log a+248\log2.
\end{equation}
For the maximum height, factor $F(1,V)$ over the splitting field.
At each finite place use multiplicativity of the Gauss norm and
at infinity bound the Mahler measure by $\|F\|_1$. The leading
coefficients cancel globally. No mark is at $U=0$. At infinity
the Gaussian norm
$2^{-1/4}\sqrt{|U|^2+|U+\pi V|^2}$ is less than
$4\max(|U|,|V|)$. Thus the thirty-two marks add at most
$64\log2$ to the bound for maximum heights.

\emph{Contact choices.}
For projective points $Z,A$ let $d_v(Z,A)$ be the valuation
of the determinant of locally primitive rows representing them.
This is nonnegative. Put $m=nv_p(a)$.
At $p\nmid a$ take $c_v(Z)=0$.
At $p\mid a$, choose a flag at which the contact
$d_v(Z,A)$ is largest and take $c_v(Z)$ to be this maximum.

At $p>5$ the displayed map has good, tame reduction.
All points in its three special fibres are defined over unramified
extensions locally, by the discriminants and simple lifting for
the maps in the composition. At $p\mid a$ the six flags each
receive two marks with contact $m/2$. The other twenty marks have
zero contact. As in Proposition~\ref{prop:low}, after an unramified
enlargement the local parameter at a point of index $j$ can be
chosen so that the map in branch coordinates is its $j$th power.
This gives a tame extension and depth equal to the order of
the target divided by $j$. At the other points above zero this
is $m/5\ge1$, above infinity it is at least $nv_p(b)/5\ge1$
and above one it is $v_p(T)/2\ge1$ whenever the target reduces
to the specified branch value. Thus the first coefficient is
integral at all zero-weight marks for $p>5$, using
\cite[(B.5)]{PM-VI} after subtraction of an unramified centre.
Away from all branch values the marks lift unramifiedly.

\emph{Contact at two, three and five.}
We do not need to separate the branches of the reduction at these
primes. At a fixed $v\mid p$ with $p\mid a$ and a primitive flag
row $A$, multiplicativity of the Gauss norm gives
\[
 \sum_W d_v(Z(W),A)=v(F(A))-\nu_v(F).
\]
Indeed one can factor the homogeneous form $F$ into linear
determinant factors with primitive coefficients and a scalar
of valuation $\nu_v(F)$. Since $N(A)=0$ and $D$ is integral,
$v(F(A))\ge m$. If $m>\nu_v(N)$, then
$\nu_v(F)=\nu_v(N)$ because $p\nmid b$. In the other case
nonnegativity suffices. Hence the sum is at least $m-\nu_v(N)$.

At odd primes the six flag rows reduce to six different lines, so
at most one of these six contacts is positive at each mark. At
two their reductions form the pairs $(0,\infty),(1,-1),(i,-i)$
in the original $W$ coordinates. The determinant of the two
primitive rows in each pair has valuation $1/2$. This follows
directly from the rows $(\pi,-1),(0,1)$ and
$(1,(\omega-1)/\pi)$ for $\omega^4=1$. The ultrametric
inequality for determinant valuations bounds the smaller of the
two contacts by $1/2$. Thus passing from the sum to the maximum
loses at most $1/2$ per mark at two. On putting
$\mathcal C(Z)=\sum_v n_v c_v(Z)\log p$, we conclude from
\eqref{eq:fifthcontent} that
\begin{equation}\label{eq:fifthcontact}
 \sum_W\mathcal C(Z(W))\ge 6n\log a-(6\cdot183+16)\log2 .
\end{equation}

\emph{Local costs and integration.}
For each of the three exceptional primes the field of an individual
mark over $\mathbb Q_p(i)$ has degree at most $192$. Indeed the
splitting field of the cubic $P$ contributes at most six and
$F(1,V)$ at most thirty-two. We may apply~\cite[(B.5)]{PM-VI}
in this smaller local field, since it contains the chart
coordinate and the flags. For $p=2,3,5$ the upper bounds on
$v_p(e)$ are respectively $7,4,3$. Thus in a chart at the
chosen flag when $c=c_v(Z)>0$ we have
\[
 v(u)\ge c,\qquad v(\partial u)\ge c-D_p,\qquad
 D_2=15/2,\quad D_3=5,\quad D_5=4 .
\]
At zero weight take any integral chart, with $v(\partial u)\ge-D_p$.

Put $k=\min(n,7)$ and choose $w,B$ from
\[
 \begin{array}{c|ccc}
 k&5&6&7\\ \hline
 w&.385&.396&.403\\
 B&.18046&.19520&.20389
 \end{array}
\]
Use weight $wc_v(Z)\log p$. For $p>5$ each positive $c$ is at
least $k/2$ and $v(\partial u)\ge c-1$. With $D_p=0$ there,
the two-pivot sum at every finite place is at least
\[
 c\min\{wt,1-2/k,2-wt\}-D_p
\]
at frequency $t$. At the exceptional primes this follows simply
by comparing the three entries of $\min\{wct,c-D_p,2c-wct\}$.
The integral and charge in Proposition~\ref{prop:low}
give $B(k/2,w)>B$ in each row, where the expression with two
arguments denotes the integral coefficient in that proof.
The different and pair charges are unchanged. With
\[
 K_*=-.83+(15/4+2/3)\log2+(5/2)\log3+2\log5
\]
we obtain for stable data by Hypothesis~\ref{hyp:fifth}
\[
 B\mathcal C(Z)\le h(Z)+K_*.
\]
The unstable cases follow as in Proposition~\ref{prop:low}.
Indeed $B/w<.53$, $w<.413$, and $K_*>8$.

Finally sum over all thirty-two marks and use
\eqref{eq:fifthheight} and~\eqref{eq:fifthcontact}. This gives
\[
 (6B-1)n\log a\le32K_*+(248+1114 B)\log2 .
\]
The three positive coefficients $6B-1$ are $.08276,.17120,.22334$.
Division yields the stated strict bounds.
\end{proof}

The argument also gives an estimate for the simple part of each sign.
Under the same comparison on the data without the condition that $T$
be powerful, add $8\log\spart(T)$ to the right side of the last
display. Indeed at a prime $p>5$ of order one in $T$, all thirty-two
marks have depth $1/2$ above one. The first coefficient is bounded
below in valuation by $-1/2$ and the normalized cost is at most
$(\log p)/4$ per mark. The three exceptional primes were already
charged independently of this condition. Consequently the simple
part grows at least as a fixed positive power of $a^n$, up to an
explicit constant, for every $n\ge5$.

\begin{corollary}[Full inputs of unequal orders]\label{cor:full5}
Fix $k\in\{5,6,7\}$. Suppose that the comparison in
Hypothesis~\ref{hyp:fifth} holds with $Y=\pm A/B$ for coprime
$k$-full integers $A>B\ge1$, using the row indexed by $k$.
If $A\pm B$ is powerful, then $\log A<6931,3417,2650$ for
$k=5,6,7$, respectively. Without the restriction on the output,
\[
 8\log\spart(A\pm B)\ \ge\
 (6b_k-1)\log A-32K_*-(248+1114b_k)\log2 ,
\]
where $b_k$ is the entry denoted by $B$ in the integral table above.
\end{corollary}
\begin{proof}
Use $F=(YB)D-BN$ in the preceding argument. At a prime of $A$ the
order $m=v_p(A)$ is at least $k$, so the twelve positive contacts
at a good prime have depth $m/2\ge k/2$. The other points above
zero and infinity have depth at least $k/5$ at primes of $A,B$,
respectively. These are the only uses of the common exponent in the
good-prime calculation. At the exceptional places the determinant
estimate uses $v_p(A)$ and $p\nmid B$, and summation replaces
$n\log a$ by $\log A$. The estimate at a simple output prime was
given above. The proof therefore applies with these replacements.
\end{proof}

In particular a primitive sum of two fifth-full positive integers
with powerful sum has both inputs below $e^{6931}$. The same is true
when their nonzero difference is powerful. Thus the argument applies
to mixed exponents and also to products whose local orders vary.

\subsection{The three bad primes at exponent five}\label{sec:fifth-sharp}

The loss of content in~\eqref{eq:fifthcontact} can be avoided.
The three images of the branch points of $f$ are close at the bad
primes, so we measure their separation in coordinates adapted to $M$.
Only the estimates on the previous data change.

\begin{proposition}\label{prop:fifthsharp}
Under Hypothesis~\ref{hyp:fifth}, if $a^5-b^5$ or $a^5+b^5$
is powerful then
\[
                         5\log a<754.
\]
More generally, the three bounds of Proposition~\ref{prop:fifth}
and Corollary~\ref{cor:full5} for powerful outputs can be replaced
by $754$, $367$ and $282$, respectively, under their respective
hypotheses.
\end{proposition}
\begin{proof}
Use the notation of Proposition~\ref{prop:fifth} and let $A_0>B_0$
be the coprime $k$-full inputs, with $k=5,6,7$ and $A_0\pm B_0$
powerful. These include $A_0=a^n$, $B_0=b^n$, $k=\min(n,7)$.
Use $Y=\pm A_0/B_0$ with the sign such that
$T=B_0|1-Y|$. Put $H=\log A_0$ and retain the row $w,B$
corresponding to $k$ in the original table. We may suppose
$H\ge282$, since smaller heights already satisfy the claim.
Write $a_1,a_2,a_3$ for the roots of $R$, thus $\alpha,\beta,\gamma$
divided by nine, and $t=M(f(W))$. Locally we may permute these roots
as convenient. Indeed $W\mapsto iW$ and $W\mapsto(W-1)/(W+1)$ induce
$x\mapsto x/(x-1)$ and $x\mapsto1-x$ on $x=f(W)$. In $[U:V]$
coordinates their matrices act by
$[U:i(U+V)]$ and $[(1-i)U+V:iU]$ respectively, so preserve the
determinant contacts and permute the flags.

\emph{Content and heights.}
Write $L=J_1/9$. The forms $J_0-9a_j L$ are, up to sign, the
products of the two differences of $9a_j$ from the other roots
of $P$, times one of $F_0,F_0-F_1,F_1$, respectively.
These last three forms have content valuation two at two and
zero at odd primes. After removing this content, each pair is
independent on reduction. At two this follows from
$F_0/4\equiv U^4$, $F_1/4\equiv U^4+V^4$.
Using
\[
 N=-9(J_0-J_1)^5\prod_{j=1}^3(J_0-9a_jL),
 \qquad D=2^{14}J_0^3J_1^5,
\]
we obtain the following table of minimum valuations.
\[
\begin{array}{c|rrrrr}
 p&J_0&J_1&J_0-J_1&N&D\\ \hline
 2&13/3&13/3&20/3&160/3&146/3\\
 3&2&3&2&21&21\\
 5&4/3&2/3&2/3&22/3&22/3
\end{array}
\]
For clarity, at two $a_j-1$ and all pairwise differences have
valuation $7/3$, since
\[
 R(1+h)=9h^3-48h^2+352h+384
\]
after $h=2^{7/3}z$ and division by $2^7$ has separable reduction
$z^3+1$. At five put $t=5^{2/3}z$ and divide $R$ by $25$ to
get separable reduction $9z^3-1$, so the roots and differences
have valuation $2/3$. At three one root is a unit congruent to
one and the other two have valuation $-1$, by the Newton polygon.
As $v_3(\operatorname{disc} R)=5$ and the leading coefficient
has valuation two, the two nonintegral roots differ to valuation
$1/2$. These valuations and the formula for $J_0,J_1$ give the
table, taking $a_1$ to be the unit at three.

Thus the summed contact at three or five, if $m=v_p(A_0)>0$, is
at least $6m$: in the determinant calculation preceding
\eqref{eq:fifthcontact} each $v(D(A_{\rm flag}))\ge\nu_v(D)=\nu_v(N)$.
At two we count the contacts directly below.
Define
\[
 E=(146/3)\log2+21\log3+(22/3)\log5,\qquad
 D_\infty=67.31+16+8\log2-E.
\]
Then
\begin{equation}\label{eq:sharpfiveheight}
 \sum_W h(Z(W))<H+D_\infty-\tfrac{14}3\mathbf1_{2\mid A_0}\log2.
\end{equation}
Indeed the content of $F$ is at least the smaller of the last two
columns. At two it is at least $160/3$ if $2\mid A_0$. For the infinite
places take $N_*,D_*$ to be $N,D$ with $F_0,F_1$ replaced by
$4W^2,(1+W^2)^2$. For either sign, the logarithm of the spherical
norm of $D_*\pm N_*$ is less than $67.31$. This is the finite
calculation
\[
 \frac12\log\left(\sum_{j=0}^{32}
 \frac{|[W^j](D_*\pm N_*)|^2}{33\binom{32}{j}}\right)<67.31,
\]
verified for all six permutations by complex ball arithmetic in
\texttt{check\_fifth\_sharp.py}. Convexity and the spherical
mean argument of Proposition~\ref{prop:gauss30} add at most
$H+67.31+16$ before the metric factor $8\log2$.
In combining this with the finite norms recall that $U=1$ gives
$W=1+\pi V$, so the finite product is exactly the one computed
using $F$. More explicitly, if $c_*$ is the leading coefficient
of the equation in $W$, then $F(1,V)$ has leading coefficient
$\pi^{32}c_*$. After cancellation of $c_*$ by the product formula,
this change contributes $16\log2$. The Hermitian normalization
contributes $-8\log2$, leaving $8\log2$ in $D_\infty$.
Each mark has height at least one. Indeed evaluation
of $[N:D]$ gives $H\le32h_0([U:V])+184\log2$ by the coefficient
bounds in the earlier proof, and $h_0([U:V])\le h([U:V])+\log4$
by the inverse metric change.

\emph{Local bookkeeping.}
Use valuation units and the relative first coefficient of
\cite[(B.5)]{PM-VI}, as in Section~\ref{sec:tetra}. If the bound
in the chart at the selected flag is $v(\partial u)\ge c-D_0$,
we may subtract $L_v=(D_0-2c/k)_+$ from the two-pivot estimate
with middle term $(1-2/k)c$. At zero weight use
$L_v=\max(0,-v(\partial u))$. As in~\eqref{eq:lowmark} this gives
\[
 B\mathcal C(Z)\le h(Z)+K_*
                 +\tfrac12\sum_v n_v L_v\log p,\qquad
 K_*=-.83+\tfrac23\log2.
\]
The same inequality for unstable data follows from $h(Z)\ge1$,
$B/w<.53$ and the two instability arguments of
Proposition~\ref{prop:tetra}. Thus at each bad prime we need an
upper bound for
\[
 \tfrac12\sum_W L_v+
 B\left(6m-\sum_W c_v(Z(W))\right),
 \qquad m=v_p(A_0).
\]
For $p>5$ the original estimate applies unchanged. The local
arguments below use the inverse transformation
\[
 x=\frac{(a_3-a_2)(a_1-t)}{(a_2-a_1)(t-a_3)}.
\]
At odd primes $f$ has good reduction. Its roots over a nonbranch
residue lift simply, and near a branch value the depth from the
corresponding flag is half the target depth.

\emph{Five.}
We prove $L_v\le2/3$ at all marks. Put $\rho=5^{2/3}$.
With $t=\rho z$ the transformation from $z$ to $x$ has good
reduction over a tame field of ramification index three.
The reduction of $g(\rho z)$ at nonzero finite $z$ is
$1-1/(2^{14}z^3)$. It is separable there.
If $5\mid A_0$, the three roots near the scaled $a_j$ lift simply,
giving contacts $m/2$ in tame fields and zero loss.
The five other roots have $v(t-1)=m/5$ by the product formula
for $g$. Their local degrees over the tame field are at most five,
since the other three roots have already lifted.
At these roots $x$ differs from $x(\infty)$, meaning the
value of the inverse transformation at $t=\infty$, to depth $2/3$.
More precisely $x-x(1)$ has valuation $2/3+m/5$. The centre $x(1)$
has first coefficient of valuation at least $-2/3$ by the first
bound of~\cite[(B.5)]{PM-VI}. The difference has first coefficient
of valuation at least $2/3+m/5-2\ge-1/3$ by its second bound.
The common reduction is outside $0,1,\infty$, so lifting by $f$
preserves the claimed lower bound on first coefficients, by the
polynomial rule and a unit derivative.

If $5\mid B_0$, write $j=v_5(B_0)$. The poles give three roots
with $v(t)=(j+2)/3$ and five with $v(t)=-j/5$, by the Newton
polygon of $g(t)=Y$. In the first case substitution of this
power of five times a unit gives a separable cubic on reduction.
Here $x-x(0)$ has depth $j/3$. In the second case
$x-x(\infty)$ has depth $2/3+j/5$ and the local degree after
the tame steps is at most five. The same centre argument gives
the claim in both cases.

If $5\nmid A_0B_0T$, three roots lift simply in the scaled chart
and away from the flags, and the other five have $t$ and $t-1$
units. This follows by reduction of the cleared equation, which
has the factor $t^3$ and, up to a unit, the other factor
$(t-1)^5+Y$ modulo five. For a unit root the derivative
\[
 g'(t)=-15Q(t)(t-1)^4/(2^{14}t^4)
\]
has valuation one, so $v(\partial t)\ge-1$. In the expression
for $x$, the dependence on $1/t$ is through $\rho/t$,
whose first coefficient has valuation at least $-1/3$. The other
coefficients are integral in the tame field, giving the claim.
Finally, when $5\mid T$ all the roots have valuation $1/4$.
Indeed $Q(t)^2=2^{14}t^3(1-Y)$ and $v(1-Y)\ge2$.
For integral $t$ the terms of $Q$ of least valuation would be
uniquely $3t^4$ below $v(t)=1/4$ or $-5$ above it, contradicting
this equality, and a negative valuation is impossible.
The field is tame: with $t=u^2$ solve
$Q(u^2)=2^7\sqrt{1-Y}\,u^3$ up to sign. On putting $u=5^{1/8}v_0$
and dividing by five this has separable reduction $3v_0^8-1$.
Now $x-x(\infty)$ has depth $2/3-1/4=5/12$, and the tame
first-coefficient bound there suffices. In all the unweighted
cases the stated centres away from the flags have nonbranch
reductions because the three scaled roots are distinct nonzero
units. This proves a cost at most $32/3$ at five.

\emph{Three.}
Choose $a_1$ integral. The splitting field of $R$ at three
is at most quadratic since its integral root lifts simply.
For $v(t)\ge0$ the inverse transformation gives
\[
 v(x)=5/2+v(t-a_1).
\]
When $3\mid B_0$, set $j=v_3(B_0)$. There are three roots with
$v(t)=j/3$ and five with $v(t)=-(j+2)/5<-1$, by balancing
the constant and highest terms of $(t-1)^5R(t)$ respectively
with $2^{14}Yt^3$. The former roots have local degree at most
three over the coefficient field and contact with the flag over
$x=0$ of depth $5/4$. The latter are tame by scaling out the
given valuation, since the equation on the residual units has
exponent five. For these $v(x)=3/2$, giving depth $3/4$.
Here the stated depths measure proximity, with weights still zero.
By~\cite[(B.5)]{PM-VI} the two losses are at most $3/4$ and $1/4$.

Suppose $3\nmid B_0$. There are six integral roots $t$ and two
with valuation $-1$. Indeed reduction of the cleared equation
has degree six with nonzero constant term, and the coefficients
of degrees seven and eight have valuations at least one and
exactly two respectively. For the latter roots put $u=3t$,
$A_j=3a_j$, so $v(A_2-A_3)=3/2$. We have
\[
 g(u/3)=-\frac{(u-3)^5\prod_j(u-A_j)}{2^{14}3^3u^3}.
\]
Thus $u=A_3+(A_2-A_3)z$ with $z$ integral, since the product
$(u-A_2)(u-A_3)$ has valuation at least three. In the new
coordinate the reduction is a nonzero constant times $z(z-1)$
and the transformation to $x$ is fractional linear with good
reduction. When $3\mid A_0$ the two roots lift simply, giving flag
depth $m/2$ and zero loss. Otherwise the residual $x$ avoids the
three branch values, since the inverse images of $0,1,\infty$
in the $z$ chart reduce to $\infty,1,0$ respectively. Each of the
two nonintegral roots has local degree at most two over
$\mathbb Q_3(i)$ itself, since the equation $g(t)=Y$ is defined
there and valuation is preserved by its Galois group. Both these
extensions and the splitting field of $R$ lie in the maximal
unramified extension with $\sqrt3$ adjoined, since every unit
acquires a square root by unramified extension. In the nonbranch
case $f$ adds only an unramified step. Thus the relative ramification
index is at most two, giving loss at most $1/2$ by
\cite[(B.5)]{PM-VI}, even for a double residual root.
For $3\nmid A_0B_0$ the six integral roots have local degree
at most six over the tame coefficient field, and their depth
is at least $5/4$, giving loss at most $3/4$. The total cost
is at most $(24\cdot3/4+8\cdot1/2)/2=11$. In the earlier case
$3\mid B_0$ the bound was $(12\cdot3/4+20\cdot1/4)/2=7$.

Finally suppose $3\mid A_0$. For the six integral roots write
$h=t-1$. They reduce to $t=1$, with $v(a_1-1)=1$ by
$R(1)=384$ and simple lifting. Hence
\[
 5v(h)+v(t-a_1)=m .
\]
If $m=5$ then $k=5$, $v(h)=5/6$ and the twenty-four corresponding
marks have $c=5/3$, so $L_v\le2-2c/k=4/3$. Including the
eight marks of depth $m/2$, the sum of the contacts is $60$,
and $16-30B<11$ bounds the cost. If $m=6$, scaling $h$ by three
and dividing the equation by $3^6$ gives a reduction
$z^5(z-z_0)=C$ with $z_0,C$ nonzero, using $v(a_1-1)=1$.
Its derivative is nonzero on units, so all six roots lift simply
and have $v(t-a_1)=1$. If $m>6$ there is one
root near $a_1$ with $v(t-a_1)=m-5$ and the five others satisfy
$v(h)=(m-1)/5$. Indeed scaling $t-a_1$ by $3^{m-5}$ gives
a simple linear equation on reduction at the first root,
and scaling $h$ by $3^{(m-1)/5}$ gives a separable fifth-power
equation on units at the others. Thus if $m\ge6$ all lifts are tame,
$c\ge7/4$ and $L_v\le1/2$. The contact sum bound already
proved, with zero loss on the eight other lifts, gives total
cost at most $24\cdot(1/2)/2=6$ in this case.

\emph{Two.}
Put $\rho=2^{7/3}$, $h=t-1$, $z=h/\rho$. The three points
$(a_j-1)/\rho$ have distinct nonzero reductions and lie in
an extension of relative ramification index three by the
calculation of $R$ above. The transformation from $z$ to $x$
has good reduction in this field.

First consider a nonbranch residue of $x$, so that $x$ and
$1-x$ are units. Then all contacts vanish: in the $[U:V]$
chart the reduction of $f$ is the fourth power of a fractional
linear transformation, taking the flag reductions precisely to
$0,1,\infty$. In terms of $y=(W^2-1)/(2W)$ we have
$x=1/(1+y^2)$, so $y$ and $1+y^2$ are units. As in
Proposition~\ref{prop:tetra}, $u=(W-1)/\pi$ is integral and
$yW=\pi u+iu^2$. Thus
\begin{equation}\label{eq:five-dyad}
 v(\partial u)\ge\min\{0,v(\partial x)\}-3/2.
\end{equation}
In fact passing from $x$ to $y^2$ costs nothing. The coefficients
$2y$ and $\pi(W-y)$ at the next two steps have valuations one
and $1/2$ respectively.

If $2\mid A_0$, then $m\ge5>14/3$.
In the $z$ coordinate the reduction of $g(1+\rho z)/2^{14/3}$
is a unit multiple of $z^5(z^3+1)$. Thus five roots approach
zero in this coordinate and three approach the scaled $a_j$.
For the first five, scaling out valuation $(m-14/3)/5$ gives
a separable fifth-power equation on units. These roots are tame,
$x$ has nonbranch reduction and~\eqref{eq:five-dyad} gives
$L_v\le2$ for their twenty lifts. The three other roots lift
simply in the tame field with depth $\ell=m-14/3$ from the
three points. At each of them permute the branch values to
obtain $v(x)=\ell$. If $m=5,6$, then $\ell=1/3,4/3$ respectively,
$W$ is a unit and $v(1+W^2)=1-\ell/2$.
Since $1+W^2=(W-1)^2+2W$, we obtain
$v(W-1)=1/2-\ell/4$. Thus the primitive coordinate
$\pi/(W-1)$ has valuation $\ell/4$, giving $c=1/12,1/3$ respectively.
The two coincident flags on reduction are at distance of
valuation $1/2$ from each other. The other flags are on
different residue lines. If $m\ge7$ then $\ell>2$,
the roots $W^2$ have valuations $\pm(\ell-2)$ by the
Newton polygon and are already in the tame field, as they
have different valuations. The closest of the two flags
at $0,\infty$ gives $c=(\ell-1)/2$. Thus on the twelve
weighted lifts the costs $L_v$ are at most $5/2$ for $m=5$,
$5/2-1/9$ for $m=6$ (since $k\le6$), and $3/2$ otherwise,
by the degree bound four or two over the tame field. Including the extra content saving in
\eqref{eq:sharpfiveheight}, the coefficients of $\log2$
are bounded respectively by
\[
 35+29B-14/3,\qquad 35-2/3+32B-14/3,\qquad 29+34B-14/3.
\]

It remains to treat $2\nmid A_0$. Write $j=v_2(B_0)$.
If $j=14$ the reduction is $(t-1)^8=t^3$ over the
residue field at two. Its roots are simple and distinct from
one and zero, so $z$ reduces to infinity and the lifts $t$ are
unramified. If $j\ge15$ the pole calculation gives $v(t)=(j-14)/3$
or $v(t)=-(j-14)/5$, with all roots tame by the odd indices.
Each $x$ has nonbranch reduction since $z$ reduces to infinity,
so $L_v\le2$. Otherwise $j=0$ or $5\le j\le13$ and all eight roots have
\[
 d=v(h)=(14-j)/8,\qquad v(R(t))=3d .
\]
Indeed $t$ must be a unit by the valuations at zero and infinity.
If $v(h)\ge7/3$ the order of $g(t)$ would be positive,
and otherwise the cubic term is uniquely lowest in $R(1+h)$.
Here again $z$ reduces to infinity.

We record the first-coefficient argument in detail. With
$\partial\log h=(\partial h)/h$, differentiation of a sum of
terms of valuation at least $D$ introduces errors of valuation
at least $D$. This follows by factoring a common element of
valuation $D$ and using compatible multiplicative brackets and
the integral error rule. Each rational coefficient of valuation
$D$ has first coefficient of valuation at least $D-1/2$ by
\cite[(B.5)]{PM-VI}. For $5\le j\le13$ use
\[
 h^5R(1+h)=-2^{14}Y(1+h)^3 .
\]
All terms have valuation at least $8d$. On taking first
coefficients and dividing by the left side, we get
\[
 v\left(\left(5+\frac{hR'(t)}{R(t)}-\frac{3h}{t}\right)
          \partial\log h\right)\ge-1/2.
\]
The coefficient in parentheses equals $15Q(t)/(tR(t))$ by
differentiating $g$, and has valuation $d$ because
$v(Q(t))=(14-j)/2=4d$. Consequently
$v(\partial\log h)\ge-1/2-d$.

For $j=0$, both inputs are odd. Since $T$ is powerful,
$s=\sqrt{1-Y}$ satisfies $v(s)\ge1$ and
$v(\partial\log s)\ge-3/2$ by the quadratic bound.
Use
\[
 Q(t)=3h^4-8h^3+48h^2+192h+128=2^7s\,t^{3/2},
\]
choosing the square roots compatibly. The left-hand terms
have valuation at least seven and $v(Q(t))\ge8$. We obtain
\[
 v\left(\left(h Q'(t)-\frac{3h}{2t}Q(t)\right)
               \partial\log h\right)\ge 13/2 .
\]
Indeed taking a square root of $t$ divides the logarithmic
first coefficient by two with compatible brackets.
The error from $t=1+h$ then has valuation at least $-1$
before multiplication by $Q(t)$, and the errors from
$s$ and $2^7$ have valuation at least $-3/2$ in logarithmic
form. On the left the common valuation seven allows error
of valuation at least $7-1/2$ also for the rational
coefficients. The coefficient of $\partial\log h$ equals
$15h^5/(2t)$, of valuation $31/4$. Thus
$v(\partial\log h)\ge-5/4$.

In the expression for $x$ the dependence on $h$ is through
$\rho/h$ in a fractional linear transformation with integral
coefficients over the tame field of relative ramification
index three, and with unit denominator. Hence
\[
 v(\partial x)\ge
 \min\{-1/3,\ 7/3-d+\min(-1/2,v(\partial\log h))\}\ge-2/3 .
\]
Here $d=7/4$ for $j=0$, and $d\le9/8$ otherwise.
By~\eqref{eq:five-dyad} the resulting loss is at most $13/6$
per mark.

\emph{Conclusion.}
At two the largest of the bounds, including $16\cdot13/6$
when $2\nmid A_0$, is $35+29B-14/3$. Summing the individual
comparisons and using the three local calculations gives
\[
 \begin{aligned}
 (6B-1)H
 &< D_\infty+32K_*+(35+29B-14/3)\log2\\
 &\qquad +11\log3+(32/3)\log5\\
 &<\begin{cases}
 62.39<754(6B-1)&(k=5),\\
 62.68<367(6B-1)&(k=6),\\
 62.86<282(6B-1)&(k=7).
 \end{cases}
 \end{aligned}
\]
The interval comparisons are reproduced by
\texttt{check\_fifth\_sharp.py}. This proves the three stated bounds.
\end{proof}

\begin{corollary}\label{cor:five641}
Under the hypotheses of Proposition~\ref{prop:fifthsharp}, the three
bounds can be decreased further to $641,312,240$, respectively.
In particular a powerful fifth-power sum or difference requires
$5\log a<641$ under Hypothesis~\ref{hyp:fifth}.
\end{corollary}
\begin{proof}
It suffices to replace the coefficient $11$ of $\log3$ by $5/2$
in that proof. All other estimates apply starting at $H=240$,
since $(240-184\log2)/32-\log4>1$. Work at three and use the same
permutation with $a_1$ integral. For integral $t$ write
\[
 x=C_0(t-a_1)/(1-t/a_3),\qquad v(C_0)=5/2,
 \qquad v(1/a_3)=1 .
\]
The constants lie in a tame field. The denominator is a unit.
For a lift near zero or infinity take $r=W$ or $1/W$ of positive
valuation. These are integral flag charts at three because
$\pi$ is a unit. Put $\partial\log r=(\partial r)/r$, and use
the same convention for other nonzero elements. Then
\[
 v(r)=v(x)/2,\qquad
 v(\partial\log r)\ge\min(0,v(\partial\log x)).
\]
Indeed the logarithmic derivative of $4r^2/(1+r^2)^2$ with respect
to $r$ in logarithmic coordinates is $2(1-r^2)/(1+r^2)$, a unit.
Products can be taken with compatible brackets and the sums in the
unit denominator have integral errors. More generally, on adding
terms of valuations at least $d$, the first-coefficient error has
valuation at least $d$, by factoring out a common element of that
valuation. These are the local rules of~\cite[Lemma~B.4]{PM-VI}.

If $3\mid B_0$, the three integral roots have $v(t)=j/3$ with
$j\ge5$. Their local degree is at most three, so
$v(\partial t)\ge j/3-2\ge-1/3$. Since $t-a_1$ is a unit,
$v(\partial\log x)\ge-1$ by the tame coefficient bounds on
$C_0,a_1,1/a_3$. Thus $v(\partial r)\ge5/4-1>0$.
Only the twenty other lifts cost anything, at most
$20\cdot(1/4)/2=5/2$.

If $3\nmid A_0B_0$, then $t,t-1,t-a_1$ are units for all six
integral roots. This follows from the cleared equation since $Y$
is a unit and $a_1\equiv1$ on reduction. Set $s^2=1-Y$.
If $s$ is a unit it lies in an unramified extension. Otherwise
$v(s)\ge1$ because $T$ is powerful, and the extension is at most
quadratic. Hence $v(\partial s)\ge0$ in either case. In
$Q(t)=2^7s\,t^{3/2}$ choose the sign and square root compatibly.
Passing to first coefficients leaves, up to integral error, the
coefficient
\[
 Q'(t)-3Q(t)/(2t)=15(t-1)^4/(2t)
\]
on $\partial t$, of valuation one. Indeed $t$ is a unit and
division by two in the square-root rule is integral at three.
Thus $v(\partial t)\ge-1$, again giving
$v(\partial\log x)\ge-1$ and integral $\partial r$.
The eight nonintegral lifts in the $t$ coordinate cost at most
$8\cdot(1/2)/2=2$ by the quadratic field argument above.

Finally let $3\mid A_0$. The two nonintegral roots give zero
loss. The earlier estimate $L_v\le1/2$ for the twenty-four
other lifts when $m\ge6$ extends to $m=5$. Indeed, in this case
$k=5$ and $h=t-1$ has valuation $5/6$. All individual terms of
\[
 h^5R(1+h)=-2^{14}Y(1+h)^3
\]
have valuation at least five, and both sides have valuation
exactly five. After taking first coefficients and dividing by the
common value, the coefficient of $\partial\log h$ is
\[
 5+hR'(t)/R(t)-3h/t=15Q(t)/(tR(t)).
\]
It has valuation $1/6$, since $v(R(t))=5/6$ and $Q(t)$ is a unit.
The remaining terms have valuation at least $-1$, using the
rational coefficient bound and the addition rule above.
Thus $v(\partial\log h)\ge-7/6$. As $v(a_1-1)=1>v(h)$ and
$v(\partial(a_1-1))\ge0$, we obtain
$v(\partial\log(t-a_1))\ge-7/6$. The denominator $1-t/a_3$
has integral first coefficient since $v(\partial t)\ge-1/3$
and $v(1/a_3)=1$. Hence $v(\partial\log x)\ge-7/6$ and
$L_v\le7/6-2(5/3)/5=1/2$.

For every $m\ge5$ the sum of contacts here is $6m+30$.
For $m=5$ it is $60$, for $m=6$ it is $24(7/4)+8(3)$,
and for $m>6$ it is
$4((m-5+5/2)/2+5\cdot7/4)+8m/2$ by the depths above.
Thus the cost is at most $6-30B<1$.
This proves the claimed uniform cost of $5/2$. The resulting
upper bounds for $(6B-1)H$ are $53.043$, $53.339$ and $53.514$,
respectively, by \texttt{check\_fifth\_sharp.py}. Division gives
the stated integers.
\end{proof}

\section{The finite verifications}\label{sec:finite}

The unconditional verification for the recurrence lists is a list of pairs $(n,p)$, where $p$ is a prime with $v_p(u_n)=1$ for the term $u_n$ in question. This section records how the primes were found and how each line is certified.

\subsection{Search}

For the original lists the recorded search began with division by all primes below $10^7$. The next step used the elliptic curve method with GMP-ECM~\cite{ZD} and first-stage bounds from $2\cdot10^3$ to $2.5\cdot10^5$, also checking for a prime cofactor. For the \NumLookup{} terms still lacking a prime of order one, the search used a prime factor recorded in FactorDB~\cite{FactorDB}, which collects among others the factorizations of the Cunningham project~\cite{BLSTW} and of its homogeneous extension to the numbers $a^n\pm b^n$. The terms of the last kind are named in the file \texttt{data/FACTORDB\_LINES.csv} of the supplement, and the corresponding entries are marked with a dagger in the tables of the appendix. For $2^{1061}-1$ the prime used is the $143$-digit factor found by Childers~\cite{Childers}. A prime found at an index $d$ was reused at the multiples of $d$ whenever it still has order one there.

For the new list $\mathcal B$, small-prime division, gcds with values at divisor indices and partial or complete factorizations with PARI supplied the witnesses. A primality screen during search never suffices for acceptance. In particular no failure to split an integer is used as evidence.

The lists for $2^n\pm1$, $a^n\pm1$ with $a\le 12$, $3^n\pm2^n$, $F_n$, $L_n$ and $P_n$ extend beyond the ranges required by the proofs, because they were computed for the weaker bounds of Proposition~\ref{prop:index} and of \textup{(T2)}. In these extended ranges four terms remain without a known prime of order one: $F_{1543}$, $P_{709}$, $P_{787}$ and $3^{653}-2^{653}$. None of them is needed: the proofs require $n\le 799$ for $F_n$, $n\le381$ for $P_n$ and $n\le N_3=294$ for $3^n-2^n$.

\subsection{Certification}

A line $(n,p)$ is certified by two independent checks. First, $u_n\equiv0\pmod p$ and $u_n\not\equiv0\pmod{p^2}$ are verified by computing $u_n$ modulo $p^2$, by modular exponentiation for $a^n\pm b^n$ and the repunits and by matrix powers for Lucas sequences. Second, the primality of $p$ is established independently of the congruence. The original records include the PARI/GP~\cite{PARI} verification logs. We checked the same \NumLines{} lines anew with FLINT~\cite{FLINT}, using its proved-primality function and computing the terms as full integers. These lines involve $2858$ distinct witness primes. The largest has \MaxDigits{} digits. The 133 lookups involve $131$ distinct primes, appearing on $141$ lines including reuse. Table~\ref{tab:summary} counts the original records and includes extended ranges. The last two rows share one file.

The new list has $404683$ lines with $10115$ distinct prime witnesses, the largest of $60$ digits. Both FLINT and PARI (version 2.15.4 through CyPari) prove primality on this list. The FLINT run uses modular powers and the second check divides full integers. The lists have different domains, and their row counts are not counts of distinct integers. The rigorous interval checks for membership in $\mathcal A$ and $\mathcal B$ have no undecided comparisons. The separate sixth-power sieve in Proposition~\ref{prop:sixth} enumerates possible factors instead of assigning a witness to each pair.

\begin{table}[!htb]
\centering\small
\caption{Certified lines by sequence. The columns give the number of lists, the range of indices, the number of lines, and how many of the primes are below $10^7$, are larger and were found here (by ECM, as a prime cofactor, or at a divisor of the index), or come from FactorDB; the last column is the number of digits of the largest prime. The last two rows before the total are the two parts of the list \texttt{high\_exponents.csv}.}\label{tab:summary}
\begin{tabular}{lrlrrrrr}
\toprule
sequence & lists & indices & lines & $<10^7$ & larger & FactorDB & digits\\
\midrule
$2^n-1$ & 1 & 1--1082 & 1081 & 1001 & 70 & 10 & 183\\
$2^n+1$ & 1 & 1--1082 & 1081 & 1061 & 20 & 0 & 18\\
$W_q$, $q$ prime & 1 & 5--359 & 70 & 42 & 26 & 2 & 104\\
$a^n-1$, $3\le a\le12$ & 10 & 1--$N$, $301\le N\le682$ & 4127 & 4038 & 76 & 13 & 317\\
$a^n+1$, $3\le a\le12$ & 10 & 1--$N$, $301\le N\le682$ & 4128 & 4022 & 90 & 16 & 275\\
$a^n-b^n$, $2\le b<a\le12$ & 34 & 1--$N$, $130\le N\le682$ & 5719 & 5241 & 471 & 7 & 309\\
$a^n+b^n$, $2\le b<a\le12$ & 34 & 1--$N$, $130\le N\le682$ & 5733 & 5536 & 187 & 10 & 101\\
$F_n$ & 1 & 1--1718 & 1713 & 1592 & 101 & 20 & 119\\
$L_n$ & 1 & 0--1619 & 1618 & 1463 & 142 & 13 & 285\\
$P_n$ & 1 & 1--819 & 815 & 754 & 55 & 6 & 200\\
$R_n$ & 1 & 0--367 & 366 & 330 & 34 & 2 & 99\\
$\rho_n(a)$, $3\le a\le12$ & 10 & 1--$N$, $135\le N\le284$ & 1784 & 1455 & 326 & 3 & 144\\
$\rho'_n(a)$, $2\le a\le12$ & 11 & 1--$N$, $141\le N\le474$ & 2284 & 1869 & 409 & 6 & 134\\
\midrule
$a^n\mp b^n$, $a\ge13$, set $\mathcal A$ & 1 & 84--125 & 8571 & 8449 & 103 & 19 & 133\\
$a^n\mp b^n$, $a\ge13$ & 1 & 80--83 & 4061 & 3966 & 81 & 14 & 131\\
\midrule
total & 117 & & 43151 & 40819 & 2191 & 141 & 317\\
\bottomrule
\end{tabular}
\end{table}

\subsection{A deterministic sieve for the four cofactors at index 83}\label{sec:sieve83}

There is a separate unconditional restriction on the four examples of
Remark~\ref{rem:lowrange}. For the tuples
\[
 (a,b,\sigma)=(39,38,-1),\ (38,11,1),\ (38,13,-1),\ (41,25,-1)
\]
in this order, put
\[
 d=a+\sigma b,\qquad N=\frac{a^{83}+\sigma b^{83}}{d},\qquad
 B=46\,724\,846\,133\,967\,569.
\]
In particular $d=1,49,25,16$, respectively. We prove that every prime $p\mid N$
satisfies
\begin{equation}\label{eq:p83}
 p>B,\qquad p\equiv1\pmod{166}.
\end{equation}
In fact, the part of $(p-1)/166$ supported on primes greater
than $65536$ exceeds $140\,737\,488\,355\,325$.
Thus $\Omega(N)=\sum_{p\mid N}v_p(N)\le7$. If $N$ were powerful, the multiset
of its positive orders would have to be one of
\[
 (2,3),\quad(2,5),\quad(3,4),\quad(2,2,3).
\]

\begin{proof}
The geometric quotient gives $N\equiv83a^{82}\pmod d$, since it is the
quotient of $a^{83}-(-\sigma b)^{83}$ by $a-(-\sigma b)$.
Thus $\gcd(N,d)=1$. Each $N$ is odd, by the same quotient for odd $a,b$
and directly when $ab$ is even. No prime dividing $N$ divides $ab$.
By Lemma~\ref{lem:lte} the multiplicative order of $a/b$ modulo $p$
is $83$ for a difference or $166$ for the sum, since $p\nmid d$.
In either case $166\mid p-1$.

We give an exact order test. Set
\[
 m=2^{23},\quad j_0=\lfloor m^2/3\rfloor=23\,456\,248\,059\,221,
 \quad E=166\operatorname{lcm}(1,\ldots,65536)^{56}.
\]
Here $m^2=3j_0+1$. In $(\mathbb Z/N\mathbb Z)^\times$ put
\[
 Y=2^E,\qquad q=Y^6,\qquad r=q^m,\qquad x=Yq^{-j_0}.
\]
Here $q$ denotes a residue class. Define
\[
 P(Z)=\prod_{j=0}^{m-1}(1-q^jZ).
\]
Write $k=(p-1)/166=uv$ with $u$ supported on the primes at most
$65536$ and $v$ coprime to those primes. For a prime $\ell\le65536$
let $f=\lfloor\log_\ell65536\rfloor$. Since $f\ge1$ and
$\ell^{f+1}>2^{16}$, we have $\ell^f>2^8$. Thus
$\ell^{56f}>2^{448}>N$ and $166u\mid E$. In particular $Y^v=1$
modulo $p$.

The products below test all exponents $6t+1$ with $-j_0\le t\le 2j_0$.
Indeed $t=mi+j-j_0$ with $0\le i,j<m$ runs through this interval.
As $v\equiv\pm1\bmod6$, if $v\le6j_0-1$ then either $v$ or $-v$
is such an exponent. If $k\le12j_0-4$ and $u\ge2$, the same
conclusion follows from $v\le6j_0-2$. Finally if $u=1$ then
$v=k\equiv1\bmod6$, since $k\equiv-1\bmod6$ would give $3\mid p$
while $p\equiv1\bmod166$. Thus $v$ itself is tested whenever
$u=1$ and $k\le12j_0-4$.
In all these cases some factor $1-q^jxr^i$ vanishes modulo $p$.
Since $B=166(12j_0-4)+1$, it suffices to verify
\[
 \gcd\left(N,\prod_{i=0}^{m-1}P(xr^i)\right)=1.
\]

We give the computation to specify its validity over a composite modulus.
The method uses the fast $q$-factorial evaluation of Bostan and
Yurkevich~\cite{BY83} and the chirp transform of Rabiner, Schafer and
Rader~\cite{RSR83} and Bluestein~\cite{Blu83}.
Put $D_j=\prod_{h=1}^{j}(1-q^h)$ and $Q_j=\prod_{h=j+1}^m(1-q^h)$.
The program first checks $\gcd(D_m,N)=1$. Thus each $D_j$ is a unit.
Writing $c_j=[Z^j]P(Z)$, the identity
$(1-Z)P(qZ)=(1-q^mZ)P(Z)$ gives
\[
 (1-q^j)c_j=-q^{j-1}(1-q^{m-j+1})c_{j-1}\qquad(1\le j\le m).
\]
Since $c_0=1$, induction gives $D_mc_j=(-1)^jq^{\binom j2}Q_jQ_{m-j}$.
Consider the polynomials
\[
 U(Z)=\sum_{j=0}^m D_mc_j x^jr^{-\binom j2}Z^{m-j},\qquad
 V(Z)=\sum_{t=0}^{2m-1}r^{\binom t2}Z^t .
\]
Using $\binom{i+j}2=\binom i2+\binom j2+ij$ yields
\[
 [Z^{m+i}](UV)=D_m r^{\binom i2}P(xr^i)\qquad(0\le i<m).
\]
The factors outside $P$ on the right are units. Lift the coefficients of
$U,V$ to $[0,N-1]$. The indices $m,\ldots,2m-1$ of their product
are unchanged by reduction modulo $Z^{2m}-1$, since the degree is
at most $3m-1$. Each lifted coefficient is below $(m+1)N^2$.
The program \texttt{check\_83\_plus.cpp} computes this cyclic
convolution modulo pairwise coprime auxiliary moduli less than
$2^{50}$ until their product exceeds $(m+1)N^2$. Reconstruction
by the Chinese remainder theorem therefore gives the exact
coefficients before reduction modulo $N$.

Here are details of the checks on this implementation. With $L=2m$
and auxiliary modulus $a_0$ the program verifies
$\omega^{L/2}=-1$, $\omega^L=1$ and the inverse of $L$ modulo
$a_0$. These conditions suffice even over a ring. For
$0<j<L$ the sum of the $L$ powers of $\omega^j$ cancels in
pairs separated by $L/2^{1+v_2(j)}$ within each block of twice
that length. Two successive transforms using the same root thus
reverse the indices and multiply by $L$. The primality screen used
to select candidate moduli is unnecessary for correctness.
The scalar transform uses unsigned $128$-bit products. In the
vectorized transform the entries are in $[0,2a_0)$, and for a
multiplier $w<a_0$ one precomputes $w'=\lfloor 2^{52}w/a_0\rfloor$.
For an entry $z$ the integer
$zw-a_0\lfloor zw'/2^{52}\rfloor$ lies in $[0,2a_0)$, since
$0\le zw/a_0-zw'/2^{52}<1$. Its low $52$ bits give the exact
residue representative. The butterfly sums and shifted differences
are below $4a_0<2^{52}$. As a separate check, the program also
computes the coefficients directly at $m=128$.

For each of the four $N$ the resulting product of the $m$ indicated
coefficients has gcd one with $N$. This proves~\eqref{eq:p83}
and the assertion about $v$. The smaller integer multiplication
implementation \texttt{check\_83.py} gives independently the
weaker bound $602\,579\,999\,999\,835$ by taking $m=1100000$,
$j_0=m^2/2$ and $E=166\cdot2^{64}3^{40}$ in a symmetric interval.
Here it suffices to strip the powers of $2,3$ from
$k\le3m^2-1$.

Finally $N<B^8$ in all four cases, proving the bound on $\Omega(N)$.
No $N$ is a square since $N\equiv3\pmod4$. For the other possible prime
exponents $\ell\le7$, the rows below give $N^{(l-1)/\ell}\bmod l$ for the
indicated auxiliary prime $l$, in the order fixed above.
\[
 \begin{array}{cc|rrrr}
 \ell&l&1&2&3&4\\ \hline
 3&7&2&2&4&4\\
 5&11&9&9&3&4\\
 7&71&37&37&32&32
 \end{array}
\]
Each entry differs from zero and one, excluding an $\ell$th power.
Thus the positive orders have greatest common divisor one. Listing
the partitions of an integer at most seven with all parts at least two
and greatest common divisor one gives the four displayed multisets.
\end{proof}

The strengthened bound eliminates both profiles $(3,5)$ and
$(2,3,3)$ allowed by the smaller computation. In particular a
powerful $N$ would have exactly one prime of odd order.
The remaining unconditional question has a one-variable formulation.
If $N$ is powerful, write $N=u^2v^3$ where $v$ is the squarefree product
of the primes of odd order. Then $u,v>1$ since $N$ is neither a cube nor
a square. Both exceed $B$, and $v$ must be prime by the list.
Moreover every odd prime $\ell\nmid N$ gives the restriction
$\left(\frac{v}{\ell}\right)=\left(\frac{N}{\ell}\right)$
by the Legendre symbol.
Also $v\equiv1\pmod{166}$ and $v\equiv N\pmod 8$, hence
\[
 B<v<(N/B^2)^{1/3},\qquad
 v\equiv
 \begin{cases}
 167\pmod{664}&\text{in the first example},\\
 499\pmod{664}&\text{in the other three}.
 \end{cases}
\]
Conversely any such prime $v$ for which $N/v^3$ is an integer square proves
powerfulness. The sieve does not exclude these possibilities by itself.

Under the Gaussian comparison, Remark~\ref{rem:lowrange} gives a prime
of order one in each original term. Since $d$ is powerful, the prime
divides $N$, so it satisfies~\eqref{eq:p83}. Writing $f$ for the
multiplicative order of $a/b$ modulo this prime, we have
$v_p(a^f-b^f)=1$ in either sign, by factoring the difference at $f=166$
in the sum case. Since $p\nmid (p-1)/f$, Lemma~\ref{lem:lte} gives
$v_p(a^{p-1}-b^{p-1})=1$.

\subsection{An enlarged search at five, six and seven}\label{sec:expand}

The finite step at seven is the point at which the tetrahedral height
estimate becomes a classification. The same sieve works at five, where
the available height bound is much larger. At six a Gaussian norm replaces
the linear factor.

\begin{proposition}\label{prop:expand}
For coprime integers $a>b\ge1$, neither sign gives a powerful
$a^n\pm b^n$ when $n=5$ and $a\le2^{21}$ or when $n=7$ and $a\le700\,000$.
For $n=6$ and $a\le2^{20}$ each sign has a simple prime divisor $p\ge5$.
These conclusions are unconditional.
\end{proposition}
\begin{proof}
\emph{Odd indices.}
Fix $n=5$ or $7$ and put $A=700\,000$, $v=a\pm b$ with the
same sign as the power and
\[
 F=\frac{a^n-(a-v)^n}{v},\qquad
 F_0=F/\gcd(n,v).
\]
We have $\gcd(a,v)=1$ and $F\equiv n a^{n-1}\pmod v$.
If $n\mid v$, lifting the exponent gives $v_n(F)=1$.
Otherwise $F\equiv1\pmod n$ by Fermat's theorem. Thus
$\gcd(F_0,nv)=1$. For a powerful value of $vF$, every prime
other than $n$ must occur in $v$ with order zero or at least two,
and $F_0$ must itself be powerful.
Consequently it suffices to take the distinct integers
\[
 v=d i^2j^3\le 2A,\qquad d\in\{1,n\},\quad i,j\ge1,
 \qquad v/2<a\le A,\quad a\ne v,\quad\gcd(a,v)=1 .
\]
Indeed removing one $n$ if its order is one leaves a powerful integer.
Conversely $b=|a-v|$ and the sign is determined by the side of $a$
on which $v$ lies.

Any prime $p\mid F_0$ is prime to $a(a-v)$ and
$(a-v)/a$ has multiplicative order $n$ modulo $p$.
In particular $p\equiv1\pmod{2n}$. Use all such primes through
$B=66\,000$ for $n=5$ and $B=15\,300\,000$ for $n=7$.
For each $p$, raise successive nonzero residues to $(p-1)/n$
until obtaining a nonidentity root. Its powers give all $n-1$
nontrivial roots. The lift of each root $z$ modulo $p^2$ is
$z^p$, since $(z^n)^p\equiv1\pmod{p^2}$ and the root is simple.
For $c=(1-z^p)^{-1}\bmod p^2$, test $a\equiv cv\pmod p$.
Such an entry has a prime of order one unless $a\equiv cv\pmod{p^2}$.
In the latter case record $p$ for removal. Distinct roots never
mark the same admissible entry at one prime.

For a surviving entry compute $F$ by Horner's rule applied to
$\sum_{j=0}^{n-1} a^{n-1-j}(a-v)^j$. Remove the indicated factor
of $n$ and divide out each recorded prime to exhaustion. The remaining
integer is at most $nA^{n-1}<B^5$, as follows directly in each row.
All partial sums are bounded in absolute value by $7A^6<2^{120}$.
The modular products of two residues modulo $p^2$ are below $B^4<2^{96}$.
Signed $128$-bit arithmetic therefore suffices. By Lemma~\ref{lem:batch}
it remains to exclude one, squares and cubes.
The program \texttt{linear.cpp} gives the following counts, before
and after the progression tests, with no powerful remainder.
\[
 \begin{array}{c|r|r|r}
 n&\#v&\text{admissible entries}&\text{final tests}\\ \hline
 5&3196&752\,101\,942&157\,526\,589\\
 7&3141&747\,131\,592&136\,692\,503
 \end{array}
\]
As a cross-check \texttt{gpu\_linear.py} takes $G=2^{18}$, $v\le2G$
and $1\le a\le G$ and tests the original powers directly modulo $p^2$
for the indicated primes $p\le251$. For these primes $v$ is powerful
where supported, so this is equivalent to testing $F_0$.
In increasing order of $v$ and then $a$, both implementations write
byte zero for an inadmissible entry, one for a survivor and two for an
elimination. The SHA-256 digests in \texttt{data/gpu\_linear.txt} agree.
Of $170\,618\,280$ and $169\,486\,117$ admissible entries,
$69\,690\,728$ and $90\,273\,477$ survive this initial test.
The CPU calculation alone suffices for the proof.

At five we repeat the same test with $A=G=2^{21}$ and
$B=170000$. Now $5A^4<B^5$. The Horner partial sums have absolute
value at most $5A^4<2^{87}$, and $B^4<2^{70}$, so the polynomial
and modular products fit in signed $128$-bit integers.
There are $5598$ rows and $3\,937\,396\,483$ admissible entries.
The two implementations \texttt{gpu\_fifth.py} and
\texttt{fifth\_large.cpp} agree on the digest of the full array
after sieving through $251$, with $1\,611\,430\,870$ survivors.
The latter continues through $B$ and performs $760\,671\,216$
residual tests. None yields a powerful value. The digest and
counts are in \texttt{gpu\_fifth.txt} and \texttt{fifth\_large.log}.

\emph{The difference at six.} This is the finite part of
Proposition~\ref{prop:sixth}.

\emph{The sum at exponent six.}
We show that for $A=2^{20}$ and $a\le A$ there is even a
prime $p\ge5$ dividing $a^6+b^6$ exactly once.
Write
\[
 a^6+b^6=(a^2+b^2)T,\qquad T=a^4-a^2b^2+b^4 .
\]
Put $h=2$ if both bases are odd, and $h=1$ otherwise.
Then $M=(a^2+b^2)/h$ and $T$ are prime to $6$, by reduction
modulo $4$ and $3$. They are coprime since
$T\equiv3b^4\bmod(a^2+b^2)$ and $\gcd(a,b)=1$.
A counterexample must make both $M$ and $T$ powerful.

Write $N$ for the norm in $\mathbb Z[i]$ and put
$\rho_1=1$, $\rho_2=1+i$. The Gaussian integer
$\xi=(a+ib)/\rho_h$ has norm $M$. It is coprime to
$\overline\xi$, since a common prime would divide $2a$ and $2b$,
whereas $M$ is odd. Every Gaussian prime dividing $\xi$ therefore
occurs to the same order in $M$, and this order is at least two
by powerfulness of $M$ over $\mathbb Z$.
Splitting each such order into an even part and either zero or three,
unique factorization gives
\[
 a+ib=\varepsilon\rho_h z^2w^3,\qquad
 N(z)^2N(w)^3\le 2A^2/h
\]
for a unit $\varepsilon$. Both $z$ and $w$ have odd norm and
coprime coordinates, since a common rational prime in either pair
of coordinates would divide $a$ and $b$.

The script \texttt{check\_six\_20.py} enumerates $w$ with
$N(w)^3\le2A^2/h$, then $z$ with
$N(z)\le\lfloor\sqrt{2A^2/(hN(w)^3)}\rfloor$. In each loop take
representatives $r+is$ with $r>0$, $s\ge0$, $\gcd(r,s)=1$ and
$r+s$ odd. Multiplying either representative by a unit preserves
the sorted absolute coordinates of $\rho_h z^2w^3$.
Retain those with $1\le b<a\le A$ and $\gcd(a,b)=1$.
The counts, including repetitions, are
\[
\begin{array}{c|rrrr}
 h&\text{choices for }w&\text{pairs }(w,z)&\text{retained}&\text{batches}\\ \hline
 1&4137&653\,901&501\,820&31\\
 2&3291&462\,355&354\,778&22
\end{array}
\]
For each retained record $1<T\le a^4\le A^4=(2^{16})^5$.
Applying Lemma~\ref{lem:batch} with the product of all primes
up to $2^{16}$ gives no powerful $T$ in either row.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tetrafinal}]\phantomsection\label{proof:tetrafinal}
Part \textup{(a)} follows from Proposition~\ref{prop:expand}
and Lemma~\ref{lem:eisenstein-six}. For part \textup{(b)} apply
Corollary~\ref{cor:tetra-all}, which combines the four rows of
Proposition~\ref{prop:tetra} with the corresponding finite exclusions.
\end{proof}

\subsection{An alternative through explicit radical inequalities}\label{sec:baker-ranks}

The finite data admit a second use. We record precisely which numerical
$abc$ assumption suffices, since the unspecified constant in ordinary
$abc$ would not justify any of the cutoffs below. For a primitive positive
sum $A_1+A_2=C$ put $R=\rad(A_1A_2C)$, $H=\log C$, $r=\log R$ and
$w=\omega(R)$, the number of prime factors of $R$. We use Baker's
explicit inequality in the form of
\cite[Conjecture~1.2]{LSexplicit}, restricted to $C>2$,
\begin{equation}\label{eq:baker-alt}
 C<\tfrac65 R\,r^w/w!.
\end{equation}
The restriction matters at $1+1=2$. This hypothesis is independent
of the spectral inputs in the sense that none of them is used below.

\begin{theorem}\label{thm:baker-ranks}
Assume~\eqref{eq:baker-alt} for primitive sums with $C>2$.
The conclusions of Theorems~\ref{thm:two}, \ref{thm:powers}\textup{(c)},
\ref{thm:fib} and~\ref{thm:more} hold. For all coprime $a>b\ge1$
and $n\ge18$ both $a^n\pm b^n$ have a prime divisor of order one.
In the four extended ranges without explicit witnesses one has
\[
\begin{aligned}
 \log\spart(F_{1543})&>105, & \log\spart(P_{709})&>89,\\
 \log\spart(P_{787})&>99, & \log\spart(3^{653}-2^{653})&>155 .
\end{aligned}
\]
\end{theorem}

\begin{proof}
\emph{Large heights.}
First $H\ge124$ implies $r>11H/18$. Otherwise write $y=11H/18$ and
$t_j$ for the logarithm of the product of the first $j$ primes. Then
$y\ge\max(124\cdot11/18,t_w)$ and
\[
 H<f_w(y),\qquad
 f_j(y)=\log(6/5)+y+j\log y-\log(j!).
\]
For $1\le j\le99$ the maximum of $f_j(y)-18y/11$ on this half-line
with $w=j$ is negative, as checked by \texttt{check\_baker.py} at
$\max(124\cdot11/18,t_j,11j/7)$ using interval arithmetic.
For $j\ge100$, $t_j/j\ge t_{100}/100>5$.
Using $j!\ge(j/e)^j$ and the decrease of $(1+\log x)/x$ for $x>1$
gives $f_j(y)\le\log(6/5)+1.53y<18y/11$. This proves the claim.

For $T=a^n\pm b^n$ take $C=\max(a^n,T)$. Since
$\rad(T)\le\sqrt{T\spart(T)}$, the preceding claim gives
\begin{equation}\label{eq:baker-high}
 \log\spart(T)>2H/9-2\log(ab)\qquad(H\ge124).
\end{equation}
This yields the fourth displayed bound. For $a=2$, $b=1$ it also
gives Theorem~\ref{thm:two}\textup{(b)}, whose right side is negative
when $H<124$. A powerful $T$ at $n\ge18$ requires $a^n<e^{124}$.
For $a\le12$ the original lists suffice, since $2^{180}>e^{124}$
and $3^{135}>e^{124}$, with the shorter exponents $n<18$ covered
directly. This gives the lists in Theorems~\ref{thm:two}
and~\ref{thm:powers}\textup{(c)}. For a powerful repunit in either
base $a$ or $-a$, the same bound on $a^n$ at $n\ge18$ follows from
$R\le a\sqrt{(a+1)C}\le a^2\sqrt C$, using the appropriate
denominator $a\pm1$. The lists in Proposition~\ref{prop:rep} and
its application therefore give Theorem~\ref{thm:more}\textup{(b),(c)}.

To complete the assertion for arbitrary bases, the unconditional test
in the proof of Corollary~\ref{cor:tetra-all} covers $a^n<2^{108}$.
In the interval $2^{108}\le a^n<10^{54}$ we have $n<180$ and
$a\le1000$. The same script checks all $1\,276\,876$ coprime signed
records with $n\ge18$. Write $d$ for the gcd of $T$ with the product
of primes up to $1000$. Only $43\,992$ records have $d^2\mid T$.
If $T$ were powerful then
\[
 w\le W=\omega(abd)+\left\lfloor\log(T/d^2)/\log(10^6)\right\rfloor,
 \qquad r\le y=\log(ab)+\tfrac12\log T,
\]
since each additional prime uses a square larger than $10^6$.
The program computes the floor by integer division and verifies
$y>W$ and $f_W(y)<H$ in every remaining case. This contradicts
\eqref{eq:baker-alt} because $y^j/j!$ is increasing up to $W$.

\emph{Ranks in the two quadratic recurrences.}
Let $(U,V)$ be $(F_n,L_n)$ or $(P_n,R_n)$, and put respectively
$P=1,2$, $D=P^2+4$, $\alpha=(P+\sqrt D)/2$, $h=n\log\alpha$.
Use $L_n^2-5F_n^2=4(-1)^n$ or $R_n^2-2P_n^2=(-1)^n$,
reordering the terms and dividing by the common gcd.
For either $W_0=U$ or $W_0=V$ the root formulas give
\[
 H\ge2h-2,\qquad
 r<1.5h+3+\tfrac12\log\spart(W_0).
\]
Indeed the larger quadratic term before removing the gcd is at
least $\alpha^{2n}$ for Fibonacci, and at least $\alpha^{2n}/4$
for Pell. The gcd is at most four and one respectively. For the
radical use $U\le\alpha^n$, $V\le2\alpha^n$ and the fixed primes
dividing $2D$, whose product is at most ten.

Take $Y=10^6$ and $z=\log Y$. The exponential series gives
$r^w/w!\le e^{r/z}z^w$. For a prime $p\le Y$ put
$c_p=2640-130\lfloor\log_2 p\rfloor$. Since
$(1+\log z)/z<0.263$, $\log z<2.64$ and
$(\log z)\log(2)/z>0.130$, we obtain
\[
 H<0.2+1.263r+10^{-3}B_n,\qquad
 B_n=\sum_{\substack{p\le Y\\p\mid 2D\ \text{or}\ 
 (p\nmid 2D,\ k_U(p)\mid 2n)}} c_p.
\]
Here $k_U(p)$ denotes the rank in the corresponding Lucas sequence.
In fact each prime of $R$ contributes $\log z$ to $w\log z$.
The portion exceeding $(\log p)\log(z)/z$ is nonpositive for $p>Y$
and at most $10^{-3}c_p$ otherwise. Every prime of $UV$ outside
$2D$ divides the Lucas term of index $2n$, which proves the stated
majorization. With $l=481,881$ respectively we have
$\log\alpha>l/1000$ and consequently
\[
 631500\log\spart(W_0)>105\cdot l\cdot n-5989000-1000B_n .
\]

Here is the finite computation in \texttt{check\_baker\_ranks.py}.
The total of $c_p$ over primes through $Y$ is $25\,420\,490$.
Even $29\,000\,000$ makes the right side positive for $n>600000$.
For each $p\nmid2D$ start with $p-(D/p)$, a multiple of $k_U(p)$
by the rank formula of Section~\ref{sec:rank-weights}. Divide out
prime factors successively while the sequence vanishes at the smaller
index modulo $p$. The resulting rank contributes to all multiples
of $k_U(p)/\gcd(2,k_U(p))$. The modular computation uses
$U_{2m}=U_m(2U_{m+1}-P U_m)$ and $U_{2m+1}=U_m^2+U_{m+1}^2$.
For the Fibonacci pair the right side is positive throughout
$1543\le n\le600000$. For the Pell pair at $368\le n\le600000$
only nineteen indices need a further check. For both terms at
each such index, trial division through $Y$ finds a prime of
order one. The respective $B_n$ at the three missing recurrence
indices are $5450,3070,3760$, giving the stated quantitative bounds.
Finally Lemmas~\ref{lem:fibfinite} and~\ref{lem:lucfinite} and the
finite lists for the Pell pair cover the shorter ranges. The Pell
terms are coprime by their quadratic identity, giving the product
assertion as well.
\end{proof}

\paragraph{A stronger test for the four cofactors.}
For a squarefree $R$ let $\Theta(R)$ count positive integers at most
$R$ supported on its prime divisors. Granville's conjecture, as
reported in \cite[Section~1]{GoldGran}, has the form
$C\ll R\Theta(R)$. The following test supplies an explicit threshold
for the implied constant. It also quantifies the consequence of a
repeated prime without assuming any conjecture.

\begin{proposition}\label{prop:baker-cofactors}
For the four cofactors $N$ in Section~\ref{sec:sieve83}, in the
order given there, consider the positive primitive sum formed from
$a^{83},b^{83},dN$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Under~\eqref{eq:baker-alt} one has $\spart(N)>10^{90}$.
Either $N$ is squarefree or $N=q^2 S$ for a prime $q\nmid S$ and
squarefree $S$ with at least $3,3,3,5$ prime factors, respectively.
\item Unconditionally, if $N$ is not squarefree then
$C/(R\Theta(R))$ exceeds, respectively,
\[
 31810,\qquad 1305249,\qquad 691720,\qquad 45446414 .
\]
Thus a Granville-type inequality $C\le30000 R\Theta(R)$ for
primitive sums would make all four $N$ squarefree.
The numerical constant is an extra assumption.
\end{enumerate}
\end{proposition}
\begin{proof}
Put $D_0=\rad(abd)$, $t=\omega(D_0)$,
$J=N/\rad(N)$ and $x=\log(D_0N/B)$, where $B$ is the bound
of Section~\ref{sec:sieve83}. If $J>1$ then $J>B$,
$\omega(N)\le6$ and $r=\log(D_0N/J)<x$.
For part (a), Baker's inequality gives
\[
 J<\frac{6D_0N}{5C}\frac{x^{t+6}}{(t+6)!}
 < Q,\qquad
 Q=10^{21},\ 4\cdot10^{19},\ 7\cdot10^{19},\ 8\cdot10^{17},
\]
respectively, since $x>10\ge t+6$. As $Q<B^2$, $J$ consists
of one prime $q$, of order two in $N$. Thus
$\spart(N)=N/q^2>N/Q^2>10^{90}$. For $m=3,3,3,5$ respectively,
$f_{t+m}(x)<H$ in the notation of the preceding proof.
Consequently $\omega(N)>m$ and $\omega(S)\ge m$.

For (b), separate a positive integer counted by $\Theta(R)$ into
its parts supported on $D_0$ and on $N$. If the exponents in the
latter part sum to $j$, that part is at least $B^j$ and has at
most $\binom{j+5}5$ choices. Since $x<8\log B$, we have
\[
 \Theta(R)\le U_*=
 \sum_{0\le j\le x/\log B}\binom{j+5}{5}
 \frac{(x-j\log B+\log D_0)^t}
 {t!\prod_{p\mid D_0}\log p}.
\]
Indeed the unit boxes based at the nonnegative exponent vectors
for the first part have disjoint interiors. Increasing all their
coordinates by at most one enlarges the logarithmic budget by
at most $\log D_0$. The containing simplex has the stated volume.
Finally $C/(R\Theta(R))>CB/(D_0NU_*)$. The interval checks for
this ratio and for part (a) are in \texttt{check\_baker.py}.
\end{proof}

\section{Consecutive products and the remaining exponent ranges}\label{sec:limits}

We return to the simple part of a product. The first step is to
bound the centre of a short block by exploiting the geometry of
the two poles. The next step uses the short blocks as disjoint
subsets of a longer one. Finally a single mark for the entire
interval gives more information on repeated prime powers.

\subsection{Three consecutive factors}\label{sec:tripleclosure}

The following result addresses the length-three case of Erd\H{o}s \href{https://www.erdosproblems.com/137}{Problem~137} and in particular the existence question in \href{https://www.erdosproblems.com/364}{Problem~364}. The finite verification is independent of previous searches for consecutive powerful integers. The following height estimate allows us to use exactly the positive contacts of Hypothesis~\ref{hyp:T}\textup{(ii)}.

\begin{lemma}[Heights near the two poles]\label{lem:rotate-value}
For a primitive triple on the degree-$24$ map with
$|\fv/\fw|\ge10^{32}$, the sum of the heights of its marks satisfies
\[
 \sum_j h(Z_j)<\log|\fv|+6\log6-4\log2+0.001<H+7.979.
\]
This estimate is independent of any spectral comparison.
\end{lemma}
\begin{proof}
For the given triple the degree-$24$ polynomial of the marks is
$F=\fw A+\fv D_*^{12}$, where $A=(1+i)RQ_*^3$.
Homogenize $F,A,D_*$ in $(W_1,W_2)$ to degrees $24,24,2$.
At either complex embedding take
\begin{gather*}
 \alpha=(1+i)(1+\sqrt3)/2,\qquad \beta=(1+i)(1-\sqrt3)/2,\\
 U=\frac{W_1-\alpha W_2}{\sqrt{1+|\alpha|^2}},\quad
 V=\frac{W_1-\beta W_2}{\sqrt{1+|\beta|^2}}.
\end{gather*}
The two poles are antipodal, since $\alpha\overline\beta=-1$.
Thus this change of coordinates is unitary, and
$(1+|\alpha|^2)(1+|\beta|^2)=6$ gives $D_*=\sqrt6\,UV$.
The sum of the absolute values of the coefficients of $A$ is
less than $3\cdot10^6$ by Proposition~\ref{prop:depth}. Hence
\[
 |A|\le 3\cdot10^6 (|U|^2+|V|^2)^{12}.
\]
At any root normalize $|U|^2+|V|^2=1$. We obtain
\[
 \frac{\min(|U|,|V|)}{\max(|U|,|V|)}
 \le 2|UV|\le\frac{2}{\sqrt6}
       \left(\frac{3\cdot10^6}{|\fv/\fw|}\right)^{1/12}<0.008 .
\]
Write $W_1-W_j W_2=c_j U+d_j V$ for the $24$ root factors.
Their coefficient ratios $\min(|c_j|,|d_j|)/\max(|c_j|,|d_j|)$
are the ratios just bounded, and $|c_j|^2+|d_j|^2=1+|W_j|^2$.
At $|U|=|V|=1$ we have $|F|\le |\fv|6^6+3\cdot10^6|\fw| 2^{12}$.
The circle mean of $\log|c_jU+d_j|$ on $|U|=1$ is
$\log\max(|c_j|,|d_j|)$ by the linear case of Jensen's formula.
The difference between $\tfrac12\log(|c_j|^2+|d_j|^2)$ and this
mean is at most $(0.008)^2/2$ by $\log(1+y)\le y$.
Applying these facts to $F=\fv\prod_j(c_j U+d_jV)$ at $V=1$ yields
\begin{align*}
 \frac12\sum_j\log(1+|W_j|^2)
 &\le \sum_j\log\max(|c_j|,|d_j|)+12(0.008)^2\\
 &\le 6\log6+\frac{3\cdot10^6 2^{12}}{|\fv/\fw| 6^6}+12(0.008)^2 .
\end{align*}
Here only the archimedean estimate has been rotated. The finite
Gauss norms are still computed in the original chart and save
$10\log2$. The archimedean row normalization adds $6\log2$.
The finite contribution from the leading coefficient is
$\log|\fv|$ by the product formula as in~\eqref{eq:sphere-est}, giving
\[
 \sum_j h(Z_j)<\log|\fv|+6\log6-4\log2+0.001 .
\]

The rounding follows from $12(0.008)^2+3\cdot10^6 2^{12}/(10^{32}6^6)<0.001$
and $6\log6-4\log2+0.001<7.979$, verified in
\texttt{check\_rotation.py}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:threeclosure}]\phantomsection\label{proof:threeclosure}
Suppose otherwise. From $\gcd(x,x^2-1)=1$ we see that both $x$ and $x^2-1$ are powerful. We allow the neighbours to have a common factor of two. Set
\[
 (\fu,\fv,\fw)=(1-x^2,x^2,1),\qquad X_0=1-x^2,\qquad H=2\log x.
\]
Use $\kappa=1.2534$ and exactly the contacts of
Proposition~\ref{prop:depth}. At $p\ge5$ there is no loss, since
$\fu$ is powerful, $\fv$ is fourth-full and $\fw=1$. Write
\[
 X=360\,000\,000\,000\,000\,000,\qquad
 X'=1\,600\,000\,000\,000\,000\,000 .
\]
We shall prove the implication
\begin{equation}\label{eq:threefinal}
 x>X\ \Longrightarrow\ x<X'\ \text{ and }\ v_2(x)=7.
\end{equation}
In proving this implication we have $H=2\log x>44$. The individual
height and stability arguments in Proposition~\ref{prop:gauss30}
therefore apply without change. Only the joint height estimate
and the numerical local losses require discussion.

Since $|\fv/\fw|=x^2>10^{32}$, Lemma~\ref{lem:rotate-value}
bounds the sum of the heights by $H+7.979$.

\emph{The prime three.}
If $3\mid x$ then $v_3(1-X_0)=2v_3(x)\ge4$, so the near-one
argument of Proposition~\ref{prop:gauss30} applies.
If $3\nmid x$ then $v_3(X_0)\ge2$ since $3\mid x^2-1$ and
$x^2-1$ is powerful. The case $v_3(\sqrt{X_0})\ge1$ in that
proof applies, with the ramified quadratic case handled as in
Proposition~\ref{prop:gauss-small}. In either case the argument
at three in the proof of Corollary~\ref{cor:gauss-plus} gives
zero loss for the six simple lifts. That local argument uses only
the involution on the quartic and the estimates of the first
coefficient. The additional dyadic contacts in that corollary
are not used here. The eighteen other marks have loss at most one
each. No positive order at three below four has to be restored.

\emph{The prime two.}
If $x$ is odd then $v_2(X_0)\ge3$. The calculation with $Y,J$
in Proposition~\ref{prop:gauss-small} only needs $v_2(X_0)\ge2$
and gives loss at most one at each mark, costing $12\log2$.
No order of $\fv$ is omitted. If $x$ is even, then
$m=v_2(1-X_0)=2v_2(x)$ is even and at least four. The two
branches of the quartic in Proposition~\ref{prop:gauss30}
give zero loss at zero weight for all these $m$. Hence the total
dyadic cost is bounded by $\kappa e_2(m)\log2$, where $e_2(m)=m$
for $m<16$ and $e_2(m)=7$ thereafter. The exceptional cost
$14\kappa\log 2$ can occur only for $v_2(x)=7$.

Summing, and using $\log|\fv|=H$ and
$K_*=-0.83+\tfrac23\log2$ as in Proposition~\ref{prop:gauss30},
we have $7.979+24K_*+9\log3<9.04$. Therefore
\[
 0.5068\log x<
 \begin{cases}
 9.04+12\kappa\log2<19.47<0.5068\log X & (v_2(x)\ne7),\\
 9.04+14\kappa\log2<21.21<0.5068\log X' & (v_2(x)=7).
 \end{cases}
\]
This proves~\eqref{eq:threefinal}. The remaining argument is
unconditional, including the extra interval for the single
exceptional order.

\emph{The finite verification.}
First suppose $x\le X$. There must be a consecutive powerful pair in the triple. For even $x$, the two neighbours are coprime and powerful. For odd $x$, exactly one neighbour is a multiple of four, and all of its odd prime divisors have order at least two, as they cannot divide the other neighbour. This neighbour and $x$ form the required pair. We enumerate all pairs $(n,n+1)$ with $1\le n\le X$. For each, we give odd primes of order one in $n-1$ and $n+2$ respectively. An odd prime in either exterior integer cannot divide either member of the pair. This rules out both possible triples.

Every powerful integer $T$ has a unique expression $T=a^2b^3$ with $a,b\ge1$ and $b$ squarefree. Indeed $b$ is the product of primes of odd order in $T$, all of which occur to order at least three. Conversely every such expression is powerful. The program \texttt{check\_triples.cpp} sieves the squarefree $b$ with $b^3\le X+1$ by removing multiples of squares. It enumerates the resulting sequences in $40$ intervals
\[
 [l,r]=[(jR)^2+1,((j+1)R)^2],\qquad R=15\,000\,000,\quad 0\le j<40 .
\]
For each $b$ maintain the least $a$ with $a^2b^3\ge l$, initially one. Visit every $T=a^2b^3$ in $[l,r+1]$, retaining the first $a$ with $a^2b^3\ge r+1$ for the next interval. This repeats exactly the boundary value when present. The next product after any visited term is at most $4(X+1)$, within unsigned $64$-bit range.

For $T\le r$ record the integer $2T$ if $T+1$ passes the following necessary test for powerfulness. For $T>l$ likewise record $2(T-1)+1$ if $T-1$ passes. The test rejects precisely when some prime $p\le47$ divides the tested number exactly once. For $2$ the test is computed directly, and for $3,5,7$ one can tabulate it modulo $9\cdot25\cdot49$. After sorting, an adjacent occurrence of $2n,2n+1$ certifies that $n,n+1$ were both enumerated. Conversely both records occur for every powerful pair in this interval, since neither test can reject. The boundary rule puts both records in the same interval.

The enumeration gives $1\,302\,894\,048$ distinct powerful integers through $X+1$ and $746\,028\,705$ records, yielding exactly $30$ pairs. For each exterior integer remove all powers of two, then try successive odd divisors from three upwards, dividing each out completely and stopping at the first of order one. A divisor found this way is prime since all smaller prime factors have already been removed. A residual integer greater than one when the trial divisor exceeds its square root is prime as well. For both exterior integers of each pair this procedure finds a prime of order one. The file \texttt{triples.log} lists $(n,p,q)$ for all pairs. The auxiliary check \texttt{check\_triple\_data.py} verifies the witnesses and the total number of powerful integers independently.

Finally let $X<x\le X'$ with $v_2(x)=7$. The two neighbours
are coprime odd integers, so both must be powerful. The congruence
$x\equiv128\bmod256$ forces $x-1\equiv127$ and
$x+1\equiv129\bmod256$. For each target $j=127,129$ tabulate all
odd residue pairs $(a,b)$ modulo $256$ satisfying
$a^2b^3\equiv j\bmod256$. For every odd squarefree $b$ with
$b^3\le X'+1$, run through the corresponding progressions of
positive $a$ with $a^2\le\lfloor(X'+1)/b^3\rfloor$.
The squarefree sieve can stop below $1200000$ since its cube
exceeds $X'+1$. Form the centre $a^2b^3+1$ for the first
target and $a^2b^3-1$ for the second, and keep it only in
$(X,X']$. The product is formed only after the square bound is
checked, and $(\sqrt{X'+1}+256)^2<2^{64}$. These lists have
$1\,265\,574$ and $10\,919\,506$ entries, respectively. Sorting
and intersecting gives the empty set, as reproduced by
\texttt{check\_v7.cpp}. This excludes the final interval.

\end{proof}

\subsection{Longer products of consecutive integers}\label{sec:four}
Call a positive integer \emph{powerful away from two and three} if every
prime $p\ge5$ dividing it has order at least two. The orders at two and
three are unrestricted. This distinction matters for a product, where a
prime of order one in one factor may also divide another factor.

\begin{lemma}\label{lem:centre-three}
Assume Hypothesis~\ref{hyp:T}\textup{(ii)}. If $x\ge2$ and $x-1,x,x+1$
are powerful away from two and three, then
\[
 x<\begin{cases}
 4\cdot10^{20}&v_2(x)\in\{0,2,3,4\}\text{ or }v_2(x)\ge8,\\
 1.2\cdot10^{22}&v_2(x)\in\{1,5\},\\
 6.7\cdot10^{23}&v_2(x)\in\{6,7\}.
 \end{cases}
\]
\end{lemma}
\begin{proof}
We may assume $x\ge10^{16}$. Use $(1-x^2,x^2,1)$,
$X_0=1-x^2$, $H=2\log x$, $\kappa=1.2534$ and
$K_*=-0.83+\tfrac23\log2$ as in the proof of
Theorem~\ref{thm:threeclosure}. Again there is no cost at $p\ge5$,
and Lemma~\ref{lem:rotate-value} gives the height sum bound $H+7.979$.
For odd $x$ the dyadic cost is at most $12\log2$ as before.
For $4\mid x$ it is at most $\kappa e_2(2v_2(x))\log2$, which
can reach $14\kappa\log2$. If $v_2(x)=1$, we have $m=v_2(1-X_0)=2$.
The scaled equation for $\widetilde P$ in Proposition~\ref{prop:gauss30}
allows loss one at each mark in this case, and omitting order two
costs a further $2\kappa\log2$.

At three the preceding proof applies if $9\mid x$ or $9\mid x^2-1$.
Consider the other cases, writing $v=v_3$, $\lambda^2=X_0$ and
$\delta=\sqrt3$ in the notation of Proposition~\ref{prop:gauss30}.
Adjoining $\lambda$ and $\delta$ costs ramification index at most two,
since a square root of a unit is unramified. The simple quartic root
for each sign of $\lambda$ gives three lifts over this tame field up to
unramified extension. Indeed the derivative is a unit, the value at
$b_*$ has valuation at least $3/2$, and the substitution
$t=1+\delta w_0$ gives the same separable reduction as there. Thus
$d_3\le1/2$ at these six marks, with $d_3=0$ if $\lambda$ is
unramified, by the involution of Corollary~\ref{cor:gauss-plus}.

If $v(X_0)=1$, then $v(\lambda)=1/2$. On the eighteen remaining
marks write $s=-1+\delta u$. As in the proof of
Proposition~\ref{prop:gauss30}, $u$ is integral since otherwise
the cubic term in the expansion at $-1$ would be uniquely smallest.
The scaled equation $L(u)=0$ there reduces to $u^3=0$, giving
\[
 v(L'(u))=v\!\left(\frac{2k_*(s)^2}{3s}\right)=1,
 \qquad k_*(s)=3(1-2\delta u+2u^2).
\]
By~\cite[(B.5)]{PM-VI} the first coefficients of $\delta,\lambda$
have valuation at least $-1/2$. Since the coefficients of $L$ are
integral polynomials in these elements, differentiation up to integral
errors gives $v(\partial u)\ge-3/2$, hence $v(\partial s)\ge-1$.
Using $t^3=s/b_*$ with $v(\partial b_*)\ge0$ gives
$v(\partial t)\ge-2$. Here $t$ reduces to $-1$, so
$z=i/2+\delta(1+t)/(2(1-t))$ gives $d_3\le3/2$.
The total coefficient of $\log3$ is at most
$(6/2+18\cdot3/2)/2=15$.

If $v(x)=1$, let $\lambda_0=\pm1$ be the sign with
$v(\lambda-\lambda_0)=2$. The six simple lifts cost zero.
For each other root the factorization about $a_0$ in
Proposition~\ref{prop:gauss30} gives $v(s-a_0)=(2+3/2)/3=7/6$.
Here $a_0$ is the triple root at $\lambda_0$ reducing to $-1$,
and the corresponding simple root reduces to $1$.
The field generated by $s$ over the tame coefficient field has
degree at most three since the simple root lies in the coefficient
field. Hence $v_3(e)\le1$ for the absolute ramification index in
the field of $s-a_0$. By~\cite[(B.5)]{PM-VI},
\[
 v(\partial(s-a_0))\ge7/6-2=-5/6,\qquad
 v(\partial a_0)\ge-1/2.
\]
Thus $v(\partial s)\ge-5/6$. As before $v(\partial t)\ge-11/6$
and $d_3\le4/3$. Allow also for the omitted order $v(x^2)=2$.
The coefficient of $\log3$ is at most $18(4/3)/2+2\kappa<15$.

In all cases we obtain
\[
 0.5068\log x<7.979+24K_*+15\log3+C_2\log2.
\]
The three rows of the lemma allow $C_2=12,12+2\kappa,14\kappa$,
respectively. The right sides are less than $23.947,25.684,27.792$.
The comparisons with the stated endpoints are checked by rational
intervals in \texttt{check\_patterns.py}.
\end{proof}

\begin{proposition}\label{prop:four}
Among blocks of four consecutive positive integers powerful away
from two and three, the only one with smaller odd entry at most
$(20\,000\,000\,001)^2$ is $1,2,3,4$.
Under Hypothesis~\ref{hyp:T}\textup{(ii)} the same holds without
restriction on the size.
\end{proposition}

\begin{proof}
Let $t,t+2$ be the odd entries, so that the block starts at $t$
or $t-1$. Write $R=20\,000\,000\,001$. Every odd integer powerful
away from two and three has the unique form
\[
 T=g d^3 j^2,\qquad g\in\{1,3\},\quad
 d\text{ squarefree},\quad \gcd(d,6)=1,\quad j\text{ odd}.
\]
Indeed $g$ records the parity of the order at three, and $d$ records
the primes at least five with odd order. Here $d,j$ are positive.
The program \texttt{check\_four.cpp} splits the range of $t$ into
$128$ intervals
\[
 [l,r]=[\lfloor Ri/128\rfloor^2+1,\lfloor R(i+1)/128\rfloor^2],
 \quad 0\le i<128.
\]
For each interval enumerate $T\in[l,r+2]$ by marking multiples of
squares below $7\,400\,000$ for the $d$ sieve, since the cube of
that bound exceeds $R^2+2$. For $h=g d^3$ take all odd $j$ with
$(l-1)/h<j^2\le(r+2)/h$. Integer square roots are corrected in
both directions by comparing exact squares.

For each $T$, retain shifts $0\le i'\le3$ for which no prime
$5\le p\le97$ has order exactly one in any of the four integers
starting at $T-i'$. This test is periodic modulo $p^2$. For
$5,7,11$ it is tabulated modulo $25\cdot49\cdot121$ using
successive differences $4h(j+1)$ and $8h$ for the values $hj^2$ at
odd $j$. For larger primes at most one multiple occurs within
$[T-3,T+3]$, namely $T+3-u$ if $u=(T+3)\bmod p\le6$.
It excludes all shifts $i'$ with $i'\le u\le i'+3$ unless
$p^2\mid T+3-u$. A block of the required type always passes.

For $T\le r$ with a retained shift $0$ or $1$ record $2(T-l)$.
For $T\ge l+2$ with a retained shift $2$ or $3$ record
$2(T-2-l)+1$. Each possible $t$ must give both records
$2(t-l),2(t-l)+1$. Sorting by the quotient on division by two
detects all matches, even at interval boundaries. The $256$ sorting
buckets are assigned by $\lfloor t/2\rfloor\bmod256$, unchanged
by first taking $t$ modulo $2^{64}$. We have $2(r-l+1)<2^{64}$.
The values $T$ and the products defining the endpoints are formed in
unsigned $128$-bit arithmetic.

Counting repetitions at boundaries there are
$21\,235\,028\,569$ odd entries tested, $3\,713\,227\,109$ records
and one match, at $t=1$. The only positive start is $1$.
These counts are recorded in \texttt{four.log}. Finally any four
consecutive entries contain a triple with odd centre $t$ or $t+2$.
By Lemma~\ref{lem:centre-three} this centre is below $4\cdot10^{20}$
under the stated assumption, completing the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:longer}]\phantomsection\label{proof:longer}
Suppose $P_k(s)$ is powerful, with $4\le k\le12$. Write
$u=s+1$ for the first integer and number the positions
$0,\ldots,k-1$. For each prime $5\le p<k$ let
$r_p=(-u)\bmod p$. Mark all positions congruent to $r_p$ modulo
$p$ if there are at least two such positions. Every unmarked
entry must be powerful away from two and three. In fact a simple
prime $p\ge5$ in such an entry would be simple in the whole
product. Four consecutive unmarked positions would give the block
$1,2,3,4$ by Proposition~\ref{prop:four}, forcing $s=0$.
But $k!$ has a simple prime by taking one in $(k/2,k]$.

\emph{The patterns without four unmarked positions in a row.}
The remaining possibilities are given by the following small
enumeration, with residues chosen independently.
\[
\begin{array}{c|rrrrrrrrr}
 k&4&5&6&7&8&9&10&11&12\\ \hline
 \text{residue tuples}&1&1&5&5&35&35&35&35&385\\
 \text{remaining tuples}&0&0&0&0&0&2&6&8&110
\end{array}
\]
Thus it remains to treat $9\le k\le12$. For every remaining
tuple there is a position $j$ and a sign $\sigma=\pm1$ such that
$x=u+j$ has the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The positions $j-1,j,j+1,j+4\sigma$ are unmarked.
\item $x\equiv23\sigma\pmod{35}$.
\item Writing $L=x-3+\sigma$, the seven integers starting at
$L$ belong to the block. The six starting at
$L+[\sigma=1]$ avoid both endpoints if $k=12$ and $r_{11}=0$.
\end{enumerate}
Here is the full enumeration rule implemented by
\texttt{check\_patterns.py}. For each $r_p=0,\ldots,p-1$, remove
$r_p,r_p+p,\ldots$ below $k$ from the initial set of all positions
if $r_p+p<k$. Skip the tuple if four consecutive positions remain.
For each $1\le j\le k-2$ and each sign test membership of all four
positions in (i), then $j-r_p\equiv23\sigma\pmod p$ for $p=5,7$.
Finally test $0\le j-3+\sigma\le k-7$ and, in the indicated
endpoint case, $1\le j-3+\sigma+[\sigma=1]\le5$.
All remaining tuples pass for at least one pair.
The point of (iii) is that no prime $p\ge13$ can divide two
entries, and $11$ can do so only at the two excluded endpoints.

\emph{Verification for the remaining tuples.}
By (i), Lemma~\ref{lem:centre-three} applies to $x$. We enumerate
candidates by their two odd entries in (i). For even $x$ these
are $x-1,x+1$, and for odd $x$ they are $x,x+4\sigma$.
Use $H_1=110\,000\,000\,000$ and $H_2=820\,000\,000\,000$.
The program \texttt{check\_twelve.cpp} uses $16$ intervals in
$(1,H_1^2]$ and four in $(H_1^2,H_2^2]$, with endpoints obtained
by squaring equal subdivisions of $[0,H_1]$ and $[H_1,H_2]$.
Each interval is open on the left and closed on the right.

For the integer range $[l,r]$ in an interval and each
$c\in\{-1,1,0,4\sigma\}$ enumerate
\[
 T=x+c=h a^2,\quad h=g d^3,\qquad
 \max(1,l-4)\le T\le r+4
\]
as in Proposition~\ref{prop:four}, with $a$ odd and with
$d<88\,000\,000$ since the cube of this bound exceeds $H_2^2+4$.
Below or at $H_1^2$, loop over the odd classes of $a$ modulo $70$
with $ha^2-c\equiv23\sigma\pmod{35}$.
For $x>4\cdot10^{20}$ require also $x\equiv2\pmod4$ or $32\mid x$.
Above $H_1^2$ only $64\mid x$ is possible by the same lemma, so
use only $c=\pm1$ and take all odd classes modulo $2240$ satisfying
the condition modulo $35$ and $ha^2-c\equiv0\pmod{64}$.
In both loops retain $l\le x\le r$ and $L\ge1$.

For each prime $13\le p\le109$ test that none of the seven integers
in (iii) has order one at $p$, and apply the analogous test at $11$
to the six specified integers. Explicitly, for an interval of length
$b<p$ starting at $a_0$, put $z=a_0\bmod p^2$. The test passes
precisely when $z=0$, $z>p^2-b$ or $(z-1)\bmod p<p-b$.
The first two alternatives include a multiple of $p^2$ and the last
contains no multiple of $p$. The code computes residues in both
sieves by splitting the argument into its low two $32$-bit words
and the remaining higher bits, reducing the powers of $2$ before
multiplication. Since all arguments are below $2^{80}$ and the
moduli here are at most $109^2$, the residue sums fit in $64$ bits.
The separate script \texttt{check\_patterns.py} compares the local
tests with direct divisibility for every residue.

Record $2x$ for $c=-1,0$ and $2x+1$ for $c=1,4\sigma$. The residue
of $x$ uniquely determines $\sigma$ by (ii), so a solution requires
both records for the same $x$. Sorting within each residue of $x$
modulo $256$ gives no match. There are $12\,878\,351\,933$ entries
after the interval and congruence restrictions and $103\,108\,135$
records after the prime tests, as logged in \texttt{twelve.log}.
This proves the theorem.

The same argument uses no comparison when $s+k\le4\cdot10^{20}$,
since all the centres are already in the initial range and no
valuation restriction is then imposed.
\end{proof}

\subsection{Simple primes in long blocks}\label{sec:weighted}

For the minimum number of simple primes, Venkat~\cite[Theorem~1.1]{Venkat}
uses rational $abc$ to handle blocks far from the origin. We use a lower
bound for the product of the simple primes in just three consecutive
integers. The passage to arbitrary weights will use a comparison of
sets of primes, so that the cutoff for the length is independent of
the weights.

\begin{proof}[Proof of Theorem~\ref{thm:weighted}]\phantomsection\label{proof:weighted}
Put $N=s+k$ and let
\[
 B_k(s)=\sum_{\substack{p>k\\v_p(P_k(s))=1}}\log p,\qquad
 C_k(s)=\#\{p>k:v_p(P_k(s))=1\}.
\]
Thus $B_k(s)\le C_k(s)\log N$. We first prove lower bounds for
these quantities in three ranges.

\emph{Large endpoints.}
For every integer $x\ge2$ we have
\begin{equation}\label{eq:weightedtriple}
 \log\spart((x-1)x(x+1))>a_0\log x-b_0.
\end{equation}
Either of the following pairs of constants suffices, under the
indicated assumption:
\[
 (a_0,b_0)=
 \begin{cases}
 (0.5068/6,72.10/6)&
       \text{by Proposition~\ref{prop:blockproduct} under
       Hypothesis~\ref{hyp:T}\textup{(ii)}},\\
 (5/3-\sqrt{5/2},\log 2345)&
       \text{by~\cite[Theorem~1.2\textup{(ii)}]{EMW}}.
 \end{cases}
\]
In the second line use the bound for $\spart(x)\spart(x^2-1)$,
which equals $\spart((x-1)x(x+1))$ since $\gcd(x,x^2-1)=1$.
In particular $a_0>0.084$ in either case.

Ordinary rational $abc$ also suffices for~\eqref{eq:weightedtriple}.
Indeed $(x^2-1)+1=x^2$ gives
$\rad(x^3-x)\gg x^{7/4}$ by taking exponent $8/7$ in the
upper bound for $x^2$. Since $\rad(T)^2\le T\spart(T)$ for positive
$T$, we get $\spart(x^3-x)\gg x^{1/2}$ and may take $a_0=1/2$
with a suitable absolute $b_0$.

Split the first $3r$ entries into $r=\lfloor k/3\rfloor$ consecutive
triples. Their centres are $s+2+3j$ for $0\le j<r$.
A prime $p>k$ divides at most one entry of the block. Each such
prime counted in a triple therefore contributes once to $B_k(s)$.
A prime $p\le k$ can occur in at most $\lceil k/p\rceil$ triples
since there are at most this many multiples in the whole block.
Legendre's formula gives
\[
 \sum_{p\le k}\lceil k/p\rceil\log p
 \le \log(k!)+\theta(k)\le 2\log(k!).
\]
Summing~\eqref{eq:weightedtriple} and discarding these smaller primes gives
\begin{equation}\label{eq:weightedtile}
 B_k(s)>r\big(a_0\log(s+2)-b_0\big)-\log(k!)-\theta(k).
\end{equation}
For $N\ge k^{100}$ we have $s+2\ge N/2$. Since
$\log(k!)\le k\log k$ and $\theta(k)=O(k)$, we obtain uniformly
\[
 \frac{B_k(s)}{k\log N}
 \ge \frac{a_0}{3}-\frac1{100}-o(1)>\frac1{100}
\]
for all sufficiently large $k$. The error comes from $r=k/3+O(1)$,
the fixed constants and $1/\log N\le1/(100\log k)$.

\emph{Polynomially bounded endpoints.}
Fix $\delta>0$. On
$k^{1+\min(\delta,1)}\le N\le k^{100}$ the second assertion of
Venkat~\cite[Theorem~3.1]{Venkat}, with length $k$, offset $s$
and upper exponent $100$, gives $C_k(s)\gg_\delta k$.
Together with the preceding estimate this proves
\[
 C_k(s)\gg_\delta k\qquad(N\ge k^{1+\delta}).
\]
In particular $B_k(s)\gg k\log k$ on $k^2\le N\le k^{100}$.
Since $\log N\le100\log k$ there, the two ranges give
$B_k(s)\gg k\log N$ throughout $N\ge k^2$.

We give the argument for this polynomial range to make explicit the
distribution estimate needed from the literature. Write
$\delta'=\min(\delta,1)$. For $k^{1+\delta'}\le N\le k^2$, every
prime $p>k$ dividing $\binom Nk$ occurs exactly once in $P_k(s)$.
As in the elementary estimate below, $\log\binom Nk\ge k\log(N/k)$
and each prime contributes at most $\log N$. Thus there are at
least $\delta' k/(1+\delta')-\pi(k)$ such primes.
For $k^2<N\le k^3$ put $Z=k(\log k)^{1/3}$. Discard $p\le Z$.
If $p>Z$ and $p^2$ divides a term, then $bp^2\in(N-k,N]$ for
some $b\le N/Z^2=o(k)$. For each $b$ two distinct squares times $b$
with roots above $Z$ differ by more than $k$. The number discarded
is therefore at most $\pi(Z)+N/Z^2=o(k)$, leaving at least
$k\log(N/k)/\log N-o(k)\ge k/2-o(k)$ simple primes.

For $k^3<N\le k^{100}$ use the estimate of Sander in
\cite[Lemma~2]{Granville}, as in \cite[Theorem~3.1]{Venkat}.
For $j=1,2$, $Y\le N^{1/j}$ and $0\le\sigma_i\le1$,
the number of primes $p\le Y$ with $\{N/p^i\}<\sigma_i$
for $1\le i\le j$ is
\[
 \pi(Y)\prod_{i=1}^j\sigma_i+
 O\left(\left(Y^{1-c(\log Y/\log N)^2}
 +Y^{1+j/2+1/10}N^{-1/2}\right)(\log N)^{4j}\right)
\]
for an absolute $0<c\le1$. Here the braces denote fractional parts.
Take $d=c/40000$ and the disjoint intervals $(P,2P]$ with
$P=2^ik$, $i\ge0$, $2P\le k^{1+d}$. Require
$\{N/p\}<k/(2P)$ and $\{N/p^2\}\ge k/P^2$.
Then $N\bmod p<k$ and $N\bmod p^2\ge k$, which is sufficient.
Subtracting the two-coordinate count from the one-coordinate
count and differencing at $P,2P$ gives the main term
\[
 (\pi(2P)-\pi(P))\frac{k}{2P}(1-k/P^2)\gg k/\log k .
\]
Both endpoints $Y$ satisfy $k\le Y\le\sqrt N$. The two powers
in the error are at most $k^{(1+d)(1-4d)}$ and
$k^{(1+d)21/10-3/2}$, so even after the logarithmic factors the
error is $o(k/\log k)$. Summing over $\gg\log k$ intervals proves
the required assertion.

\emph{Smaller endpoints.}
For $e^6k\le N\le k^2$ use $P_k(s)=k!\binom Nk$.
All primes $p>k$ dividing $\binom Nk$ occur exactly once in the block
because $p^2>N$. For each $p\le k$, every summand in the difference
of the three Legendre sums for $v_p\binom Nk$ is zero or one and
vanishes for $p^j>N$. Thus $v_p\binom Nk\log p\le\log N$.
Since $(N-i)/(k-i)\ge N/k$ for $0\le i<k$, we get
\[
 B_k(s)\ge k\log(N/k)-\pi(k)\log N
          \ge \tfrac12 k\log(N/k).
\]
Here the prime number theorem gives $\pi(k)\log N\le3k$ for large $k$.
This bound yields $C_k(s)\ge 3k/(2\log k)$. Finally, for
$2k\le N\le e^6k$ every prime in $(N-k,N]$ exceeds $k$ and
occurs exactly once. Their number is $(1+o(1))k/\log k$ uniformly
by the prime number theorem, since both endpoints lie in $[k,e^6k]$.

\emph{Comparison with the initial block.}
For any $s\ge0$ every prime at most $k/2$ divides at least two
entries. At $s=0$ the simple primes are precisely those in $(k/2,k]$.
Thus if $S_k(s)>S_k(0)$, every lost prime can be paired with a new
one exceeding $k$, with at least one new prime left over.
Positivity and monotonicity give $A_{k,w}(s)>A_{k,w}(0)$ simultaneously
for every admissible $w$. The estimates for $C_k(s)$ give the strict
count inequality for $N\ge2k$, since $S_k(0)\sim k/(2\log k)$.
For $3k/2\le N\le2k$ every prime in $(N/2,N]$ belongs to the block
and occurs once. Their number is $(1+o(1))N/(2\log N)$ uniformly,
again more than $S_k(0)$ for large $k$.

If $0\le s\le k/2$, then every prime $p>k/2$ is larger than $s$,
so its order in the block equals its order in $N!$. This gives the
weighted version of~\cite[Lemma~2.1]{Venkat},
\begin{equation}\label{eq:weightedequal}
 A_{k,w}(s)=D_w(N) \qquad(0\le s\le k/2).
\end{equation}
For the comparison on the right, $D_1(t)=\pi(t)-\pi(t/2)$ satisfies
$D_1(t)>D_1(k)$ for every integer $t\ge3k/2$ and all large $k$.
Indeed $D_1(t)\sim t/(2\log t)$, uniformly for $t\ge3k/2$
as $k\to\infty$, and $t/\log t$ is increasing there.
The same pairing gives $D_w(t)>D_w(k)$ as the new primes exceed $k$.
Both sets of minimizing indices are therefore contained in the
range of~\eqref{eq:weightedequal}, proving the asserted correspondence.

\emph{A shorter common interval.}
It suffices to take $0<\varepsilon<1/10$. Suppose
$k^{17/30+\varepsilon}\le s\le k/2$. Uniformly for these $s$,
\[
 \pi(k+s)-\pi(k)=(1+o(1))\frac{s}{\log k},\qquad
 \pi((k+s)/2)-\pi(k/2)=(1+o(1))\frac{s}{2\log k}.
\]
To check the range of Guth and Maynard~\cite[Corollary~1.3]{GuthMaynard},
divide each interval into $m=\lceil s/k^{9/10}\rceil$ equal pieces.
Each left endpoint $u$ lies in $[k/2,3k/2]$, and each length $y$
is between $\min(s,k^{9/10})/4$ and $k^{9/10}$.
For large $k$ this gives $u^{17/30+\varepsilon/2}\le y\le u^{0.99}$.
The relative error tends uniformly to zero and $\log u=\log k+O(1)$,
so summation gives the two estimates.
Their difference is positive. Hence $D_1(k+s)>D_1(k)$ and the
pairing above again applies. This proves the common bound for all
minimizers, including when the weights vary with $k$.

\emph{The minima and the uniform estimate.}
By the definition of the $j$th Ramanujan prime, it is at most $k$
exactly when $D_1(t)\ge j$ for all $t\ge k$. Real arguments give the
same test since $D_1$ is constant on each $[m,m+1)$ for integral $m$.
Thus the minimum count equals $\pi_R(k)$, as in
\cite[Theorem~1.1]{Venkat} under rational $abc$. At every minimizing
endpoint $t=k+o(k)$ the prime number theorem gives
$D_1(t)\sim k/(2\log k)$ and $D_{\log}(t)=\theta(t)-\theta(t/2)\sim k/2$.
In particular $W_k(s)\gg k$ for all $s$, which suffices for
$k\le N\le e^6k$. For larger $N$ the estimates for $B_k(s)$
give $W_k(s)\gg k\log(eN/k)$. Conversely
$\spart(P_k(s))$ divides $\binom Nk\prod_{p\le k}p$. Hence
\[
 W_k(s)\le \log\binom Nk+\theta(k)\le k\log(eN/k)+O(k),
\]
where we used $k!\ge(k/e)^k$. This proves Theorem~\ref{thm:weighted}.
\end{proof}

\begin{corollary}\label{cor:fixedpower}
Under any input of Theorem~\ref{thm:weighted}, put
$Q_2(T)=T/\spart(T)$ for $T\ge1$. For each fixed $k\ge3$, let
$r=\lfloor k/3\rfloor$ and take $a_0,b_0$ from the proof above. Then
\[
 Q_2(P_k(s))<
 k!\exp(\theta(k)+rb_0)\,(s+k)^k(s+2)^{-ra_0}.
\]
In particular $Q_2(P_k(s))/(s+1)^k\to0$ as $s\to\infty$.
Also there are only finitely many pairs $(k,s)$ with $k\ge3$,
$s\ge0$ and $P_k(s)$ powerful.
\end{corollary}
\begin{proof}
Use $\log\spart(P_k(s))\ge B_k(s)$ in~\eqref{eq:weightedtile}
and $P_k(s)\le(s+k)^k$. The limit resolves part (iii)
of~\cite{Bloom935} under the indicated input, with $n=s+1$ and
$\ell=k-1$. In particular only finitely many offsets can give a
powerful product at each fixed length. The minimum number of simple
primes tends to infinity by Theorem~\ref{thm:weighted}, so only
finitely many lengths need be considered.
\end{proof}

\subsection{The powerful part of a binomial coefficient}\label{sec:sharpbinom}

The maximal prime powers in a block can also be treated directly.
We adapt the assignment of primes to positions and the single rational
mark in An~\cite[Section~4]{An137}. We change the metric and frequency
interval, and estimate the contribution of repeated prime powers
without assuming powerfulness of the block.

\begin{proposition}\label{prop:sharpbinom}
Assume the absolute spectral comparison and isolated-layer estimate
of~\cite[Theorem~2.1 and Lemma~2.4]{OAI-spec} over $\mathbb Q$
for the data below. Let $N\ge k\ge3$, $m=k-1$, and put
\[
 e_p=\max_{0\le i\le m}v_p(N-i),\qquad
 A_*=\sum_{e_p\ge2}e_p\log p,\qquad
 Q_2(t)=t/\spart(t)\quad(t\ge1).
\]
Then
\begin{align}
 \log Q_2\left(\binom Nk\right)
 &\le A_*<\tfrac{16}{3}\sqrt{k-1}\,\log(8N),\label{eq:sharpbinom}\\
 -A_*-\theta(k)&\le
 \log\spart(P_k(N-k))-\log\binom Nk\le\theta(k).
 \label{eq:sharpblock}
\end{align}
In particular if $k\to\infty$ and $N/k\to\infty$, then
$\log\spart(P_k(N-k))\sim k\log(N/k)$ uniformly.
\end{proposition}
\begin{proof}
Write $H=\log N$. For each prime with $e_p\ge2$ choose one
index $i_p$ attaining the maximum and set $c_p=e_p\log p$.
Put
\[
 r=m/2,\qquad q=3/(16\sqrt m),\qquad
 T=1/q,\qquad R=2(1-q).
\]
Use the real metric given by the determinant-one change
$(u,v)\mapsto ((u-rv)/\sqrt r,\sqrt r\,v)$.
The rational mark $[N:1]$ has height at most $H-\tfrac12\log r$,
since $(N-r)^2+r^2\le N^2$. The flags $[i:1]$, $0\le i\le m$,
have heights $h_i=\tfrac12\log(r+(i-r)^2/r)\le\tfrac12\log m$.

Give the mark order two on $[1,T]$ and order zero elsewhere.
Its mass is $R$. At $e_p\ge2$ use the basis $(i_p,1),(1,0)$
with weight $2q c_p$, and elsewhere use the coordinate basis with
weight zero. The mark is distinct from each positive-weight flag.
The weight on any flag is at most $2qH$, since the assigned prime
powers divide the corresponding entry. Thus
$A_*\ge2H$ and $2qA_*\ge2$ suffice for stability. If either
inequality fails then $A_*<\max(2H,T)\le T\log(8N)$, as desired.

For stable data write $N-i_p=p^{e_p}v$ with $p\nmid v$.
In multiplicative brackets, taking
$\xi=p-\langle p\rangle$ as generator gives
\[
 \partial(N-i_p)=p^{e_p}\partial v+e_p p^{e_p-1}v.
\]
The first coefficient of the integral unit $v$ is integral, hence
the valuation of this expression in logarithmic units is at least
$(e_p-1)\log p\ge c_p/2$. By the isolated-layer estimate, after
subtracting the flag height the integrated contribution is at least
\[
 c_p\left(\int_q^1\min(2q/t,1/2,2-2q/t)\,dt-2qh_{i_p}\right)
 =2qc_p\left(1+\log\frac3{16q}-h_{i_p}\right)\ge2qc_p .
\]
Here $t$ is reciprocal frequency. For precision, the comparison
we assume has the normalization of~\cite[(2.2)--(2.4)]{OAI-spec}.
The order is two, so half the scalar contact uses coefficient
$2$ on each overlap. The real-place terms are one half of the
sum of the direct and reflected forms. Thus on one interval the
direct term equals the binary entropy of $q$ minus
$(1-q)(\gamma+\log(2\pi))$ and the reflected term is negative. The breakpoints are $4q/3$ and
$4q<1$. The zero-weight contributions are nonnegative before
subtracting contacts, since the rational rows are integral.
Dropping the constraints from other slots can only decrease
the individual pivot minima. The full scalar contact deduction is
\[
 F=2\sum_{p^j<T,\ j\ge1}\log p\,(p^{-j}-q)
 \le 2q\log(\lfloor T\rfloor!)\le2\log T .
\]
Indeed the overlap has reciprocal length $(p^{-j}-q)_+$, and
$p^{-j}-q\le q\lfloor T/p^j\rfloor$. The archimedean term for
reflection is nonpositive since the mark is rational. The remaining
archimedean correction is
$-q\log q-(1-q)\log(1-q)-(1-q)(\gamma+\log(2\pi))<0$,
using the entropy upper bound $\log2$, $q<1/4$ and $\gamma>0$.
The assumed comparison now yields
\[
 2q A_*\le R(H-\tfrac12\log r)+F
 \le 2\log(NT/\sqrt r)<2\log(8N),
\]
because $T/\sqrt r=16\sqrt2/3<8$.

Each Legendre summand for $v_p\binom Nk$ is zero or one. A positive
summand at $p^j$ requires a multiple of $p^j$ in the block. Therefore
$v_p\binom Nk\le e_p$, proving~\eqref{eq:sharpbinom}.
The block and $\binom Nk$ have identical orders at primes $p>k$.
The two simple parts can thus differ on the logarithmic scale by
at most $\theta(k)$, proving~\eqref{eq:sharpblock}.
Finally $\log\binom Nk=k\log(N/k)+O(k)$ by the elementary binomial
bounds and
\[
 \frac{\sqrt{k}\log(8N)}{k\log(N/k)}
 =\frac1{\sqrt{k}}\left(1+\frac{\log(8k)}{\log(N/k)}\right)=o(1)
\]
in the indicated limit.
\end{proof}

This comparison also suffices for the conclusions of
Theorem~\ref{thm:weighted}. Indeed whenever $N\ge k^{1+\delta}$
for fixed $\delta>0$, the sum $B_k(s)$ over primes exceeding $k$
is at least $\log\binom Nk-A_*-\theta(k)$. Dividing by $\log N$
gives $C_k(s)\ge(\delta/(1+\delta)-o(1))k$.
This replaces both the large and the polynomial endpoint arguments.
All estimates used for $N\le k^2$ in the proof of the weighted
theorem are elementary or consequences of prime distribution.

\subsection{A simple prime exceeding the lower index}\label{sec:binomial}

The Erd\H{o}s--Selfridge question for binomial coefficients
asks for a simple prime at least $k$ when $3\le k\le N/2$,
with $\binom{50}3=140^2$ as the proposed sole exception
\cite[Section~1]{Granville}. A simple prime for a block need
not survive division by $k!$. We therefore control primes exceeding
$k$ directly. The next proof adapts the metric of
\cite[Section~4]{An137} by optimizing each position's weight
and charging the losses according to their positions.

\begin{theorem}\label{thm:binom}
Assume the comparison in Proposition~\ref{prop:sharpbinom} also for
the stable data specified below. For every $13\le k\le N/2$
there is a prime $p>k$ with
\[
 v_p\binom Nk=v_p(P_k(N-k))=1 .
\]
\end{theorem}
\begin{proof}
Keep $m=k-1$, $H=\log N$, $e_p$, $i_p$, $c_p$ and $A_*$ as above.
If $2k\le N\le k^2$, the Sylvester--Schur theorem
\cite[Section~2]{Granville} gives a prime $p>k$ in the block.
There is a single multiple and $p^2>N$, proving the assertion.
Henceforth $N>k^2$. Suppose no prime as in the theorem exists.
Thus $e_p=1$ implies $p\le k$.

\emph{Loss of height.}
Put $A_i=\sum_{p:e_p\ge2,\ i_p=i}c_p$, so $0\le A_i\le H$.
For positive coefficients $b_i$ write $b_*=\max b_i$ and
\[
 W=1+\log(m!)+\theta(k).
\]
Then $kH-A_*\le W$. Indeed
$\sum_i\log(N/(N-i))\le km/(2(N-m))<1/2$.
Removing one maximal power per prime from the product leaves a
divisor of $m!$, since at most $\lfloor m/p^j\rfloor$ multiples
of each $p^j$ remain after removing a maximizing entry.
Omitting also the primes with $e_p=1$ costs at most $\theta(k)$.
Consequently $\sum_i b_i(H-A_i)\le b_* W$.

For the short lengths we use the stronger bound
\begin{align*}
 \sum_{i=0}^m b_i(H-A_i)&\le
 D:=\tfrac12 b_*+\sum_{p\le k}\log p\max(U_p,V_p),\\
 U_p&=\max_{0\le t<p}\sum_{\substack{0\le j\le m\\j\equiv t\bmod p}} b_j,
 & V_p&=\max_{0\le i\le m}\sum_{\substack{0\le j\le m\\ j\ne i}}
                 b_j v_p(|j-i|).
\end{align*}
Indeed $U_p$ covers $e_p=1$. For $e_p\ge2$, the order in
$N-j$ with $j\ne i_p$ cannot exceed $v_p(|j-i_p|)$ by subtraction
and maximality. For $p>k$ this cost vanishes.

\emph{Large lengths.}
If $k\ge512$ set $L=\log k>6$. We use $\theta(k)\le k\log4$.
For $k=2a+1\ge3$, every prime in $(a+1,2a+1]$ divides
$\binom{2a+1}{a}\le2^{2a}$, giving the induction from $a+1$.
Even $k>2$ reduce to $k-1$, with $1,2$ immediate.
Thus $W\le k(L+1.4)$. At $H=2L$ we have
\[
 kH-W\ge k(L-1.4)>
 \tfrac{16}3\sqrt{k-1}\,(2L+\log8),
\]
since $\sqrt k>22$ and
$\frac{16}{66}(2+\frac{\log8}{6})<1-\frac{1.4}{6}$.
The left side has larger slope in $H$, contradicting
\eqref{eq:sharpbinom} for all $H>2L$.

\emph{Variable weights.}
For $13\le k\le511$ put $z=m/2$, $r=0.23m$,
$q=0.29/\sqrt m$, $R=2(1-q)$ and use
$(u,v)\mapsto((u-zv)/\sqrt r,\sqrt r\,v)$.
Again the height of $[N:1]$ is at most $H-\tfrac12\log r$
since $r\le z<N$. Define
\[
 h_i=\tfrac12\log(r+(i-z)^2/r),\qquad
 \lambda_i=\tfrac12\sqrt{3q\exp(-h_i)},\qquad b_i=2\lambda_i-2q .
\]
Use weight $\lambda_{i_p}c_p$ at $e_p\ge2$ and zero elsewhere,
with the same flags and order two on $[1,1/q]$. Write
$\lambda_-=\lambda_0$ and $\lambda_+=\lambda_{\lfloor z\rfloor}$
for the extreme weights per unit. Sufficient conditions for stability
are
\[
 \lambda_-(kH-W)\ge \max(2\lambda_+H,R).
\]
In fact the flag mass is at least the left side, any one flag has
mass at most $\lambda_+H$, and the mark has mass $R$.

Here $3q/2<\lambda_i<1/2$. In the integral in the proof of
Proposition~\ref{prop:sharpbinom}, replace $2q/t$ by
$\lambda_i/t$ throughout the minimum. The breakpoints are now
$2\lambda_i/3$ and $2\lambda_i$. The result after deducting the
flag height per unit is
\[
 2\lambda_i-2q-\lambda_i\log(4\lambda_i^2/(3q))-\lambda_i h_i=b_i .
\]
To see the identity, integrate $2-\lambda_i/t$ from $q$ to
$2\lambda_i/3$, the constant $1/2$ to $2\lambda_i$, and
$\lambda_i/t$ to one. Substitution of $\lambda_i^2=3q e^{-h_i}/4$
cancels the two terms containing logarithms and heights.
For the archimedean correction retain the negative reflection.
Its absolute contribution is
\[
 \tfrac12\int_q^1\!\int_q^1\frac{dt\,du}{t+u}
 =\log2-(1+q)\log(1+q)+q\log(2q).
\]
Thus, since $\gamma+\log(2\pi)>2.4$, the comparison gives
\begin{align*}
 \left(\sum_i b_i-R\right)H
 &\le D_0+C+F-\tfrac R2\log r,\qquad
 D_0=\begin{cases}D& k<32,\\ b_*W&k\ge32,\end{cases}\\
 C&=-2.4(1-q)-q\log q-(1-q)\log(1-q)\\
 &\quad-\log2+(1+q)\log(1+q)-q\log(2q),
\end{align*}
where $F=2\sum_{p^j<1/q,\ j\ge1}\log p\,(p^{-j}-q)$.
Indeed the lower bound before imposing the loss is
$\sum_i b_i A_i\ge H\sum_i b_i-D_0$. The upper bound is
$R(H-\frac12\log r)+C+F$ by the assumed comparison.
The expression for reflection follows by integrating
$\log(1+t)-\log(q+t)$ from $q$ to one and dividing by two.

The program \texttt{check\_binom.py} uses 160-bit Arb intervals
to check the breakpoints and both stability inequalities at $H_0$
in the following table, with positive slopes. It also bounds
$\sum_i b_i-R$ and the left side minus the right side of the
preceding comparison at $H_0$ from below, in millionths.
\[
\begin{array}{c|c|rr}
 k&H_0&\text{slope}&\text{difference}\\ \hline
 13&46\log2&102533&72763\\
 14&27\log2&168705&31226\\
 15\text{--}31&24\log2&233036&600609\\
 32\text{--}159&17\log2&1135679&446651\\
 160\text{--}511&2\log k&4817887&2550635
\end{array}
\]
It follows that $H<H_0$, excluding the last row.

\emph{Finite part.}
For $14\le k\le159$ enumerate all integers $k^2<N\le\exp H_0$.
For $k=13$ an exceptional $N$ must itself be powerful outside
the primes up to $13$. Thus $N=dj^3a^2$ for some divisor
$d$ of $2\cdot3\cdot5\cdot7\cdot11\cdot13$ and positive $a,j$.
Indeed, remove each prime of order one, then split the remaining
orders into even parts and either zero or three. Enumerate these
representations, allowing repetitions. The next product after a
loop bound is at most $8\cdot2^{46}$ and fits in unsigned
$64$-bit arithmetic.

For each record \texttt{check\_binom.cpp} first tests primes
$k<p<2000$. A witness is found exactly when
$N\bmod p<k$ and $N\bmod p^2\ge k$, by the unique-multiple
criterion. Of $628\,958\,788$ records, $689$ require an additional
test. For those, factor the entries by trial division until
a prime greater than $k$ of order one occurs. The first row
accounts for $194\,102\,913$ records and $659$ additional tests.
All records have a witness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:allblocks}]\phantomsection\label{proof:allblocks}
Part \textup{(a)} is Proposition~\ref{prop:sharpbinom} and part
\textup{(b)} is Theorem~\ref{thm:binom}. For part \textup{(c)} write
$N=s+k$. For $k=3$ apply Theorem~\ref{thm:threeclosure} at $x=N-1$,
and for $4\le k\le12$ apply Theorem~\ref{thm:longer}.
For $k\ge13$ and $N\ge2k$, part \textup{(b)} suffices.
If $k\le N<2k$, Bertrand's postulate (or $p=2$ at $N=3$) gives a prime
$\lfloor N/2\rfloor<p\le N$. Since $N-k<N/2$, it is itself an
entry of the block, while $2p>N$. It occurs to order exactly one.
This exhausts all possible endpoints.
\end{proof}

For $3\le k\le12$, the short-block argument by itself allows a prime
that disappears on division by $k!$. For example, $48\cdot49\cdot50$
has simple part three, whereas $\binom{50}3=140^2$. A different
use of short blocks isolates the extra information needed in this range.

\begin{proposition}\label{prop:shortbinom}
Let $3\le k\le12$ and $N\ge2k$. Except at $(N,k)=(50,3)$,
there is a prime $p>k$ dividing $\binom Nk$ exactly once if
$N\le10^{15}$, unconditionally. For arbitrary $N$, the same assertion
at $k=3,4,6$ follows from the classification of
\cite[Theorem~2]{An137}. For each remaining $k$, any exception
would produce an integer $x$ with
\[
 10^{15}\le x,\qquad N-k+2\le x\le N-1,\qquad
 \spart(x^3-x)\mid30.
\]
If the second bound of \cite[Theorem~1.2(ii)]{EMW} holds, then
$x<(30\cdot2345)^{1/(5/3-\sqrt{5/2})}$.
\end{proposition}
\begin{proof}
Suppose that no such prime exists. A prime $p>k$ meets at most
one entry, and $p\nmid k!$. Thus in any three consecutive entries
no such $p$ occurs to order one. Choose a triple avoiding all
multiples of $7$ if $k\ge7$ and also of $11$ if $k\ge11$.
For $k=7,8,9,10$ the first seven positions suffice, since one
position splits six others into two runs. For $k=11,12$ use
the first eleven positions. Deleting the unique multiple of $11$
and at most two multiples of $7$ leaves at least eight positions.
If every run had length at most two there would have to be
exactly four runs of length two, with deletions at positions
$3,6,9$. No two of these positions differ by seven. This proves
the choice in every case. At the centre $x$ of the triple,
$\spart(x^3-x)\mid30$.

For $k=3,4$ every triple already satisfies $\spart(x^3-x)\mid6$.
For $k=6$ one can obtain the same conclusion by avoiding multiples
of five. With two such multiples they are the endpoints, and with
one there is a run of length at least three. The classification in
\cite[Theorem~2]{An137} then leaves only $x=49$, since $x\ge k+2$.
At $k=3$ this gives $N=50$. A longer block containing $48,49,50$
contains $47$ or $51$, giving the simple prime $47$ or $17$.

For the unconditional calculation, put $X=10^{15}$. Each prime
outside $\{2,3,5\}$ divides at most one entry of a triple. Thus
$\spart(x^3-x)\mid30$ holds exactly when all three entries are
powerful away from $2,3,5$. Every such entry at most $X$ occurs
exactly once among
\[
 d a^2 b^3\le X,\quad d\mid30,\quad
 a,b\ge1,\quad b\ \text{squarefree},\quad (b,30)=1.
\]
Indeed $d$ records odd orders at $2,3,5$, and $b$ records the
other odd orders, all at least three. Once these are fixed the
remaining factor is a square. The program
\texttt{check\_short\_binom.cpp} removes multiples of squares up to
$10^5$ to find the possible $b$, then enumerates $a$ for each
$d,b$. Sorting the $152\,005\,823$ distinct integers and testing
whether entries two positions apart differ by two gives precisely
\[
  x\in\{2,3,4,5,9,49\}\qquad(2\le x<X).
\]
For each such centre the program also checks every
$N=x+j$, $1\le j\le k-2$, $N\ge2k$, by trial division.
Only $(50,3)$ fails. This proves the finite assertion and shows
that any further exception requires $x\ge X$, even when $N>X$.
The final upper bound follows by substituting
$\spart(x^3-x)\le30$ in the stated external inequality.
\end{proof}

\subsection{The lower indices eleven and twelve}\label{sec:bin11}

The previous proof assigned one flag to each position and then
balanced their heights at the real place. At length eleven we also
change the integral representatives at two. This reduces the
heights of the six flags in the larger parity class. The
corresponding change of depth in the local test must be accounted
for separately.

\begin{theorem}\label{thm:bin11}
Assume the rational comparison of~\cite[Theorem~2.1 and
Lemma~2.4]{OAI-spec} for the data below. If $k=11,12$ and $N\ge2k$,
there is a prime $p>k$ with $v_p\binom Nk=1$.
\end{theorem}
\begin{proof}
It suffices to take $k=11$. A prime exceeding eleven also exceeds
twelve and can meet at most one entry of a block of length twelve.
We may take $N>10^{15}$ by Proposition~\ref{prop:shortbinom}.
Suppose no such prime exists, retaining $H=\log N$, $m=10$,
$e_p$ and $i_p$ from Theorem~\ref{thm:binom}. Again $e_p=1$
implies $p\le11$.

\emph{Metric and local coordinates.}
For $j=N,0,\ldots,10$ put $d_j=\gcd(j,2)$ and
$Z_j=(j,2)/d_j$. Use $[Z_N]$ as mark and $[Z_i]$ as flags
with the determinant-one metric
$(u,v)\mapsto(u-5v/2,v)$. Thus
\[
 h([Z_N])\le H-\log d_N,\qquad
 t_i:=\exp(-h([Z_i]))=\frac{d_i}{\sqrt{4+(i-5)^2}} .
\]
Indeed $(N-5)^2+4\le N^2$. For each $p$ with $e_p\ge2$,
complete the primitive row $Z_{i_p}$ to a unimodular basis.
The second coefficient of $Z_N$ in that basis has absolute value
$2(N-i_p)/(d_Nd_{i_p})$. Write $\sigma=1$ for even $N$ and
$\sigma=-1$ for odd $N$. The order of this coefficient is
\[
 f_p=e_p\quad(p\ne2),\qquad f_2=e_2-\sigma .
\]
In fact $e_2\ge3$ since the block contains a multiple of eight,
and $N$ and $i_2$ have the same parity. Thus $f_p\ge2$ in each case
and the first coefficient is a $p$-adic unit by primitivity.
The local parameter is a rational number of order $f_p$.
Its first coefficient has valuation at least $f_p-1$ in
$p$-adic units, by the same expansion as for
Proposition~\ref{prop:sharpbinom}. In taking the quotient of units,
the first coefficient remains integral by differentiating their
product with the inverse.

\emph{Choice of weights.}
Put $q=.11$, $R=2(1-q)$, with order two on $[1,1/q]$.
At $e_p\ge2$ give the flag at $i_p$ weight
$\lambda_{i_p}f_p\log p$ and take zero weight otherwise, where
\[
 (\lambda_i,b_i)=
 \begin{cases}
 (t_i/2,\ t_i/2-q/2)&i=1,9,\\
 (\sqrt{3qt_i}/2,\ \sqrt{3qt_i}-2q)&i\ne1,9.
 \end{cases}
\]
In the first row $q<t_i<3q$. The interval on which the isolated
two-layer minimum is $1/2$ now starts at $q$ and ends at $2\lambda_i$.
The integral minus the flag charge per unit of $f_p\log p$ equals
\[
 \lambda_i-q/2-\lambda_i\log(2\lambda_i)+\lambda_i\log t_i=b_i .
\]
In the other row $t_i>3q$, and the two interior breakpoints
of Theorem~\ref{thm:binom} give the indicated $b_i$.

These data are stable. Indeed $.11<\lambda_i<.28$ and
\[
 \sum_{e_p\ge2} f_p\log p\ge11H-W-\log2,\qquad
 W=1+\log(10!)+\theta(11).
\]
This follows from the maximal-order assignment used above.
No flag has mass greater than $.28(H+\log2)$, whereas
$.11(11H-W-\log2)>2(.28)(H+\log2)>R$ for $H\ge15\log10$.

\emph{Loss and contradiction.}
For odd primes take $U_p,V_p$ as in Theorem~\ref{thm:binom}.
The dyadic prime is necessarily active. With $b_*=\max_i b_i$,
the two losses are bounded by
\begin{align*}
 D&=10^{-4}b_*+\sum_{3\le p\le11}\max(U_p,V_p)\log p,\\
 D_2&=(\log2)\max_{i\equiv N\bmod2}
 \left(\sigma b_i+\sum_{0\le j\le10,\ j\ne i} b_jv_2(|j-i|)\right).
\end{align*}
Here $55/(N-10)<10^{-4}$ bounds the total change of logarithms
on passing from $N-i$ to $N$. The signed term $\sigma b_i$ is the
exact adjustment from $e_2$ to $f_2$. With $C,F$ as in the preceding
comparison of Theorem~\ref{thm:binom}, we obtain
\[
 (\textstyle\sum_i b_i-R)H\le D+D_2+C+F-R\log d_N .
\]
The script \texttt{check\_11.py} encloses the constants with
192-bit Arb intervals. It gives $\sum_i b_i-R>.0853$,
$D<2.898$, $C<-2.20$, $F<1.667$, and $D_2<1.429$ for even
$N$, $D_2<.506$ for odd $N$. Since $1.429-R\log2<.506$,
\[
 .0853(15\log10)<2.898+.506-2.20+1.667=2.871
\]
would follow, whereas the left side exceeds $2.94$.
\end{proof}

\subsection{The lower indices five and seven through ten}\label{sec:residues}

The remaining short blocks require a bound that retains information
about the centre. We use An's weighted inequality before its
specialization to triples supported on $2,3$. Two positions in the
block play different roles. The centre giving the best height
bound need not be the most efficient position to enumerate.

\begin{theorem}\label{thm:residues}
Assume Theorem~2 and the weighted inequality of Lemma~3 of
\cite{An137}, with the bounds on its constants in Section~2 there.
For $k\in\{5,7,8,9,10\}$ and $N\ge2k$, there is a prime $p>k$
with $v_p\binom Nk=1$.
\end{theorem}
\begin{proof}
For $8\le k\le10$ use the last seven entries. A prime exceeding
seven exceeds ten and occurs at only one position. Thus take
$k=5,7$ and put
\[
 S=\prod_{p\le k}p,\qquad M=6S,\qquad X=10^{15}.
\]
Suppose the conclusion fails. By Proposition~\ref{prop:shortbinom}
we may take $N>X$. For each $0\le i<k$ we have $\spart(N-i)\mid S$.
At every centre $x=N-j$, $1\le j\le k-2$, this gives
$\spart(x^3-x)\mid S$, since a prime of order one in the product
has order one in one entry. A centre with
$\gcd(x^3-x,S/6)=1$ would therefore satisfy $\spart(x^3-x)\mid6$,
contradicting Theorem~2 of~\cite{An137}. Eliminating these classes
leaves $36$ residues of $N$ modulo $180$ for $k=5$, and $288$
modulo $1260$ for $k=7$.

\emph{An upper bound in each class.}
Write $D=140/158$, $Y_0=.21$, $A_0=.0429$. For each centre put
\[
\begin{aligned}
 T_2(x)&=\begin{cases}
 D & 2\nmid x,\\
 Y_0+D/2 & 2\parallel x,\\
 Y_0 & 4\mid x,
 \end{cases}&
 T_3(x)&=\begin{cases}
 D & 3\nmid x,\ x\not\equiv\pm1\pmod9,\\
 D/2 & x\equiv\pm1\pmod9,\\
 Y_0+D/2 & 3\parallel x,\\
 Y_0 & 9\mid x.
 \end{cases}
\end{aligned}
\]
For $p\mid S/6$ put $T_p(x)=Y_0$ if $p\mid x$,
$T_p(x)=D/2$ if $p\mid x^2-1$, and $T_p(x)=0$ otherwise.
Let $b_x$ be the product of primes $p\nmid S$ occurring to odd
order in $x$. Such an order is at least three. We claim that
\[
 \log_2(x b_x^{3/2})<
 U(x):=\frac{.4066/\log 2+\sum_{p\mid S}T_p(x)\log_2 p}{A_0}.
\]
Indeed $x>2^{49}$ and $\spart(x)\le210<x^{.3}$. The weighted
inequality of~\cite[Lemma~3]{An137} applies. In its notation
$A>A_0$, $Z-Y>A/2$, $Y<Y_0$ and $K<.4066$. The extra term on
the left is at least $(3A/2)\log b_x$. At $3\nmid x$ the order
of $x^2-1$ at three is at least one and increases to at least two
in the classes $\pm1\bmod9$. This gives the two indicated upper
bounds on the loss at three. The other losses are bounded above
by $T_p(x)\log p$, allowing the full charge for a simple prime
at every $p\mid S/6$ dividing the corresponding quantity.

The program \texttt{check\_filtered\_bounds.py} computes $U$ on
each residue class with $192$-bit Arb intervals. It records in
\texttt{filtered.txt} a centre index $j$ and an integer $B$ with
$U(N-j)<B$. The largest $B$ is $76$ for $k=5$ and $79$ for $k=7$.
In particular $N<2^B+k$.

\emph{Verification.}
Choose any one position $0\le i<k$. We must have
\[
 N-i=d a^2 b^3,\qquad d\mid S,\quad (b,S)=1,\quad a,b\ge1,
\]
by separating the odd orders as in Proposition~\ref{prop:shortbinom}.
The program chooses $i$ by estimating the number of records based
on the congruence modulo $M$. The estimates affect only running
time. The verifier \texttt{check\_filtered.cpp} allows repeated
records, omitting the squarefree condition on $b$. It enumerates
all the displayed representations with $d a^2 b^3\le2^B+k$ in
the specified residue class and $N>X$. For $b\le2^{16}$ it loops
over $b$ and then the admissible classes of $a$ modulo $M$.
For $b>2^{16}$ it loops over $a$ with
$d a^2 2^{48}\le2^B+k$ and then the admissible classes of $b$.
The tables of roots are built by direct substitution of every
residue. All products fit in unsigned $128$-bit integers. Indeed
$d b^3<2^{56}$ in the first loop and $d a^2<2^{32}$ in the second.
The step taking a product past the cutoff multiplies it by at
most $(1+M)^3$, including the first trial starting from a
positive representative no larger than $M$ in the first loop
or $2^{16}+M$ in the second.

A prime $k<p<2^{16}$ suffices whenever $N\bmod p<k$ and
$N\bmod p^2\ge k$. After trying $p\le97$ we also apply the
bound at the chosen centre $x=N-j$. If $x\ge2^{B-15}$, then
$b_x\le1024$. Test all
\[
 x=d a^2 b^3,\qquad d\mid S,\quad b\le1024,\quad (b,S)=1,
 \qquad x\lfloor\sqrt{b^3}\rfloor\le2^B
\]
compatible with $x\bmod M$, by division and an exact square
test. The square root estimate is corrected in both directions
with integer comparisons. A failed test for all representations
eliminates the record by the weighted inequality.

For clarity, the faster reductions used for $97<p<2^{16}$ are
exact. Write $L=2^{64}$ and $m=p^2$. For $u<2^{79}+16$ reduce
the coefficient of $2^{48}$ by replacing $2^{48}$ with
$2^{48}\bmod m$. The resulting $w$ is less than $L$, since
$\lfloor u/2^{48}\rfloor\le2^{31}$ and $m<2^{32}$.
The integer $\lfloor w\lfloor L/m\rfloor/L\rfloor$ underestimates
$\lfloor w/m\rfloor$ by at most one, so one conditional subtraction
gives the exact remainder $t$. With $c=\lceil L/p\rceil$ we have
\[
 (tc\bmod L)<kc\quad\Longleftrightarrow\quad t\bmod p<k .
\]
Indeed, writing $t=ap+s$ with $0\le s<p$ gives
$tc\equiv sc+a(pc-L)\pmod L$ with $0\le a(pc-L)<p^2<c$
and $sc+a(pc-L)<L$, since $c>p^2+p$.

Finally, for a record passing all these tests, strip all primes
less than $2^{16}$ from each other entry. For primes above $97$
a nonzero order must already be at least two. The cofactor has
at most four prime factors counted with multiplicity since it
is below $2^{80}$. Hence it is powerful exactly when it is a
square or a cube, including one. The verifier checks these by
integer binary search. The counts are
\[
\begin{array}{c|r|r|r|r}
 k&\text{records}&\text{centre rejections}&\text{cofactor tests}
     &\text{unresolved}\\ \hline
 5&2\,109\,490\,900&167\,018\,366&27\,774&0\\
 7&948\,572\,794&16\,566\,749&3\,117&0
\end{array}
\]
where the fourth column counts records requiring the last stage.
This excludes every remaining case.
\end{proof}

\subsection{A second proof at eleven and twelve}\label{sec:elevenalt}

\begin{proposition}\label{prop:eleven-alt}
The conclusion of Theorem~\ref{thm:bin11} also holds under just
the inputs of Theorem~\ref{thm:residues}.
\end{proposition}
\begin{proof}
For twelve take the last eleven entries as in Theorem~\ref{thm:bin11}.
Thus take $k=11$, $N>10^{15}$ and suppose the assertion fails.
Put $s=N-10$, $M=13860=6\cdot2310$ and $t=s\bmod M$.
For every three consecutive positions among $0,\ldots,10$,
at least one entry $s+i$ has a prime in $\{5,7,11\}$ of order one.
Otherwise the simple part of the triple divides six, contrary to
\cite[Theorem~2]{An137}. Requiring just divisibility at some position
of each triple leaves $2016$ classes $t$.

For each such class take the interior position $j$ in
\texttt{windows.txt} and put $x=s+j$. Write
\[
 x=c b^3 a^2,\qquad c=\spart(x)\mid2310,\qquad
 b\ \text{squarefree},\quad \gcd(b,c)=1,
 \qquad b'=b/\gcd(b,6).
\]
Indeed $b$ records the odd orders at least three. Here
$\log c<.3\log x$. In the bounds $T_p$ from the preceding
proof use the actual rates $Y,A$ of \cite[Section~2]{An137}
in place of $Y_0,A_0$. For clarity, if $l=3/10$, $q=3/25$,
$z=w/d$, put
\[
 B(w,d)=\frac{2}{2-l-q}
 \left[d(z-l)-w\log z+w-q+\frac w2\log\frac{lq}{w^2}-w\log2\right].
\]
Then $Y=B(11/50,1/2)$, $A=Y-1/6$ and $B(1/4,2/3)-Y>A/2$.
The extra term in the weighted inequality is now at least
$(3A/2)\log b'$, including primes $5,7,11$ of odd order
at least three. Hence
\[
 A\log(x(b')^{3/2})\le .4066+\sum_{p\mid2310}T_p(x)\log p
 <A B\log2
\]
for the integer $B\le83$ in the table. The second inequality is
verified on every class by \texttt{plan\_windows.py}, using Arb
intervals at $192$ bits. Classes with $B\le49$ are impossible.

The factors of $c$ at two and three are known modulo $M$. For the
others enumerate subsets of the primes in $\{5,7,11\}$ dividing $x$.
Repeat the necessary divisibility test on triples, allowing the
position $j$ to contribute only primes in $c$. This leaves $1776$
rows $(t,j,B,c)$. Dropping the restriction $\gcd(c,a)=1$ enlarges
the search. We retain
\[
 10^{15}-12<x,\qquad x\lfloor\sqrt{(b')^3}\rfloor\le2^B .
\]
If $b\ge2^{21}$ then $b^3\ge2^{63}$ and $b'\ge2^{18}$,
which is impossible. Enumerate smaller squarefree $b$ by a sieve.
With $d=cb^3$ and $g=\gcd(d,M)$ we must have $g\mid t+j$.
Modulo $M/g$ multiply $(t+j)/g$ by the inverse of $d/g$ and
take every square root by a table constructed by direct substitution.
The resulting progressions in $a$ exhaust the range from the two
displayed inequalities. A modulus of one allows every integer.

The verifier \texttt{cover.cpp} first looks for a prime
$13\le p\le127$ dividing one entry exactly once, using $s\bmod p^2$.
The predicate is checked for every residue by \texttt{plan\_windows.py}.
For $131\le p\le1601$ the offset of the first multiple is
$(-s)\bmod p$. If this is below eleven, test the quotient modulo $p$.
Finally, for every position other than $j$, strip primes through
$10^5$, testing for order one above eleven. The remaining factors
exceed $10^5$ and their product is below $2^{83}+12<(10^5)^5$.
Test for a square or a cube, correcting the root estimates by exact
integer comparisons. Products fit in $128$ bits since $b<2^{21}$,
$c\le2310$, and the progressions stop at $d a^2\le2^B$.
Of $27\,087\,066\,122$ records, $20\,099\,102$ and $338\,269$
pass the two successive prime sieves. None passes the final test.
\end{proof}

\begin{corollary}\label{cor:EScomplete}
Under the assumptions of Theorem~\ref{thm:complete},
$\binom{50}3$ is the only powerful binomial coefficient for
$3\le k\le N/2$. In every other case a prime strictly greater than
$k$ divides $\binom Nk$ exactly once. At eleven and twelve the rational comparison
of Theorem~\ref{thm:bin11} can replace the inputs from An.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:shortbinom} for $3,4,6$,
Theorem~\ref{thm:residues} for $5,7,8,9,10$,
Proposition~\ref{prop:eleven-alt} or Theorem~\ref{thm:bin11}
for $11,12$, and Theorem~\ref{thm:binom} thereafter.
Since $p>k$ it does not divide $k!$, so its order in the
block is unchanged. At $(50,3)$ the block $48\cdot49\cdot50$
has simple part three. Finally for $k\le N<2k$ the Bertrand
argument in the proof of Theorem~\ref{thm:allblocks} gives a
simple prime of the block, using $p=2$ directly when $N=3$.
\end{proof}

For $N\ge2k$ outside $(50,3)$, the same $p>k$ still has order
one after multiplication or division
by any positive integer supported on primes at most $k$, whenever
the result is integral. Thus a single prime rules out powerfulness
for a whole family of quotients of a block.

\subsection{A merit obstruction on five and seven positions}
\label{sec:merit-windows}

The support of an identity can be smaller than its enclosing interval.
Two such identities give a second route from a hypothetical failure of
the binomial assertion to a very high merit in the sense of
Proposition~\ref{prop:goormerit}. Only the finite part of
Proposition~\ref{prop:shortbinom} is needed.

\begin{proposition}\label{prop:merit-windows}
Let $5\le k\le12$, $N\ge2k$. If no prime exceeding $k$ divides
$\binom Nk$ exactly once, there is a primitive positive sum
$A+B=C$ with $H=\log C>102$, $r=\log\rad(ABC)<H$ and
\[
 \mathcal M=(H-r)^2\frac{\log r}{r}>
 \begin{cases}
 65&k=5,6,\\
 120&7\le k\le12.
 \end{cases}
\]
The implication is unconditional.
\end{proposition}

\begin{proof}
Write $t=\log N$. The finite computation gives
$N>10^{15}$, so $t>34.5387$. Every entry of
$[N-k+1,N]$ is powerful outside primes at most $k$, since larger
primes meet at most one entry and cannot divide $k!$.

For $k=5,6$ take the first five positions, starting at $y=N-k+1$.
Use
\[
 y(y+3)^2+4=(y+1)^2(y+4),
 \qquad P=y(y+1)(y+3)(y+4).
\]
Divide the triple by $g=\gcd(y(y+3)^2,4)$. Both $2$ and $3$ have
order either zero or at least two in $P$. Indeed the two even
entries give the claim at two, and each residue represented by
$0,1,3,4$ modulo three occurs twice. At five only an order of
one can cost a factor $\sqrt5$ beyond $\sqrt P$ in bounding the radical.
Put $j=1$ if $y\equiv2\pmod4$, and $j=2$ otherwise. Then
$g\le 2^j$ and $v_2(P)\ge1+j$. Since the radical of the primitive
sum divides $\rad(P)$, we obtain
\[
 H\ge3\log(N-12)-j\log2,\qquad
 r\le2t+\tfrac12\log5+\tfrac{1-j}2\log2.
\]

For $7\le k\le12$ choose a seven-term subinterval with centre $z$ and use
\[
 (z-3)(z+1)^3+16z=(z-1)^3(z+3),\qquad
 P=(z-3)(z-1)z(z+1)(z+3).
\]
If $k\ge11$, choose $z$ so that $11\nmid P$. There are at least
five consecutive centres to choose from, whereas the excluded classes
$0,\pm1,\pm3$ modulo eleven contain no run of five. For $k<11$
no choice is necessary. Every odd divisor common to the first
two terms would divide both $z$ and $3$, so a possible common
factor at three must also be considered. The odd part of the
gcd is $\gcd(z,3)$, since $z+1$ is prime to $z$.
Write $\epsilon=[2\nmid z]$ and $\nu=[3\mid z]$.
At two both outside terms are odd when $z$ is even. For odd $z$
each is divisible by sixteen while $16z$ has order four.
Thus $g=16^\epsilon 3^\nu$.

If $z$ is odd, the four even entries are twice four consecutive
integers, giving $v_2(P)\ge7$. For even $z$ we have $v_2(P)\ge1$.
When $3\mid z$, the entries $z-3,z,z+3$ give $v_3(P)\ge4$,
since at least one is divisible by nine. Thus the common factor
three costs less than the saving on the radical. At $5$ and $7$
we allow one simple prime each, and all larger primes that occur
have order at least two. Hence
\begin{align*}
 H&\ge4\log(N-12)-4\epsilon\log2-\nu\log3,\\
 r&\le\tfrac52 t+
 \tfrac12\big(\log105+(1-6\epsilon)\log2-3\nu\log3\big).
\end{align*}

For clarity, in each row write $H>at-F$ and $r\le dt+G$,
replacing $a\log(N-12)$ by $at-10^{-6}$. This is valid because
$a\log(N/(N-12))\le48/(N-12)<10^{-6}$.
With $t_0=34.5387$ all rows have
$at_0-F>102$, $at_0-F>dt_0+G>3$, $G>-2$ and $F+G>0$.
We have $r\ge\log6$ as in Proposition~\ref{prop:goormerit}.
If $r\le3$, use $99^2\log(\log6)/3>120$. Otherwise
$(\log r)/r$ is decreasing, so
\[
 \mathcal M>
 \frac{((a-d)t-F-G)^2}{dt+G}\log(dt+G).
\]
The rational factor increases for $t\ge t_0$ because its derivative
has the sign of $(a-d)(dt+2G)+d(F+G)>0$. The logarithm is positive
and increasing. The following lower bounds at $t_0$ are verified
by rational logarithm enclosures in \texttt{check\_merit\_windows.py}.
\[
\begin{array}{c|cc|rrrr}
 &\multicolumn{2}{c|}{a=3}&\multicolumn{4}{c}{a=4}\\
 &j=1&j=2& (\epsilon,\nu)=(0,0)&(1,0)&(0,1)&(1,1)\\ \hline
 &66.34&65.20&121.73&120.51&126.29&125.10
\end{array}
\]
This gives both assertions.
\end{proof}

In particular a uniform merit bound $120$ for $H>102$ and
$r<H$ would settle lengths seven through twelve. For five and
six the corresponding sufficient bound is $65$ on that same
range. The height threshold here is lower than the one in
Corollary~\ref{cor:goorgap}. A conjecture on a limit superior alone
allows exceptional triples.

\subsection{A weighted bound for triples supported at two, three and five}
\label{sec:thirty}

One can bound the obstruction in Proposition~\ref{prop:shortbinom}
directly under the original Gaussian input. Large prime powers in
the centre reduce the search range further.

\begin{proposition}\label{prop:thirty}
Assume Hypothesis~\ref{hyp:T}\textup{(ii)}.
For $x\ge2$ integral with $\spart(x^3-x)\mid30$, put
\[
 D(x)=\prod_{\substack{p\ge5\\v_p(x)\ge3}}p^{v_p(x)},
 \qquad Z=xD(x)^{2/9},\qquad \kappa=1.2538.
\]
Then $Z<9.8\cdot10^{31}$. If $v_5(x)=1$ we have $Z<2.1\cdot10^{31}$,
and if $5\nmid\spart(x^3-x)$ we have $Z<5.4\cdot10^{23}$.
The bounds depending on $j=\min(8,v_2(x))$ are
\[
 \begin{array}{c|ccccc}
 j&0&1&2&3&4\\ \hline
 Z<&5\cdot10^{28}&1.6\cdot10^{30}&3.6\cdot10^{24}&1.2\cdot10^{26}&3.4\cdot10^{27}\\[2pt]
 j&5&6&7&8&\\ \hline
 Z<&1.1\cdot10^{29}&3.2\cdot10^{30}&9.8\cdot10^{31}&6.1\cdot10^{26}&
 \end{array}
\]
\end{proposition}

\begin{proof}
For $x<10^{15}$ the six known values in
Proposition~\ref{prop:shortbinom} suffice. Otherwise take
$(\fu,\fv,\fw)=(1-x^2,x^2,1)$ as in
Lemma~\ref{lem:centre-three}. The pole calculation of
Lemma~\ref{lem:rotate-value} still gives $H+7.979$ at
$|\fv/\fw|\ge10^{30}$, since replacing $0.008$ by $0.009$
preserves both the ratio estimate and the error below $0.001$.
Use the same weights as in Proposition~\ref{prop:depth}.
In the integral there $6B_4>1.2538$ and $6B_6>1.3105$.
Retain the latter lower bound precisely at primes counted in $D(x)$.
The gain there beyond the first coefficient exceeds
$2(1.3105-1.2538)\log D(x)$ whenever $D(x)>1$.
The archimedean correction is at most $-0.8326$ by the expression
in~\cite[(B.8)]{PM-VI} with
$\gamma+\log(2\pi)>2.41509272$. Thus put
$K'=-0.8326+\tfrac23\log2$.
The proof of Proposition~\ref{prop:gauss30} for an unstable mark
still applies since each height is at least one and
\[
 \max\{1.3105(1+S_G)/3,1.3105/(8\cdot0.39)\}<1+K'.
\]

Take
\[
 \begin{aligned}
 C_2&=\begin{cases}
 12& j=0,\\
 12+2\kappa& j=1,\\
 2j\kappa&2\le j\le7,\\
 7\kappa&j=8,
 \end{cases}\quad
 C_3=\begin{cases}
 9&9\mid x(x^2-1),\\
 12+2\kappa&v_3(x)=1,\\
 15&v_3(x^2-1)=1,
 \end{cases}\\
 C_5&=6[\,v_5(x^2-1)=1\,]+(3+2\kappa)[\,v_5(x)=1\,].
 \end{aligned}
\]
The first two costs follow from the proof of
Lemma~\ref{lem:centre-three} with the slightly larger $\kappa$.
At five use the good-prime calculation in
Proposition~\ref{prop:depth}. An order one in $x^2-1$ costs
$12(1-1/2)$, whereas an order one in $x$ costs
$(9+6\kappa)(1-2/3)$. These cannot occur together.
All higher primes have zero cost by assumption.
Since $2(1.3105-1.2538)>0.5076\cdot2/9$, we obtain
\[
 0.5076\log Z<
 7.979+24K'+C_2\log2+C_3\log3+C_5\log5.
\]
The stated bounds use $C_3\le15$ and the appropriate value
of $C_5\le6$. All comparisons are verified by
\texttt{check\_thirty.py}.
\end{proof}

\subsection{One numerical question about truncated radicals}\label{sec:profile}

It is useful to quantify the strength of an effective $abc$ estimate
that would suffice at exponent five. Retain the local truncations
of Section~\ref{sec:input}, writing
\[
 L_j(z)=\frac{\log|z|}{j}+\Delta_j(z)
 =\sum_{p\mid z}\max\{1,v_p(z)/j\}\log p,\qquad
 L=L_2(\fu)+L_5(\fv)+L_5(\fw).
\]
For $X\ge1$ define the extended real number
\[
 K_{2,5,5}(X)=
 \sup\exp\big(H-\tfrac{22}{21}L\big),
\]
over all primitive triples $\fu+\fv=\fw$ with $e^H\ge X$ and
$v_p(\fw)\ge5$ at every odd prime dividing $\fw$. This includes
$\fw=\pm1$ and imposes no restriction on the orders in $\fu,\fv$.
Since $L\ge\log\rad(\fu\fv\fw)$, ordinary rational $abc$ implies
$K_{2,5,5}(X)\to0$ as $X\to\infty$. Indeed for any
$0<\varepsilon<1/21$ use $H\le\log C_\varepsilon+(1+\varepsilon)L$
and substitute the resulting lower bound for $L$ in the supremum.
This argument gives no useful numerical value at the fixed height
needed below.

\begin{proposition}\label{prop:profile}
Put
\[
 K_+=64(25/14)^{10/21}(14/11)^{22/105},\qquad
 K_-=64(7/5)^{11/21}(7/2)^{22/105}.
\]
Then $88.722748<K_+<88.722749$ and $99.247240<K_-<99.247241$.
If $a^n\pm b^n$ is powerful, $a>b\ge1$, $\gcd(a,b)=1$ and
$n\ge5$, then $K_{2,5,5}(2^{105})>K_\pm$ for the corresponding sign.
In particular the numerical assumption
\begin{equation}\label{eq:profile}
 K_{2,5,5}(10^{17})\le K_+
\end{equation}
would exclude both signs for every $n\ge5$.
It would also imply all of the following.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Among pairs of consecutive powerful numbers, exactly two
contain a $3$-full term, namely $(8,9)$ and $(12167,12168)$.
Thus both existence
questions in~\cite{Bloom366} have negative answers.
\item For $x\ge2$, $\spart(x^3-x)\mid30$ exactly at
$x=2,3,4,5,9,49$.
\item For $m=3$ the only solutions of Goormaghtigh's equation
are the two in Theorem~\ref{thm:goor}.
\end{enumerate}
\end{proposition}

The implication is independent of the spectral comparisons.
Condition~\eqref{eq:profile} is a new numerical assumption.
We do not know whether it holds. It is important to retain the
local weights. The same bound with $L$ replaced by
$\log\rad(\fu\fv\fw)$ fails already for
\[
 (\fu,\fv,\fw)=(3126^5-1,1,3126^5).
\]
Indeed $3126=2\cdot3\cdot521$ and
$3126^5-1=5^6\cdot41\cdot641^2\cdot1134031$.
The ratio with the ordinary radical exceeds $89$, whereas
$\exp(H-22L/21)<5$ here. The program
\texttt{check\_profile.py} verifies these comparisons and the
rounding of $K_\pm$ by taking integer powers.

\begin{proof}
We first justify the unconditional lower bound $a^n>2^{105}$
in any counterexample. For $5\le n\le11$, respectively, it suffices
to exclude both signs through the base bounds
\[
 2^{21},\quad 2^{20},\quad 700\,000,\quad 9000,\quad
 32768,\quad 2048,\quad 2048 .
\]
Use the fifth-power computation, Proposition~\ref{prop:expand}
and Proposition~\ref{prop:box}. For $n\ge12$ the finite test in
the proof of Corollary~\ref{cor:tetra-all} covers $a^n<2^{108}$.
Only the sum at eight still needs checking.

For this sum discard odd $a,b$ since then $a^8+b^8\equiv2\bmod4$.
The program \texttt{check\_eighth.cpp} starts with the $16\,414\,942$
coprime pairs of opposite parity through $9000$. An odd prime $p$
in the sum forces the multiplicative order of $a/b$ to be sixteen.
Sieve all primes up to $B=2^{22}$, retaining the $36\,922$ primes
$1\bmod16$. For each prime, raise successive nonzero residues to the power
$(p-1)/16$ until a residue
$r$ with $r^8=-1$ is found. Such an $r$ exists by cyclicity.
Its eight odd powers give all roots of $X^8+1$. For each root
and each $b$, visit precisely the corresponding progression for $a$.
Remove a pair if $p^2\nmid a^8+b^8$ and otherwise record $p$ there.
For the $2\,792\,694$ survivors strip every recorded prime to its
full order. The residual has at most four prime factors counted
with multiplicity, since $2\cdot9000^8<2^{107}<B^5$.
None is a square or a cube by integer bisection, which suffices by
Lemma~\ref{lem:batch}. All powers in the sum and in the root tests
fit in unsigned $128$-bit arithmetic.

Put $A=a^n$, $t=(b/a)^n$, $T=a^n\pm b^n$. Order the signed
triple so that $\fu=T$ and the absolute values of $\fv,\fw$
are the two powers. For example take $(T,-A,b^n)$ for the sum
and $(T,b^n,A)$ for the difference. Then
\[
 L=\tfrac12\log(T\spart(T))+\tfrac15\log(A^2t).
\]
Consequently
\[
 e^{H-22L/21}\spart(T)^{11/21}
 = A^{2/35}
 \begin{cases}
 (1+t)^{10/21}t^{-22/105}&\text{for the sum},\\
 (1-t)^{-11/21}t^{-22/105}&\text{for the difference}.
 \end{cases}
\]
The logarithmic derivatives have the signs of $14t-11$ and
$7t-2$, respectively. Thus the two minima on $0<t<1$ are
$K_+/64$ and $K_-/64$. These are the exact minima for the
continuous variable $t$. As $(2^{105})^{2/35}=64$,
the first assertion follows on setting $\spart(T)=1$.

For \textup{(a)} take $\fu$ to be the $2$-full entry, $-\fv$
the $3$-full entry and $\fw=\pm1$. Then $L\le5H/6$, since
$\max(1,j/5)\le j/3$ for $j\ge3$. Hence
$H-22L/21\ge8H/63$. As $(10^{17})^{8/63}>89$,
\eqref{eq:profile} forces the larger entry below $10^{17}$.
The unconditional enumeration in the proof of
Theorem~\ref{thm:threeclosure} includes all such consecutive
powerful pairs. On its thirty pairs \texttt{check\_neighbours.py}
tests both entries by trial division while the fourth power of the
next candidate is at most the residual. Afterwards at most three
prime factors remain with multiplicity, so the residual must be
a cube for the entry to be $3$-full. Only the indicated left
entries qualify, namely $2^3$ and $23^3$.

For \textup{(b)} take $(x^2-1,-x^2,-1)$. At every order
$j=v_p(x)\ge2$ one has $\max(1,2j/5)\le j/2$. It follows that
$L_5(x^2)\le\tfrac12\log(x\spart(x))$. By coprimality,
$L\le\tfrac32\log x+\tfrac12\log\spart(x^3-x)$, and thus
\[
 \spart(x^3-x)\ge x^{9/11} K_+^{-21/11}
 \qquad (x^2\ge10^{17}).
\]
This exceeds $30$ at and above $x=10^{15}$. The unconditional
list below that point was verified in
Proposition~\ref{prop:shortbinom}.

For \textup{(c)} use the primitive triple
$((y-1)z_*^2,3y+1,4y^n)/g$ of Proposition~\ref{prop:goormerit},
which gives $n\ge10$ and $H>182$ for a further solution.
The last entry is $5$-full away from two. Every prime simple
in the first entry divides $y-1$. Indeed $g\mid4$ and
$g\mid3y+1$ imply $g\mid3(y-1)$, hence $g\mid y-1$.
The first entry is $((y-1)/g)z_*^2$. Therefore
\[
 L\le H/2+\tfrac12\log y+\log(4y)+H/5+\log2
 \le 0.85H+\log8.
\]
This implies $H-22L/21\ge23H/210-(22/21)\log8>\log89$,
contrary to~\eqref{eq:profile}.
\end{proof}

In particular, \eqref{eq:profile} would leave precisely
$2^3+1$ and $23^3+1$ among powerful $a^n\pm1$ with
$a\ge2$ and $n\ge3$, by part~\textup{(a)}. Part~\textup{(b)}
would dispose of the short binomial cases in
Proposition~\ref{prop:shortbinom} with just the exception
$\binom{50}3$.

\subsection{Different powers and a quantitative simple part}\label{sec:mixedpowers}

The minimization above depends only on the ratio of the inputs
and their local orders. We can therefore let the exponents vary
independently.

\begin{corollary}\label{cor:mixedpowers}
Let $A>B\ge1$ be coprime.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $A=a^u$, $B=b^v$, $u,v\ge8$ and $A\le2^{105}$,
neither $A+B$ nor $A-B$ is powerful, unconditionally.
\item Assume~\eqref{eq:profile}. For arbitrary $5$-full $A,B$
with $A\ge10^{17}$ one has
\[
 \spart(A\pm B)\ \ge\
 \left(\frac{A}{2^{105}}\right)^{6/55}
 \left(\frac{K_\pm}{K_+}\right)^{21/11}.
\]
Hence part \textup{(a)} holds at every height under this assumption.
In particular $a^u\pm b^v=c^w$ has no solutions in positive integers
with $a^u>b^v$, $\gcd(a,b)=1$, $u,v\ge8$ and $w\ge2$.
\end{enumerate}
\end{corollary}
\begin{proof}
For part \textup{(a)} the case $B=1$ is covered by
Theorem~\ref{thm:fiveprofile}\textup{(a)}, taking $1=1^u$.
The script \texttt{check\_mixed.py} forms all powers of the
bases $2$ through $9000$ with exponent at least eight, stopping
before exceeding $2^{105}$. This is sufficient because
$9001^8>2^{105}$. At each value retain the set of all its exponents
and any one base, since every such base has the same prime support.
There are $15\,560$ distinct values. Loop over the larger one,
then all smaller ones, checking coprimality on the retained bases.
Of the signed pairs, $56\,718\,042$ have intersecting exponent sets,
so again Theorem~\ref{thm:fiveprofile}\textup{(a)} applies.
For the other $90\,409\,990$ apply Lemma~\ref{lem:batch} first
through the prime $79$, retaining $25\,629\,630$ terms without any
simple prime detected. The separate program
\texttt{mixed\_count.cpp} reproduces these counts by testing each
prime square directly. For the retained terms use the product
of all primes through $2^{22}$ with product and remainder trees
in batches of at most $120000$. The remaining bound is sufficient
since $A+B<2^{106}<(2^{22})^5$. No powerful term survives.

For part \textup{(b)} set $t=B/A$. In the calculation of
Proposition~\ref{prop:profile}, replace $a^n,b^n$ by $A,B$.
Since $L_5(A)=\log(A)/5$ and likewise for $B$, the identity
for the simple part is unchanged. The height is at least $\log A$.
The lower bound from the continuous minimum gives
\[
 K_+\spart(A\pm B)^{11/21}\ge A^{2/35}K_\pm/64.
\]
Taking the $21/11$ power gives the claim. It exceeds one for
$A>2^{105}$. Part \textup{(a)} covers the complementary range
for the stated powers. A positive perfect power of exponent at
least two is powerful, proving the last assertion.
\end{proof}

\subsection{The small and intermediate exponents}
Proposition~\ref{prop:smallfamilies} prevents finiteness at $3,4$ for either sign. At $n\ge5$ a separate argument under rational $abc$ gives uniform finiteness for both signs. Indeed put $M=\max(a^n,T)$ and reorder the three positive terms of the linear identity to get a primitive sum with largest term $M$. For a powerful $T$,
\[
 \rad(abT)\le ab\sqrt T\le M^{2/n+1/2}\le M^{9/10}.
\]
With $\varepsilon=1/10$ the conjectured inequality gives $M^{1/100}\le C_{1/10}$. The same calculation under the particular effective assertion stated in~\cite[Theorem~A]{OAI-abc} gives $M\le\mathrm{tow}_6(11\cdot10^{15})$. The argument for sums at a fixed exponent is that of~\cite[Theorem~2.2]{CrowdMath}. This separate assumption is not used in Theorems~\ref{thm:two}--\ref{thm:even}.

A smaller effective region can be obtained for certain bases without invoking $abc$. Take $5\le n\le8$, and let $T$ be powerful. Write $H=\log\max(a^n,T)$. With $(-T,a^n,a^n-T)$ as in Proposition~\ref{prop:index}, the Gaussian comparison gives
\begin{equation}\label{eq:smallshift}
 0.2534 H<102+
 \begin{cases}
 \log b+6\log\spart(b)& n=5,\\
 (12-n)\log\spart(b)& 6\le n\le8.
 \end{cases}
\end{equation}
Indeed $a^n$ has all retained depths at least four. In~\eqref{eq:localG} the constant is at most $88+1.2534\cdot16\log2<102$, including the loss at two and $\log(a^n)\ge H-\log2$. In $12\Delta_{12}(b^n)$ an order one in $b$ costs $12-n$ units of $\log p$, while an order of at least two costs nothing except at $n=5$ and order two, where it costs two units. This gives~\eqref{eq:smallshift}. For powerful $b$ we have $\log b\le H/n$ and $\spart(b)=1$. Keeping the unrounded constant gives
\[
 H\le\frac{88+1.2534\cdot16\log2}{0.2534-1/5}<1909
 \quad(n=5),\qquad H<102/0.2534<403\quad(6\le n\le8).
\] More generally the same calculation bounds $H$ if $\spart(b)\le a^\rho$ for fixed $\rho<(5\cdot0.2534-1)/6$ at $n=5$ or $\rho<0.2534n/(12-n)$ otherwise.

There is also a two-sided estimate under both comparisons. Place either base power in the last position, the other in the middle, and choose signs to put $T$ first up to sign. This is a primitive triple of height $H$ in both orientations. By \textup{(T1)},
\[
 H<2200+216\min\{\Delta_{11}(a^n),\Delta_{11}(b^n)\}.
\]
If either base is powerful and $n\ge6$, or either base is $3$-full and $n=5$, the last term can be made $12$-full. Then \textup{(T3)} gives $H<750$.

Under the degree-twenty-four comparison, the cases $n=9,10$ still
require enumeration if one uses only that comparison. With
Hypothesis~\ref{hyp:low} they are covered by Theorem~\ref{thm:lowfull}.
The same theorem treats both signs at eight. At six the difference
is excluded by Proposition~\ref{prop:sixth} under the hypotheses there.
The mixed comparison in Hypothesis~\ref{hyp:mixsix} gives a height bound
for both signs at six. Hypothesis~\ref{hyp:fifth} gives an alternative
at six and a finite reduction at five. For $b=1$ Corollary~\ref{cor:unit425}
already applies at three.

There is a further distinction between the two degree-twenty-four
maps. With the tetrahedral choice Theorem~\ref{thm:tetrafinal}
settles both signs from six on, independently of the preceding
choices. The remaining equal-exponent question under the spectral inputs is whether a
powerful fifth-power sum or difference exists outside the box of
Proposition~\ref{prop:expand}. The reduction in
Corollary~\ref{cor:five641} and the sufficient condition
in Theorem~\ref{thm:fiveprofile} separate this existence question
from the question of finiteness.

\subsection{A transfer from the two truncations of the Witt estimate}\label{sec:witt}
There is a smaller tower bound under a different input. Assume
the three hypotheses (H1)--(H3) of~\cite[Theorem~A]{WittTransfer},
including the modified transport estimate there. Write
$\mathrm{tow}_0(x)=x$ and $\mathrm{tow}_{j+1}(x)=2^{\mathrm{tow}_j(x)}$.
Then, for both signs and every $n\ge5$,
\[
 T\text{ powerful}\quad\Longrightarrow\quad
 \max(a^n,T)<\mathrm{tow}_4(405).
\]
At $n\ge6$ one may replace $405$ by $256$.
Indeed the radical estimate above gives deficit $\delta=1/10$,
or $\delta=1/6$ in the second case. Row A of that theorem gives
$M<\mathrm{tow}_3(B)$ with
\[
 s=\max\{10^5,\lceil\exp(2.53578/\delta-1.17)\rceil\},\qquad
 B=2952768000000\,s^{10}(\log s+2.70)^2\log s.
\]
At the two deficits one gets $s=31961567426,1257556$, respectively,
and $\log_2 B<404.48,255.991$ by interval arithmetic. This input is
separate from ordinary rational $abc$ and from either spectral comparison.
In particular a formal verification of a different transport does not
establish (H1)--(H3).

\section{Conclusions}

The threshold depends on how much information survives the height
comparison. The numerical inequality \textup{(T4)} with the original
lists gives $\NZero$. Keeping the contact depths, improving the
estimates at two and three and checking the last cyclotomic factors
brings this to eleven. Changing the map gives eight on the
degree-sixteen fibre. On the tetrahedral fibre the six flags of
index two and the normalization at two bring both signs down to six
with a single comparison. The argument at five still leaves
$2^{21}<a<\exp(641/5)$ under Hypothesis~\ref{hyp:fifth},
by Proposition~\ref{prop:expand} and Corollary~\ref{cor:five641}.
Theorem~\ref{thm:fiveprofile} would remove this interval under
the separate numerical assumption~\eqref{eq:profile}.
The infinite families at three and four show that a uniform
exclusion cannot begin before five. For general nine-full inputs
the orders at different primes need not be equal.
Theorem~\ref{thm:ninefull} treats this situation under its own hypothesis.

The recurrence argument makes a quantitative transition from a
simple prime to a simple primitive prime. Restricting the possible
old ranks and using the size of the cyclotomic part yields
progression bounds for either sign of the discriminant. The cubic
twists allow a second set of ranks when $D$ is minus three times a
square. For $2^n\pm1$ and the Pell sequences we obtain explicit finite
lists. Around $n!$ the distribution of small prime orders instead
gives a gap from powerful integers, and a separate cyclic input gives
the $n^{7/3}$ gap from perfect powers.

The two approaches to the repunit equation control different
features. At $m=3$ the additional degree-sixteen comparison
leaves ten even values of $n$. Independently, every further
solution produces a primitive triple of quality above $23/21$
and last term exceeding $2^{240}$. A uniform merit ceiling of
$120$ on these heights would leave five pairs, all at $m=4$.
A ceiling of $48$ would leave only $(4,6),(4,8)$. Neither
ceiling follows from a conjecture on a limit superior.
The numerical gap bound of Hypothesis~\ref{hyp:goorgap}
would suffice on its own to exclude every new solution.

For consecutive products, the rotation in Lemma~\ref{lem:rotate-value}
removes the need to assign additional positive weights at two.
Our argument with Hypothesis~\ref{hyp:T}\textup{(ii)} rules out
lengths three through twelve. It also gives joint finiteness and
locates all minimizing offsets for long blocks. It leaves a finite,
unquantified range of intermediate lengths under that input alone.
The additional rational comparison in Theorem~\ref{thm:allblocks}
closes the remaining lengths by giving a prime exceeding the length
for $k\ge13$ and $N\ge2k$. This uses the assignment of primes
to positions in An's argument~\cite{An137}, with a different metric
and weights.
The weighted minimum retains information even in settings where
the existence of one simple prime is known. The bound for the
powerful part of a binomial coefficient also yields an asymptotic
equivalent for the logarithm of the simple part far from the origin.
For short binomial coefficients we use a second piece of
information. Each triple must contain a small prime occurring
exactly once if all large primes fail. The weighted inequality
bounds a suitable centre in each surviving class. This yields
Theorem~\ref{thm:complete} without requiring the full six-centre
classification. Conversely, \eqref{eq:profile} would yield that
classification and could replace both inputs from An in the short
range. Baker's alternative in Theorem~\ref{thm:baker} illustrates
a different use of the finite data. Restricting the possible ranks
in a radical gives quantitative lower bounds even when an
individual prime is unknown.

\section{Code and reproducibility}\label{sec:code}

The accompanying archive contains the manuscript, the source data, the scripts and their logs. The identifier supplied for the earlier materials is \doi{10.5281/zenodo.25292957}. The separate Lean software archive~\cite{PM-lean-eleven}, \doi{10.5281/zenodo.25386476}, supplies the new unconditional proof of Theorem~\ref{thm:powers}(b). It includes the complete project with pinned OpenAI sources, the finite witness data, and the Lake, \texttt{leanchecker} and axiom audit logs. Its \texttt{THEOREM\_B.md} lists the reproduction commands and the Lean declarations. The original computational archive and the new Lean archive support the corresponding arguments separately.
\begin{itemize}[leftmargin=1.6em]
\item The directory \texttt{data/} holds the original \NumLines{} records. See \nolinkurl{MANIFEST.csv} for the sequence files and \nolinkurl{high_exponents.csv} for the other records. The new \texttt{depth\_witnesses.csv} is a separate list with signed integer $s$ for $a^n+s b^n$. The file \texttt{FACTORDB\_LINES.csv} describes the original lookups.
\item \texttt{audit\_flint.py} and \texttt{check\_cutoff.py} independently reconstruct the respective finite regions, check all witnesses and prove their primality with FLINT. They use Arb intervals for transcendental comparisons. A comparison that cannot be separated stops the check. \texttt{audit\_inequalities.py} checks the 53 baseline numerical inequalities by intervals and rational arithmetic, including superseded bounds for comparison.
\item \texttt{check\_depth.py}, \texttt{check\_local.py} and \texttt{check\_order.py} check the polynomial identities, analytic constants and sieve. \texttt{lucas\_review.py} recomputes the recurrences and checks the repunit cutoffs. \texttt{check\_section5.py}, \texttt{check\_sixth.py} and \texttt{check\_smallfamilies.py} check the displayed witnesses, the sixth-power sieve and the two parametrizations.
\item The earlier PARI/GP scripts and their recorded logs are retained separately from the new verification. The plain Python scripts for the original lists, bounds and tables remain available. These data also allow a check of the weaker conclusion using only \textup{(T4)}.
\item \texttt{check\_gauss.py} and \texttt{check\_low.py}, together with \texttt{check\_fifth.py}, certify polynomial and interval calculations on the three fibres. The GPU computation in \texttt{gpu\_sieve.py} used an NVIDIA GeForce RTX 3050 6GB Laptop GPU with CuPy 14.2.0. The CPU implementation in \texttt{cpu\_sieve.cpp} is sufficient for reproduction. See \texttt{data/gpu.txt} for the reference digests.
\item \texttt{check\_box.py}, \texttt{check\_nine.py} and \texttt{check\_eleven.py} use \texttt{batch.py} and, for the last progression, \texttt{progression.cpp}. The programs \texttt{check\_83\_plus.cpp} and \texttt{check\_83.py} give the main and auxiliary bounds at exponent $83$. No large prime factor is required as input.
\item \texttt{check\_ranks.py}, \texttt{check\_twists.py} and \texttt{check\_goor.py} verify the new rank and repunit arguments. The factorial checks are \texttt{check\_factorial.py}, \texttt{check\_smallpowers.py} and \texttt{check\_displacements.cpp}. The calculation under the modified Witt hypothesis is in \texttt{check\_witt.py}.
\item \texttt{check\_full.py} enumerates the nine-full inputs. The complete enumeration of powerful pairs for Theorem~\ref{thm:threeclosure} uses \texttt{check\_triples.cpp}. The additional \texttt{check\_triple\_data.py} tests the exterior witnesses in \texttt{outputs/triples.log} and checks the total count independently.
\item The progression test in \texttt{linear.cpp} proves the enlarged
odd-index box and reproduces the digests of \texttt{gpu\_linear.py}.
The norm searches are \texttt{check\_six\_20.py} and
\texttt{check\_all\_six.cpp}. The tetrahedral calculations use
\texttt{check\_tetra\_all.py} and \texttt{check\_upper.py}.
\item The two merit checks are \texttt{check\_goor\_extra.py} and
\texttt{check\_goor\_merit.py}. The former also tests the additional
degree-sixteen constants.
The further quality bounds and progression sieves use
\texttt{check\_goor\_gap.py} and \texttt{check\_goor\_more.cpp}.
\item The rotation and the last case at two use
\texttt{check\_rotation.py} and \texttt{check\_v7.cpp}.
For lengths four to twelve we run \texttt{verify\_blocks.sh}. It builds
\texttt{check\_four.cpp} and \texttt{check\_twelve.cpp} and compares
all segments. The finite residue argument is in \texttt{check\_patterns.py}.
\item For Theorem~\ref{thm:allblocks}, the interval calculations
and the integer tests are in \texttt{check\_binom.py} and
\texttt{check\_binom.cpp}. Primality in the finite sieve uses
trial division. The short binomial range has its own integer
enumeration in \texttt{check\_short\_binom.cpp}.

\item \begingroup\raggedright \texttt{check\_fifth\_sharp.py} checks the sharpened constants.
The enlarged boxes use \texttt{fifth\_large.cpp} and
\texttt{check\_eighth.cpp}, with an additional GPU check at five.
The mixed-exponent tests use
\texttt{check\_mixed.py} and \texttt{mixed\_count.cpp}.
The numerical radical bounds use \texttt{check\_baker.py},
\texttt{check\_baker\_ranks.py} and \texttt{check\_profile.py}.\par\endgroup
\item \begingroup\raggedright \texttt{check\_11.py} checks the dyadic adjustment.
For five and seven use \texttt{check\_filtered\_bounds.py} and
\texttt{check\_filtered.cpp}. The independent eleven-position
check uses \texttt{plan\_windows.py} and \texttt{cover.cpp}.
The additional obstruction bounds use \texttt{check\_merit\_windows.py}
and \texttt{check\_thirty.py}. Run \texttt{bash verify12.sh} for
these additions and the extended repunit sieves.\par\endgroup
\end{itemize}
The archive's \texttt{README.md} gives the commands and software versions. The files in \texttt{outputs/} are reference results. The checks prove finite arithmetic assertions. They do not prove the external height comparisons.

\section*{Use of artificial intelligence}

The initial draft, calculations and factor searches were prepared with
Claude (Anthropic) using the author's collection of problems and earlier
papers. ChatGPT (OpenAI), working through Codex and parallel research
agents, assisted in the mathematical review, proposed the new local
estimates and applications, drafted proofs, examined references and
wrote and ran verification programs. These tasks included the
degree-sixteen and degree-thirty-two fibres, the rank and gap arguments, the nine-full and consecutive-product arguments, the reductions for
Goormaghtigh's equation and the arithmetic at exponent $83$.
The review also included the tetrahedral fibre, both norm searches,
the unitary rotation, the short binomial sieve, the weighted block minima and the extension of
An's rational-mark argument, including the optimization for binomial
coefficients. The later work included the two proofs at eleven,
the residue searches, the improved local estimates at five, unequal powers, Baker's
alternative and the proposed numerical hypotheses. The initial
modular sieves and the enlarged sieve at five were run on a GPU
and independently repeated on a CPU.
The interval calculations, integer tests and residue certificates were
run on CPUs. Codex also assisted in adapting the proved cyclic
comparison, generating the finite witnesses and formalizing the
unconditional proof of Theorem~\ref{thm:powers}(b).
The Lean verification for this part, with its exact scope, is documented
in~\cite{PM-lean-eleven}. The remaining results are stated with their
respective hypotheses. The manuscript remains a research draft
pending the author's complete line-by-line review.

\appendix

\section{Tables of primes of order one}\label{sec:tables}

The tables give, for each prime index, one prime of order one in the corresponding term. An entry of the form $\mathrm{P}k$ refers to the $k$-digit prime printed in full in Section~\ref{sec:large}, and a dagger marks the primes taken from~\cite{FactorDB}.

{\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{longtable}{rlrlrlrl}
\caption{A prime $p(M_q)$ of order one in $M_q=2^q-1$, for every prime $q\le 1082$. The entry $M_q$ means that $M_q$ itself is prime.}\label{tab:M}\\
\toprule
$q$ & prime & $q$ & prime & $q$ & prime & $q$ & prime\\
\midrule
\endfirsthead
\toprule
$q$ & prime & $q$ & prime & $q$ & prime & $q$ & prime\\
\midrule
\endhead
\bottomrule
\endfoot
2 & $3$ & 3 & $7$ & 5 & $31$ & 7 & $127$\\
11 & $23$ & 13 & $8191$ & 17 & $131071$ & 19 & $524287$\\
23 & $47$ & 29 & $233$ & 31 & $2147483647$ & 37 & $223$\\
41 & $13367$ & 43 & $431$ & 47 & $2351$ & 53 & $6361$\\
59 & $179951$ & 61 & $M_{61}$ & 67 & $193707721$ & 71 & $228479$\\
73 & $439$ & 79 & $2687$ & 83 & $167$ & 89 & $M_{89}$\\
97 & $11447$ & 101 & $7432339208719$ & 103 & $2550183799$ & 107 & $M_{107}$\\
109 & $745988807$ & 113 & $3391$ & 127 & $M_{127}$ & 131 & $263$\\
137 & $\mathrm{P}20$ & 139 & $5625767248687$ & 149 & $\mathrm{P}20$ & 151 & $18121$\\
157 & $60726444167$ & 163 & $150287$ & 167 & $2349023$ & 173 & $730753$\\
179 & $359$ & 181 & $43441$ & 191 & $383$ & 193 & $13821503$\\
197 & $7487$ & 199 & $164504919713$ & 211 & $15193$ & 223 & $18287$\\
227 & $\mathrm{P}17$ & 229 & $1504073$ & 233 & $1399$ & 239 & $479$\\
241 & $22000409$ & 251 & $503$ & 257 & $535006138814359$ & 263 & $23671$\\
269 & $13822297$ & 271 & $15242475217$ & 277 & $1121297$ & 281 & $80929$\\
283 & $9623$ & 293 & $\mathrm{P}26^{\dagger}$ & 307 & $14608903$ & 311 & $5344847$\\
313 & $10960009$ & 317 & $9511$ & 331 & $16937389168607$ & 337 & $18199$\\
347 & $\mathrm{P}23$ & 349 & $1779973928671$ & 353 & $931921$ & 359 & $719$\\
367 & $12479$ & 373 & $25569151$ & 379 & $180818808679$ & 383 & $1440847$\\
389 & $4765678679$ & 397 & $2383$ & 401 & $856971565399$ & 409 & $4480666067023$\\
419 & $839$ & 421 & $614002928307599$ & 431 & $863$ & 433 & $\mathrm{P}20$\\
439 & $104110607$ & 443 & $887$ & 449 & $1256303$ & 457 & $150327409$\\
461 & $2767$ & 463 & $11113$ & 467 & $121606801$ & 479 & $33385343$\\
487 & $4871$ & 491 & $983$ & 499 & $20959$ & 503 & $3213684984979279$\\
509 & $12619129$ & 521 & $M_{521}$ & 523 & $\mathrm{P}69^{\dagger}$ & 541 & $6115209994009$\\
547 & $5471$ & 557 & $3343$ & 563 & $\mathrm{P}25^{\dagger}$ & 569 & $55470673$\\
571 & $5711$ & 577 & $3463$ & 587 & $554129$ & 593 & $104369$\\
599 & $\mathrm{P}23$ & 601 & $3607$ & 607 & $M_{607}$ & 613 & $\mathrm{P}17$\\
617 & $59233$ & 619 & $110183$ & 631 & $\mathrm{P}18$ & 641 & $35897$\\
643 & $3189281$ & 647 & $\mathrm{P}24$ & 653 & $289837969$ & 659 & $1319$\\
661 & $1330270433$ & 673 & $581163767$ & 677 & $1943118631$ & 683 & $1367$\\
691 & $906642603313$ & 701 & $796337$ & 709 & $216868921$ & 719 & $1439$\\
727 & $\mathrm{P}98^{\dagger}$ & 733 & $694653525743$ & 739 & $\mathrm{P}24$ & 743 & $1487$\\
751 & $\mathrm{P}66^{\dagger}$ & 757 & $9815263$ & 761 & $4567$ & 769 & $1591805393$\\
773 & $6864241$ & 787 & $9951597611230279$ & 797 & $2006858753$ & 809 & $\mathrm{P}61^{\dagger}$\\
811 & $326023$ & 821 & $419273207$ & 823 & $\mathrm{P}22$ & 827 & $66161$\\
829 & $72953$ & 839 & $26849$ & 853 & $513740645819473$ & 857 & $6857$\\
859 & $7215601$ & 863 & $8258911$ & 877 & $35081$ & 881 & $26431$\\
883 & $8831$ & 887 & $16173559$ & 907 & $1170031$ & 911 & $1823$\\
919 & $\mathrm{P}17$ & 929 & $13007$ & 937 & $28111$ & 941 & $7529$\\
947 & $295130657$ & 953 & $343081$ & 967 & $23209$ & 971 & $\mathrm{P}53^{\dagger}$\\
977 & $867577$ & 983 & $\mathrm{P}43^{\dagger}$ & 991 & $8218291649$ & 997 & $\mathrm{P}57^{\dagger}$\\
1009 & $3454817$ & 1013 & $6079$ & 1019 & $2039$ & 1021 & $40841$\\
1031 & $2063$ & 1033 & $196271$ & 1039 & $5080711$ & 1049 & $33569$\\
1051 & $3575503$ & 1061 & $\mathrm{P}143^{\dagger}$ & 1063 & $1485761479$ & 1069 & $\mathrm{P}17$\\
\end{longtable}
}
{\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{longtable}{rlrlrlrl}
\caption{A prime $p(W_q)$ of order one in $W_q=(2^q+1)/3$, for every prime $5\le q\le 359$. The entry $W_q$ means that $W_q$ itself is prime.}\label{tab:W}\\
\toprule
$q$ & prime & $q$ & prime & $q$ & prime & $q$ & prime\\
\midrule
\endfirsthead
\toprule
$q$ & prime & $q$ & prime & $q$ & prime & $q$ & prime\\
\midrule
\endhead
\bottomrule
\endfoot
5 & $11$ & 7 & $43$ & 11 & $683$ & 13 & $2731$\\
17 & $43691$ & 19 & $174763$ & 23 & $2796203$ & 29 & $59$\\
31 & $715827883$ & 37 & $1777$ & 41 & $83$ & 43 & $2932031007403$\\
47 & $283$ & 53 & $107$ & 59 & $2833$ & 61 & $W_{61}$\\
67 & $7327657$ & 71 & $56409643$ & 73 & $1753$ & 79 & $W_{79}$\\
83 & $499$ & 89 & $179$ & 97 & $971$ & 101 & $W_{101}$\\
103 & $415141630193$ & 107 & $643$ & 109 & $104124649$ & 113 & $227$\\
127 & $W_{127}$ & 131 & $1049$ & 137 & $1097$ & 139 & $4506937$\\
149 & $1193$ & 151 & $18717738334417$ & 157 & $15073$ & 163 & $11281292593$\\
167 & $W_{167}$ & 173 & $347$ & 179 & $58745093521$ & 181 & $1811$\\
191 & $W_{191}$ & 193 & $6563$ & 197 & $197002597249$ & 199 & $W_{199}$\\
211 & $4643$ & 223 & $219256122131$ & 227 & $297371$ & 229 & $18754643$\\
233 & $467$ & 239 & $340337$ & 241 & $2411$ & 251 & $238451$\\
257 & $37239639534523$ & 263 & $1579$ & 269 & $\mathrm{P}24^{\dagger}$ & 271 & $1627$\\
277 & $25792643401363$ & 281 & $563$ & 283 & $1699$ & 293 & $587$\\
307 & $1249678499$ & 311 & $64067$ & 313 & $W_{313}$ & 317 & $326330579$\\
331 & $5297$ & 337 & $21569$ & 347 & $W_{347}$ & 349 & $131282633$\\
353 & $\mathrm{P}37^{\dagger}$ & 359 & $3536450843$ &  &  &  & \\
\end{longtable}
}
{\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{longtable}{rlrlrlrl}
\caption{A prime $p(F_q)$ of order one in the Fibonacci number $F_q$, for every prime $7\le q\le 1718$ except $q=1543$, where no prime factor of $F_q$ is known. The entry $F_q$ means that $F_q$ itself is prime.}\label{tab:F}\\
\toprule
$q$ & prime & $q$ & prime & $q$ & prime & $q$ & prime\\
\midrule
\endfirsthead
\toprule
$q$ & prime & $q$ & prime & $q$ & prime & $q$ & prime\\
\midrule
\endhead
\bottomrule
\endfoot
7 & $13$ & 11 & $89$ & 13 & $233$ & 17 & $1597$\\
19 & $37$ & 23 & $28657$ & 29 & $514229$ & 31 & $557$\\
37 & $73$ & 41 & $2789$ & 43 & $433494437$ & 47 & $2971215073$\\
53 & $953$ & 59 & $353$ & 61 & $4513$ & 67 & $269$\\
71 & $6673$ & 73 & $9375829$ & 79 & $157$ & 83 & $F_{83}$\\
89 & $1069$ & 97 & $193$ & 101 & $743519377$ & 103 & $519121$\\
107 & $1247833$ & 109 & $827728777$ & 113 & $677$ & 127 & $27941$\\
131 & $F_{131}$ & 137 & $F_{137}$ & 139 & $277$ & 149 & $110557$\\
151 & $5737$ & 157 & $313$ & 163 & $977$ & 167 & $18104700793$\\
173 & $1639343785721$ & 179 & $21481$ & 181 & $8689$ & 191 & $4870723671313$\\
193 & $9465278929$ & 197 & $15761$ & 199 & $397$ & 211 & $22504837$\\
223 & $4013$ & 227 & $23609$ & 229 & $457$ & 233 & $139801$\\
239 & $10037$ & 241 & $11042621$ & 251 & $582416774750273$ & 257 & $5653$\\
263 & $4733$ & 269 & $5381$ & 271 & $449187076348273$ & 277 & $\mathrm{P}27$\\
281 & $174221$ & 283 & $10753$ & 293 & $64390759997$ & 307 & $613$\\
311 & $837833$ & 313 & $1877$ & 317 & $1307309$ & 331 & $29129$\\
337 & $673$ & 347 & $324097$ & 349 & $1358309$ & 353 & $736357$\\
359 & $F_{359}$ & 367 & $733$ & 373 & $2237$ & 379 & $757$\\
383 & $1639241$ & 389 & $2333$ & 397 & $\mathrm{P}36^{\dagger}$ & 401 & $13885829$\\
409 & $4909$ & 419 & $11623061$ & 421 & $11789$ & 431 & $F_{431}$\\
433 & $F_{433}$ & 439 & $877$ & 443 & $8861$ & 449 & $F_{449}$\\
457 & $6397$ & 461 & $26737$ & 463 & $2777$ & 467 & $\mathrm{P}38^{\dagger}$\\
479 & $2637373$ & 487 & $1949$ & 491 & $1621212105820049$ & 499 & $997$\\
503 & $10061$ & 509 & $F_{509}$ & 521 & $9377$ & 523 & $8369$\\
541 & $54101$ & 547 & $1093$ & 557 & $\mathrm{P}18$ & 563 & $10133$\\
569 & $F_{569}$ & 571 & $F_{571}$ & 577 & $1153$ & 587 & $3080261369$\\
593 & $3557$ & 599 & $4304994428485397$ & 601 & $\mathrm{P}17$ & 607 & $1213$\\
613 & $\mathrm{P}59^{\dagger}$ & 617 & $234461$ & 619 & $1237$ & 631 & $593141$\\
641 & $149993$ & 643 & $5077129$ & 647 & $4381535761$ & 653 & $\mathrm{P}29^{\dagger}$\\
659 & $\mathrm{P}30^{\dagger}$ & 661 & $25117$ & 673 & $282661$ & 677 & $212741833$\\
683 & $258173$ & 691 & $8346682124689$ & 701 & $42061$ & 709 & $63428557^{\dagger}$\\
719 & $\mathrm{P}27^{\dagger}$ & 727 & $1453$ & 733 & $379693$ & 739 & $\mathrm{P}17$\\
743 & $\mathrm{P}30^{\dagger}$ & 751 & $551233$ & 757 & $10597$ & 761 & $36529$\\
769 & $50753$ & 773 & $4637$ & 787 & $47221$ & 797 & $1784390549$\\
809 & $48541$ & 811 & $48661$ & 821 & $39409$ & 823 & $29629$\\
827 & $183593$ & 829 & $1657$ & 839 & $15422497$ & 853 & $13649$\\
857 & $\mathrm{P}39^{\dagger}$ & 859 & $108233$ & 863 & $327941$ & 877 & $1753$\\
881 & $264301$ & 883 & $5297$ & 887 & $74509$ & 907 & $2069773$\\
911 & $107578169$ & 919 & $23893$ & 929 & $11149$ & 937 & $1873$\\
941 & $2981089$ & 947 & $93251696081$ & 953 & $148320002521$ & 967 & $1933$\\
971 & $52433$ & 977 & $42989$ & 983 & $5897$ & 991 & $\mathrm{P}28$\\
997 & $1993$ & 1009 & $2017$ & 1013 & $4374133$ & 1019 & $44006533$\\
1021 & $14293$ & 1031 & $2083628317$ & 1033 & $20308781$ & 1039 & $8457461$\\
1049 & $84872012481121$ & 1051 & $116035312373$ & 1061 & $93514417$ & 1063 & $224221020017$\\
1069 & $2137$ & 1087 & $4349$ & 1091 & $\mathrm{P}71^{\dagger}$ & 1093 & $17489$\\
1097 & $243533$ & 1103 & $72797$ & 1109 & $29095502201$ & 1117 & $20166317$\\
1123 & $6737$ & 1129 & $9168843087905453$ & 1151 & $23021$ & 1153 & $6917$\\
1163 & $134909$ & 1171 & $114757$ & 1181 & $5453857$ & 1187 & $3427272581$\\
1193 & $2756569661$ & 1201 & $1169173501$ & 1213 & $43669$ & 1217 & $53549$\\
1223 & $\mathrm{P}72^{\dagger}$ & 1229 & $133806106229561$ & 1231 & $\mathrm{P}47^{\dagger}$ & 1237 & $2473$\\
1249 & $182353$ & 1259 & $28153153906621$ & 1277 & $933793481$ & 1279 & $2557$\\
1283 & $410561$ & 1289 & $\mathrm{P}18$ & 1291 & $2795980669$ & 1297 & $2593$\\
1301 & $6400921$ & 1303 & $7817$ & 1307 & $26141$ & 1319 & $1010353$\\
1321 & $18493$ & 1327 & $5309$ & 1361 & $29605206941$ & 1367 & $\mathrm{P}29^{\dagger}$\\
1373 & $\mathrm{P}55^{\dagger}$ & 1381 & $189705209$ & 1399 & $2797$ & 1409 & $5052673$\\
1423 & $12854269213$ & 1427 & $7394713$ & 1429 & $2857$ & 1433 & $581797$\\
1439 & $39330749$ & 1447 & $91479341$ & 1451 & $49333$ & 1453 & $\mathrm{P}47^{\dagger}$\\
1459 & $2917$ & 1471 & $20593$ & 1481 & $11119349$ & 1483 & $2016881$\\
1487 & $16760408322193$ & 1489 & $107209$ & 1493 & $\mathrm{P}51^{\dagger}$ & 1499 & $17989$\\
1511 & $\mathrm{P}48^{\dagger}$ & 1523 & $56070769$ & 1531 & $46582692857$ & 1543 & ---\\
1549 & $133213$ & 1553 & $195677$ & 1559 & $134918977$ & 1567 & $6269$\\
1571 & $12569$ & 1579 & $37235977$ & 1583 & $9497$ & 1597 & $\mathrm{P}32^{\dagger}$\\
1601 & $12348378932261$ & 1607 & $151057$ & 1609 & $3217$ & 1613 & $9677$\\
1619 & $79827644441$ & 1621 & $223697$ & 1627 & $3253$ & 1637 & $14131063418369$\\
1657 & $3313$ & 1663 & $3751729$ & 1667 & $1377094300453$ & 1669 & $169179853$\\
1693 & $44017$ & 1697 & $15728746321$ & 1699 & $10193$ & 1709 & $\mathrm{P}18$\\
\end{longtable}
}
{\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{longtable}{rlrlrlrl}
\caption{A prime $p(L_q)$ of order one in the Lucas number $L_q$, for every prime $5\le q\le 1619$. The entry $L_q$ means that $L_q$ itself is prime.}\label{tab:L}\\
\toprule
$q$ & prime & $q$ & prime & $q$ & prime & $q$ & prime\\
\midrule
\endfirsthead
\toprule
$q$ & prime & $q$ & prime & $q$ & prime & $q$ & prime\\
\midrule
\endhead
\bottomrule
\endfoot
5 & $11$ & 7 & $29$ & 11 & $199$ & 13 & $521$\\
17 & $3571$ & 19 & $9349$ & 23 & $139$ & 29 & $59$\\
31 & $3010349$ & 37 & $54018521$ & 41 & $370248451$ & 43 & $6709$\\
47 & $6643838879$ & 53 & $119218851371$ & 59 & $709$ & 61 & $5600748293801$\\
67 & $4021$ & 71 & $688846502588399$ & 73 & $151549$ & 79 & $L_{79}$\\
83 & $35761381$ & 89 & $179$ & 97 & $3299$ & 101 & $809$\\
103 & $619$ & 107 & $47927441$ & 109 & $128621$ & 113 & $L_{113}$\\
127 & $509$ & 131 & $1049$ & 137 & $541721291$ & 139 & $30859$\\
149 & $952111$ & 151 & $1511$ & 157 & $39980051$ & 163 & $1043201$\\
167 & $766531$ & 173 & $78889$ & 179 & $359$ & 181 & $97379$\\
191 & $22921$ & 193 & $303011$ & 197 & $\mathrm{P}17$ & 199 & $2389$\\
211 & $33128448586319$ & 223 & $209621$ & 227 & $39499$ & 229 & $6871$\\
233 & $818757341$ & 239 & $479$ & 241 & $1156801$ & 251 & $15061$\\
257 & $2107028233569599$ & 263 & $1579$ & 269 & $13451$ & 271 & $59621$\\
277 & $1109$ & 281 & $20567460049$ & 283 & $1699$ & 293 & $287141$\\
307 & $1229$ & 311 & $34211$ & 313 & $L_{313}$ & 317 & $4014648883841$\\
331 & $526291$ & 337 & $21569$ & 347 & $662771$ & 349 & $\mathrm{P}20$\\
353 & $L_{353}$ & 359 & $719$ & 367 & $2298889$ & 373 & $2239$\\
379 & $342912379$ & 383 & $7901291$ & 389 & $\mathrm{P}19$ & 397 & $\mathrm{P}24$\\
401 & $1775629$ & 409 & $1427411$ & 419 & $839$ & 421 & $1995541$\\
431 & $188779$ & 433 & $12361187009$ & 439 & $4391$ & 443 & $2659$\\
449 & $369079$ & 457 & $143392891$ & 461 & $2757586237369$ & 463 & $106332581$\\
467 & $72176719$ & 479 & $4717331869$ & 487 & $4871$ & 491 & $3929$\\
499 & $10979$ & 503 & $L_{503}$ & 509 & $1019$ & 521 & $\mathrm{P}23$\\
523 & $20921$ & 541 & $3697129081$ & 547 & $33717760469$ & 557 & $916159171$\\
563 & $28151$ & 569 & $280587322711$ & 571 & $1414424101$ & 577 & $31159$\\
587 & $102139$ & 593 & $13407731$ & 599 & $89228239$ & 601 & $6011$\\
607 & $\mathrm{P}22$ & 613 & $L_{613}$ & 617 & $L_{617}$ & 619 & $\mathrm{P}35^{\dagger}$\\
631 & $44171$ & 641 & $12821$ & 643 & $1604929$ & 647 & $12941$\\
653 & $3919$ & 659 & $1319$ & 661 & $6193571$ & 673 & $\mathrm{P}53^{\dagger}$\\
677 & $771781$ & 683 & $67040549$ & 691 & $1458011$ & 701 & $1597304209$\\
709 & $207029$ & 719 & $1439$ & 727 & $17090774011$ & 733 & $2362047163951$\\
739 & $916361$ & 743 & $30088529$ & 751 & $405541$ & 757 & $166541$\\
761 & $12523836359$ & 769 & $451602701611$ & 773 & $17769677621$ & 787 & $31481$\\
797 & $11159$ & 809 & $1619$ & 811 & $241679$ & 821 & $187189$\\
823 & $\mathrm{P}27^{\dagger}$ & 827 & $1257041$ & 829 & $\mathrm{P}19$ & 839 & $25171$\\
853 & $\mathrm{P}19$ & 857 & $\mathrm{P}32^{\dagger}$ & 859 & $169755581$ & 863 & $L_{863}$\\
877 & $12952354065601$ & 881 & $200869$ & 883 & $8831$ & 887 & $150791$\\
907 & $2960449$ & 911 & $19423613201$ & 919 & $229751$ & 929 & $\mathrm{P}67^{\dagger}$\\
937 & $9371$ & 941 & $733981$ & 947 & $\mathrm{P}41^{\dagger}$ & 953 & $8316278261$\\
967 & $125711$ & 971 & $\mathrm{P}24$ & 977 & $13679$ & 983 & $\mathrm{P}18$\\
991 & $191091912727379$ & 997 & $3989$ & 1009 & $1373313908971$ & 1013 & $6079$\\
1019 & $2039$ & 1021 & $30631$ & 1031 & $\mathrm{P}37^{\dagger}$ & 1033 & $161149$\\
1039 & $10391$ & 1049 & $2099$ & 1051 & $1514184109$ & 1061 & $\mathrm{P}39^{\dagger}$\\
1063 & $15157348891$ & 1069 & $10691$ & 1087 & $20143397009$ & 1091 & $17271503606219$\\
1093 & $72139$ & 1097 & $L_{1097}$ & 1103 & $6619$ & 1109 & $13309$\\
1117 & $69846011$ & 1123 & $54936414329$ & 1129 & $203221$ & 1151 & $\mathrm{P}23$\\
1153 & $3605979829$ & 1163 & $628021$ & 1171 & $56209$ & 1181 & $59051$\\
1187 & $\mathrm{P}20$ & 1193 & $851952319$ & 1201 & $12011$ & 1213 & $1389753509$\\
1217 & $255571$ & 1223 & $264169$ & 1229 & $2459$ & 1231 & $219119$\\
1237 & $\mathrm{P}23$ & 1249 & $\mathrm{P}115^{\dagger}$ & 1259 & $166189$ & 1277 & $\mathrm{P}133^{\dagger}$\\
1279 & $\mathrm{P}68^{\dagger}$ & 1283 & $4203109$ & 1289 & $2579$ & 1291 & $12911$\\
1297 & $\mathrm{P}17$ & 1301 & $429331686043961$ & 1303 & $14026497720551$ & 1307 & $227419$\\
1319 & $55883368259$ & 1321 & $1477165979$ & 1327 & $490991$ & 1361 & $L_{1361}$\\
1367 & $984241$ & 1373 & $2067739$ & 1381 & $24859$ & 1399 & $562399$\\
1409 & $2819$ & 1423 & $41474759$ & 1427 & $833844619$ & 1429 & $11263379$\\
1433 & $8599$ & 1439 & $2879$ & 1447 & $3695639$ & 1451 & $3494009$\\
1453 & $210897139$ & 1459 & $14591$ & 1471 & $44131$ & 1481 & $289282186799$\\
1483 & $68219$ & 1487 & $29741$ & 1489 & $19391899021189$ & 1493 & $\mathrm{P}39^{\dagger}$\\
1499 & $2999$ & 1511 & $698003429$ & 1523 & $54829$ & 1531 & $116871469542341$\\
1543 & $70979$ & 1549 & $4228771$ & 1553 & $9319$ & 1559 & $3119$\\
1567 & $1612684319$ & 1571 & $3159861657311$ & 1579 & $15791$ & 1583 & $\mathrm{P}18$\\
1597 & $6389$ & 1601 & $336211$ & 1607 & $28225349$ & 1609 & $16091$\\
1613 & $9679$ & 1619 & $19429$ &  &  &  & \\
\end{longtable}
}

\subsection{The large primes}\label{sec:large}

The primes with more than \LargeCut{} digits that occur in Tables~\ref{tab:M}--\ref{tab:L}, other than the terms that are themselves prime, are listed here in full, labelled by the term they divide.

\begingroup
\linespread{0.90}\selectfont
{\footnotesize
\begin{description}[leftmargin=3.4em, labelwidth=3.0em, labelsep=0.4em, itemsep=1pt, parsep=0pt, font=\normalfont]
\item[$M_{137}$]\,\bignum{32032215596496435569}
\item[$M_{149}$]\,\bignum{86656268566282183151}
\item[$M_{227}$]\,\bignum{26986333437777017}
\item[$M_{293}$]$^{\dagger}$\,\bignum{40122362455616221971122353}
\item[$M_{347}$]\,\bignum{14143189112952632419639}
\item[$M_{433}$]\,\bignum{22086765417396827057}
\item[$M_{523}$]$^{\dagger}$\,\bignum{160188778313202118610543685368878688932828701136501444932217468039063}
\item[$M_{563}$]$^{\dagger}$\,\bignum{2815747080256641401887817}
\item[$M_{599}$]\,\bignum{16659379034607403556537}
\item[$M_{613}$]\,\bignum{44599476833089207}
\item[$M_{631}$]\,\bignum{333628015107245479}
\item[$M_{647}$]\,\bignum{303303806129303896428103}
\item[$M_{727}$]$^{\dagger}$\,\bignum{17606291711815434037934881872331611670777491166445300472749449436575622328171096762265466521858927}
\item[$M_{739}$]\,\bignum{184603056517613273120809}
\item[$M_{751}$]$^{\dagger}$\,\bignum{227640245125324450927745881868402667694620457976381782672549806487}
\item[$M_{809}$]$^{\dagger}$\,\bignum{4148386731260605647525186547488842396461625774241327567978137}
\item[$M_{823}$]\,\bignum{1460915248436556406607}
\item[$M_{919}$]\,\bignum{33554520197234177}
\item[$M_{971}$]$^{\dagger}$\,\bignum{23917104973173909566916321016011885041962486321502513}
\item[$M_{983}$]$^{\dagger}$\,\bignum{1808226257914551209964473260866417929207023}
\item[$M_{997}$]$^{\dagger}$\,\bignum{167560816514084819488737767976263150405095191554732902607}
\item[$M_{1061}$]$^{\dagger}$\,\bignum{46817226351072265620777670675006972301618979214252832875068976303839400413682313921168154465151768472420980044715745858522803980473207943564433}
\item[$M_{1069}$]\,\bignum{17481727674576239}
\item[$W_{269}$]$^{\dagger}$\,\bignum{424255915796187428893811}
\item[$W_{353}$]$^{\dagger}$\,\bignum{3803909572078746837295094051706948091}
\item[$F_{277}$]\,\bignum{505471005740691524853293621}
\item[$F_{397}$]$^{\dagger}$\,\bignum{135263838653434038307643992992133441}
\item[$F_{467}$]$^{\dagger}$\,\bignum{73330281865487664068079924400662001093}
\item[$F_{557}$]\,\bignum{753249714226730309}
\item[$F_{601}$]\,\bignum{22549039789436761}
\item[$F_{613}$]$^{\dagger}$\,\bignum{89824816176020664407957288521932489478482660934516789842973}
\item[$F_{653}$]$^{\dagger}$\,\bignum{62717654313498903288590615641}
\item[$F_{659}$]$^{\dagger}$\,\bignum{693082088640921294810854855809}
\item[$F_{719}$]$^{\dagger}$\,\bignum{817691446812956253389205301}
\item[$F_{739}$]\,\bignum{76566426675034441}
\item[$F_{743}$]$^{\dagger}$\,\bignum{537771403239312279772324930133}
\item[$F_{857}$]$^{\dagger}$\,\bignum{188114752716182481542615469389235776029}
\item[$F_{991}$]\,\bignum{1284145418062487805715353557}
\item[$F_{1091}$]$^{\dagger}$\,\bignum{13126104546421803634380630263104078519429043694065692605495299885243873}
\item[$F_{1223}$]$^{\dagger}$\,\bignum{250626653357000176109507458647263846240161438143339215342835761187616181}
\item[$F_{1231}$]$^{\dagger}$\,\bignum{59482830935187123166942554591028067918126168713}
\item[$F_{1289}$]\,\bignum{637214282142268373}
\item[$F_{1367}$]$^{\dagger}$\,\bignum{23600761633114379785308959441}
\item[$F_{1373}$]$^{\dagger}$\,\bignum{1660628743985115694406751909133039664414423654917008893}
\item[$F_{1453}$]$^{\dagger}$\,\bignum{13067284222248951203625402199798223462869795253}
\item[$F_{1493}$]$^{\dagger}$\,\bignum{158922162297681344233923761752107956816928290909081}
\item[$F_{1511}$]$^{\dagger}$\,\bignum{445468358887160160479248162548281910795216820009}
\item[$F_{1597}$]$^{\dagger}$\,\bignum{11144839714262653068143078433637}
\item[$F_{1709}$]\,\bignum{190101891523194401}
\item[$L_{197}$]\,\bignum{31498587119111339}
\item[$L_{349}$]\,\bignum{81922033248592814089}
\item[$L_{389}$]\,\bignum{3904919893017807509}
\item[$L_{397}$]\,\bignum{138787200818838488796281}
\item[$L_{521}$]\,\bignum{26698303031240509089959}
\item[$L_{607}$]\,\bignum{1998568519854223633759}
\item[$L_{619}$]$^{\dagger}$\,\bignum{13532654250972086714565765232740689}
\item[$L_{673}$]$^{\dagger}$\,\bignum{46523137415548703309380746547451067704348530289796899}
\item[$L_{823}$]$^{\dagger}$\,\bignum{892500476268161887047522701}
\item[$L_{829}$]\,\bignum{3686507827604259331}
\item[$L_{853}$]\,\bignum{5099295571518325369}
\item[$L_{857}$]$^{\dagger}$\,\bignum{45432739195282771730113230930859}
\item[$L_{929}$]$^{\dagger}$\,\bignum{1002836025764727871725835585359422036513240549613889661672460206621}
\item[$L_{947}$]$^{\dagger}$\,\bignum{65032070834719585026647900836152206261939}
\item[$L_{971}$]\,\bignum{757184232044672479316201}
\item[$L_{983}$]\,\bignum{266198101145100101}
\item[$L_{1031}$]$^{\dagger}$\,\bignum{1677581772417730378025665438026210401}
\item[$L_{1061}$]$^{\dagger}$\,\bignum{486071254993997585690596683493981937971}
\item[$L_{1151}$]\,\bignum{23220461662840659273761}
\item[$L_{1187}$]\,\bignum{70241589087940079281}
\item[$L_{1237}$]\,\bignum{19109912062123877384099}
\item[$L_{1249}$]$^{\dagger}$\,\bignum{1230907246701748850213178915950086177557919307463961418238191238338563780421891858424331033928188919064775254538919}
\item[$L_{1277}$]$^{\dagger}$\,\bignum{1968713615111618271539160277061755340724636268324928756535818414815976263634266978986498520053266230149202510193251991913203540371799}
\item[$L_{1279}$]$^{\dagger}$\,\bignum{11796685657411858681673189671529474078015358355745635406322085184849}
\item[$L_{1297}$]\,\bignum{20577751330299769}
\item[$L_{1493}$]$^{\dagger}$\,\bignum{471465445160567250247703033480271503959}
\item[$L_{1583}$]\,\bignum{146913589015862531}
\end{description}
}
\endgroup

\end{document}